\documentclass[11pt,a4paper]{article}
\def\pharelang{en}

\providecommand{\pharelang}{en}
\newif\ifphareFR
\makeatletter
\def\phare@fr{fr}
\ifx\pharelang\phare@fr\phareFRtrue\else\phareFRfalse\fi
\makeatother

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\ifphareFR
  \usepackage[english,main=french]{babel}
\else
  \usepackage[english]{babel}
\fi

\usepackage[a4paper,margin=2.55cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[autostyle=true]{csquotes}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning,fit}
\usepackage{rotating}
\usepackage{pdflscape}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots}
\definecolor{figbleu}{HTML}{2171B5}
\definecolor{figbleuclair}{HTML}{9ECAE1}
\definecolor{figorange}{HTML}{E6550D}
\definecolor{figvert}{HTML}{31A354}
\definecolor{figgris}{HTML}{969696}
\newcounter{figlettre}
\newcommand{\figurelettree}{\stepcounter{figlettre}\addtocounter{figure}{-1}%
  \renewcommand{\thefigure}{\Alph{figlettre}}%
  \renewcommand{\theHfigure}{lettre.\arabic{figlettre}}}

\usepackage[most]{tcolorbox}
\newtcolorbox{cadre}{enhanced,colback=white,colframe=black!80,boxrule=0.6pt,
  arc=0pt,left=8pt,right=8pt,top=4pt,bottom=4pt}
\usepackage{xr-hyper}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Jean-Bernard Dit Adam}}
\makeatletter
\let\phare@MakeRemoteAction\Hy@MakeRemoteAction
\def\phare@zero{0}
\def\Hy@MakeRemoteAction{\ifx\Hy@href@page\phare@zero\let\Hy@href@page\@empty\fi\phare@MakeRemoteAction}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newenvironment{idea}{\begin{proof}[Idea of the proof]}{\end{proof}}

\newcommand{\thmw}{Theorem}
\newcommand{\propw}{Proposition}
\newcommand{\lemw}{Lemma}
\newcommand{\corw}{Corollary}
\newcommand{\defw}{Definition}

\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Ploc}{\PP_{\loc}}
\newcommand{\Eloc}{\EE_{\loc}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}

\newcommand{\fp}{\mathfrak p}
\newcommand{\fX}{\mathfrak X}

\newcommand{\sM}{\mathsf M}
\newcommand{\sP}{\mathsf P}

\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}

\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\Imac}{I_{\mathrm{mac}}}

\newcommand{\sw}{\mathsf w}
\newcommand{\sW}{\mathsf W}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fe}{\mathfrak e}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fs}{\mathfrak s}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cX}{\mathcal X}
\newcommand{\sL}{\mathsf L}
\newcommand{\cR}{\mathcal R}
\newcommand{\etr}{\varepsilon^{\mathrm{tr}}_n}

\newcommand{\RLpre}[2]{J.-B.~Dit Adam, \enquote{#1}, preprint, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.#2}{\nolinkurl{doi:10.5281/zenodo.#2}}.}

\usepackage{afterpage}
\newcommand{\phareStretch}[1]{\renewcommand{\arraystretch}{#1}}
\newcommand{\phareET}[1]{\parbox[t]{4.3cm}{\raggedright #1\strut}}
\newcommand{\phareOBS}[1]{\parbox[t]{6.3cm}{\raggedright #1\strut}}
\newcommand{\phareRefnameIA}{\renewcommand{\refname}{AI use: methodological reference and AI-graphy}}
\newcommand{\chapeau}[1]{{\normalsize\scshape FHK programme over $\FF_q[t]$ --- #1}\\[4mm]}
\hypersetup{pdftitle={The Fyodorov-Hiary-Keating conjecture for quadratic L-functions over function fields. I. Upper bounds}}
\title{\chapeau{synthesis, paper~I/II}The Fyodorov--Hiary--Keating conjecture for quadratic $L$-functions over function fields.\\ I.~Upper bounds}
\author{
  Jean-Bernard Dit Adam \\
  \small\href{mailto:role14@proton.me}{\texttt{role14@proton.me}}
}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $q$ be a power of an odd prime and let $D$ be a uniformly random monic squarefree polynomial of degree $n$ in $\FF_q[t]$. We bound from above the upper tail of $\max_{t\in\RR}\log\lvert L(\frac12+it,\chi_D)\rvert-\log n+\frac34\log\log n$. Over the whole period, the probability that it exceeds $y$ is at most $C(q)(1+y)e^{-y}$ for $1\le y\le\frac1{100}\log n$ and, for every $\eta\in\,]0,\frac1{10}]$, at most $C(q,\eta)e^{-y}$ for $y\ge(\frac12+\eta)\log n$. On the macroscopic window, away from the symmetry points, it is at most $C(q)(1+y)e^{-2y}$ for every $y\ge1$. The proof adapts the iteration scheme of Arguin, Bourgade and Radziwiłł: the points are sorted by their distance to the symmetry points, where a squares term raises the field, and, in each slice, barriers are imposed on a windowed tube, with a twisted fourth moment computed in a local model. A separately published proof, which follows this scheme with an upper barrier anchored at the elbow of the walk of partial sums, shows that the probability over the whole period is at most $C_{\mathrm{ex}}(q)e^{-y}$ for $0\le y\le\frac1{100}\log n$, without the factor $1+y$; together with the lower bound of Paper~II, it is of exact order $e^{-y}$ for $n$ large enough and $1\le y\le\frac1{100}\log n$.
\end{abstract}

\begin{quote}\footnotesize\raggedright
\textbf{Keywords:} Fyodorov--Hiary--Keating conjecture; quadratic $L$-functions over $\FF_q[t]$; maximum on the critical line; upper tail; barrier method; twisted fourth moment; symmetry points; local model; exact order; anchored barrier.

\textbf{Mathematics Subject Classification (MSC 2020):} 11M38, 11M50, 60G70, 60F10, 11K65.
\end{quote}

\tableofcontents

\section{Introduction}\label{I:sec:intro}

We bound from above the upper tail of the maximum of quadratic Dirichlet $L$-functions over $\FF_q[t]$ on the critical line, at the scale of the conjecture of Fyodorov, Hiary and Keating, on the whole period, on a window away from the symmetry points, and for large deviations.

\subsection{Notation and results}\label{I:ss:results}

\textbf{Notation.} Throughout, $q$ is a power of an odd prime and $n\ge2$ is an integer. Let $\cH_n$ be the set of monic squarefree polynomials of degree $n$ in $\FF_q[t]$, let $D$ be uniform in $\cH_n$, with probability $\PP_D$, and let $L(s,\chi_D)$ be the $L$-function of the quadratic character $\chi_D=(D/\cdot)$ (\S\ref{I:ss:L}). The function $t\mapsto\lvert L(\frac12+it,\chi_D)\rvert$ is even and periodic of period $2\fp$, with $\fp=\pi/\log q$; it is symmetric about every point of $\fp\ZZ$, the \emph{symmetry points}. Put $s(t)=\dist(t,\fp\ZZ)$, $\Imac=[\frac14\fp,\frac34\fp]$ (the \emph{macroscopic window}) and
\[\sM_n=\max_{t\in\RR}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert,\qquad N=\log n,\qquad m_n=N-\tfrac34\log N .\]
Constants written $C(q)$, $C(q,\eta)$ depend only on $q$ and on the parameters indicated; Table~\ref{I:tab:constants} lists the constants that appear in the statements.

\begin{cadre}
\begin{theorem}\label{I:t:main}
Let $q$ be a power of an odd prime.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{(The period.)} There is $C(q)$ such that, for every integer $n\ge2$ and every $1\le y\le\frac N{100}$,
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C(q)\,(1+y)\,e^{-y}.\]
\item \emph{(Large deviations.)} For every $\eta\in\,]0,\frac1{10}]$, there is $C(q,\eta)$ such that, for every integer $n\ge2$,
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le\begin{cases}C(q,\eta)\,e^{-y}\,n^{-\eta^2/8}&\text{if}\ (\frac12+\eta)N\le y\le N,\\ C(q,\eta)\,e^{-y}&\text{if}\ y>N.\end{cases}\]
\item \emph{(The macroscopic window.)} There is $C(q)$ such that, for every integer $n\ge2$ and every $y\ge1$,
\[\PP_D\Bigl(\sup_{t\in\Imac}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>m_n+y\Bigr)\le C(q)\,(1+y)\,e^{-2y}.\]
\end{enumerate}
\end{theorem}
\end{cadre}

\begin{cadre}
\begin{corollary}\label{I:c:tight}
For every $\varepsilon\in\,]0,1[$, there is $y=y(\varepsilon,q)\ge1$ such that $\PP_D(\sM_n>m_n+y)\le\varepsilon$ for every integer $n$ with $\log n\ge100\,y$.
\end{corollary}
\end{cadre}

Theorem~\ref{I:t:main} and Corollary~\ref{I:c:tight} are proved in \S\ref{I:ss:proofmain}. The body contains two further bounds. Away from the symmetry points, for every integer $\gamma_0\ge0$, the supremum over $\{s(t)\ge e^{-\gamma_0}\}$ exceeds $m_n+y$ with probability at most $C(q)\,e^{\gamma_0}(1+y)e^{-2y}$ if $1\le y\le\frac N{200}$ (Theorem~\ref{I:t:offsym}), and at most $C(q)\,e^{\gamma_0-2y}$ if $y\ge\max\{\frac N{200},3\gamma_0\}$ (Theorem~\ref{I:t:far}). With a single constant, $\PP_D(\sM_n>m_n+y)\le C(q,\eta)(1+y)e^{-y}$ for every $y\in[1,\frac N{100}]\cup[(\frac12+\eta)N,\infty[$ (Corollary~\ref{I:c:unif}). Figure~\ref{I:f:F1} shows the ranges of $y$.

On the period, a separately published proof \cite{P16} removes the factor $1+y$ of Theorem~\ref{I:t:main}(a).

\begin{cadre}
\begin{theorem}[Upper bound of exact order on the period, after {\cite[\thmw~1.1(i)]{P16}}]\label{I:t:exact}
Let $q$ be a power of an odd prime, and let $C_{\mathrm{ex}}(q)$ be the constant \cite[(7.2)]{P16}; one has $\log C_{\mathrm{ex}}(q)\ge2^{10020}+6\log(q+1)$. For every integer $n\ge2$ and every $0\le y\le\frac N{100}$,
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C_{\mathrm{ex}}(q)\,e^{-y}.\]
\end{theorem}
\end{cadre}

For $n\ge3$, let $2g=n-1-\ind_{2\mid n}$, the number $n'$ of Theorem~\ref{I:t:weil}, and $m_{2g}=\log(2g)-\frac34\log\log(2g)$; for every $0\le y\le\frac1{100}\log(2g)$, $\PP_D(\sM_n>m_{2g}+y)\le2\,C_{\mathrm{ex}}(q)\,e^{-y}$ \cite[\thmw~1.1(ii)]{P16}. Theorem~\ref{I:t:main}(a) is Theorem~\ref{I:t:period}, proved in \S\ref{I:sec:period}; Theorem~\ref{I:t:exact} is proved in \cite{P16}, which follows the scheme of \S\ref{I:sec:period}, and \S\ref{I:ss:exact} describes its steps.

On the period, by Theorem~\ref{I:t:exact} and the lower bound of \cite[\thmw~1.1(iii)(a)]{PII}, the upper tail is of exact order $e^{-y}$: for every integer $n\ge n_c(q)$ and every $1\le y\le\frac N{100}$,
\[c_\sharp(q)\,e^{-y}\le\PP_D\bigl(\sM_n>m_n+y\bigr)\le C_{\mathrm{ex}}(q)\,e^{-y},\]
where $c_\sharp(q)>0$ and $n_c(q)$ are the constant and the threshold of that theorem. On $\Imac$, the bound is of order $(1+y)e^{-2y}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\foreach \yy/\lab in {2.6/{the period, (a)--(b)},1.5/{$s(t)\ge e^{-\gamma_0}$},0.4/{$\Imac$, (c)}}
  {\node[anchor=east] at (3.6,\yy) {\lab};}
\node[anchor=east,align=right] at (3.6,3.7) {the period,\\ Theorem~\ref{I:t:exact}};
\draw[-{Latex[length=2mm]},black!60] (3.8,4.55) -- (15.6,4.55) node[right] {$y$};
\draw[densely dotted,black!55] (4.4,4.48) -- (4.4,0.1);
\fill[figbleu!15] (3.95,3.42) rectangle (9.0,3.98);
\draw[figbleu] (3.95,3.42) rectangle (9.0,3.98);
\node at (6.475,3.7) {$C_{\mathrm{ex}}(q)\,e^{-y}$};
\fill[figbleuclair!45] (4.4,2.32) rectangle (9.0,2.88);
\draw[black!70] (4.4,2.32) rectangle (9.0,2.88);
\node at (6.7,2.6) {$C(q)\,(1+y)\,e^{-y}$};
\fill[figbleu!30] (11.0,2.32) rectangle (13.6,2.88);
\fill[figbleuclair!45] (13.6,2.32) rectangle (15.4,2.88);
\draw[black!70] (15.4,2.32) -- (11.0,2.32) -- (11.0,2.88) -- (15.4,2.88) (13.6,2.32) -- (13.6,2.88);
\node[font=\scriptsize] at (12.3,2.6) {$C(q,\eta)\,e^{-y}\,n^{-\eta^2/8}$};
\node[font=\scriptsize] at (14.5,2.6) {$C(q,\eta)\,e^{-y}$};
\draw[-{Latex[length=1.6mm]},black!70] (15.4,2.6) -- (15.85,2.6);
\node[black!60,font=\scriptsize\itshape] at (10.0,2.6) {not covered};
\fill[figbleuclair!45] (4.4,1.22) rectangle (7.0,1.78);
\draw[black!70] (4.4,1.22) rectangle (7.0,1.78);
\node[font=\scriptsize] at (5.7,1.5) {$C(q)\,e^{\gamma_0}(1+y)e^{-2y}$};
\fill[figbleuclair!45] (7.6,1.22) rectangle (15.4,1.78);
\draw[black!70] (15.4,1.22) -- (7.6,1.22) -- (7.6,1.78) -- (15.4,1.78);
\node at (11.5,1.5) {$C(q)\,e^{\gamma_0-2y}$};
\draw[-{Latex[length=1.6mm]},black!70] (15.4,1.5) -- (15.85,1.5);
\node[anchor=north,font=\scriptsize] at (7.6,1.2) {$\max\{\frac N{200},3\gamma_0\}$};
\fill[figbleuclair!45] (4.4,0.12) rectangle (15.4,0.68);
\draw[black!70] (15.4,0.12) -- (4.4,0.12) -- (4.4,0.68) -- (15.4,0.68);
\node at (9.9,0.4) {$C(q)\,(1+y)\,e^{-2y}$};
\draw[-{Latex[length=1.6mm]},black!70] (15.4,0.4) -- (15.85,0.4);
\foreach \xx/\lab in {3.95/{$0$},4.4/{$1$},7.0/{$\frac N{200}$},9.0/{$\frac N{100}$},11.0/{$(\frac12+\eta)N$},13.6/{$N$}}
  {\draw[black!60] (\xx,4.48) -- (\xx,4.62); \node[anchor=south,inner sep=1.5pt] at (\xx,4.62) {\lab};}
\end{tikzpicture}
\caption{The ranges of $y$ of the upper bounds, to a schematic scale ($N=\log n$, $\eta\in\,]0,\frac1{10}]$, $\gamma_0\ge0$ an integer). Each bar carries the bound on the probability that the supremum over the set named on the left exceeds $m_n+y$. On the period: Theorem~\ref{I:t:exact}, after \cite{P16}, for $0\le y\le\frac N{100}$ (\S\ref{I:ss:exact}); Theorem~\ref{I:t:main}(a) for $1\le y\le\frac N{100}$ (\S\ref{I:sec:period}), and~(b) for $y\ge(\frac12+\eta)N$ (\S\ref{I:sec:LD}); the range $\frac N{100}<y<(\frac12+\eta)N$ is not covered. Away from the symmetry points: Theorem~\ref{I:t:offsym} for $y\le\frac N{200}$ and Theorem~\ref{I:t:far} for $y\ge\max\{\frac N{200},3\gamma_0\}$. On $\Imac$, where $s(t)\ge\frac\fp4$, the two bounds combine into Theorem~\ref{I:t:main}(c), for every $y\ge1$.}\label{I:f:F1}
\end{figure}

\subsection{Context}\label{I:ss:context}

Fyodorov, Hiary and Keating \cite{FHK12,FK14} conjectured that, for $\tau$ uniform in $[T,2T]$,
\[\max_{\lvert h\rvert\le1}\log\bigl\lvert\zeta(\tfrac12+i\tau+ih)\bigr\rvert=\log\log T-\tfrac34\log\log\log T+O_\PP(1),\]
with an upper tail of order $y\,e^{-2y}$ at level $y$, as for logarithmically correlated fields. The leading order was proved by Najnudel \cite{Naj18} under the Riemann hypothesis, and unconditionally by Arguin, Belius, Bourgade, Radziwiłł and Soundararajan \cite{ABBRS19}; Harper \cite{Har19} proved the upper bound with the second-order term. Arguin, Bourgade and Radziwiłł proved the upper bound $C\,y\,e^{-2y}$, uniformly in $y\ge1$ \cite[\thmw~1]{ABR1}, and the tightness \cite{ABR2}. Table~\ref{I:tab:ABR} compares the upper bound of \cite{ABR1} with Theorems~\ref{I:t:main} and~\ref{I:t:exact}.

For fixed $q$ and $n\to\infty$, the $L(s,\chi_D)$, $D\in\cH_n$, are, up to the factor $1-q^{-s}$ when $n$ is even, the $L$-functions of the hyperelliptic curves defined by the polynomials $D$; the family has symplectic symmetry \cite{KS99}. Its moments at the central point were studied by Andrade and Keating \cite{AK12} and Florea \cite{F17}, shifted moments by Gao and Zhao \cite{GZs}, moments of twists of elliptic curves by Bui, Florea, Keating and Roditty-Gershon \cite{BFKRG20}, traces of Frobenius by Rudnick \cite{Rud10}, and linear combinations of $\log\lvert L(\frac12+it_j,\chi_D)\rvert$ at shifted points by Çiçek, Darbar and Lumley \cite{CDL25}. Here the randomness lies in $D$, the variable $t$ ranges over the whole period, and $m_n$ is the analogue of $\log\log T-\frac34\log\log\log T$, the degree $n$ playing the part of $\log T$.

The exact order $e^{-y}$ of the tail on the period has two analogues. For a Haar-distributed matrix $U$ on the unitary symplectic group $\mathrm{USp}(2r)$, the upper tail of $\max_{\varphi\in\RR}\log\lvert\det(I-e^{i\varphi}U)\rvert-\log(2r)+\frac34\log\log(2r)$ is of exact order $e^{-y}$, up to absolute constants, for $r$ large enough and $1\le y\le\frac1{100}\log(2r)$ \cite[\corw~1.2]{ORD}: the lower bound is \cite[\thmw~1.1]{MIN}, and the upper bound \cite[\thmw~1.1(ii)]{ORD} holds for every $r\ge1$ and every $0\le y\le\frac1{100}\log(2r)$. For the characters $\chi_{8d}$, $d$ odd and squarefree in $]X,2X]$, and under the generalized Riemann hypothesis, the upper tail of $\max_{\lvert t\rvert\le1}\log\lvert L(\frac12+it,\chi_{8d})\rvert-\log\log X+\frac34\log\log\log X$ is of exact order $e^{-y}$ for $X$ large enough and $1\le y\le\frac1{100}\log\log X$ \cite[\thmw~1.1, \corw~1.2(i)]{P18}; \cite{P18} carries the proofs of \cite{P16} and \cite{P10bis} over to $\QQ$, and removes the factor $1+y$ from the upper bound of \cite[\thmw~B(ii)]{P12}.

\begin{table}[htbp]
\centering\footnotesize
\phareStretch{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
& \cite{ABR1} ($\zeta$) & Theorems~\ref{I:t:main} and~\ref{I:t:exact} ($\chi_D$, $\FF_q[t]$)\\
\midrule
random variable & height $\tau\in[T,2T]$ & polynomial $D\in\cH_n$\\
set of $t$ & interval of length $2$, no symmetry point & whole period; symmetry points $\fp\ZZ$\\
centring & $\log\log T-\frac34\log\log\log T$ & $m_n=\log n-\frac34\log\log n$\\
bound on a window without symmetry point & $C\,y\,e^{-2y}$, $y\ge1$ & $C(q)(1+y)e^{-2y}$ on $\Imac$, $y\ge1$\\
bound on the period & --- & $C(q)(1+y)e^{-y}$, $1\le y\le\frac N{100}$; $C(q,\eta)e^{-y}$, $y\ge(\frac12+\eta)N$; $C_{\mathrm{ex}}(q)e^{-y}$, $0\le y\le\frac N{100}$ (Theorem~\ref{I:t:exact})\\
method & iterated barriers, twisted moments & the same, in slices $\gamma=\log^+\frac1{s(t)}$; transfer to a local model\\
hypothesis & none & none (Weil)\\
\bottomrule
\end{tabular}
\caption{The upper bound of \cite{ABR1} and Theorems~\ref{I:t:main} and~\ref{I:t:exact}.}\label{I:tab:ABR}
\end{table}

\textbf{Limits.} Theorem~\ref{I:t:main}(a) holds for $1\le y\le\frac N{100}$ and~(b) for $y\ge(\frac12+\eta)N$; the range $\frac N{100}<y<(\frac12+\eta)N$ is covered neither by these bounds nor by Theorem~\ref{I:t:exact}. The bound~(a) carries the factor $1+y$, which Theorem~\ref{I:t:exact} removes; in~(c), $(1+y)e^{-2y}$ has the order $y\,e^{-2y}$ of the tail conjectured by Fyodorov, Hiary and Keating, for $y\ge1$. The constants depend on $q$ and are not explicit.

\afterpage{%
\begin{landscape}
\begin{figure}[p]
\figurelettree
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,
             text width=11.5cm,minimum height=0.95cm,inner sep=2.2pt},
  lg/.style={bx,fill=black!6,text width=24.0cm,minimum height=0.86cm},
  th/.style={bx,fill=figbleu!22,draw=figbleu,line width=0.8pt,text width=24.0cm,
             minimum height=0.9cm},
  tete/.style={font=\footnotesize\scshape,align=flush center,text width=11cm,inner sep=0pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt},
  ex/.style={bx,fill=figbleu!6,draw=figbleu,densely dashed,line width=0.7pt}]
\node[lg] (s2) at (12.3,0) {%
  \S\ref{I:sec:setting} Setting: Weil, mirror symmetry; local model, transfer (Lemma~\ref{I:l:transfer})\\
  $\EE_D\sP(\chi_D)=\Eloc\sP(\xi)+O\bigl(\sw\,q^{-(n-\sw)/2}\nrm{\sP}\bigr)$
  for $\deg\sP\le\sw<n$};
\node[lg] (s3) at (12.3,-1.3) {%
  \S\ref{I:sec:tools} Deterministic tools: Soundararajan-type inequality (Proposition~\ref{I:p:sound}), grid $\cT_n$ of $4n$ points (Proposition~\ref{I:p:grid})\\
  $\log\lvert L\rvert\le$ sum over primes $+$ squares term $+\,O(1)$; squares term $\frac12\log\frac1{s(t)}$ near $\fp\ZZ$};
\node[tete] at (6.05,-2.35) {The period (\S\S\ref{I:sec:scales}--\ref{I:sec:period})};
\node[tete] at (18.55,-2.35) {Large deviations (\S\ref{I:sec:LD})};
\node[bx] (a4) at (6.05,-3.3) {%
  \S\S\ref{I:ss:scales}--\ref{I:ss:gausstools} Scales, slices $\gamma=\log^+\frac1{s(t)}$, barriers, elbow; Gaussian tools\\
  $\to$ variance profile $V_{\le k}(t)\le\frac{T_k}2+\frac\gamma2+5$ (Lemma~\ref{I:l:varprofile})};
\node[bx] (b4) at (6.05,-4.6) {%
  \S\ref{I:ss:fourth} Twisted fourth moment (Proposition~\ref{I:p:fourth}); \S\ref{I:ss:tube} windowed tube, twists\\
  $\to$ transferable polynomial majorants of the tube (Theorem~\ref{I:t:twists})};
\node[bx] (a5) at (6.05,-5.9) {%
  \S\S\ref{I:ss:initial}--\ref{I:ss:recursion} Initial step and recursion on a slice $\cS_\gamma$\\
  $\to$ initial step $K\beta(\gamma,y)$; recursion $KB(\gamma,y)\varepsilon_\ell$ (Propositions~\ref{I:p:initial}, \ref{I:p:recursion})};
\node[bx] (b5) at (6.05,-7.2) {%
  \S\S\ref{I:ss:final}--\ref{I:ss:zones} Final step; zones II--III; sum over slices (Theorem~\ref{I:t:period})\\
  $\to C(q)(1+y)e^{-y}$, every $n$; off $\fp\ZZ$, $C(q)e^{\gamma_0}(1+y)e^{-2y}$ (Theorem~\ref{I:t:offsym})};
\node[ex] (c5) at (6.05,-8.85) {%
  \S\ref{I:ss:exact} Exact order, after \cite{P16}: imposed elbow for $\gamma>y-2\log(1+y)$, barrier anchored at the elbow, target functions $\gamma^{-1/2}e^{-\kappa_\gamma^2/(2\gamma)}$ with sum $\le5.025\,e^{-y}$\\
  $\to C_{\mathrm{ex}}(q)\,e^{-y}$, every $n\ge2$, $0\le y\le\frac N{100}$ (Theorem~\ref{I:t:exact})};
\node[bx] (a6) at (18.55,-3.3) {%
  \S\ref{I:ss:one} One scale: fine grid, pointwise reduction (Proposition~\ref{I:p:red})\\
  $\to C\,e^{-y}$, $y\ge\fb_1N$ (Theorem~\ref{I:t:per}); off $\fp\ZZ$, $y\ge\frac N{200}$ (Theorem~\ref{I:t:far})};
\node[bx] (b6) at (18.55,-4.6) {%
  \S\ref{I:ss:two} Two scales near the symmetry points\\
  $\to C(q,\eta)e^{-y}n^{-\eta^2/8}$ for $(\frac12+\eta)N\le y\le N$ (Theorem~\ref{I:t:two})};
\node[th] (th) at (12.3,-10.4) {%
  Theorem~\ref{I:t:main} (\S\ref{I:ss:proofmain}): (a) the period, (b) large deviations, (c) $\Imac$ for every $y\ge1$\\
  Corollary~\ref{I:c:tight}: upper half of tightness; Corollaries~\ref{I:c:mac}, \ref{I:c:unif}};
\draw[fl] (s2) -- (s3);
\draw[fl] ([xshift=-3.6cm]s3.south-|a4.north) -- ([xshift=-3.6cm]a4.north);
\draw[fl] ([xshift=-3.6cm]s3.south-|a6.north) -- ([xshift=-3.6cm]a6.north);
\draw[fl] (a4) -- (b4);
\draw[fl] (b4) -- (a5);
\draw[fl] (a5) -- (b5);
\draw[fl] (a6) -- (b6);
\draw[fl,densely dashed] (b5.south) -- (c5.north);
\draw[fl] (b5.east) -- ++(0.3,0) -- ([xshift=0.3cm]b5.east|-th.north);
\draw[fl] (b6.south) -- (b6.south|-th.north);
\draw[fl] (a6.west) -- ++(-0.15,0) -- ([xshift=-0.15cm]a6.west|-th.north);
\end{tikzpicture}
\caption{Plan of the proof. Each box gives the method (first line) and what it yields (second line), with the sections and statements concerned; an arrow $A\to B$ means that $B$ uses $A$, and dependencies that follow by transitivity are not drawn. In \S\S\ref{I:ss:initial}--\ref{I:ss:recursion}, $K=K(q)$, and $\beta$, $B$ and $\varepsilon_\ell$ are the notation of \S\ref{I:ss:scales}; the bound on a slice is the sum of Propositions~\ref{I:p:initial}--\ref{I:p:zones}, made by Lemma~\ref{I:l:summation}, after the final step (\S\ref{I:ss:final}). In \S\S\ref{I:ss:final}--\ref{I:ss:zones}, $n\ge2$ and $1\le y\le\frac N{100}$; off $\fp\ZZ$ means $s(t)\ge e^{-\gamma_0}$, with $\gamma_0\ge0$ an integer and $1\le y\le\frac N{200}$. In \S\ref{I:ss:one}, $\fb_1>\frac{\sqrt5-1}2$, and off $\fp\ZZ$ the bound is $C(q)e^{\gamma_0-2y}$ for $y\ge\max\{\frac N{200},3\gamma_0\}$. In \S\ref{I:ss:two}, $\eta\in\,]0,\frac1{10}]$. The bound~(c) combines Theorems~\ref{I:t:offsym} and~\ref{I:t:far}; on a bounded range of $y$, it is trivial. The box of \S\ref{I:ss:exact}, with a dashed border, summarises the proof of Theorem~\ref{I:t:exact} given in \cite{P16}, with $\kappa_\gamma=\frac\gamma2+y$; the dashed arrow means that this proof rereads the scheme of \S\S\ref{I:ss:scales}--\ref{I:ss:zones}, and Theorem~\ref{I:t:main} does not depend on it.}\label{I:f:FA}
\end{figure}
\end{landscape}}

\subsection{Method and plan}\label{I:ss:plan}

The proof follows the iteration scheme of \cite{ABR1}. By a Soundararajan-type inequality \cite{Sou09} (Proposition~\ref{I:p:sound}), $\log\lvert L(\frac12+it,\chi_D)\rvert$ is bounded by a sum over primes plus a squares term, of size $\frac12\log\frac1{s(t)}$ near the symmetry points. The points $t$ are sorted into slices $\cS_\gamma$, $\gamma=\log^+\frac1{s(t)}$: in the slice $\cS_\gamma$, the walk of the partial sums over primes has variance $\frac12(T_k+\gamma)+O(1)$ at the scales $2^k$, $k\ge\tilde k_\gamma$ (Lemma~\ref{I:l:twosided}), its barriers are lowered by $\frac\gamma2$, and, for $\gamma>y$, it must pass below a point, the elbow, at the variance $\approx\gamma$. A slice then costs $O(B(\gamma,y))$, and the sum over the slices, of order $(1+y)e^{-y}$, is dominated by $\gamma\approx2y$ (Figure~\ref{I:f:F5}). In each slice, the scheme of barriers runs on a windowed tube, built with Ingham's function and the window polynomials of \cite{ABR1,ABR2}; the high primes are handled by a fourth moment of $L$ twisted by the polynomial of the tube, in the manner of Soundararajan \cite{Sou09} and Harper \cite{Har13}, computed in a local model by a transfer lemma (Lemma~\ref{I:l:transfer}). For large deviations, a single scale suffices away from the symmetry points and for $y\ge\fb_1N$, $\fb_1>\frac{\sqrt5-1}2$; near the symmetry points, a second scale separates the part of the field common to the points close to a symmetry point (\S\ref{I:sec:LD}).

The proof of Theorem~\ref{I:t:exact} in \cite{P16} follows the same scheme, with three differences: the elbow is imposed as soon as $\gamma>y-2\log(1+y)$; on the slices $y-2\log(1+y)<\gamma\le4y$, the upper barrier is anchored at the elbow, at a bounded height above it; the target functions of these slices are $\gamma^{-1/2}e^{-y-(\gamma-2y)^2/(8\gamma)}$, with sum at most $5.025\,e^{-y}$ (\S\ref{I:ss:exact}, Figure~\ref{I:f:exact}).

\textbf{Plan.} Figure~\ref{I:f:FA} represents the proof. Section~\ref{I:sec:setting} fixes the setting and the transfer to the local model; \S\ref{I:sec:tools} gives the deterministic tools. Section~\ref{I:sec:scales} introduces the scales, the slices and the barriers, states the four propositions of the scheme, and proves the twisted fourth moment, the Gaussian tools and the twists of the windowed tube. Section~\ref{I:sec:period} proves the four propositions and the bounds on the period and away from the symmetry points; its \S\ref{I:ss:exact} describes the proof of Theorem~\ref{I:t:exact} given in \cite{P16}. Section~\ref{I:sec:LD} treats the large deviations and proves Theorem~\ref{I:t:main} and Corollary~\ref{I:c:tight}.

\section{Setting}\label{I:sec:setting}

Throughout, $q$ is a power of an odd prime, so $q\ge3$, and $n\ge2$ is an integer. A \emph{prime} is a monic irreducible polynomial of $\FF_q[t]$; for a prime $P$ we write $\lvert P\rvert=q^{\deg P}$, and $N_q(d)$ is the number of primes of degree $d$. For $m\ge0$, $\cH_m$ is the set of monic squarefree polynomials of degree $m$. The polynomial $D$ is uniform in $\cH_n$, and $\PP_D$, $\EE_D$ are the corresponding probability and expectation. For monic $f$, $\chi_D(f)=(D/f)$ is the Jacobi symbol, which vanishes when $\gcd(D,f)\ne1$; it is completely multiplicative in $f$. For $\Re s>1$, $L(s,\chi_D)=\sum_f\chi_D(f)\lvert f\rvert^{-s}$, the sum running over monic $f$, and $u=q^{-s}$. We set
\begin{equation}\label{I:e:basic}
v=\log2,\qquad\fp=\frac\pi{\log q},\qquad N=\log n,\qquad J_n=\lfloor\log_2n\rfloor,\qquad m_n=N-\tfrac34\log N,
\end{equation}
and $\sM_n(D)=\max_{t\in\RR}\log\lvert L(\frac12+it,\chi_D)\rvert$; the maximum exists by Lemma~\ref{I:l:poly}. Constants written $C(q)$, $c(q)$, $n_0(q)$ depend only on $q$ and on the parameters indicated; they may change from one line to the next.

\subsection{The \texorpdfstring{$L$}{L}-functions}\label{I:ss:L}

\begin{lemma}[$L$ is a polynomial {\cite[\lemw~2.1]{P08}}]\label{I:l:poly}
For $D\in\cH_n$ and $m\ge0$, let $c_m^{(D)}=\sum_{\deg f=m}\chi_D(f)$, the sum running over monic $f$. Then $c_m^{(D)}=0$ for $m\ge n$. Hence $L(s,\chi_D)=\cL(q^{-s},\chi_D)$, where $\cL(u,\chi_D)=\sum_{m<n}c_m^{(D)}u^m$ is a polynomial of degree at most $n-1$, and
\[L(\tfrac12+it,\chi_D)=\sum_{m=0}^{n-1}c_m^{(D)}q^{-m/2}e^{-imt\log q}\qquad(t\in\RR).\]
\end{lemma}

\begin{proof}
By quadratic reciprocity in $\FF_q[t]$ \cite[\thmw~3.3]{Ros02}, $\chi_D(f)=(-1)^{(q-1)n\deg f/2}(f/D)$. Write $D=P_1\cdots P_r$ with distinct primes $P_i$. Since $q$ is odd, there is $a$ with $(a/P_1)=-1$, and the Chinese remainder theorem gives $a'$ with $a'\equiv a\bmod P_1$ and $a'\equiv1\bmod P_i$ for $i\ge2$; so $\psi(f)=(f/D)$ is a non-trivial Dirichlet character modulo $D$. For $m\ge n$, each residue class modulo $D$ contains exactly $q^{m-n}$ monic polynomials of degree $m$, hence $c_m^{(D)}=(-1)^{(q-1)nm/2}q^{m-n}\sum_{a\bmod D}\psi(a)=0$.
\end{proof}

\begin{theorem}[Weil {\cite{Wei48}}; {\cite[\S2.3]{Rud10}}, {\cite[\thmw~3.1]{P01}}]\label{I:t:weil}
Let $D\in\cH_n$ and $n'=n-1-\ind_{2\mid n}$. There are complex numbers $\alpha_1,\dots,\alpha_{n'}$ with $\lvert\alpha_j\rvert=\sqrt q$ such that
\[\cL(u,\chi_D)=(1-u)^{\ind_{2\mid n}}\prod_{j=1}^{n'}(1-\alpha_ju).\]
\end{theorem}

The coefficients $c_m^{(D)}$ are real. Hence $t\mapsto\log\lvert L(\frac12+it,\chi_D)\rvert$ is continuous with values in $[-\infty,\infty[$, even and periodic of period $2\fp$; it is therefore symmetric about every point of $\fp\ZZ$, and $\sM_n(D)=\max_{t\in[0,\fp]}\log\lvert L(\frac12+it,\chi_D)\rvert$. The points of $\fp\ZZ$ are the \emph{symmetry points}.

\subsection{Counting}\label{I:ss:count}

By \cite[\S2]{Ros02}, for every $d\ge1$ and $m\ge2$,
\begin{equation}\label{I:e:Nq}
N_q(d)\le\frac{q^d}d,\qquad\Bigl\lvert N_q(d)\,q^{-d}-\frac1d\Bigr\rvert\le\frac{2q^{-d/2}}d,\qquad\lvert\cH_m\rvert=q^m-q^{m-1}\ge\tfrac23q^m .
\end{equation}
We set $a_q=\sum_{d\ge1}q^{-d/2}/d=-\log(1-q^{-1/2})\le a_3<0.862$.

\begin{lemma}[Pólya--Vinogradov in arbitrary degree {\cite[\lemw~4.1]{P01}}]\label{I:l:PV}
Let $f$ be monic, not a square, of degree $\mathfrak d$. Then $\bigl\lvert\sum_{D\in\cH_n}\chi_D(f)\bigr\rvert\le\mathfrak d\,q^{(n+\mathfrak d)/2}$.
\end{lemma}

\begin{proof}
If $\mathfrak d\ge n$, the sum is at most $\lvert\cH_n\rvert\le q^n\le\mathfrak d\,q^{(n+\mathfrak d)/2}$. Let $\mathfrak d<n$ and write $f=f_1f_2^2$ with $f_1\ne1$ squarefree. The indicator that $D$ is squarefree is $\sum_{R^2\mid D}\mu(R)$, with $\mu$ the Möbius function; writing $D=R^2E$, and since $(R^2E/f)=\ind_{\gcd(R,f)=1}(E/f_1)\ind_{\gcd(E,f_2)=1}$,
\[\sum_{D\in\cH_n}\chi_D(f)=\sum_{\deg R\le n/2}\mu(R)\ind_{\gcd(R,f)=1}\Sigma(n-2\deg R),\qquad\Sigma(m)=\sum_{\deg E=m}\Bigl(\frac E{f_1}\Bigr)\ind_{\gcd(E,f_2)=1},\]
the sum over $E$ running over monic polynomials. The map $E\mapsto(E/f_1)\ind_{\gcd(E,f_2)=1}$ is a non-trivial Dirichlet character modulo $\mathrm{rad}(f)$, which has degree $\le\mathfrak d$. Hence $\Sigma(m)=0$ for $m\ge\mathfrak d$, and $\lvert\Sigma(m)\rvert\le q^m$ otherwise. Only the $R$ with $(n-\mathfrak d)/2<\deg R\le n/2$ contribute: at most $\mathfrak d$ values of $\deg R$, each contributing at most $q^{\deg R}q^{n-2\deg R}<q^{(n+\mathfrak d)/2}$.
\end{proof}

\begin{lemma}[Diagonal density {\cite[\lemw~10.1]{P08}}]\label{I:l:diag}
Let $F$ be monic squarefree with $1\le\deg F<n$. Then
\[\Bigl\lvert\PP_D\bigl(\gcd(D,F)=1\bigr)-\prod_{P\mid F}\bigl(1+\lvert P\rvert^{-1}\bigr)^{-1}\Bigr\rvert\le\tfrac{15}4\,\deg F\;q^{-(n-\deg F)/2}.\]
\end{lemma}

\begin{proof}
Let $e_0=\lfloor(n-\deg F)/2\rfloor$ and, for $m\ge0$, let $\cE(m)$ be the number of monic polynomials of degree $m$ coprime to $F$; then $\cE(m)\le q^m$, and $\cE(m)=q^m\prod_{P\mid F}(1-\lvert P\rvert^{-1})$ for $m\ge\deg F$. As in the previous proof,
\[\#\{D\in\cH_n:\gcd(D,F)=1\}=\sum_{\deg R\le n/2,\ \gcd(R,F)=1}\mu(R)\,\cE(n-2\deg R).\]
The terms with $\deg R\le e_0$ give $q^n\prod_{P\mid F}(1-\lvert P\rvert^{-1})\sum_{\deg R\le e_0,\gcd(R,F)=1}\mu(R)\lvert R\rvert^{-2}$. The complete series equals $\prod_{P\nmid F}(1-\lvert P\rvert^{-2})=(1-q^{-1})\prod_{P\mid F}(1-\lvert P\rvert^{-2})^{-1}$; divided by $\lvert\cH_n\rvert=q^n(1-q^{-1})$, the main term is $\prod_{P\mid F}(1+\lvert P\rvert^{-1})^{-1}$. The tail of the series is at most $\sum_{e>e_0}q^{-e}\le\frac32q^{-(n-\deg F)/2}$, which costs $\frac94q^{-(n-\deg F)/2}$ after division by $\lvert\cH_n\rvert\ge\frac23q^n$. The at most $\lceil\deg F/2\rceil$ degrees $e_0<e\le n/2$ contribute at most $q^eq^{n-2e}<q^{(n+\deg F)/2}$ each, hence $\frac32\lceil\deg F/2\rceil q^{-(n-\deg F)/2}$ in total. Finally $\frac94+\frac32\lceil\deg F/2\rceil\le\frac{15}4\deg F$.
\end{proof}

\subsection{The local model and the transfer}\label{I:ss:transfer}

\begin{definition}[Local model {\cite[\defw~6.6]{P01}}]\label{I:d:local}
The \emph{local model} is a family $(\xi_P)_P$ of independent random variables, indexed by the primes, with
\[\Ploc(\xi_P=0)=\frac1{\lvert P\rvert+1},\qquad\Ploc(\xi_P=1)=\Ploc(\xi_P=-1)=\frac{\lvert P\rvert}{2(\lvert P\rvert+1)} .\]
\end{definition}

Thus $\Eloc\xi_P=0$, $\Eloc\xi_P^2=(1+\lvert P\rvert^{-1})^{-1}$ and $\Eloc e^{x\xi_P}\le\cosh x\le e^{x^2/2}$ for $x\in\RR$.

\begin{definition}[Polynomials in the characters {\cite[\S5.1]{P09}}]\label{I:d:algebra}
Let $\fX$ be the algebra of real polynomials in indeterminates $x_P$ indexed by the primes. For a monic $f=\prod_PP^{e_P}$ put $x^f=\prod_Px_P^{e_P}$. For $\sP=\sum_f\kappa_fx^f\in\fX$ (a finite sum), the \emph{degree} of $\sP$ is $\max\{\deg f:\kappa_f\ne0\}$ and its \emph{mass} is $\nrm{\sP}=\sum_f\lvert\kappa_f\rvert$. We write $\sP(\chi_D)$ and $\sP(\xi)$ for the values of $\sP$ at $x_P=\chi_D(P)$ and at $x_P=\xi_P$.
\end{definition}

Evaluation is an algebra morphism, the value of $x^f$ at $\chi_D$ is $\chi_D(f)$, and
\begin{equation}\label{I:e:rules}
\deg(\sP\sP')\le\deg\sP+\deg\sP',\qquad\nrm{\sP\sP'}\le\nrm\sP\,\nrm{\sP'},\qquad\nrm{\sP+\sP'}\le\nrm\sP+\nrm{\sP'} .
\end{equation}
If $u\mapsto\sP_u$ maps a bounded Borel set $\cB\subset\RR^k$ into $\fX$, with coefficients that are bounded Borel functions of $u$, supported on a fixed finite set of monomials, and $\deg\sP_u\le\sw$ for all $u$, then $\int_\cB\sP_u\,du$, defined coefficientwise, has degree $\le\sw$, its values are the integrals of the values, and $\nrm{\int_\cB\sP_u\,du}\le\int_\cB\nrm{\sP_u}\,du$.

\begin{lemma}[Transfer {\cite[\lemw~5.1]{P09}}]\label{I:l:transfer}
Let $\sw$ be real with $1\le\sw<n$ and $\sP\in\fX$ of degree $\le\sw$. Then
\begin{cadre}
\[\bigl\lvert\EE_D\,\sP(\chi_D)-\Eloc\,\sP(\xi)\bigr\rvert\le\tfrac{15}4\,\sw\,q^{-(n-\sw)/2}\,\nrm{\sP}.\]
\end{cadre}
\end{lemma}

\begin{proof}
By linearity it suffices to bound $\lvert\EE_D\chi_D(f)-\Eloc\xi(f)\rvert$ by $\frac{15}4\mathfrak d\,q^{-(n-\mathfrak d)/2}$ for monic $f$ of degree $\mathfrak d\le\sw$, where $\xi(f)=\prod_P\xi_P^{e_P}$; indeed $x\mapsto xq^{x/2}$ is increasing. If $\mathfrak d=0$, both expectations equal $1$. If $f$ is not a square, some $e_P$ is odd, so $\Eloc\xi(f)=0$ by symmetry and independence, while Lemma~\ref{I:l:PV} and $\lvert\cH_n\rvert\ge\frac23q^n$ give $\lvert\EE_D\chi_D(f)\rvert\le\frac32\mathfrak d\,q^{-(n-\mathfrak d)/2}$. If $f=m^2$, let $F$ be the product of the primes dividing $m$; then $\chi_D(f)=\ind_{\gcd(D,F)=1}$ and $\Eloc\xi(f)=\prod_{P\mid F}(1+\lvert P\rvert^{-1})^{-1}$, and Lemma~\ref{I:l:diag} applies, with $\deg F\le\mathfrak d$.
\end{proof}

\begin{definition}[Forms {\cite[\defw~6.7]{P01}}]\label{I:d:forms}
For an integer $H\ge1$ and real coefficients $\lambda=(\lambda_P)_{\deg P\le H}$ with $\lvert\lambda_P\rvert\le\lvert P\rvert^{-1/2}$, put
\[\sW_\lambda=\sum_{\deg P\le H}\lambda_P\,\chi_D(P),\qquad\sW_\lambda^\loc=\sum_{\deg P\le H}\lambda_P\,\xi_P,\qquad\sigma_\lambda^2=\sum_{\deg P\le H}\lambda_P^2 .\]
\end{definition}

\begin{corollary}[Moments of forms; cf.\ {\cite[\lemw~6.8]{P01}}]\label{I:c:moments}
Let $H\ge1$, let $\lambda^{(1)},\dots,\lambda^{(m)}$ be coefficient families as in Definition~\ref{I:d:forms}, and $r_1,\dots,r_m\ge0$ integers with $r=\sum_sr_s$ and $rH\le\frac25n$. Then
\[\Bigl\lvert\EE_D\prod_{s=1}^m\sW_{\lambda^{(s)}}^{r_s}-\Eloc\prod_{s=1}^m\bigl(\sW^\loc_{\lambda^{(s)}}\bigr)^{r_s}\Bigr\rvert\le\etr:=\tfrac32\,n\,q^{-n/14} .\]
Moreover $\etr\le q^{-n/20}$ for $n\ge400$.
\end{corollary}

\begin{proof}
We may assume $r\ge1$. The two products are the values at $\chi_D$ and at $\xi$ of $\sP=\prod_s(\sum_P\lambda^{(s)}_Px_P)^{r_s}$, which by~\eqref{I:e:rules} has degree $\le\sw:=rH<n$ and mass $\le\bigl(\sum_{\deg P\le H}\lvert P\rvert^{-1/2}\bigr)^r\le\bigl(\sum_{d\le H}q^{d/2}/d\bigr)^r$ by~\eqref{I:e:Nq}. Writing $d=H-k$, the quotient $q^{-H/2}\sum_{d\le H}q^{d/2}/d=\sum_{0\le k<H}q^{-k/2}/(H-k)$ is $1$ for $H=1$, at most $\frac12+3^{-1/2}$ for $H=2$, at most $\frac13+\frac12\cdot3^{-1/2}+\frac13$ for $H=3$, and, for $H\ge4$, at most $\frac14+\frac13\cdot3^{-1/2}+\frac12\sum_{k\ge2}3^{-k/2}+3^{-3/2}<1.04$. So $\nrm\sP\le(1.08\,q^{H/2})^r$, and Lemma~\ref{I:l:transfer} bounds the difference by
\[\tfrac{15}4\,rH\,1.08^{\,r}\,q^{rH-n/2}\le\tfrac32\,n\,1.08^{\,2n/5}\,q^{-n/10}\le\tfrac32\,n\,q^{-n/14},\]
since $r\le rH\le\frac25n$ and $1.08^{\,2/5}\le3^{1/35}\le q^{1/35}$. Finally $\frac32n\le q^{3n/140}$ for $n\ge400$: it holds for $n=400$ and $q=3$, and $x\mapsto\frac{3x}{140}\log3-\log\frac{3x}2$ increases for $x\ge43$.
\end{proof}

\subsection{Sums over primes, blocks and slices}\label{I:ss:sums}

For a prime $P$, $t\in\RR$ and $X\ge1$, put
\begin{equation}\label{I:e:aP}
a_P(t)=\frac{\cos(t\deg P\log q)}{\lvert P\rvert^{1/2}},\qquad\Psi_X(D;t)=\sum_{\deg P\le X}\chi_D(P)\,a_P(t).
\end{equation}
Thus $\lvert a_P(t)\rvert\le\lvert P\rvert^{-1/2}$, and $\Psi_X(D;\cdot)$ is a trigonometric polynomial in $t\log q$, even and $2\fp$-periodic. We write $\Psi_{2^k}$ in full.

\begin{lemma}[Mirror symmetry {\cite[\lemw~10.6]{P01}}]\label{I:l:mirror}
For $s\in\RR$ and every prime $P$, $a_P(\fp-s)=(-1)^{\deg P}a_P(s)$. Hence $\Psi_X(D;\fp-s)$ is the form whose coefficients are those of $\Psi_X(D;s)$ multiplied by $(-1)^{\deg P}$; it has the same variance $\sum_{\deg P\le X}a_P(s)^2$.
\end{lemma}

\begin{proof}
$\cos(\pi d-x)=(-1)^d\cos x$, and $((-1)^{\deg P})^2=1$.
\end{proof}

\textbf{Blocks.} Let $\cD_0$ be the set of primes of degree $1$ and, for $i\ge1$, $\cD_i$ the set of primes $P$ with $2^{i-1}<\deg P\le2^i$. For $D\in\cH_n$, $t\in\RR$ and $i,k\ge0$, put
\begin{equation}\label{I:e:blocks}
\begin{gathered}Y_i(D;t)=\sum_{P\in\cD_i}\chi_D(P)a_P(t),\qquad Y_i^\loc(t)=\sum_{P\in\cD_i}a_P(t)\,\xi_P,\\ V_i(t)=\sum_{P\in\cD_i}a_P(t)^2,\qquad V_{\le k}(t)=\sum_{i\le k}V_i(t),\end{gathered}
\end{equation}
and $T_k=kv$. Thus $\Psi_{2^k}=\sum_{i\le k}Y_i$, and the families $(Y_i^\loc(t))_t$, $i\ge0$, are independent.

\textbf{Distance to the symmetry points, slices.} Put $s(t)=\dist(t,\fp\ZZ)$ and $\gamma(t)=\log^+\frac1{s(t)}$, with $\log^+x=\max\{\log x,0\}$ and $1/0=+\infty$. The \emph{slices} are $\cS_1=\{t:\gamma(t)\le1\}$ and, for integers $\gamma\ge2$, $\cS_\gamma=\{t:\gamma-1<\gamma(t)\le\gamma\}$; on $\cS_\gamma$ with $\gamma\ge2$, $e^{-\gamma}\le s(t)<e^{1-\gamma}$. Let $\gamma_{\max}=\lfloor\frac9{10}N\rfloor$; the slices $\cS_\gamma$, $1\le\gamma\le\gamma_{\max}$, cover $\{t:s(t)\ge e^{-\gamma_{\max}}\}$. The \emph{macroscopic window} is $\Imac=[\frac14\fp,\frac34\fp]$.

\textbf{The squares term.} For $H\ge1$ and $t\in\RR$, put
\begin{equation}\label{I:e:fm}
\fm_H(t)=\tfrac12\log^+\min\Bigl\{H,\ \frac1{2s(t)\log q}\Bigr\},\qquad\fm(t)=\fm_n(t)\in\bigl[0,\tfrac N2\bigr].
\end{equation}
By Lemma~\ref{I:l:env} below, $\fm(t)$ bounds the squares term of the Soundararajan-type inequality, up to $\frac12\log N+O(1)$. It vanishes when $s(t)\ge\frac1{2\log q}$, in particular on $\Imac$, and equals $\frac N2$ when $s(t)\le\frac1{2n\log q}$. Figure~\ref{I:f:F2} shows these objects.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.6cm,y=1.35cm,font=\footnotesize]
\fill[figvert!22] ({0.25*2.8596},-0.32) rectangle ({0.75*2.8596},-0.08);
\draw[figvert!70!black] ({0.25*2.8596},-0.32) rectangle ({0.75*2.8596},-0.08);
\node[figvert!50!black] at ({0.5*2.8596},-0.2) {$\Imac$};
\foreach \g/\c in {2/30,3/18,4/30,5/18}{
  \pgfmathsetmacro{\a}{exp(-\g)}\pgfmathsetmacro{\b}{exp(1-\g)}
  \fill[figbleu!\c] (\a,-0.32) rectangle (\b,-0.08);
  \fill[figbleu!\c] ({2.8596-\b},-0.32) rectangle ({2.8596-\a},-0.08);}
\node[figbleu!80!black,below] at ({0.5*(exp(-2)+exp(-1))},-0.34) {$\cS_2$};
\node[figbleu!80!black,below] at ({0.5*(exp(-3)+exp(-2))},-0.34) {$\cS_3$};
\node[figbleu!80!black,below] at ({2.8596-0.5*(exp(-2)+exp(-1))},-0.34) {$\cS_2$};
\node[figbleu!80!black,below] at ({2.8596-0.5*(exp(-3)+exp(-2))},-0.34) {$\cS_3$};
\draw[figbleu!80!black,|-|] ({exp(-1)},-0.5) -- ({2.8596-exp(-1)},-0.5);
\node[figbleu!80!black,below] at ({0.5*2.8596},-0.52) {$\cS_1=\{s(t)\ge e^{-1}\}$};
\draw[->] (-0.03,0) -- ({2.8596+0.12},0) node[right] {$t$};
\draw[->] (0,-0.02) -- (0,2.35) node[above] {$\fm(t)$};
\foreach \x/\lab in {0/0,{0.25*2.8596}/{\frac14\fp},{0.5*2.8596}/{\frac12\fp},{0.75*2.8596}/{\frac34\fp},{2.8596}/{\fp}}
  {\draw (\x,0.05) -- (\x,0) ; \node[above] at (\x,0.04) {$\lab$};}
\fill[figorange] (0,0) circle (1.8pt); \fill[figorange] ({2.8596},0) circle (1.8pt);
\draw[densely dashed,black!55] (0,1.9) -- (0.12,1.9) node[right] {$\frac N2$};
\draw[thick,figorange!85!black,domain=0.0105:0.455,samples=80] plot (\x,{min(1.9,0.5*ln(0.4551/\x))});
\draw[thick,figorange!85!black] (0,1.9) -- (0.0105,1.9);
\draw[thick,figorange!85!black,domain=0.0105:0.455,samples=80] plot ({2.8596-\x},{min(1.9,0.5*ln(0.4551/\x))});
\draw[thick,figorange!85!black] ({2.8596},1.9) -- ({2.8596-0.0105},1.9);
\draw[thick,figorange!85!black] (0.455,0) -- ({2.8596-0.455},0);
\node[figorange!85!black,anchor=west] at (0.5,1.0) {$\fm(t)=\frac12\log^+\min\bigl\{n,\frac1{2s(t)\log q}\bigr\}$};
\end{tikzpicture}
\caption{The half-period $[0,\fp]$ for $q=3$, to scale except for the height $\frac N2$. The symmetry points $0$ and $\fp$ are marked. The slices $\cS_\gamma$, $\gamma\ge2$, are the sets $e^{-\gamma}\le s(t)<e^{1-\gamma}$; they accumulate at both symmetry points, as $s(\fp-t)=s(t)$. The bracket marks $\cS_1\cap[0,\fp]=[e^{-1},\fp-e^{-1}]$. The curve is the bonus $\fm(t)$ of~\eqref{I:e:fm}: it vanishes for $s(t)\ge\frac1{2\log q}$, hence on $\Imac$ and on most of $\cS_1$, and it reaches $\frac N2$ when $s(t)\le\frac1{2n\log q}$.}
\label{I:f:F2}
\end{figure}

\section{Deterministic tools for the upper bound}\label{I:sec:tools}

\subsection{A Soundararajan-type inequality and the squares term}\label{I:ss:sound}

For integers $h\ge1$, $j\ge1$ and $0\le jd\le h$, put $\varpi_j(d)=(1-jd/h)\,e^{-jd/h}\in[0,1]$.

\begin{proposition}[Soundararajan-type inequality {\cite[\propw~10.1]{P01}}; cf.\ {\cite[\S1]{Sou09}}, {\cite[\propw~3.2]{GZs}}, and, for quadratic twists of an elliptic curve, {\cite[\propw~4.3]{BFKRG20}}]\label{I:p:sound}
Let $D\in\cH_n$, $h\ge1$ an integer and $n'=n-1-\ind_{2\mid n}$. For every $t\in\RR$,
\begin{equation}\label{I:e:sound}
\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert\le\frac{n'}h+S_h(D;t)+m_2(D;t)+m_{\ge3}(D;t)+\ind_{2\mid n}\,c_q,
\end{equation}
where $c_q=\log\frac{1+q^{-1/2}}{1-q^{-1/2}}$ and
\[\begin{gathered}S_h(D;t)=\sum_{\deg P\le h}\chi_D(P)\,\varpi_1(\deg P)\,a_P(t),\\ m_2(D;t)=\frac12\sum_{\deg P\le h/2}\frac{\chi_D(P)^2\,\varpi_2(\deg P)\cos(2t\deg P\log q)}{\lvert P\rvert},\\ m_{\ge3}(D;t)=\sum_{j\ge3}\ \sum_{j\deg P\le h}\frac{\chi_D(P)^j\,\varpi_j(\deg P)\cos(jt\deg P\log q)}{j\,\lvert P\rvert^{j/2}} .\end{gathered}\]
\end{proposition}

\begin{proof}
Let $\cL^*(u)=\prod_{j\le n'}(1-\alpha_ju)$ (Theorem~\ref{I:t:weil}). For $\lvert u\rvert<q^{-1}$, taking logarithms in the Euler product and subtracting $\ind_{2\mid n}\log(1-u)$ gives $\log\cL^*(u)=\sum_{k\ge1}c_ku^k/k$, with $c_k=\sum_{j\deg P=k}(\deg P)\chi_D(P)^j+\ind_{2\mid n}$; on the other hand $c_k=-\sum_j\alpha_j^k$, so $\lvert c_k\rvert\le n'q^{k/2}$.

\emph{Shift to the right.} Fix $t$. For $\sigma>\frac12$ put $u_\sigma=q^{-\sigma-it}$, $w_j=\alpha_ju_\sigma$, $r_\sigma=q^{1/2-\sigma}=\lvert w_j\rvert<1$, $\mathfrak a_j=\Re\frac1{1-w_j}-\frac12=\frac{1-r_\sigma^2}{2\lvert1-w_j\rvert^2}\ge0$ and $\mathfrak F=\sum_j\mathfrak a_j$. Since $\partial_\sigma w_j=-w_j\log q$, we get $\partial_\sigma\log\lvert\cL^*(u_\sigma)\rvert=(\mathfrak F-\frac{n'}2)\log q\ge-\frac{n'}2\log q$. Integrating up to $\sigma_h=\frac12+\frac1{h\log q}$ and letting $\sigma\downarrow\frac12$ gives $\log\lvert\cL^*(q^{-1/2-it})\rvert\le\log\lvert\cL^*(u_{\sigma_h})\rvert+\frac{n'}{2h}$.

\emph{Smoothing.} For $w\ne1$, $\sum_{k=1}^h(h-k)w^k=\frac{hw}{1-w}-\frac{w(1-w^h)}{(1-w)^2}$. We apply it at $w=w_j$, sum over $j$, multiply by $\frac{\log q}h$ and integrate over $\sigma\in[\sigma_h,\infty[$; the interchange is licit since $\sum_k\lvert c_ku_\sigma^k\rvert\le n'\sum_kr_\sigma^k$. With $\int_{\sigma_h}^\infty u_\sigma^k\log q\,d\sigma=u_{\sigma_h}^k/k$ and $\partial_\sigma\frac1{1-w_j}=-\frac{w_j\log q}{(1-w_j)^2}$, we obtain, writing $w_{j,h}=w_j(\sigma_h)$,
\[\frac1h\sum_{k=1}^h\frac{(h-k)c_ku_{\sigma_h}^k}k=\sum_j\log(1-w_{j,h})+\frac1h\sum_j\frac{w_{j,h}}{1-w_{j,h}}-\cR,\qquad\cR=\frac{\log q}h\sum_j\int_{\sigma_h}^\infty\frac{w_j^{h+1}}{(1-w_j)^2}\,d\sigma .\]
Since $r\mapsto r/\lvert1-re^{i\phi}\rvert^2$ increases on $]0,1[$, for $\sigma\ge\sigma_h$ we have $\bigl\lvert\frac{w_j^{h+1}}{(1-w_j)^2}\bigr\rvert\le r_\sigma^h\frac{r_{\sigma_h}}{\lvert1-w_{j,h}\rvert^2}=r_\sigma^h\frac{\mathfrak a_j(\sigma_h)}{\sinh(1/h)}$, and $\int_{\sigma_h}^\infty r_\sigma^h\,d\sigma=\frac{e^{-1}}{h\log q}$; as $h\sinh(1/h)\ge1$, $\lvert\cR\rvert\le\frac{e^{-1}}h\mathfrak F(\sigma_h)$. Taking real parts, with $\Re\sum_j\frac{w_{j,h}}{1-w_{j,h}}=\mathfrak F(\sigma_h)-\frac{n'}2$, gives $\log\lvert\cL^*(u_{\sigma_h})\rvert\le\Re\frac1h\sum_{k\le h}\frac{(h-k)c_ku_{\sigma_h}^k}k+\frac{n'}{2h}$.

\emph{Identification.} For a pair $(P,j)$ with $k=j\deg P\le h$ and $d=\deg P$, $\Re\bigl[\frac{h-k}{hk}d\,\chi_D(P)^ju_{\sigma_h}^k\bigr]=\frac{\chi_D(P)^j\varpi_j(d)\cos(jtd\log q)}{j\lvert P\rvert^{j/2}}$: the terms $j=1$, $j=2$ and $j\ge3$ give $S_h$, $m_2$ and $m_{\ge3}$. The term $\ind_{2\mid n}$ of $c_k$ contributes at most $\sum_kq^{-k/2}/k=\log\frac1{1-q^{-1/2}}$, and $\log\lvert1-q^{-1/2-it}\rvert\le\log(1+q^{-1/2})$; their sum is $c_q$.
\end{proof}

\begin{lemma}[Powers of order at least three {\cite[\lemw~10.2]{P08}}]\label{I:l:powers}
For every $h\ge1$, $\lvert m_{\ge3}(D;t)\rvert\le\Theta_q:=\sum_{j\ge3}\frac1j\log\frac1{1-q^{1-j/2}}$. The function $\Theta_q$ decreases in $q$, and $\Theta_3<0.471$; also $c_3=\log(2+\sqrt3)<1.317$, so $\Theta_q+c_q<1.8$.
\end{lemma}

\begin{proof}
By~\eqref{I:e:Nq}, $\sum_P\lvert P\rvert^{-j/2}\le\sum_{m\ge1}q^{m(1-j/2)}/m=\log\frac1{1-q^{1-j/2}}$ for $j\ge3$, and $0\le\varpi_j\le1$. Each term decreases in $q$. For $q=3$, the terms $3\le j\le60$ sum to $0.470041$ (numerical evaluation), and since $\log\frac1{1-x}\le1.01\,x$ for $x\le3^{-29}$, the terms $j\ge61$ sum to less than $10^{-15}$.
\end{proof}

\begin{lemma}[Oscillating sums {\cite[\lemw~3.3]{P10}}]\label{I:l:osc}
Let $H\ge1$ be an integer, $(c_d)_{1\le d\le H}$ non-increasing with $0\le c_d\le1/d$, $\phi\in\RR$ and $\lVert\phi\rVert=\dist(\phi,2\pi\ZZ)$. Then $\sum_{d\le H}c_d\cos(d\phi)\le\log^+\min\{H,1/\lVert\phi\rVert\}+1+\pi$.
\end{lemma}

\begin{proof}
Let $K=H$ if $\lVert\phi\rVert\le1/H$, and $K=\lfloor1/\lVert\phi\rVert\rfloor$ otherwise; then $K\le\min\{H,1/\lVert\phi\rVert\}$. The terms $d\le K$ contribute at most $\sum_{d\le K}\frac1d\le1+\log^+K$. If $K<H$, the partial sums of $\sum\cos(d\phi)$ have modulus at most $1/\lvert\sin(\phi/2)\rvert\le\pi/\lVert\phi\rVert$, and Abel summation bounds the terms $K<d\le H$ by $c_{K+1}\pi/\lVert\phi\rVert<\pi$, as $K+1>1/\lVert\phi\rVert$.
\end{proof}

\begin{lemma}[Envelopes {\cite[\lemw~10.2]{P01}}, {\cite[\lemw~3.4]{P10}}]\label{I:l:env}
Let $n\ge3$, $D\in\cH_n$, $t\in\RR$ and $S(D)=\sum_{P\mid D}\lvert P\rvert^{-1}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every integer $1\le h\le2n$, $m_2(D;t)\le\fm_{\lceil h/2\rceil}(t)+\frac12S(D)+3$, and $\fm_{\lceil h/2\rceil}\le\fm$. Moreover $S(D)\le\log N+\frac52$ and $\EE_DS(D)\le1$; in particular $m_2(D;t)\le\fm(t)+\frac12\log N+4.5$.
\item For every integer $1\le H\le n$ and every $\varpi$ with values in $[0,1]$, $\sum_{\deg P\le H}\varpi(\deg P)^2a_P(t)^2\le\frac12\log H+\fm_H(t)+2.6\le\frac N2+\fm(t)+2.6$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\phi=2t\log q$; then $\lVert\phi\rVert=2s(t)\log q$.

(ii) By~\eqref{I:e:Nq} and $\cos^2=\frac12(1+\cos2\,\cdot)$, the sum is at most $\frac12\sum_{d\le H}\frac1d+\frac12\sum_{d\le H}\frac{\cos(d\phi)}d\le\frac12(1+\log H)+\frac12(\log^+\min\{H,1/\lVert\phi\rVert\}+1+\pi)$, by Lemma~\ref{I:l:osc}; and $1+\frac\pi2<2.6$.

(i) Since $\chi_D(P)^2=1-\ind_{P\mid D}$,
\[m_2(D;t)\le\frac12\sum_{d\le h/2}\varpi_2(d)\cos(d\phi)\frac{N_q(d)}{q^d}+\frac12S(D).\]
By~\eqref{I:e:Nq}, the first sum differs from $\frac12\sum_{d\le h/2}\varpi_2(d)\cos(d\phi)/d$ by at most $a_q$. The sequence $\varpi_2(d)/d$ is non-increasing on $[1,h/2]$; Lemma~\ref{I:l:osc} with $H=\lfloor h/2\rfloor$ bounds this sum by $\fm_{\lceil h/2\rceil}(t)+\frac{1+\pi}2$ (the sum is empty if $h=1$), and $\fm_{\lceil h/2\rceil}\le\fm$ as $\lceil h/2\rceil\le n$; finally $\frac{1+\pi}2+0.862<3$. For $S(D)$, let $d_0=\lceil\log_qn\rceil\le N+1$: the primes of degree $\le d_0$ contribute at most $\sum_{d\le d_0}\frac1d\le2+\log N$, and, as $D$ has at most $n/d$ prime factors of degree $d$, those of degree $>d_0$ contribute at most $\sum_{d>d_0}\frac ndq^{-d}\le\frac1{d_0(q-1)}\le\frac12$. Finally $\PP_D(P\mid D)\le\frac q{q-1}\lvert P\rvert^{-1}$, so $\EE_DS(D)\le\frac q{q-1}\sum_dq^{-d}/d=\frac q{q-1}\log\frac q{q-1}<1$.
\end{proof}

\begin{lemma}[Deterministic bound {\cite[\lemw~3.5]{P10}}]\label{I:l:det}
For every $n\ge2$ and $D\in\cH_n$, $\sM_n(D)\le(n-1)\log2$. There is $n_0(q)$ such that $\sM_n(D)\le2n\log q/N$ for $n\ge n_0(q)$ and $D\in\cH_n$.
\end{lemma}

\begin{proof}
On $\Re s=\frac12$, each factor of Theorem~\ref{I:t:weil} has modulus at most $2$, whence the first bound. For the second, take $h=H=\lfloor\log_qn\rfloor\ge1$ in Proposition~\ref{I:p:sound}. By~\eqref{I:e:Nq}, $\lvert S_h\rvert\le\sum_{d\le H}q^{d/2}/d\le q^{H/2}/(1-q^{-1/2})\le2.4\sqrt n$ and $\lvert m_2\rvert\le\frac12\sum_{d\le H/2}\frac1d\le\frac12(1+\log N)$; with Lemma~\ref{I:l:powers}, $\sM_n\le\frac nH+2.4\sqrt n+\frac12(1+\log N)+1.8$. Since $\frac nH\le\frac{n\log q}{N-\log q}\le\frac{3n\log q}{2N}$ for $N\ge3\log q$, and the remaining terms are at most $\frac{n\log q}{2N}$ for $n$ large in terms of $q$, the claim follows.
\end{proof}

\subsection{Bernstein, oversampling and the grid}\label{I:ss:grid}

\begin{lemma}[Bernstein {\cite[vol.~II, ch.~X, (3.13)]{Zyg59}}, {\cite[\lemw~3.2]{P01}}]\label{I:l:bernstein}
Let $T(\theta)=\sum_{\lvert k\rvert\le d}c_ke^{ik\theta}$ with $c_k\in\CC$. Then $\sup_\RR\lvert T'\rvert\le d\,\sup_\RR\lvert T\rvert$.
\end{lemma}

This is stated in \cite{Zyg59} for real $T$. For complex $T$ and a point $\theta_0$, choose $\alpha$ with $e^{-i\alpha}T'(\theta_0)=\lvert T'(\theta_0)\rvert$ and apply the real case to $\Re(e^{-i\alpha}T)$.

\begin{lemma}[Oversampling {\cite[\lemw~10.3]{P01}}]\label{I:l:oversampling}
Let $T$ be a real trigonometric polynomial of degree $\le d$ in $\theta=t\log q$, and $R>\pi d$ an integer. Then
\[\sup_\RR\lvert T\rvert\le\Bigl(1-\frac{\pi d}R\Bigr)^{-1}\max_{0\le l<R}\Bigl\lvert T\Bigl(\frac{2\pi l}{R\log q}\Bigr)\Bigr\rvert .\]
\end{lemma}

\begin{proof}
Let $t^*$ realize $\sup\lvert T\rvert$ and $t_l$ be a node at distance $\le\frac\pi{R\log q}$ from $t^*$ modulo the period. By Lemma~\ref{I:l:bernstein}, $\sup\lvert T\rvert\le\lvert T(t_l)\rvert+\frac{\pi d}R\sup\lvert T\rvert$.
\end{proof}

\begin{proposition}[The grid {\cite[\propw~2.2]{P08}}]\label{I:p:grid}
Let $\cT_n=\{t_j=\frac{2\pi j}{4n\log q}:0\le j<4n\}$ and $C_G=\max\{4,\frac{8\log q}\pi\}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every $D\in\cH_n$, $\max_{t\in\RR}\lvert L(\frac12+it,\chi_D)\rvert\le e^{c_0}\max_{t\in\cT_n}\lvert L(\frac12+it,\chi_D)\rvert$, where $e^{c_0}=\frac8{8-\pi}$.
\item For every $a>0$, $\#\{t\in\cT_n:s(t)<a\}\le\min\{4n,\frac{8\log q}\pi na+2\}\le C_G(na+1)$.
\item For every integer $\gamma\ge1$, $\lvert\cS_\gamma\cap\cT_n\rvert\le C_G(e\,ne^{-\gamma}+1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{I:l:poly}, $L(\frac12+it,\chi_D)=Q(\theta)$, where $\theta=-t\log q$ and
\[Q(\theta)=\sum_{m<n}c_m^{(D)}q^{-m/2}e^{im\theta}.\]
The function $\widetilde Q(\varphi)=e^{-i(n-1)\varphi}Q(2\varphi)$ is a trigonometric polynomial of degree $\le n-1$ with $\lvert\widetilde Q(\varphi)\rvert=\lvert Q(2\varphi)\rvert$; by Lemma~\ref{I:l:bernstein}, $\theta\mapsto e^{-i(n-1)\theta/2}Q(\theta)$ has derivative at most $\frac{n-1}2\max\lvert Q\rvert$. The angles $-t_j\log q$ are, modulo $2\pi$, the multiples of $\frac{2\pi}{4n}$, so one of them is within $\frac\pi{4n}$ of a maximum point of $\lvert Q\rvert$; there $\lvert Q\rvert\ge(1-\frac{\pi(n-1)}{8n})\max\lvert Q\rvert\ge(1-\frac\pi8)\max\lvert Q\rvert$.

(ii) We have $t_j=j\fp/(2n)$ and $s(t_j)=\frac\fp{2n}\dist(j,2n\ZZ)$. Put $x=2na/\fp$: the condition $s(t_j)<a$ means that $j$ lies, modulo $4n$, in two open intervals of length $2x$, which contain at most $2(2x+1)=\frac{8\log q}\pi na+2$ integers.

(iii) For $\gamma\ge2$, $\cS_\gamma\subset\{s<e^{1-\gamma}\}$, and (ii) applies with $a=e^{1-\gamma}$; for $\gamma=1$, $\lvert\cT_n\rvert=4n\le C_G(n+1)$.
\end{proof}

\section{Scales, barriers and tools}\label{I:sec:scales}

This section gathers the tools of the proof of the upper bound on the period (\S5 below): the twisted fourth moment (\S\ref{I:ss:fourth}), the scales, slices, barriers and the four propositions of the recursion (\S\ref{I:ss:scales}), Gaussian tools (\S\ref{I:ss:gausstools}) and the windowed tube with its twists (\S\ref{I:ss:tube}). Statements at level R are given with the idea of their proof and their reference in \cite{P08}.

\textbf{Standing assumptions.} In \S\S\ref{I:ss:fourth}--\ref{I:ss:tube}, $q$ is a power of an odd prime, $D$ is uniform in $\cH_n$, $\chi=\chi_D$, $N=\log n$, and $n\ge n_0(q)$, where $n_0(q)\ge\exp\max\{2^{63},250\log q\}$ depends only on $q$ and may be enlarged finitely many times; in particular $N\ge2^{63}$ and $N\ge250\log q$. Unless said otherwise, $C$, $C_1,\dots$ depend only on $q$.

\subsection{The twisted fourth moment}\label{I:ss:fourth}

In this subsection $n$ is odd, $t\in\RR$, $s=s(t)$ and $a_P=a_P(t)$ (see~\eqref{I:e:aP}). The local model is that of Definition~\ref{I:d:local}: $\Eloc e^{u\xi_P}=\frac{1+\lvert P\rvert\cosh u}{\lvert P\rvert+1}\le\cosh u\le e^{u^2/2}$ and $\Eloc\xi_P=0$. For an integer $r\ge0$, $\exp_r(x)=\sum_{i\le r}x^i/i!$ is the truncated exponential.

\textbf{Parameters.} Put $d_{\min}=380$ and, for integers $d\ge0$,
\begin{equation}\label{I:e:param}
\mathsf a_d=e^{120}\,2^{d/2},\qquad R_d=\lceil2^d/20\rceil,\qquad r_d=2\lceil3e^2\mathsf a_d\rceil .
\end{equation}
Thus $2^{d_{\min}/2}\ge4000\,e^{120}$.

\textbf{Primes and blocks.} Let $d_{\mathrm s}=\lceil\log_qn\rceil$ and let $k$ be an integer with
\begin{equation}\label{I:e:K}
2^{10}d_{\mathrm s}\le2^k\le n/2^{1000}.\tag{K}
\end{equation}
Put $\cP_{\mathrm s}=\cP_{\le d_{\mathrm s}}$ (low primes), $\cP_{\mathrm m}=\cP_{\le2^k}\setminus\cP_{\le d_{\mathrm s}}$ (middle primes) and let $\cP_{\mathrm h}$ be the set of primes of degree $>2^k$ (high primes). For $d\ge0$ let $\cR_d=\{P:\ n2^{-d-1}<\deg P\le n2^{-d}\}$ and $d_{\max}=\max\{d:\ n2^{-d}\ge2^k\}$; then $d_{\max}\ge1000$ and $2^{d_{\max}}\le n/2^k$. Put $e_{\max}=d_{\max}-12$ and $\cR'_d=\cR_d\cap\cP_{\mathrm h}$ for $d_{\min}\le d\le d_{\max}$. By~\eqref{I:e:Nq},
\begin{equation}\label{I:e:Rvar}
\sum_{P\in\cR_d}\lvert P\rvert^{-1}\le\sum_{n2^{-d-1}<i\le n2^{-d}}\frac1i\le1 .
\end{equation}
The blocks $\cD_j$, $0\le j\le k$, of \S\ref{I:ss:sums} partition $\cP_{\le2^k}$. Let $j_{\mathrm s}=\lceil\log_2d_{\mathrm s}\rceil$; then $\cD_j\subset\cP_{\mathrm s}$ for $j<j_{\mathrm s}$, $\cD_j\cap\cP_{\mathrm s}=\emptyset$ for $j>j_{\mathrm s}$, and $2^{j_{\mathrm s}}<2d_{\mathrm s}\le2^{k-9}$. For $\nu:\{1,\dots,2^k\}\to\RR$, put $\mathsf G_\nu=\sum_{P\in\cP_{\le2^k}}\nu(\deg P)\,a_P\,\xi_P$.

\textbf{Cut-offs.} For $d_{\min}\le e\le e_{\max}$, let $h_e=\lfloor n2^{-e}\rfloor$ and let $\varpi^{(e)}_1$, $\varpi^{(e)}_2$ be the weights $\varpi_1$, $\varpi_2$ of \S\ref{I:ss:sound} with $h=h_e$. As $n2^{-d_{\max}}\ge2^k$,
\begin{equation}\label{I:e:he}
h_e\ge2^{k+12},\qquad\frac{2^k}{h_e}\le1.01\cdot2^{e-d_{\max}},\qquad\frac n{h_e}\le1.02\cdot2^e .
\end{equation}
For $P\in\cP_{\mathrm h}$, put $c_P=\varpi^{(e)}_1(\deg P)\,a_P$ if $\deg P\le h_e$ and $c_P=0$ otherwise; for every $P$, put $c'_P=\varpi^{(e)}_2(\deg P)\,\ind_{\deg P\le h_e/2}\cos(2t\deg P\log q)/\lvert P\rvert$. For $e\le d\le d_{\max}$, let
\[\mathsf Y_d^{(e)}=\sum_{P\in\cR'_d}c_P\chi(P),\qquad\mathsf m_d^{(e)}=2\sum_{P\in\cR'_d}c'_P\chi(P)^2,\qquad x_d^{(e)}=4\mathsf Y_d^{(e)}+\mathsf m_d^{(e)} .\]
By~\eqref{I:e:Rvar}, $\lvert c_P\rvert\le\lvert P\rvert^{-1/2}$, $\lvert c'_P\rvert\le\lvert P\rvert^{-1}$ and $\lvert\mathsf m_d^{(e)}\rvert\le2$.

\textbf{Corrections.} Let
\begin{gather*}\mathrm{Co}^{(e)}=\sum_{\deg P\le2^k}\bigl(\varpi^{(e)}_1(\deg P)-1\bigr)a_P\chi(P),\\ \mathsf m_{\mathrm s}^{(e)}=2\sum_{P\in\cP_{\mathrm s}}c'_P\chi(P)^2,\qquad\mathsf m_{\mathrm m}^{(e)}=2\sum_{P\in\cP_{\mathrm m}}c'_P\chi(P)^2,\end{gather*}
and $\omega_{\mathrm s}^{(e)}=\sum_{P\in\cP_{\mathrm s}}c'_P$, $\omega_{\mathrm m}^{(e)}=\sum_{P\in\cP_{\mathrm m}}c'_P$ (deterministic). For $0\le j\le j_{\mathrm s}$, let
\[\mathsf m_{\mathrm s,j}^{(e)}=2\sum_{P\in\cD_j\cap\cP_{\mathrm s}}c'_P\chi(P)^2,\quad\omega_{\mathrm s,j}^{(e)}=\sum_{P\in\cD_j\cap\cP_{\mathrm s}}c'_P,\quad r_{\mathrm s,j}=2(14+j),\quad\mathsf T_{\mathrm s,j}^{(e)}=\exp_{r_{\mathrm s,j}}\bigl(\mathsf m_{\mathrm s,j}^{(e)}\bigr),\]
and $\mathsf T_{\mathrm s}^{(e)}=\prod_{j\le j_{\mathrm s}}\mathsf T_{\mathrm s,j}^{(e)}$. Thus $\mathsf m_{\mathrm s}^{(e)}=\sum_j\mathsf m_{\mathrm s,j}^{(e)}$ and $\omega_{\mathrm s}^{(e)}=\sum_j\omega_{\mathrm s,j}^{(e)}$.

\textbf{Events.} For $d_{\min}\le e\le e_{\max}$, let
\[\cG_e=\bigl\{\lvert\mathsf Y_d^{(e)}\rvert\le\mathsf a_d\ \ (e\le d\le d_{\max}),\ \ \lvert\mathrm{Co}^{(e)}\rvert\le2^{e-3}\bigr\}.\]

Figure~\ref{I:f:fourth} shows the split of the primes used in the proof of Proposition~\ref{I:p:fourth}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
\fill[figvert!22] (0,0) rectangle (2.2,0.8);
\fill[figbleuclair!40] (2.2,0) rectangle (6.2,0.8);
\foreach \a/\b/\c in {6.2/7/45,7/8/30,8/9/45,9/10/30,10/11/45} {\fill[figorange!\c] (\a,0) rectangle (\b,0.8);}
\fill[black!10] (11,0) rectangle (14,0.8);
\foreach \x in {11.25,11.75,...,13.75} {\draw[black!30] (\x-0.25,0) -- (\x+0.25,0.8);}
\draw (0,0) rectangle (14,0.8);
\foreach \x in {1,2,3,4,5,6} {\draw[black!45] (\x,0) -- (\x,0.35);}
\foreach \x in {7,8,9,10,11,12,13} {\draw[black!70] (\x,0) -- (\x,0.8);}
\node at (1.1,0.55) {$\cP_{\mathrm s}$};
\node at (4.2,0.55) {$\cP_{\mathrm m}$};
\node[font=\tiny] at (6.6,0.55) {$\cR'_{d_{\max}}$};
\foreach \x/\d in {7.5/{},8.5/{},9.5/{},10.5/{e}} {\node at (\x,0.55) {$\cR'_{\d}$};}
\node at (12.5,0.4) {unused};
\draw[-{Latex[length=2mm]}] (0,-0.05) -- (14.6,-0.05) node[right] {$\deg P$};
\foreach \x/\lab in {0/1,2.2/{d_{\mathrm s}},6.2/{2^k},11/{h_e},14/n}
  {\draw (\x,0.02) -- (\x,-0.15); \node[below] at (\x,-0.15) {$\lab$};}
\node[below,black!60] at (4.2,-0.15) {blocks $\cD_j$, $j\le k$};
\node[below,black!60] at (8.75,-0.15) {ranges $\cR'_d$, $e\le d\le d_{\max}$};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,0.9) -- (2.2,0.9) node[midway,above=4pt,align=center] {$\mathsf T^{(e)}_{\mathrm s}$};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,1.55) -- (6.2,1.55) node[midway,above=4pt] {$\cQ^2$, $\Psi_{2^k}$};
\draw[decorate,decoration={brace,amplitude=4pt}] (6.2,0.9) -- (11,0.9) node[midway,above=4pt,align=center] {$\exp_{r_d}(x^{(e)}_d)$ on $\cG_e$:\\ $\lvert\mathsf Y^{(e)}_d\rvert\le\mathsf a_d$};
\draw[decorate,decoration={brace,amplitude=4pt}] (11,0.9) -- (14,0.9) node[midway,above=4pt,align=center] {beyond the cut-off\\ $h_e=\lfloor n2^{-e}\rfloor$};
\end{tikzpicture}
\caption{The primes in the proof of Proposition~\ref{I:p:fourth}, by degree, on a logarithmic scale (schematic). The twist $\cQ^2$ and $\Psi_{2^k}$ depend only on the primes of degree $\le2^k$ (blocks $\cD_j$, $j\le k$); the low primes $\cP_{\mathrm s}$, of degree $\le d_{\mathrm s}=\lceil\log_qn\rceil$, carry the polynomial $\mathsf T^{(e)}_{\mathrm s}$ of the squares term. At the cut-off $e\in[d_{\min},e_{\max}]$, the Soundararajan-type inequality uses the primes of degree $\le h_e$; the high primes of degree in $]2^k,h_e]$ form the ranges $\cR'_d$, $e\le d\le d_{\max}$, each of which carries the polynomial $\exp_{r_d}(x^{(e)}_d)$, a majorant of $e^{x^{(e)}_d}$ on the event $\cG_e$ (Lemma~\ref{I:l:blocks}(a)). For a given $D$, the cut-off is the least $e$ with $D\in\cG_e$ (Step~4 of the proof); the failure of $\cG_{e-1}$ is bounded by Markov's inequality of even order, whose bound $2e^{18-12\cdot2^{d'}}$ in the model (Lemma~\ref{I:l:blocks}(c)) compensates the factor $e^{5\cdot2^e}$ of~\eqref{I:e:SH}.}\label{I:f:fourth}
\end{figure}

\textbf{Forms with a quadratic part.} A \emph{form of degree $\le v$} is $\sW=\sum_{\deg P\le v}\bigl(\lambda_P\chi(P)+\lambda'_P\chi(P)^2\bigr)$ with $\lvert\lambda_P\rvert\le\lvert P\rvert^{-1/2}$ and $\lvert\lambda'_P\rvert\le\lvert P\rvert^{-1}$; its local model is $\sW^\loc=\sum_P(\lambda_P\xi_P+\lambda'_P\xi_P^2)$. We put $v^+=2v$ if $\lambda'\not\equiv0$ and $v^+=v$ otherwise: as an element of $\fX$ (Definition~\ref{I:d:algebra}), $\sW$ has degree $\le v^+$. The forms with $\lambda'\equiv0$ are those of Definition~\ref{I:d:forms}. If $\sW$ is a form and $c\in\RR$, the polynomial $\exp_r(c\sW)=\sum_{i\le r}\frac{c^i}{i!}\sW^i$ is a combination of powers of $\sW$ whose coefficients have moduli summing to $\le e^{\lvert c\rvert}$. The forms used below are $x_d^{(e)}/4$, $\mathsf m_{\mathrm s,j}^{(e)}/2$ and, without quadratic part, $\mathsf Y_{d'}^{(e)}/\mathsf a_{d'}$ and $\mathrm{Co}^{(e)}/2^{e-3}$ (note $\mathsf a_{d'}\ge1$ and $0\le1-\varpi_1^{(e)}\le1$).

\textbf{Twists.} Let $C_\cQ\ge0$ and $K_\cQ\ge1$. A \emph{twist} is a function $\cQ^2\ge0$ of $(\chi(P))_{P\in\cP_{\le2^k}}$ such that:
\begin{enumerate}[label=(\Alph*),leftmargin=3em]
\item[(T)] $\cQ^2=\sum_f\kappa_f\chi(f)$, a finite sum over monic $f$ all of whose prime factors lie in $\cP_{\le2^k}$, with $\deg f\le W_\cQ\le n/5$ and $\sum_f\lvert\kappa_f\rvert\le n^{C_\cQ}q^{W_\cQ/2}$;
\item[(S)] for every $e\in[d_{\min},e_{\max}]$ and every $\nu$ with $\lvert\nu(i)\rvert\le2000\,i/h_e$ ($1\le i\le2^k$), $\Eloc\bigl[\cQ^2e^{\mathsf G_\nu}\bigr]\le K_\cQ\,\Eloc\cQ^2$;
\item[(S$_{\mathrm s}$)] for the same $e$ and $\nu$, $\Eloc\bigl[\cQ^2\,\mathsf T_{\mathrm s}^{(e)}e^{\mathsf G_\nu}\bigr]\le K_\cQ\,e^{2\omega_{\mathrm s}^{(e)}}\,\Eloc\cQ^2$.
\end{enumerate}
In (S) and (S$_{\mathrm s}$), $\cQ^2$ and $\mathsf T_{\mathrm s}^{(e)}$ are evaluated at $(\xi_P)$. The function $\cQ^2=1$ is a twist with $W_\cQ=0$, $C_\cQ=0$ and $K_\cQ=e^9$: (S) follows from Lemma~\ref{I:l:stab} below with $F=0$, and (S$_{\mathrm s}$) from Lemma~\ref{I:l:holder} below with $\mathfrak q_{j,c}=1$ and $C_{\mathrm R}=0$.

\begin{proposition}[Twisted fourth moment {\cite[\propw~8.1]{P08}}; cf.\ {\cite{Sou09}}, {\cite{Har13}}]\label{I:p:fourth}
There are $C_0$, depending only on $q$ and $K_\cQ$, and $n_0$, depending only on $q$ and $C_\cQ$, such that, for every odd $n\ge n_0$, \emph{every} $t\in\RR$, every $k$ with~\eqref{I:e:K} and every twist $\cQ^2$,
\begin{equation}\label{I:e:fourth}
\begin{split}
\EE_D\Bigl[\ind_{\cG_{e_{\max}}}\cQ^2\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert^4e^{-4\Psi_{2^k}(D;t)}\Bigr]\le{}&C_0\Bigl(\frac n{2^k}\Bigr)^4\max\Bigl\{1,\frac{\min\{n,1/s\}}{2^k}\Bigr\}^4\\&\times\min\Bigl\{n,\frac1s\Bigr\}^2\Eloc\cQ^2+q^{-n/12}.
\end{split}
\end{equation}
One can take $C_0=C\,K_\cQ\,e^{5.5\cdot2^{d_{\min}}}$.
\end{proposition}

\begin{remark}\label{I:r:fourtheven}
For even $n$, the same holds with $C_0$ replaced by $e^{4c_q}C_0\le194\,C_0$, by the proof below and \cite[proof of \thmw~10.6, Step~2]{P08}: in Step~1, Proposition~\ref{I:p:sound} has the extra term $\ind_{2\mid n}c_q$, and $e^{4c_q}\le(2+\sqrt3)^4<194$ (Lemma~\ref{I:l:powers}); the other steps do not use the parity of $n$.
\end{remark}

\begin{corollary}[Load {\cite[\corw~8.2]{P08}}]\label{I:c:load}
Under the same conditions,
\begin{equation}\label{I:e:load}
\EE_D\bigl[\cQ^2\,\ind_{\cG^c_{e_{\max}}}\bigr]\le\varrho_{\mathrm{ch}}\,\Eloc\cQ^2+q^{-n/12},\qquad\varrho_{\mathrm{ch}}=4e^{18}e^{-12\cdot2^{d_{\max}-12}}+4K_\cQ\,e^{-48\cdot2^{d_{\max}-12}} .
\end{equation}
If $K_\cQ\le e^{2^{d_{\max}-12}}$, then $\varrho_{\mathrm{ch}}\le e^{-2^{d_{\max}-12}}\le e^{-2^{988}}$.
\end{corollary}

\subsubsection{Auxiliary lemmas}\label{I:sss:aux}

A function $\cQ^2$ of $(\xi_P)_{P\in\cP_{\le2^k}}$ has \emph{form} (P) if $\cQ^2=\sum_c\varsigma_c\prod_{j=0}^k\mathfrak q_{j,c}$, a finite sum with $\varsigma_c\ge0$ and $\mathfrak q_{j,c}\ge0$ a function of $(\xi_P)_{P\in\cD_j}$ only. Let $C_{\mathrm R}\ge0$ and $\varepsilon^{\mathrm R}_j\ge0$ with $\sum_j\varepsilon^{\mathrm R}_j\le1$; the family $(\mathfrak q_{j,c})$ satisfies (R) if, for all $j$, $c$ and $p\in[1,2]$, $\bigl(\Eloc\mathfrak q_{j,c}^{\,p}\bigr)^{1/p}\le(1+\varepsilon^{\mathrm R}_j)\,e^{C_{\mathrm R}(p-1)}\,\Eloc\mathfrak q_{j,c}$. For a linear form $F=\sum_{P\in\cP_{\le2^k}}f_P\xi_P$, put $\mathfrak N(F)^2=\sum_P\frac{\deg P}{2^k}f_P^2$.

\begin{lemma}[Comparison {\cite[\lemw~8.3]{P08}}]\label{I:l:comp}
Let $\cQ^2$ be a twist, $\sW_1,\dots,\sW_p$ forms of degrees $\le v_1,\dots,v_p$ and $r_1,\dots,r_p\ge0$ integers with $W_\cQ+\sum_sr_sv_s^+\le\frac25n$ and $\sum_{s:\,\lambda'^{(s)}\not\equiv0}r_s\le n^{3/4}$. Then, for $n\ge n_0(q,C_\cQ)$, $\bigl\lvert\EE_D\bigl[\cQ^2\prod_s\sW_s^{r_s}\bigr]-\Eloc\bigl[\cQ^2\prod_s(\sW_s^\loc)^{r_s}\bigr]\bigr\rvert\le q^{-n/11}$. For a linear combination of such products with coefficients of moduli summing to $\le n^9$, the difference is $\le n^9q^{-n/11}$.
\end{lemma}

\begin{lemma}[Blocks {\cite[\lemw~8.4]{P08}}]\label{I:l:blocks}
Let $d_{\min}\le e\le e_{\max}$, $e\le d\le d_{\max}$ and $x=x_d^{(e)}$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $\lvert x\rvert\le4\mathsf a_d+2$, then $e^x\le(1+2e^{-5\mathsf a_d})\exp_{r_d}(x)$.
\item In the local model, $e^{-2}\le\Eloc e^x\le\exp\bigl(8\sum_{P\in\cR'_d}c_P^2+2\sum_{P\in\cR'_d}c'_P+C\sum_{P\in\cR'_d}\lvert P\rvert^{-2}\bigr)$ and $\Eloc\exp_{r_d}(x)\le(1+2e^{-5\mathsf a_d})\Eloc e^x$.
\item Let $e'\in[d_{\min},e_{\max}]$, $d'\in[e',d_{\max}]$ and $\mathsf Y=\mathsf Y_{d'}^{(e')}$. In the local model, $\Eloc\bigl[(\mathsf Y/\mathsf a_{d'})^{2R_{d'}}\bigr]\le2e^{18-12\cdot2^{d'}}$ and $\Eloc\bigl[(\mathsf Y/\mathsf a_{d'})^{2R_{d'}}\exp_{r_{d'}}(x_{d'}^{(e)})\bigr]\le2e^{18-12\cdot2^{d'}}$ for $d_{\min}\le e\le d'$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Stability under tilting {\cite[\lemw~8.5]{P08}}]\label{I:l:stab}
Let $e\in[d_{\min},e_{\max}]$, $\nu$ as in~(S), $F$ any linear form in $(\xi_P)_{P\in\cP_{\le2^k}}$. Then $\Eloc e^{F+\mathsf G_\nu}\le\exp\bigl(0.065+0.5\,\mathfrak N(F)\bigr)\Eloc e^F$. In particular, if $\cQ^2=\sum_i\varsigma_ie^{F_i}$ (finite sum, $\varsigma_i\ge0$) with $\mathfrak N(F_i)\le X$, then (S) holds with $K_\cQ=\exp(0.065+0.5X)$.
\end{lemma}

\begin{lemma}[Block Hölder inequality, low primes included {\cite[\lemw~8.6]{P08}}]\label{I:l:holder}
If $\cQ^2$ has form~(P) and satisfies~(R), then $\cQ^2$ satisfies (S) and (S$_{\mathrm s}$) with $K_\cQ=\exp\bigl(7+1.3(C_{\mathrm R}+1)\bigr)$. In particular $K_\cQ=e^{13.5}$ if $C_{\mathrm R}=4$, and $K_\cQ=e^{8.3}$ if $C_{\mathrm R}=0$.
\end{lemma}

\begin{lemma}[Taylor squares {\cite[\lemw~8.7]{P08}}]\label{I:l:taylor}
Let $F=\sum_Pf_P\xi_P$ be a finite sum with $\sigma^2=\sum_Pf_P^2\le1$, $r$ even, $\varkappa\ge20$ and $r+1\ge8\varkappa$. For $\mathfrak q=\exp_r(F)^2$ and every $p\in[1,2]$, $\bigl(\Eloc\mathfrak q^{\,p}\bigr)^{1/p}\le(1+e^{-5\varkappa})\,e^{4\sigma^2(p-1)}\,\Eloc\mathfrak q$. In particular $\mathfrak q$ satisfies~(R) with $C_{\mathrm R}=4$ and $\varepsilon^{\mathrm R}=e^{-5\varkappa}$.
\end{lemma}

\begin{lemma}[Taylor squares, any variance; majorant of an indicator {\cite[\lemw~8.8]{P08}}]\label{I:l:taylorbis}
Let $F=\sum_Pf_P\xi_P$ be a finite sum, $\sigma^2\ge\sum_Pf_P^2$, $r$ even, $\varkappa\ge20$ and $r+1\ge8\varkappa$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\exp_r(x)\ge(1-e^{-6\varkappa})e^x$ for $\lvert x\rvert\le\varkappa$.
\item $\Eloc e^{2F}\le e^{2\sigma^2}$ and, if $\varkappa\ge8\sigma^2$, $\Eloc\exp_r(F)^2\le(1+3e^{-\varkappa})\Eloc e^{2F}$.
\item For $z>0$ and $u>0$, $\ind_{\lvert F\rvert>z}\le\sum_\pm\exp_r(\pm uF)^2/\exp_r(uz)^2$. If moreover $u=z/(2\sigma^2)$, $\varkappa\ge\max\{20,2z^2/\sigma^2\}$ and $r+1\ge8\varkappa$, then $\Ploc(\lvert F\rvert>z)\le\Eloc\bigl[\sum_\pm\exp_r(\pm uF)^2/\exp_r(uz)^2\bigr]\le2(1+4e^{-\varkappa})e^{-z^2/(2\sigma^2)}$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Polynomials of the low primes {\cite[\lemw~8.9]{P08}}]\label{I:l:Ts}
Let $d_{\min}\le e\le e_{\max}$ and $0\le j\le j_{\mathrm s}$. For every $D$ and $t$, and in the local model:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert\mathsf m_{\mathrm s,j}^{(e)}\rvert\le2$;
\item $(1+2e^{-25-2j})^{-1}e^{\mathsf m_{\mathrm s,j}^{(e)}}\le\mathsf T_{\mathrm s,j}^{(e)}\le(1+2e^{-25-2j})\,e^{\mathsf m_{\mathrm s,j}^{(e)}}$;
\item $\prod_j(1+2e^{-25-2j})\le2$, hence $e^{\mathsf m_{\mathrm s}^{(e)}}\le2\,\mathsf T_{\mathrm s}^{(e)}$ and $\mathsf T_{\mathrm s}^{(e)}\le2\,e^{\mathsf m_{\mathrm s}^{(e)}}$;
\item $\mathsf T_{\mathrm s,j}^{(e)}=\exp_{r_{\mathrm s,j}}(2\cdot\frac12\mathsf m_{\mathrm s,j}^{(e)})$ is a polynomial of degree $r_{\mathrm s,j}$ in the form $\frac12\mathsf m_{\mathrm s,j}^{(e)}$, of degree $\le2\min\{2^j,d_{\mathrm s}\}$ in $\fX$, with coefficients of moduli summing to $\le e^2$; moreover $\sum_jr_{\mathrm s,j}\cdot2\min\{2^j,d_{\mathrm s}\}\le8(30+2\log_2d_{\mathrm s})\,d_{\mathrm s}=o(n)$ and $\sum_jr_{\mathrm s,j}\le(\log n)^2$.
\end{enumerate}
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:comp}--\ref{I:l:Ts}]
\emph{Comparison.} Expanding the product gives terms $w\,\chi(f')$ with $\deg f'\le\sum_sr_sv_s^+$ and $\lvert w\rvert\le q^{-\deg f'/2}$, at most $2^{n^{3/4}}q^{\sum_sr_sv_s^+}$ of them; for each monomial $\kappa_f\chi(f)$ of $\cQ^2$, the product $ff'$ has degree $\le\frac25n<n$, and Lemmas~\ref{I:l:PV} and~\ref{I:l:diag} give $\lvert\EE_D\chi(ff')-\Eloc\xi(ff')\rvert\le\frac{15}4n\,q^{-n/2}q^{\deg f/2}q^{\deg f'/2}$; summing gives $\le C\,n^{C_\cQ+1}2^{n^{3/4}}q^{-n/10}\le q^{-n/11}$. \emph{Truncated exponentials.} For $\lvert x\rvert\le a$ and $r+1\ge e^2a$, $\lvert e^x-\exp_r(x)\rvert\le(ea/(r+1))^{r+1}e^a$ (Stirling), which gives Lemma~\ref{I:l:blocks}(a), Lemma~\ref{I:l:taylorbis}(i) and Lemma~\ref{I:l:Ts}(ii) (where $\lvert\mathsf m_{\mathrm s,j}^{(e)}\rvert\le2$ by~\eqref{I:e:Nq}); in mean, the remainder is bounded by Cauchy--Schwarz with $\Eloc\mathsf Y^{2i}\le2(2i)^i$ \cite[\lemw~6.9]{P01} and $\Eloc e^{\pm8\mathsf Y}\le e^{32}$. \emph{Independence.} For one prime, $\Eloc e^{u\xi_P+v\xi_P^2}=\frac{1+\lvert P\rvert e^v\cosh u}{\lvert P\rvert+1}\le\exp\bigl(\frac{u^2}2+v+C\lvert P\rvert^{-2}\bigr)$ for $\lvert u\rvert\le4\lvert P\rvert^{-1/2}$, $\lvert v\rvert\le2\lvert P\rvert^{-1}$; products over primes give Lemma~\ref{I:l:blocks}(b), and the Markov-type moments of Lemma~\ref{I:l:blocks}(c) follow from $4R_{d'}/\mathsf a_{d'}^2\le e^{-240}$. \emph{Tilting.} In Lemma~\ref{I:l:stab}, the ratio $\Eloc e^{F+\mathsf G_\nu}/\Eloc e^F$ factorises over primes, and $\sum_P\lvert f_P\nu(\deg P)a_P\rvert\le\mathfrak N(F)\cdot2000\,(2^k/h_e)\le0.4932\,\mathfrak N(F)$ by Cauchy--Schwarz and~\eqref{I:e:he}. \emph{Hölder.} In Lemma~\ref{I:l:holder}, one applies, in each block $\cD_j$, Hölder's inequality with exponents $p_j=1+\sigma_j$ and $p'_j=1+1/\sigma_j$, where $\mathsf s_j^2=\sum_{P\in\cD_j}\nu(\deg P)^2a_P^2$, $\upsilon_j=(q^{2^{j-1}+1}-1)^{-1}$ ($\upsilon_0=(q-1)^{-1}$) and $\sigma_j=\mathsf s_j+\upsilon_j$; (R) bounds the factor $\mathfrak q_{j,c}$, and the factor $e^{p'_j(\mathsf m_{\mathrm s,j}+\mathsf G_{\nu,j})}$, where $\mathsf G_{\nu,j}$ is the part of $\mathsf G_\nu$ carried by $\cD_j$, is computed prime by prime; as $\sum_j\mathsf s_j\le0.62$ (using $d_{\mathrm s}\ge250$, true for $n\ge n_0(q)$) and $\sum_j\upsilon_j\le0.68$, the exponents sum to $\le1.3(C_{\mathrm R}+1)$. \emph{Taylor squares.} Lemmas~\ref{I:l:taylor} and~\ref{I:l:taylorbis}(ii)--(iii) compare $\exp_r(F)^2$ with $e^{2F}$ in $L^p$, use $\Eloc e^{2pF}\le e^{2p^2\sigma^2}$, and, for (iii), Markov's inequality applied to $\exp_r(\pm uF)^2$. See \cite[\S8.2]{P08}.
\end{idea}

\subsubsection{Proof of Proposition~\ref{I:p:fourth}}\label{I:sss:prooffourth}

\begin{proof}
Fix $n\ge n_0$ odd, $t$, $k$ with~\eqref{I:e:K} and a twist $\cQ^2$. Put $\varphi=2s\log q\in[0,\pi]$; as $t\in\fp\ZZ\pm s$, $\cos(2tm\log q)=\cos(\varphi m)$ for every integer $m$.

\emph{Step 1: Soundararajan-type inequality at cut-off $e$.} Let $d_{\min}\le e\le e_{\max}$. By Proposition~\ref{I:p:sound} with $h=h_e\ge2^k$ (here $n'=n-1$) and Lemma~\ref{I:l:powers}, for every $D$,
\[\log\lvert L\rvert\le\frac n{h_e}+\sum_{\deg P\le h_e}\chi(P)\varpi^{(e)}_1(\deg P)a_P+m_2+0.471,\qquad4m_2=2\sum_Pc'_P\chi(P)^2 .\]
We split $\deg P\le2^k$ and $\deg P>2^k$: the first part of the sum is $\Psi_{2^k}+\mathrm{Co}^{(e)}$, the second is $\sum_{d=e}^{d_{\max}}\mathsf Y_d^{(e)}$, and $4m_2=\mathsf m_{\mathrm s}^{(e)}+\mathsf m_{\mathrm m}^{(e)}+\sum_{d=e}^{d_{\max}}\mathsf m_d^{(e)}$. By~\eqref{I:e:he}, $4n/h_e\le4.08\cdot2^e$; with $C_1=e^{4\cdot0.471}<6.6$,
\begin{equation}\label{I:e:SH}
\lvert L\rvert^4e^{-4\Psi_{2^k}}\le C_1e^{5\cdot2^e}\exp\Bigl(\sum_{d=e}^{d_{\max}}x_d^{(e)}+4\mathrm{Co}^{(e)}+\mathsf m_{\mathrm s}^{(e)}+\mathsf m_{\mathrm m}^{(e)}\Bigr).
\end{equation}

\emph{Step 2: the middle and low parts.} For $D\in\cH_n$, at most $n/d_{\mathrm s}$ primes of $\cP_{\mathrm m}$ divide $D$, and $\lvert c'_P\rvert\le\lvert P\rvert^{-1}\le(qn)^{-1}$ for $P\in\cP_{\mathrm m}$. As $\chi(P)^2=1-\ind_{P\mid D}$,
\begin{equation}\label{I:e:Mm}
\mathsf m_{\mathrm m}^{(e)}\le2\omega_{\mathrm m}^{(e)}+\frac{2n}{d_{\mathrm s}}\cdot\frac1{qn}\le2\omega_{\mathrm m}^{(e)}+1 .
\end{equation}
By Lemma~\ref{I:l:Ts}(iii), for every $D$, $e^{\mathsf m_{\mathrm s}^{(e)}}\le2\,\mathsf T_{\mathrm s}^{(e)}$. The factor $\mathsf T_{\mathrm s}^{(e)}$ is not independent of $\cQ^2$; it is treated together with $\cQ^2$ by~(S$_{\mathrm s}$) in Step~6.

\emph{Step 3: majorant polynomials.} On $\cG_e$, $\lvert x_d^{(e)}\rvert\le4\mathsf a_d+2$ and $\lvert4\mathrm{Co}^{(e)}\rvert\le2^{e-1}$. Let $\mathsf T_e=\prod_{d=e}^{d_{\max}}\exp_{r_d}(x_d^{(e)})\ge0$. By Lemma~\ref{I:l:blocks}(a), $\prod_d(1+2e^{-5\mathsf a_d})\le2$, \eqref{I:e:Mm} and Step~2,
\begin{equation}\label{I:e:poly}
\ind_{\cG_e}\exp\Bigl(\sum_dx_d^{(e)}+4\mathrm{Co}^{(e)}+\mathsf m_{\mathrm s}^{(e)}+\mathsf m_{\mathrm m}^{(e)}\Bigr)\le4\,e^{1+2\omega_{\mathrm m}^{(e)}+2^{e-1}}\,\mathsf T_e\,\mathsf T_{\mathrm s}^{(e)} .
\end{equation}

\emph{Step 4: first typical cut-off.} For $D\in\cG_{e_{\max}}$, let $e^*(D)=\min\{e\in[d_{\min},e_{\max}]:\ D\in\cG_e\}$. By~\eqref{I:e:SH},
\begin{equation}\label{I:e:sumX}
\EE_D\bigl[\ind_{\cG_{e_{\max}}}\cQ^2\lvert L\rvert^4e^{-4\Psi_{2^k}}\bigr]\le C_1\sum_{e=d_{\min}}^{e_{\max}}e^{5\cdot2^e}\cX_e,
\end{equation}
\[\cX_e=\EE_D\Bigl[\ind_{e^*=e}\,\cQ^2\exp\Bigl(\sum_dx_d^{(e)}+4\mathrm{Co}^{(e)}+\mathsf m_{\mathrm s}^{(e)}+\mathsf m_{\mathrm m}^{(e)}\Bigr)\Bigr].\]
For $e>d_{\min}$, $\{e^*=e\}\subset\cG_e\setminus\cG_{e-1}$ and, by Markov's inequality of even order, with $2m_e=8\cdot2^e$,
\[\ind_{\cG_{e-1}^c}\le\sum_{d'=e-1}^{d_{\max}}\Bigl(\frac{\mathsf Y_{d'}^{(e-1)}}{\mathsf a_{d'}}\Bigr)^{2R_{d'}}+\Bigl(\frac{\mathrm{Co}^{(e-1)}}{2^{e-4}}\Bigr)^{2m_e}=:\Sigma_{\mathsf Y}^{(e)}+\Sigma_{\mathrm{Co}}^{(e)} .\]
By~\eqref{I:e:poly}, $\cX_{d_{\min}}\le4e^{1+2\omega_{\mathrm m}^{(d_{\min})}+2^{d_{\min}-1}}\EE_D\bigl[\cQ^2\mathsf T_{d_{\min}}\mathsf T_{\mathrm s}^{(d_{\min})}\bigr]$ and, for $e>d_{\min}$,
\begin{equation}\label{I:e:Te}
\cX_e\le4e^{1+2\omega_{\mathrm m}^{(e)}+2^{e-1}}\,\EE_D\bigl[\cQ^2\bigl(\Sigma_{\mathsf Y}^{(e)}+\Sigma_{\mathrm{Co}}^{(e)}\bigr)\mathsf T_e\,\mathsf T_{\mathrm s}^{(e)}\bigr].
\end{equation}

\emph{Step 5: degree budget and passage to the model.} Each product in~\eqref{I:e:Te} is a linear combination of products of forms whose coefficients have moduli summing to $\le n^9$: the factors $\exp_{r_d}(x_d^{(e)})$ contribute $\le e^4$ each and there are $\le J_n$ of them; the factors $\mathsf T_{\mathrm s,j}^{(e)}$ contribute $\le e^2$ each, and there are $j_{\mathrm s}+1$ of them; the Markov factor contributes $\le1$; and $e^{4J_n}e^{2(j_{\mathrm s}+1)}\le n^9$. The degrees $v^+$ in $\fX$ are:
\begin{center}
\begin{tabular}{lll}
$\cQ^2$ & by~(T) & $\le0.20\,n$\\
$\mathsf T_e$ & $\sum_{d\ge d_{\min}}2r_dn2^{-d}\le(303\,e^{120}2^{-d_{\min}/2}+8\cdot2^{-d_{\min}})\,n$ & $\le0.08\,n$\\
$\mathsf T_{\mathrm s}^{(e)}$ & Lemma~\ref{I:l:Ts}(iv) & $o(n)$\\
a term of $\Sigma_{\mathsf Y}^{(e)}$ & $2R_{d'}n2^{-d'}\le n/10+2n2^{-d'}$ & $\le0.11\,n$\\
$\Sigma_{\mathrm{Co}}^{(e)}$ & $8\cdot2^e\,2^k\le8\cdot2^{d_{\max}-12}2^k\le n/512$ & $\le0.002\,n$
\end{tabular}
\end{center}
Only one Markov term occurs in each product: the total is $\le0.39\,n+o(n)\le\frac25n$. The factors with a quadratic part number $\sum_dr_d+\sum_{j\le j_{\mathrm s}}r_{\mathrm s,j}\le n^{3/4}$, as $\sum_{d\le d_{\max}}r_d\le Cn^{1/2}$ and $\sum_jr_{\mathrm s,j}\le(\log n)^2$. Lemma~\ref{I:l:comp} therefore replaces each expectation in~\eqref{I:e:Te}, and that of $\cX_{d_{\min}}$, by its local model, up to $n^9q^{-n/11}$.

\emph{Step 6: computation in the model.} In the model, $\cQ^2$, $\mathsf T_{\mathrm s}^{(e)}$ and $\mathrm{Co}^{(e-1)}$ depend only on $(\xi_P)_{P\in\cP_{\le2^k}}$, while $\mathsf T_e$ and $\Sigma_{\mathsf Y}^{(e)}$ depend only on $(\xi_P)_{P\in\cP_{\mathrm h}}$; the two families are independent. Let $E^{\mathrm h}_e=8\sum_{P\in\cP_{\mathrm h}}c_P^2+2\sum_{P\in\cP_{\mathrm h}}c'_P$. By Lemma~\ref{I:l:blocks}(b) and the independence of the blocks,
\begin{equation}\label{I:e:ETe}
\Eloc\mathsf T_e\le\prod_{d=e}^{d_{\max}}(1+2e^{-5\mathsf a_d})\,\Eloc e^{x_d^{(e)}}\le2\,e^{E^{\mathrm h}_e+C},\qquad\Eloc e^{x_d^{(e)}}\ge e^{-2} .
\end{equation}
\emph{Typical term.} By independence, (S$_{\mathrm s}$) with $\nu=0$ and~\eqref{I:e:ETe},
\begin{equation}\label{I:e:typ}
\Eloc\bigl[\cQ^2\mathsf T_{d_{\min}}\mathsf T_{\mathrm s}^{(d_{\min})}\bigr]=\Eloc\bigl[\cQ^2\mathsf T_{\mathrm s}^{(d_{\min})}\bigr]\Eloc\mathsf T_{d_{\min}}\le C\,K_\cQ\,e^{E^{\mathrm h}_{d_{\min}}+2\omega_{\mathrm s}^{(d_{\min})}}\Eloc\cQ^2 .
\end{equation}
\emph{The term $\Sigma_{\mathsf Y}^{(e)}$.} By independence, $\Eloc[\cQ^2\Sigma_{\mathsf Y}^{(e)}\mathsf T_e\mathsf T_{\mathrm s}^{(e)}]=\Eloc[\cQ^2\mathsf T_{\mathrm s}^{(e)}]\,\Eloc[\Sigma_{\mathsf Y}^{(e)}\mathsf T_e]$, and the first factor is $\le K_\cQ e^{2\omega_{\mathrm s}^{(e)}}\Eloc\cQ^2$ by (S$_{\mathrm s}$) with $\nu=0$. For $d'\in[e-1,d_{\max}]$, the factor of the block $d'$ in $\Eloc[(\mathsf Y_{d'}^{(e-1)}/\mathsf a_{d'})^{2R_{d'}}\mathsf T_e]$ is $\le2e^{18-12\cdot2^{d'}}$ by Lemma~\ref{I:l:blocks}(c) (for $d'=e-1$ this block does not occur in $\mathsf T_e$). The other blocks of $\mathsf T_e$ contribute $\le2e^2e^{E^{\mathrm h}_e+C}$ by~\eqref{I:e:ETe}, since the part of the block $d'$ in $E^{\mathrm h}_e$ is $\ge-2$ by~\eqref{I:e:Rvar}. Summing over $d'\ge e-1$,
\begin{equation}\label{I:e:alpha}
\Eloc\bigl[\cQ^2\Sigma_{\mathsf Y}^{(e)}\mathsf T_e\mathsf T_{\mathrm s}^{(e)}\bigr]\le C\,K_\cQ\,e^{-12\cdot2^{e-1}}e^{E^{\mathrm h}_e+2\omega_{\mathrm s}^{(e)}}\Eloc\cQ^2 .
\end{equation}
\emph{The term $\Sigma_{\mathrm{Co}}^{(e)}$.} For $z\in\RR$, $(1000\lvert z\rvert)^{2m}\le(2m)!\,(e^{1000z}+e^{-1000z})$; hence
\[\Bigl(\frac{\mathrm{Co}^{(e-1)}}{2^{e-4}}\Bigr)^{2m_e}\le\frac{(2m_e)!}{(1000\cdot2^{e-4})^{2m_e}}\sum_\pm e^{\pm1000\,\mathrm{Co}^{(e-1)}} .\]
Here $e^{\pm1000\,\mathrm{Co}^{(e-1)}}=e^{\mathsf G_\nu}$ with $\nu(i)=\pm1000(\varpi^{(e-1)}_1(i)-1)$, and $\lvert\nu(i)\rvert\le2000\,i/h_{e-1}\le2000\,i/h_e$, as $(1-x)e^{-x}$ has derivative of modulus $\le2$ on $[0,1]$ and $h_{e-1}\ge h_e$. Property (S$_{\mathrm s}$) at cut-off $e$ gives $\Eloc[\cQ^2\mathsf T_{\mathrm s}^{(e)}e^{\pm1000\mathrm{Co}^{(e-1)}}]\le K_\cQ e^{2\omega_{\mathrm s}^{(e)}}\Eloc\cQ^2$. As $1000\cdot2^{e-4}=62.5\cdot2^e$, $2m_e=8\cdot2^e$ and $i!\le e\sqrt i\,(i/e)^i$,
\[\frac{(2m_e)!}{(62.5\cdot2^e)^{2m_e}}\le e^{0.5\cdot2^e}\Bigl(\frac8{62.5\,e}\Bigr)^{8\cdot2^e}\le e^{-23\cdot2^e} .\]
By the independence of $\mathsf T_e$ and~\eqref{I:e:ETe},
\begin{equation}\label{I:e:gamma}
\Eloc\bigl[\cQ^2\Sigma_{\mathrm{Co}}^{(e)}\mathsf T_e\mathsf T_{\mathrm s}^{(e)}\bigr]\le C\,K_\cQ\,e^{-23\cdot2^e}e^{E^{\mathrm h}_e+2\omega_{\mathrm s}^{(e)}}\Eloc\cQ^2 .
\end{equation}

\emph{Step 7: summation.} Let $\Delta_e=E^{\mathrm h}_e+2\omega_{\mathrm s}^{(e)}+2\omega_{\mathrm m}^{(e)}=8\sum_{P\in\cP_{\mathrm h}}c_P^2+2\sum_Pc'_P$. For $2^k<m\le h_e$, the primes of degree $m$ have $8c_P^2=4\varpi^{(e)}_1(m)^2(1+\cos\varphi m)/\lvert P\rvert$, and $\sum_{\deg P=m}\lvert P\rvert^{-1}=\frac1m+O(q^{-m/2}/m)$ by~\eqref{I:e:Nq}; hence
\[8\sum_{P\in\cP_{\mathrm h}}c_P^2\le4\sum_{2^k<m\le h_e}\frac{\varpi^{(e)}_1(m)^2}m+4\sum_{2^k<m\le h_e}\frac{\varpi^{(e)}_1(m)^2\cos\varphi m}m+C\le4\log\frac{h_e}{2^k}+4\,\mathcal O+C,\]
where $\mathcal O$ bounds the oscillating sum. If $\varphi=0$, $\mathcal O=\log(h_e/2^k)+1\le\log^+(\min\{n,1/s\}/2^k)+1$, as $1/s=\infty$ and $h_e\le n$. If $\varphi>0$, let $M_1=1/\varphi\le1/s$ (as $2\log q\ge1$): the terms $2^k<m\le\min\{h_e,M_1\}$ contribute $\le\log^+(\min\{h_e,M_1\}/2^k)+1$; for $m>\max\{2^k,M_1\}$, the weight $\varpi^{(e)}_1(m)^2/m$ is positive and decreasing and the partial sums of $\sum\cos\varphi m$ have modulus $\le\pi/\varphi$, so Abel summation gives $\le\pi$. In all cases $\mathcal O\le\log^+(\min\{n,1/s\}/2^k)+\pi+1$.

Next, $2\sum_Pc'_P=2\sum_{m\le h_e/2}\varpi^{(e)}_2(m)\cos(\varphi m)/m+C$. The partial sums $S(x)=\sum_{m\le x}\cos(\varphi m)/m$ satisfy $S(x)\le\log^+\min\{x,M_1\}+C$ by the same splitting; as $1/s\ge0.69$ (since $s\le\frac\pi{2\log q}<1.43$) and $x\le h_e\le n$, $S(x)\le\log\min\{n,1/s\}+C$. The weight $\varpi^{(e)}_2$ decreases from $1$ to $0$ on $[1,h_e/2]$, so Abel summation gives $2\sum_Pc'_P\le2\log\min\{n,1/s\}+C$. Hence, with $h_e\le n2^{-e}$,
\begin{equation}\label{I:e:frakE}
\Delta_e\le4\log\frac n{2^{k+e}}+4\log^+\Bigl(\frac{\min\{n,1/s\}}{2^k}\Bigr)+2\log\min\Bigl\{n,\frac1s\Bigr\}+C_3 .
\end{equation}
Let $\Upsilon=(n/2^k)^4\max\{1,\min\{n,1/s\}/2^k\}^4\min\{n,1/s\}^2$, so that $e^{\Delta_e}\le C\,2^{-4e}\Upsilon$. By~\eqref{I:e:sumX}, \eqref{I:e:Te}, \eqref{I:e:typ}, \eqref{I:e:alpha}, \eqref{I:e:gamma}, \eqref{I:e:frakE} and Lemma~\ref{I:l:comp},
\begin{gather*}\EE_D\bigl[\ind_{\cG_{e_{\max}}}\cQ^2\lvert L\rvert^4e^{-4\Psi_{2^k}}\bigr]\le C\,\Upsilon\,\Eloc\cQ^2\,\Sigma_0+\mathcal E,\\ \Sigma_0=K_\cQ\Bigl(e^{5.5\cdot2^{d_{\min}}}2^{-4d_{\min}}+\sum_{e>d_{\min}}2^{-4e}e^{5.5\cdot2^e}\bigl(e^{-6\cdot2^e}+e^{-23\cdot2^e}\bigr)\Bigr),\end{gather*}
where we used $e^{2^{e-1}+5\cdot2^e}=e^{5.5\cdot2^e}$, and the comparison error is $\mathcal E\le Cn^Ce^{5.5\cdot2^{d_{\max}}}n^9q^{-n/11}\le q^{-n/12}$, because $5.5\cdot2^{d_{\max}}\le5.5\,n/2^{10}\le0.0054\,n\le n\log q/132-C\log n$. The series in $e>d_{\min}$ is $\le C$, so $\Sigma_0\le C\,K_\cQ\,e^{5.5\cdot2^{d_{\min}}}$. This proves~\eqref{I:e:fourth} with $C_0=C\,K_\cQ\,e^{5.5\cdot2^{d_{\min}}}$.
\end{proof}

\subsubsection{Proof of Corollary~\ref{I:c:load}}\label{I:sss:proofload}

\begin{proof}
At cut-off $e_{\max}$, by Markov's inequality of even order, with $2m'=16\cdot2^{e_{\max}}$,
\[\ind_{\cG^c_{e_{\max}}}\le\sum_{d'=e_{\max}}^{d_{\max}}\Bigl(\frac{\mathsf Y_{d'}^{(e_{\max})}}{\mathsf a_{d'}}\Bigr)^{2R_{d'}}+\Bigl(\frac{\mathrm{Co}^{(e_{\max})}}{2^{e_{\max}-3}}\Bigr)^{2m'} .\]
These are powers of forms without quadratic part, with coefficient $1$. Their degrees are $\le0.2\,n+0.11\,n$ for the first terms and $\le0.2\,n+16\cdot2^{e_{\max}}2^k\le0.2\,n+n/256$ for the last; Lemma~\ref{I:l:comp} applies to each of the $\le J_n+1$ terms and costs $q^{-n/12}$ in total. In the model, $\cQ^2$ depends only on $\cP_{\le2^k}$ and $\mathsf Y_{d'}$ only on $\cP_{\mathrm h}$; they are independent, and Lemma~\ref{I:l:blocks}(c) gives $\Eloc[\cQ^2(\mathsf Y_{d'}/\mathsf a_{d'})^{2R_{d'}}]\le2e^{18-12\cdot2^{d'}}\Eloc\cQ^2$, whence the sum over $d'\ge e_{\max}$ is $\le4e^{18}e^{-12\cdot2^{e_{\max}}}\Eloc\cQ^2$. For the last term, we write $e^{\pm1000\,\mathrm{Co}^{(e_{\max})}}=e^{\mathsf G_\nu}$ with $\nu(i)=\pm1000(\varpi^{(e_{\max})}_1(i)-1)$, $\lvert\nu(i)\rvert\le2000\,i/h_{e_{\max}}$, and (S) gives $\Eloc[\cQ^2e^{\pm1000\,\mathrm{Co}^{(e_{\max})}}]\le K_\cQ\Eloc\cQ^2$. As $1000\cdot2^{e_{\max}-3}=125\cdot2^{e_{\max}}$,
\[\frac{(2m')!}{(125\cdot2^{e_{\max}})^{2m'}}\le e^{0.5\cdot2^{e_{\max}}}\Bigl(\frac{16}{125\,e}\Bigr)^{16\cdot2^{e_{\max}}}\le e^{-48\cdot2^{e_{\max}}},\]
so this term is $\le2K_\cQ e^{-48\cdot2^{e_{\max}}}\Eloc\cQ^2$. This gives~\eqref{I:e:load}. If $K_\cQ\le e^X$ with $X=2^{e_{\max}}=2^{d_{\max}-12}\ge2^{988}$, then $4e^{18}e^{-12X}\le\frac12e^{-X}$ and $4K_\cQ e^{-48X}\le\frac12e^{-X}$, so $\varrho_{\mathrm{ch}}\le e^{-X}$.
\end{proof}
\subsection{Scales, slices, barriers; the four propositions}\label{I:ss:scales}

\textbf{Constants.} Put
\begin{equation}\label{I:e:CV}
C_V(q)=3.2+\tfrac12\log(2\log q),\qquad C'=C_V(q)+11,\qquad y_0(q)=\max\{8000,\,10\,C'\},
\end{equation}
and, for $k\ge0$ and $t\in\RR$, $\cV_k(t)=\sum_{\deg P\le2^k}a_P(t)^2\frac{\lvert P\rvert}{\lvert P\rvert+1}=\Var\bigl(\sum_{\deg P\le2^k}a_P(t)\xi_P\bigr)$. We enlarge $n_0(q)$ so that, for $n\ge n_0(q)$, $C_G\le N$, $C_V(q)\le\frac12\log N+0.79$ and $C'\le\frac12\log N+11.8$ (this uses only $N\ge2^{63}$ and $N\ge250\log q$). Recall $J_n=\lfloor\log_2n\rfloor$, so that $T_{J_n}\le N<T_{J_n}+v$, and the grid $\cT_n$, the constants $c_0$ and $C_G$ of Proposition~\ref{I:p:grid}. Let $d_{\mathrm s}=\lceil\log_qn\rceil$ (\S\ref{I:ss:fourth}) and $k_0=\lceil\log_2d_{\mathrm s}\rceil+10$, so that $2^{10}d_{\mathrm s}\le2^{k_0}<2^{11}d_{\mathrm s}$.

\textbf{The sequence of scales.} Let $\delta_0=\lceil J_n/2\rceil$, $\mathfrak f(\delta)=\lceil800\log_2\delta\rceil+1000$ and $\mathfrak f^\sharp(\delta)=\max\{\mathfrak f(\delta),\lceil\delta^{1/400}\rceil\}$. Let
\begin{equation}\label{I:e:deltabar}
\begin{gathered}\underline\delta_q=\max\bigl\{11841,\ \lceil\log_2\log(q+1)\rceil+16\bigr\},\qquad\overline\delta_q=\max\bigl\{12000,\ \bigl\lceil2^{(\lceil\log_2\log(q+1)\rceil-984)/800}\bigr\rceil\bigr\},\\ \mathfrak D(N)=\max\{8319,\,N^{1/800}\}.\end{gathered}
\end{equation}
While $\delta_\ell>\overline\delta_q$, put $\delta_{\ell+1}=\mathfrak f^\sharp(\delta_\ell)$; let $\sL$ be the first index with $\delta_\sL\le\overline\delta_q$. Put $J_\ell=J_n-\delta_\ell$ ($0\le\ell\le\sL$) and $J_{-1}=k_0-1$. We enlarge $n_0(q)$ so that $(\overline\delta_q+1)v\le\mathfrak D(N)\le10^{-6}N$ for $n\ge n_0(q)$.

\begin{lemma}[Thresholds {\cite[\lemw~2.1(i)--(ii)]{P10}}]\label{I:l:thresholds}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If $\log(q+1)\le2^{11824}$, then $\overline\delta_q=12000$ and $\underline\delta_q=11841$; this is the case if $q\le e^{2^{11000}}$.
\item $\mathfrak f(\overline\delta_q+1)\ge\underline\delta_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\lambda_q=\lceil\log_2\log(q+1)\rceil$. (i) We have $\lambda_q\le11824$, so $2^{(\lambda_q-984)/800}\le2^{13.55}<11994$ and $\overline\delta_q=12000$; and $\lambda_q+16\le11840<11841$. If $q\le e^{2^{11000}}$, then $\log(q+1)\le2^{11000}+1\le2^{11824}$. (ii) The function $\mathfrak f$ increases. On the one hand $\mathfrak f(\overline\delta_q+1)\ge\mathfrak f(12001)=\lceil10840.7\rceil+1000=11841$. On the other hand $\overline\delta_q+1>2^{(\lambda_q-984)/800}$, so $\mathfrak f(\overline\delta_q+1)\ge800\log_2(\overline\delta_q+1)+1000>\lambda_q+16$.
\end{proof}

\begin{lemma}[Sequence of scales {\cite[\lemw~2.2]{P10}}]\label{I:l:scales}
For $n\ge n_0(q)$, $\sL\ge1$ and:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $(\delta_\ell)_{0\le\ell\le\sL}$ decreases strictly, $\delta_\ell>\overline\delta_q\ge12000$ for $\ell<\sL$, and $\underline\delta_q\le\delta_\sL\le\overline\delta_q$;
\item $2^{\delta_{\ell+1}}\ge2^{1000}\delta_\ell^{800}$ for $0\le\ell<\sL$;
\item $\sum_{0\le\ell<\sL}\delta_\ell^{-2}\le1/12000$;
\item $J_{-1}<J_0$ and $J_\sL\le J_n-\underline\delta_q\le J_n-11841$; for $J_\ell<k\le J_{\ell+1}$, $\delta_{\ell+1}\le J_n-k<\delta_\ell$;
\item the $\delta_\ell$, $0\le\ell\le\sL$, are the first $\sL+1$ terms of the sequence of \cite[\S3.2]{P08}, and $\sL$ is at most the stopping index of \cite{P08}; if $\overline\delta_q=12000$, both constructions coincide;
\item $\delta_\sL\le\delta_1\le10^{-6}J_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
The function $\delta\mapsto\delta-800\log_2\delta-1001$ increases for $\delta\ge800/v$, hence for $\delta\ge1155$, and equals $159.3$ at $12001$; with $\delta^{1/400}<\delta$, this gives $\mathfrak f^\sharp(\delta)<\delta$ for $\delta\ge12001$.

(i) As $\overline\delta_q\ge12000$, the sequence decreases strictly while $\delta_\ell>\overline\delta_q$, so it reaches $\{\delta\le\overline\delta_q\}$. As $\delta_{\sL-1}\ge\overline\delta_q+1$ and $\mathfrak f$ increases, $\delta_\sL\ge\mathfrak f(\delta_{\sL-1})\ge\mathfrak f(\overline\delta_q+1)\ge\underline\delta_q$ by Lemma~\ref{I:l:thresholds}(ii). For $n\ge n_0(q)$, $\overline\delta_q\le\mathfrak D(N)/v\le1.5\cdot10^{-6}N<\lceil J_n/2\rceil=\delta_0$, as $J_n\ge N/v-1$; so $\sL\ge1$.

(ii) $2^{\delta_{\ell+1}}\ge2^{\mathfrak f(\delta_\ell)}\ge2^{1000}2^{800\log_2\delta_\ell}$.

(iii) The $\delta_\ell$, $\ell<\sL$, are distinct integers $>12000$, so $\sum_{\ell<\sL}\delta_\ell^{-2}\le\sum_{i>12000}i^{-2}\le\frac1{12000}$.

(iv) As $d_{\mathrm s}\le N$, $k_0\le\log_2N+11<\lfloor J_n/2\rfloor=J_0$ for $n\ge n_0(q)$. The rest follows from (i) and $J_\ell=J_n-\delta_\ell$.

(v) Both sequences start at $\delta_0=\lceil J_n/2\rceil$ and follow the same recursion; \cite{P08} stops at the first index where $\delta\le12000$, the present rule at the first index where $\delta\le\overline\delta_q$, with $\overline\delta_q\ge12000$.

(vi) The sequence decreases and $\sL\ge1$, so $\delta_\sL\le\delta_1$; and $\delta_1=\mathfrak f^\sharp(\delta_0)\le800\log_2J_n+1002+J_n^{1/400}\le10^{-6}J_n$ for $J_n\ge2^{63}$.
\end{proof}

\begin{lemma}[Twist constant {\cite[\lemw~2.3]{P10}}]\label{I:l:twistconst}
For every integer $d\ge\underline\delta_q$, $e^{444}(1+d)^{10}(q+1)^6e^{2^{10020}}\le e^{2^{d-12}}$.
\end{lemma}

\begin{proof}
As $d\ge11841$, $444+10\log(1+d)\le10\,d\le2^{d-14}$ and $2^{10020}\le2^{d-14}$; so $444+10\log(1+d)+2^{10020}\le2^{d-13}$. As $d\ge\lceil\log_2\log(q+1)\rceil+16$, $2^{d-13}\ge8\log(q+1)\ge6\log(q+1)$. Summing, the logarithm of the left-hand side is $\le2^{d-12}$.
\end{proof}

\textbf{Centring and barriers.} For $y\ge1$ and $k\ge0$, let
\begin{equation}\label{I:e:barriers}
m(k)=T_k\Bigl(1-\frac34\,\frac{\log N}N\Bigr),\qquad U_y(k)=y+\begin{cases}+\infty,&T_k<y/4,\\10^3\log\min\{T_k,N-T_k\},&T_k\ge y/4,\end{cases}
\end{equation}
\[L_y(k)=y-\begin{cases}+\infty,&T_k<y/4,\\20\min\{T_k,N-T_k\},&T_k\ge y/4.\end{cases}\]
For $T_k\le0.9N+2.4$, $N-T_k\ge0.1N-2.4>0$. Figure~\ref{I:f:F4}(a) shows these objects.

\textbf{Slices and elbow.} The slices $\cS_\gamma$ and $\gamma_{\max}=\lfloor\frac9{10}N\rfloor$ are those of \S\ref{I:ss:sums}; we write $\hat\gamma(t)$ for the index of the slice containing $t$ ($s(t)\ge e^{-\gamma_{\max}}$). By Proposition~\ref{I:p:grid}(iii), $\lvert\cS_\gamma\cap\cT_n\rvert\le C_G(e\,ne^{-\gamma}+1)$. Put
\begin{equation}\label{I:e:ktilde}
\tilde k_\gamma=\Bigl\lceil\frac{\gamma+1}v\Bigr\rceil+1,\qquad Z_\gamma(t)=\Psi_{2^{\tilde k_\gamma}}(D;t),\qquad k_\gamma=\max\{k_0,\tilde k_\gamma\}.
\end{equation}
Then $T_{\tilde k_\gamma}\in[\gamma+1+v,\gamma+1+2v[$ and, for $t\in\cS_\gamma$, $2^{\tilde k_\gamma}s(t)\ge e^{T_{\tilde k_\gamma}-\gamma}\ge2e$. Hence, for $k\ge k_\gamma$ and $t\in\cS_\gamma$, $2^{10}d_{\mathrm s}\le2^k$ and $2^ks(t)\ge2e$. The slice $\cS_\gamma$ is \emph{deep} if $k_\gamma>J_0$. As $k_0\le J_0$ (Lemma~\ref{I:l:scales}(iv)), a deep slice has $\tilde k_\gamma\ge J_0+1$, hence $T_{\tilde k_\gamma}\ge\frac12(T_{J_n}+v)>\frac N2$ and
\begin{equation}\label{I:e:deep}
\text{deep slice}\ \Longrightarrow\ \gamma>\frac N2-2.4,\qquad k_\gamma=\tilde k_\gamma,\qquad T_{k_\gamma}<\gamma+2.4\le0.9N+2.4.
\end{equation}
A non-deep slice has $k_\gamma\le J_0$, hence $T_{k_\gamma}\le N/2$. In both cases, for $\gamma\le\gamma_{\max}$, $k_\gamma\le J_n-\lceil J_n/11\rceil$: this is clear if $k_\gamma\le J_0$, and otherwise $T_{k_\gamma}\le0.9N+2.4$ while $T_{J_n-\lceil J_n/11\rceil}\ge\frac{10}{11}(N-v)-v\ge0.9N+2.4+0.009N-3.7$, with $0.009N>3.7$.

For $\gamma\ge1$ and $k\ge\tilde k_\gamma$, the shifted barriers are
\begin{equation}\label{I:e:bgamma}
b_\gamma(k)=m(k)+U_y(k)-\frac\gamma2,\qquad a_\gamma(k)=m(k)+L_y(k)-\frac\gamma2
\end{equation}
($b_\gamma(k)=+\infty$ and $a_\gamma(k)=-\infty$ if $T_k<y/4$). For $\gamma>y$ only, the \emph{elbow} is the event $\cK_\gamma(t)=\{Z_\gamma(t)\le\kappa_\gamma\}$, with $\kappa_\gamma=\frac\gamma2+y$.

\textbf{Base scale.} Put
\begin{equation}\label{I:e:mflat}
m_\flat=m_\flat(N)=\max\{6\cdot10^6,\ \lceil4000\log N\rceil\},\qquad c_\flat=m_\flat v\ge4.1588\cdot10^6,
\end{equation}
\begin{equation}\label{I:e:J0g}
J_0^\gamma=\max\{J_0,\ \tilde k_\gamma+m_\flat\}\ \ \text{(non-deep slice)},\qquad J_0^\gamma=k_\gamma\ (=\tilde k_\gamma)\ \ \text{(deep slice)},
\end{equation}
and $I_0^\gamma=\{k:\ \tilde k_\gamma\le k\le J_0^\gamma\}$ (scales of the barriers), $I_{0,\cG}^\gamma=\{k:\ k_\gamma\le k\le J_0^\gamma\}$ (scales of the events $\cG_k$); for a deep slice, $I_0^\gamma=I_{0,\cG}^\gamma=\{k_\gamma\}$. For a non-deep slice, $k_\gamma\le J_0\le J_0^\gamma$, and $J_0^\gamma=J_0$ except for at most $c_\flat+3$ \emph{hinge} slices, $\gamma\in\,]\frac N2-c_\flat-3.1,\frac N2-1.69[$, for which $J_0^\gamma=\tilde k_\gamma+m_\flat>J_0$ (Lemma~\ref{I:l:base}(i) below).

\textbf{Target functions.} Let $\beta(\gamma,y)=e^{\gamma-2y}$ if $1\le\gamma\le y$, and $\beta(\gamma,y)=\sqrt\gamma\,e^{-y-(\gamma-2y)^2/(8\gamma)}$ if $y<\gamma\le\gamma_{\max}$; and
\begin{equation}\label{I:e:B}
B(\gamma,y)=(1+y)\,e^{\gamma-2y}\ \ (\gamma\le y),\qquad B(\gamma,y)=(1+y)^{1/2}\,e^{-y-(\gamma-2y)^2/(8\gamma)}\ \ (y<\gamma\le\gamma_{\max}).
\end{equation}
Note $\kappa_\gamma^2/(2\gamma)=y+(\gamma-2y)^2/(8\gamma)$.

\textbf{Zones.} Zone~I is $\{s(t)\ge e^{-\gamma_{\max}}\}$, cut into the slices $\cS_\gamma$, $1\le\gamma\le\gamma_{\max}$ (R1 for $\gamma\le y$, R2 for $y<\gamma\le\gamma_{\max}$). Zone~II is $\{N^{16}/n\le s(t)<e^{-\gamma_{\max}}\}$ and zone~III is $\{s(t)<N^{16}/n\}$. Figure~\ref{I:f:F5} shows the zones and the target function.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.56cm,y=0.62cm,font=\scriptsize]
\fill[black!8] (0,-3.6) rectangle (0.6,3.8);
\node[align=center,rotate=90,font=\tiny] at (0.3,-2.0) {no barrier};
\fill[figbleu!6] plot[domain=0.6:13.2,samples=50] (\x,{\x<=7 ? 1.6+0.8*ln(1+\x) : 1.6+0.8*ln(15-\x)}) -- plot[domain=13.2:0.6,samples=50] (\x,{\x<=7 ? -0.8-0.35*\x : -0.8-0.35*(14-\x)}) -- cycle;
\draw[->] (0,0) -- (14.6,0) node[right] {$T_k$};
\draw[->] (0,-3.6) -- (0,4.0) node[above] {$\Psi_{2^k}-m(k)$};
\foreach \x/\lab in {0.6/\frac y4,7/\frac N2,13.2/T_{J_\sL}} { \draw (\x,0.08) -- (\x,-0.08) node[below,fill=white,inner sep=1pt] {$\lab$}; }
\draw (14,0.08) -- (14,-0.08); \node[above] at (14,0.08) {$N$};
\draw (0.08,1) -- (-0.08,1) node[left] {$y$};
\draw[thick,figorange!80!black,domain=0.6:13.2,samples=50] plot (\x,{\x<=7 ? 1.6+0.8*ln(1+\x) : 1.6+0.8*ln(15-\x)});
\draw[thick,figorange!80!black,domain=0.6:13.2,samples=50] plot (\x,{\x<=7 ? -0.8-0.35*\x : -0.8-0.35*(14-\x)});
\node[figorange!80!black,anchor=south] at (7,3.3) {$U_y(k)$};
\node[figorange!80!black,anchor=north] at (7,-3.3) {$L_y(k)$};
\draw[densely dashed,figorange!60!black,domain=2.5:13.2,samples=40] plot (\x,{\x<=7 ? 1.0+0.8*ln(1+\x) : 1.0+0.8*ln(15-\x)});
\draw[densely dotted,black!50] (2.5,0) -- (2.5,2.0);
\node[anchor=north,fill=white,inner sep=1pt] at (2.5,-0.12) {$T_{\tilde k_\gamma}$};
\node[figorange!60!black,anchor=north west] at (3.4,2.0) {$U_y-\frac\gamma2$};
\draw[thick,figbleu] (0,0) -- (0.7,0.25) -- (1.4,-0.2) -- (2.1,0.35) -- (2.8,0.1) -- (3.5,0.55) -- (4.2,0.2) -- (4.9,0.6) -- (5.6,0.35) -- (6.3,0.8) -- (7,0.45) -- (7.7,0.75) -- (8.4,0.5) -- (9.1,0.95) -- (9.8,0.7) -- (10.5,1.05) -- (11.2,0.8) -- (11.9,1.15) -- (12.6,0.9) -- (13.3,1.2) -- (14,1);
\fill[figbleu] (14,1) circle (1.6pt);
\node at (7,-4.6) {(a)};
\begin{scope}[shift={(15.6,-3.2)},x=0.4cm,y=0.42cm]
\draw[->] (0,0) -- (13.2,0) node[right] {$\cV_k$};
\draw[->] (0,-0.5) -- (0,11) node[above] {$\mathbb S$};
\draw (4,0.15) -- (4,-0.15) node[below] {$\cV_1$};
\draw (12,0.15) -- (12,-0.15) node[below] {$\cV$};
\draw[thick,densely dashed,figorange!70!black,domain=4:12,samples=30] plot (\x,{3.6+0.75*(\x-4)+0.3*ln(1+(\x-4))});
\draw[line width=2pt,figorange!80!black] (4,0) -- (4,2);
\draw[thick,figorange!80!black] (3.7,2) -- (4.3,2);
\node[figorange!80!black,anchor=west] at (4.3,1.0) {$\kappa_\gamma+\rho$};
\draw[densely dotted,thick,black!60] (0,0) -- (12,9);
\draw[very thick,figbleu] (0,0) -- (4,2) -- (12,9);
\fill[figbleu] (4,2) circle (2pt);
\fill[figbleu] (12,9) circle (1.8pt);
\node[anchor=west] at (12.15,9) {$x$};
\node at (6.5,-2.2) {(a) inset: the elbow};
\end{scope}
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=0.9cm,y=0.5cm,font=\scriptsize]
\fill[figbleuclair!30] plot[domain=1.2:10.5,samples=30] (\x,{1.2+0.9*ln(14-\x)}) -- (10.5,-0.1) -- (1.2,-2.704) -- cycle;
\draw[->,black!70] (0.6,-4.3) -- (13.7,-4.3) node[right] {$k$};
\draw[->,black!70] (0.6,-4.3) -- (0.6,5.6);
\node[anchor=south west] at (0.3,5.6) {$\Psi_{2^k}-m(k)+\frac\gamma2$};
\foreach \xx/\lab in {1.2/{j},10.5/{J_{\ell+1}},13/{J_n}} {\draw[black!70] (\xx,-4.18) -- (\xx,-4.42); \node[below] at (\xx,-4.45) {$\lab$};}
\draw[densely dotted,black!50] (10.5,-4.3) -- (10.5,4.8);
\draw[thick,figorange!80!black] plot[domain=1.2:10.5,samples=30] (\x,{1.2+0.9*ln(14-\x)});
\draw[thick,figorange!80!black] (1.2,-2.704) -- (10.5,-0.1);
\draw[densely dashed,figvert!60!black,thick] (1.2,4.8) -- (10.5,4.8) (1.2,-3.5) -- (10.5,-3.5);
\draw[very thick,black!75] (1.2,-2.704) -- (1.2,3.494);
\foreach \i in {0,...,15} {\draw[black!75] (1.12,{3.494-0.4*\i}) -- (1.28,{3.494-0.4*\i});}
\fill[figorange] (1.1,1.494) rectangle (1.3,1.894);
\node[left,inner sep=1.5pt] at (1.1,3.494) {$b_*$};
\node[left,inner sep=1.5pt] at (1.1,-2.704) {$a_*$};
\node[anchor=west,figorange!85!black] at (1.4,0.85) {$\Psi_{2^j}\in I_i$};
\draw[figbleu,thick] (1.2,1.7) -- (2.2,2.1) -- (3.2,1.6) -- (4.2,2.2) -- (5.2,1.8) -- (6.2,2.3) -- (7.2,1.7) -- (8.2,2.0) -- (9.2,1.5) -- (10.5,1.75);
\fill[figbleu] (10.5,1.75) circle (1.6pt);
\draw[figbleu,densely dashed] (6.2,2.3) -- (6.8,2.75) -- (7.4,3.3);
\draw[figbleu,densely dashed] (7.2,1.7) -- (7.8,0.6) -- (8.4,-0.5) -- (8.9,-1.2);
\node[figorange!80!black,anchor=south] at (3.6,3.55) {$(\cB)$};
\node[figorange!80!black,anchor=north west] at (3.4,-2.35) {$(\cC)$};
\node[figvert!50!black,anchor=west] at (10.6,4.8) {$(\cA)$: $\lvert\Psi_{2^k}-\Psi_{2^j}\rvert\le10^3\delta$};
\node[anchor=west] at (7.5,3.45) {failure of $(\cB)$};
\node[anchor=north] at (8.9,-1.35) {failure of $(\cC)$};
\node[figbleu,anchor=west] at (10.6,1.9) {$t\in G_{\ell+1}^\gamma$};
\node[anchor=west] at (10.6,0.6) {$(\cE)$: $\cG_k(t)$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!75] (1.25,-5.5) -- (10.5,-5.5);
\node[below] at (5.875,-5.75) {$I_{\ell+1}$};
\node at (6.5,-7.2) {(b)};
\end{tikzpicture}
\caption{(a) The centring $m(k)$ and the barriers~\eqref{I:e:barriers}, schematically ($U_y$ and $L_y$ are in fact much farther from $y$ than the walk). A high point corresponds to $\Psi_{2^k}-m(k)\approx y$ at the end; its typical path is ballistic, of slope $y/N$. The barriers are imposed only for $T_k\ge y/4$ and up to the last level $J_\sL$. For $t\in\cS_\gamma$, both barriers are lowered by $\frac\gamma2$ and imposed only from $\tilde k_\gamma$ on (dashed: $b_\gamma(k)-m(k)$). Inset: for $\gamma>y$, in variance time, the model walk must pass below $\kappa_\gamma+\rho$ at variance $\cV_1\approx\gamma$; the optimal path is broken there, and its first segment costs about $\kappa_\gamma^2/(2\gamma)=y+(\gamma-2y)^2/(8\gamma)$. (b) One step of the recursion, schematically, in the coordinate $\Psi_{2^k}-m(k)+\frac\gamma2$, where $b_\gamma(k)$ and $a_\gamma(k)$ become $U_y(k)$ and $L_y(k)$: at the base level $j$, $]a_*,b_*]$ is covered by the unit windows $I_i$; a point of $G_\ell^\gamma$ stays in $G_{\ell+1}^\gamma$ if $(\cA)$, $(\cB)$, $(\cC)$, $(\cE)$ hold for all $k\in I_{\ell+1}$ (see \S5.2).}
\label{I:f:F4}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.85cm,y=1cm,font=\scriptsize]
\fill[figbleu!22] (0,0) rectangle (3,0.7);
\fill[figbleu!10] (3,0) rectangle (9.6,0.7);
\fill[figorange!22] (9.6,0) rectangle (12.2,0.7);
\fill[figorange!45] (12.2,0) rectangle (14.6,0.7);
\foreach \x in {0.3,0.6,...,9.4} { \draw[black!45] (\x,0) -- (\x,0.7); }
\draw (0,0) rectangle (14.6,0.7);
\fill[figorange!80!black] (14.6,0.35) circle (2.2pt);
\draw[->] (0,-0.05) -- (15.3,-0.05) node[right] {$\gamma$};
\foreach \x/\lab in {0/0,3/y,6.2/\frac N2,9.6/\gamma_{\max},12.2/N-16\log N} { \draw (\x,0.03) -- (\x,-0.13) node[below] {$\lab$}; }
\node[below] at (14.6,-0.13) {$+\infty$};
\foreach \x/\lab in {0/\asymp1,9.6/e^{-\gamma_{\max}},12.2/{N^{16}/n},14.6/0} { \node at (\x,-0.95) {$\lab$}; }
\node[anchor=east] at (-0.15,-0.95) {$s(t)$:};
\node at (1.5,0.35) {R1};
\node at (6.3,0.35) {R2};
\node at (10.9,0.35) {II};
\node at (13.4,0.35) {III};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,0.8) -- (9.6,0.8) node[midway,above=4pt] {zone I: slices $\cS_\gamma$};
\draw[decorate,decoration={brace,amplitude=4pt}] (9.6,0.8) -- (14.6,0.8) node[midway,above=4pt] {zones II, III};
\draw[decorate,decoration={brace,amplitude=3pt,mirror}] (6.2,-1.3) -- (9.6,-1.3) node[midway,below=3pt] {deep slices};
\node at (7.3,-2.3) {(a)};
\end{tikzpicture}

\medskip
\begin{tikzpicture}
\begin{axis}[width=12cm,height=4.6cm,xmin=0,xmax=82,ymin=0,ymax=5.2,
  xlabel={$\gamma$},ylabel={$e^{y}\beta(\gamma,y)$},
  xtick={0,10,20,40,60,80},xticklabels={$0$,$y$,$2y$,$40$,$60$,$80$},
  tick label style={font=\scriptsize},label style={font=\footnotesize},
  axis lines=left]
\addplot[ycomb,figbleu!80!black,mark=*,mark size=1pt,domain=1:10,samples=10] {exp(x-10)};
\addplot[ycomb,figbleu!80!black,mark=*,mark size=1pt,domain=11:80,samples=70] {sqrt(x)*exp(-(x-20)^2/(8*x))};
\addplot[densely dashed,black!50] coordinates {(10,0) (10,5.2)};
\addplot[densely dashed,black!50] coordinates {(20,0) (20,5.2)};
\node[font=\scriptsize,anchor=west] at (axis cs:1,4.2) {R1: $e^{\gamma-2y}$};
\node[font=\scriptsize,anchor=west] at (axis cs:32,4.2) {R2: $\sqrt\gamma\,e^{-y-(\gamma-2y)^2/(8\gamma)}$};
\end{axis}
\node[font=\scriptsize] at (5.4,-1.45) {(b)};
\end{tikzpicture}
\caption{(a) The points $t$ according to their distance $s(t)$ to the symmetry points, in the logarithmic scale $\gamma=\log(1/s)$, schematically. Zone~I consists of the slices $\cS_\gamma$, $1\le\gamma\le\gamma_{\max}$, each containing at most $C_G(e\,ne^{-\gamma}+1)$ points of $\cT_n$; deep slices have $\gamma>\frac N2-2.4$. Zones~II and~III are treated without recursion (Proposition~\ref{I:p:zones}). (b) The target function $\beta(\gamma,y)$, normalised by $e^y$, for $y=10$ for readability (the proof takes $y\ge y_0(q)\ge8000$; the shape is the same up to the scale $\gamma/y$). A slice R1 costs $e^{\gamma-2y}$; the slices R2 peak near $\gamma\approx2y$, on a width of order $\sqrt y$, and their sum, of order $(1+y)e^{-y}$ (Lemma~\ref{I:l:summation}), sets the tail on the period.}
\label{I:f:F5}
\end{figure}

\textbf{Costs of the steps.} For every slice, put $\delta_0^\gamma=J_n-J_0^\gamma$ and $\delta_\ell^\gamma=\delta_\ell$ for $\ell\ge1$; thus $\delta_0^\gamma\le\delta_0$. By Lemma~\ref{I:l:scales}(iii),
\begin{equation}\label{I:e:sumdelta}
\sum_{0\le\ell<\sL}\varepsilon_\ell^\gamma\le10^{-6}+\frac1{12000}\le10^{-4},\qquad\varepsilon_0^\gamma:=10^{-6},\ \ \varepsilon_\ell^\gamma:=(\delta_\ell^\gamma)^{-2}\ (\ell\ge1).
\end{equation}

\begin{lemma}[Base scale of a slice {\cite[\lemw~3.2(i)--(iii)]{P08}}]\label{I:l:base}
For $n\ge n_0(q)$ and $1\le\gamma\le\gamma_{\max}$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{(hinge slices)} If $\cS_\gamma$ is not deep, $J_0\le J_0^\gamma\le J_0+m_\flat$ and $J_0^\gamma\ge\tilde k_\gamma+m_\flat$. If moreover $J_0^\gamma>J_0$, then $\gamma>\frac N2-c_\flat-3.1$; in particular $J_0^\gamma=J_0$ if $\gamma\le y\le N/100$. At most $c_\flat+3$ non-deep slices have $J_0^\gamma>J_0$.
\item \emph{(range of the initial scales)} If $\cS_\gamma$ is not deep, every $k\in I_0^\gamma$ satisfies $T_k\le\frac N2+c_\flat\le0.51\,N$ and $2^k\le e^{c_\flat}\sqrt n\le n^{0.51}$; if $J_0^\gamma>J_0$, then $T_{J_0^\gamma}>\frac N2$; and $N-T_k\ge0.49N$ for $T_k>\frac N2$. In all cases, $k_\gamma\le J_0^\gamma\le J_n-\lceil J_n/11\rceil$, so $I_{0,\cG}^\gamma\subset[k_0,J_n-\lceil J_n/11\rceil]$.
\item \emph{(scales $\delta$)} $\delta_0^\gamma\ge\lceil J_n/11\rceil$ and $\delta_0^\gamma-\delta_1\ge J_n/12$; for a non-deep slice, $\lceil J_n/2\rceil-m_\flat\le\delta_0^\gamma\le\delta_0$ and $\delta_0^\gamma-\delta_1\ge J_n/4$. In particular $I_1^\gamma=\,]J_0^\gamma,J_1]$ is not empty, $\lvert I_1^\gamma\rvert\ge J_n/12\ge10^{18}$, and $J_1-J_0=\delta_0-\delta_1\ge J_n/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a non-deep slice, $\tilde k_\gamma\le k_\gamma\le J_0$, so $J_0^\gamma=\max\{J_0,\tilde k_\gamma+m_\flat\}\in[J_0,J_0+m_\flat]$, and $J_0^\gamma\ge\tilde k_\gamma+m_\flat$. If $J_0^\gamma>J_0$, then $\tilde k_\gamma>J_0-m_\flat$, so $T_{\tilde k_\gamma}>T_{J_0}-c_\flat$; as $T_{J_0}\ge\frac12(T_{J_n}-v)>\frac N2-0.7$ and $T_{\tilde k_\gamma}<\gamma+2.39$, we get $\gamma>\frac N2-c_\flat-3.1$. As $\frac N2-c_\flat-3.1>\frac N{100}\ge y$ (since $c_\flat\le0.01N$, see (ii)), $J_0^\gamma=J_0$ if $\gamma\le y$. The values of $\gamma$ concerned are integers of $]\frac N2-c_\flat-3.1,\frac N2-1.69[$ (a non-deep slice has $T_{\tilde k_\gamma}\le T_{J_0}\le\frac N2$, so $\gamma<\frac N2-1.69$): at most $c_\flat+3$.

(ii) For $k\in I_0^\gamma$, $k\le J_0^\gamma\le J_0+m_\flat$, so $T_k\le T_{J_0}+c_\flat\le\frac N2+c_\flat$; $c_\flat\le\max\{4.16\cdot10^6,2773\log N+1\}\le0.01N$ and $2^k=e^{T_k}\le e^{c_\flat}\sqrt n\le n^{0.51}$. If $J_0^\gamma>J_0$, then $J_0^\gamma\ge J_0+1\ge\frac{J_n+1}2$, so $T_{J_0^\gamma}\ge\frac12(T_{J_n}+v)>\frac N2$. For $T_k>\frac N2$ with $k\in I_0^\gamma$, $N-T_k\ge\frac N2-c_\flat\ge0.49N$. For the last assertion: for a non-deep slice, $J_0^\gamma\le J_0+m_\flat\le\frac{J_n}2+m_\flat\le J_n-\lceil J_n/11\rceil$, as $\frac9{22}J_n\ge m_\flat+2$; for a deep slice, $J_0^\gamma=k_\gamma\le J_n-\lceil J_n/11\rceil$ by what precedes~\eqref{I:e:bgamma}. Finally $k_\gamma\ge k_0$ and $k_\gamma\le J_0^\gamma$.

(iii) $\delta_0^\gamma=J_n-J_0^\gamma\ge J_n-J_0-m_\flat=\lceil J_n/2\rceil-m_\flat$ (non-deep slice), and $\le J_n-J_0=\delta_0$. As $J_n\ge N\ge2^{63}$, $\frac{J_n}2-m_\flat\ge\frac{J_n}{11}$; for a deep slice, $\delta_0^\gamma=J_n-k_\gamma\ge\lceil J_n/11\rceil$ by (ii). Next $\delta_1\le10^{-6}J_n$ (Lemma~\ref{I:l:scales}(vi)), so $\delta_0^\gamma-\delta_1\ge\frac{J_n}2-m_\flat-10^{-6}J_n\ge\frac{J_n}4$ (non-deep slice) and $\delta_0^\gamma-\delta_1\ge\frac{J_n}{11}-10^{-6}J_n\ge\frac{J_n}{12}$ (deep slice). Finally $J_1-J_0=\delta_0-\delta_1\ge\frac{J_n}2-10^{-6}J_n\ge\frac{J_n}4$.
\end{proof}

\textbf{The events $\cG_k(t)$.} For $k$ with $2^{10}d_{\mathrm s}\le2^k\le n/2^{1000}$ and $t\in\RR$, let $\cG_k(t)$ be the event $\cG_{e_{\max}}$ of \S\ref{I:ss:fourth} relative to $(t,k)$; then $d_{\max}=J_n-k$. The condition $2^k\le n/2^{1000}$ holds for every $k\le J_n-1000$, hence for every $k\le J_\sL$ and, by Lemma~\ref{I:l:base}(ii), for every $k\le J_n-\lceil J_n/11\rceil$.

\begin{lemma}[The events $\cG_k$ {\cite[\lemw~3.3]{P08}}]\label{I:l:Gk}
For odd $n\ge n_0(q)$, $\PP_D\bigl(\exists t\in\cT_n,\ \exists k,\ k_0\le k\le J_n-\lceil J_n/11\rceil:\ \cG_k(t)\text{ fails}\bigr)\le e^{-n^{1/12}}$.
\end{lemma}

\begin{proof}
For $k$ in this range, $d_{\max}=J_n-k\ge J_n/11$. Corollary~\ref{I:c:load}, with $\cQ^2=1$ and $K_\cQ=e^9\le e^{2^{d_{\max}-12}}$, gives $\PP_D(\cG_k(t)^c)\le e^{-2^{d_{\max}-12}}+q^{-n/12}$. As $J_n>\log_2n-1$, $2^{d_{\max}-12}\ge(n/2)^{1/11}2^{-12}\ge n^{0.09}/2^{13}$. A union bound over the $4n$ points $t$ and the $J_n\le2\log n$ values of $k$ gives $8n\log n\,(e^{-n^{0.09}/2^{13}}+q^{-n/12})\le e^{-n^{1/12}}$ for $n\ge n_0(q)$.
\end{proof}

\textbf{Good points of a slice.} Let $\gamma\ge1$ and $y\ge1$. The following sets are subsets of $\cS_\gamma$. Let $I_1^\gamma=\{k:\ J_0^\gamma<k\le J_1\}$ and $I_\ell=\{k:\ J_{\ell-1}<k\le J_\ell\}$ for $\ell\ge2$; put $I_\ell^\gamma=I_{\ell,\cG}^\gamma=I_\ell$ for $\ell\ge2$ and $I_{1,\cG}^\gamma=I_1^\gamma$. Let $\cA_0^\gamma=\cB_{-1}^\gamma=\cC_{-1}^\gamma=\cE_{-1}^\gamma=\cS_\gamma$ and, for $\ell\ge0$,
\[\begin{aligned}
\cB_\ell^\gamma&=\cB_{\ell-1}^\gamma\cap\bigl\{t:\ \Psi_{2^k}(D;t)\le b_\gamma(k)\ \ \forall k\in I_\ell^\gamma\bigr\},\\
\cC_\ell^\gamma&=\cC_{\ell-1}^\gamma\cap\bigl\{t:\ \Psi_{2^k}(D;t)>a_\gamma(k)\ \ \forall k\in I_\ell^\gamma\bigr\},\\
\cE_\ell^\gamma&=\cE_{\ell-1}^\gamma\cap\bigl\{t:\ \cG_k(t)\text{ holds}\ \ \forall k\in I_{\ell,\cG}^\gamma\bigr\},\\
\cA_1^\gamma&=\cA_0^\gamma\cap\bigl\{t:\ \lvert\Psi_{2^k}(D;t)-\Psi_{2^{J_0^\gamma}}(D;t)\rvert\le10^3\,\delta_0^\gamma\ \ \forall k\in I_1^\gamma\bigr\},\\
\cA_{\ell+1}^\gamma&=\cA_\ell^\gamma\cap\bigl\{t:\ \lvert\Psi_{2^k}(D;t)-\Psi_{2^{J_\ell}}(D;t)\rvert\le10^3\,\delta_\ell\ \ \forall k\in I_{\ell+1}\bigr\}\qquad(1\le\ell<\sL),
\end{aligned}\]
and
\begin{equation}\label{I:e:Gell}
G_\ell^\gamma=\cA_\ell^\gamma\cap\cB_\ell^\gamma\cap\cC_\ell^\gamma\cap\cE_\ell^\gamma\cap\bigl[\cK_\gamma\ \text{if}\ \gamma>y\bigr]\qquad(0\le\ell\le\sL).
\end{equation}
These sets depend on $D$ and $y$ and decrease with $\ell$. For a hinge slice, the initial tube ($\cB_0^\gamma$, $\cC_0^\gamma$, $\cE_0^\gamma$) extends from $J_0$ to $J_0^\gamma$, and $\cA_1^\gamma$ compares with $\Psi_{2^{J_0^\gamma}}$; the scales $k\in\,]J_0,J_0^\gamma]$ have $\frac N2<T_k\le\frac N2+c_\flat$ (Lemma~\ref{I:l:base}(ii)). In $G_0^\gamma$, the events $\cG_k(t)$, $k\in I_{0,\cG}^\gamma$, are well defined, since $k_0\le k_\gamma\le k\le J_n-\lceil J_n/11\rceil$ and $2^ks\ge2e$. The \emph{high points} are $\cW(y)=\{t\in\cT_n:\ \lvert L(\frac12+it,\chi_D)\rvert>e^y\,n\,N^{-3/4}\}$.

\textbf{The four propositions.} In the next four statements, $n\ge n_0(q)$ is odd and $K=K(q)$ depends only on $q$; they are proved in \S5.

\begin{proposition}[Initial step {\cite[\propw~3.4]{P08}}]\label{I:p:initial}
For $8000\le y\le N/100$ and $1\le\gamma\le\gamma_{\max}$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\PP_D\bigl(\exists t\in\cS_\gamma:\ \cK_\gamma(t)\text{ fails (if}\ \gamma>y),\ \text{or}\ \Psi_{2^k}(D;t)>b_\gamma(k)\ \text{for some}\ k\in I_0^\gamma\bigr)\le K\,\beta(\gamma,y)$;
\item $\PP_D\bigl(\exists t\in\RR\ \text{with}\ s(t)\ge e^{-\gamma_{\max}},\ \exists k\in I_0^{\hat\gamma(t)}:\ \Psi_{2^k}(D;t)\le m(k)+L_y(k)\bigr)\le2e^{-3y}+e^{-N/2}$;
\item $\PP_D\bigl(\exists t\in\cT_n,\ \exists k,\ k_0\le k\le J_n-\lceil J_n/11\rceil:\ \cG_k(t)\text{ fails}\bigr)\le e^{-n^{1/12}}$.
\end{enumerate}
In particular, $\PP_D(\exists t\in\cS_\gamma\cap\cT_n\setminus G_0^\gamma)\le K\beta(\gamma,y)+2e^{-3y}+e^{-N/2}+e^{-n^{1/12}}$, where the terms (b) and (c) are counted only once after summation over $\gamma$; as the lower barrier of $G_0^\gamma$ is shifted by $-\frac\gamma2$, its failure is contained in the event of (b).
\end{proposition}

\begin{proposition}[Recursion {\cite[\propw~3.5]{P08}}]\label{I:p:recursion}
For $y_0(q)\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$ and $0\le\ell<\sL$,
\[\PP_D\bigl(\exists t\in\cW(y)\cap\cS_\gamma\cap G_\ell^\gamma\cap\cT_n\bigr)\le K\,B(\gamma,y)\,\varepsilon_\ell^\gamma+\PP_D\bigl(\exists t\in\cW(y)\cap\cS_\gamma\cap G_{\ell+1}^\gamma\cap\cT_n\bigr).\]
\end{proposition}

\begin{proposition}[Final step {\cite[\propw~3.6]{P08}}]\label{I:p:final}
For $y_0(q)\le y\le N/100$ and $1\le\gamma\le\gamma_{\max}$, $\PP_D\bigl(\exists t\in\cW(y)\cap\cS_\gamma\cap G_\sL^\gamma\cap\cT_n\bigr)\le K\,B(\gamma,y)$.
\end{proposition}

\begin{proposition}[Zones II and III {\cite[\propw~3.7]{P08}}]\label{I:p:zones}
For $8000\le y\le N/100$, $\PP_D\bigl(\exists t\in\cW(y):\ s(t)<e^{-\gamma_{\max}}\bigr)\le2e^{-y}+K_8\,e^{-4y}$, where $K_8=K_8(q)$ depends only on $q$.
\end{proposition}

\begin{lemma}[Summation {\cite[\lemw~3.8]{P08}}]\label{I:l:summation}
For every $y\ge8000$ and every $\gamma_{\max}\ge1$,
\[\sum_{1\le\gamma\le\gamma_{\max}}\beta(\gamma,y)\le10.1\,(1+y)\,e^{-y},\qquad\sum_{1\le\gamma\le\gamma_{\max}}B(\gamma,y)\le8.7\,(1+y)\,e^{-y}.\]
\end{lemma}

\begin{proof}
\emph{Slices $\gamma\le y$.} For $m=\lfloor y\rfloor$, $\sum_{\gamma=1}^me^{\gamma-2y}\le\frac e{e-1}e^{m-2y}\le1.5820\,e^{-y}$, and the same sum multiplied by $1+y$ for $B$.

\emph{Slices $\gamma>y$, function $\beta$.} As $-y-\frac{(\gamma-2y)^2}{8\gamma}=-\frac y2-\frac\gamma8-\frac{y^2}{2\gamma}$, $\beta(\gamma,y)=e^{-y/2}g(\gamma)$ with $g(x)=\sqrt x\,e^{-x/8-y^2/(2x)}$. As $(\log g)''=-\frac1{2x^2}-\frac{y^2}{x^3}<0$, $g$ is unimodal and $\sum_{\gamma\ge1}g(\gamma)\le\int_0^\infty g+\max g$. The maximum is at $x^*=2+2\sqrt{1+y^2}\le2y+3$, and, as $\frac x8+\frac{y^2}{2x}\ge\frac y2$, $\max g\le\sqrt{2y+3}\,e^{-y/2}$. Differentiating $\int_0^\infty x^{-1/2}e^{-ax-b/x}dx=\sqrt{\pi/a}\,e^{-2\sqrt{ab}}$ ($a,b>0$) in $a$ gives $\int_0^\infty x^{1/2}e^{-ax-b/x}dx=\sqrt\pi\,a^{-3/2}(\frac12+\sqrt{ab})e^{-2\sqrt{ab}}$; with $a=\frac18$, $b=\frac{y^2}2$, $\int_0^\infty g=4\sqrt{2\pi}\,(y+2)\,e^{-y/2}$. Hence $\sum_{\gamma>y}\beta(\gamma,y)\le(4\sqrt{2\pi}(y+2)+\sqrt{2y+3})e^{-y}$. Adding the slices $\gamma\le y$ and dividing by $(1+y)e^{-y}$, for $y\ge8000$ ($4\sqrt{2\pi}<10.0266$),
\[\frac{1.5820}{1+y}+10.0266\,\frac{y+2}{y+1}+\frac{\sqrt{2y+3}}{y+1}\le0.0002+10.0279+0.0159\le10.05.\]

\emph{Function $B$, $\gamma>y$.} $B(\gamma,y)=(1+y)^{1/2}e^{-y}h(\gamma)$ with $h(x)=e^{-(x-2y)^2/(8x)}$; the exponent $\frac x8-\frac y2+\frac{y^2}{2x}$ is convex, so $h$ is unimodal with maximum $1$, and $\sum_\gamma h(\gamma)\le1+\int_0^\infty h$. The substitution $x=2yu$, then $w=\sqrt u-1/\sqrt u$ (an increasing bijection of $]0,\infty[$ onto $\RR$, with $u=\frac{w^2+2+w\sqrt{w^2+4}}2$ and $du=\frac{2u}{\sqrt{w^2+4}}dw$), gives, as $(x-2y)^2/(8x)=\frac y4w^2$ and after symmetrisation $w\mapsto-w$ ($u(w)+u(-w)=w^2+2$),
\[\int_0^\infty h=2y\int_\RR e^{-yw^2/4}\,\frac{w^2+2}{\sqrt{w^2+4}}\,dw .\]
As $\frac{(w^2+2)^2}{w^2+4}=w^2+\frac4{w^2+4}\le w^2+1$, $\frac{w^2+2}{\sqrt{w^2+4}}\le\sqrt{1+w^2}\le1+\frac{w^2}2$; with $\int_\RR e^{-cw^2}(1+\frac{w^2}2)dw=\sqrt{\pi/c}\,(1+\frac1{4c})$, $c=\frac y4$, we get $\int_0^\infty h\le4\sqrt{\pi y}\,(1+\frac1y)$. Dividing by $(1+y)e^{-y}$, for $y\ge8000$ ($4\sqrt\pi<7.0899$),
\[\frac{\sum_{\gamma>y}B(\gamma,y)}{(1+y)e^{-y}}\le4\sqrt\pi\,\sqrt{1+\frac1y}+\frac1{\sqrt{1+y}}\le7.0899\,(1+10^{-4})+0.0112\le7.1025.\]
With the slices $\gamma\le y$ ($\le1.5820$), $\sum_\gamma B\le8.6845\,(1+y)e^{-y}$.
\end{proof}

\textbf{The step $\ell$.} We now fix the notation used in the recursion (\S5.2). The \emph{standing assumptions of the step $\ell$} are: $n\ge n_0(q)$ odd, $y_0(q)\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$, $0\le\ell\le\sL$ and $t\in\cS_\gamma$. \emph{Convention (C):} the tube of $G_0^\gamma$ extends up to $J_0^\gamma$, with $J_0^\gamma=\max\{J_0,\tilde k_\gamma+m_\flat\}$ for a non-deep slice and $J_0^\gamma=k_\gamma=\tilde k_\gamma$ for a deep slice, and $\cA_1^\gamma$ compares with $\Psi_{2^{J_0^\gamma}}$ with the bound $10^3\delta_0^\gamma$; for a non-deep slice, $J_0^\gamma=J_0$ if $\gamma\le y$ (and as soon as $\gamma\le\frac N2-c_\flat-3.1$); for the at most $c_\flat+3$ remaining hinge slices, $J_0<J_0^\gamma\le J_0+m_\flat$ and $T_{J_0^\gamma}>\frac N2$ (Lemma~\ref{I:l:base}(i),(ii)).

\emph{Base level.} Let $j=J_\ell$ if $\ell\ge1$ and $j=J_0^\gamma$ if $\ell=0$, and $\delta=J_n-j=\delta_\ell^\gamma$; for $\ell<\sL$, $\delta\ge12001$ (for $\ell\ge1$ as $\ell<\sL$, for $\ell=0$ as $\delta_0^\gamma\ge\lceil J_n/11\rceil$). For $\ell<\sL$, let $I_{\ell+1}$ be the set of scales of $G_{\ell+1}^\gamma$ above $j$ ($I_1^\gamma$ if $\ell=0$); for $k\in I_{\ell+1}$, $\delta_{\ell+1}\le J_n-k<\delta$ and $k>j\ge k_\gamma\ge\tilde k_\gamma$. As $T_j\ge T_{J_0}\ge\frac N2-v>\frac y4$, for every $k\ge j$, $U_y(k)=y+10^3\log\min\{T_k,N-T_k\}$ and $L_y(k)=y-20\min\{T_k,N-T_k\}$. At the base level, let
\begin{equation}\label{I:e:step}
\begin{gathered}
u_*=10^3\log\min\{T_j,N-T_j\},\qquad b_*=b_\gamma(j)=m(j)+y+u_*-\tfrac\gamma2,\\ w_*=u_*+20\min\{T_j,N-T_j\},\qquad a_*=a_\gamma(j)=b_*-w_*,\qquad i_*=\lceil w_*\rceil,\\ v_i=b_*-i,\qquad I_i=\,]v_i-1,v_i],\qquad x_i=b_*-i-2.001\qquad(i\ge0\ \text{integer}).
\end{gathered}
\end{equation}
The windows $I_i$, $0\le i<i_*$, cover $]a_*,b_*]$, as $b_*-i_*\le a_*<b_*-i_*+1$. For $\ell<\sL$, let $i_\sharp=\min\{i_*,\lfloor b_*+4\cV_j\rfloor\}$. For $0\le i<i_\sharp$, $\inf I_i=b_*-i-1\ge b_*-i_\sharp\ge-4\cV_j$; if $i_\sharp<i_*$, the windows $i\ge i_\sharp$ are contained in $\{\Psi_{2^j}<1-4\cV_j\}$, as $b_*-\lfloor b_*+4\cV_j\rfloor<1-4\cV_j$. For $1\le\ell<\sL$, $i_\sharp=i_*$: indeed $a_*=m(j)+y-\frac\gamma2-20\min\{T_j,N-T_j\}\ge0.548N>0$, as $T_j\ge N-10^{-3}N$, $N-T_j\le(\delta+1)v\le10^{-6}N+1$, $T_j-m(j)\le\frac34\log N$ and $\gamma\le0.9N$; so $w_*<b_*$ and $i_*\le\lfloor b_*+4\cV_j\rfloor$.

\begin{lemma}[Final level {\cite[\lemw~2.5]{P10}}]\label{I:l:finallevel}
Let $n\ge n_0(q)$, $\ell=\sL$, $j=J_\sL$, $\delta=\delta_\sL$ and $T=T_j$, with $u_*$, $w_*$, $i_*$ as in~\eqref{I:e:step}.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $8207\le\delta v\le N-T<(\delta+1)v\le(\overline\delta_q+1)v\le\mathfrak D(N)\le10^{-6}N$.
\item $9012\le u_*\le10^3\log\bigl((\overline\delta_q+1)v\bigr)$, $w_*<16\delta-1$, $i_*\le16\delta\le16\,\overline\delta_q$ and $16\delta\le2.4\cdot10^{-5}N$.
\item $n\,e^{-T}<2^{\delta+1}\le2^{\overline\delta_q+1}$ and $2^{J_\sL}\ge n^{0.9}$.
\item $T\ge(1-10^{-6})N$, $N^{3(N-T)/N}\le2$ and $J_\sL\ge0.95\,J_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $T_{J_n}\le N<T_{J_n}+v$ and $T=T_{J_n}-\delta v$, so $N-T\in[\delta v,(\delta+1)v[$; $\delta\ge11841$ gives $\delta v\ge8207$; $\delta\le\overline\delta_q$ is Lemma~\ref{I:l:scales}(i), and the rest is the choice of $n_0(q)$. In particular $T>\frac N2$, so $\min\{T,N-T\}=N-T$.

(ii) The lower bound on $u_*$ comes from $N-T\ge8207$ and $10^3\log8207>9012$; the upper bound from (i). Let $h(x)=16x-1-10^3\log((x+1)v)-20(x+1)v$. Then $h(11841)>16000$ and $h'(x)=16-\frac{10^3}{x+1}-20v>0$ for $x\ge468$. So $w_*<10^3\log((\delta+1)v)+20(\delta+1)v\le16\delta-1$, and $i_*\le16\delta-1$. Finally $16\delta\le16\,\mathfrak D(N)/v\le2.4\cdot10^{-5}N$ by (i).

(iii) $n<2^{J_n+1}$ and $n\,e^{-T}=n2^{-J_n}2^\delta<2^{\delta+1}$. Moreover $2^{J_\sL}=2^{J_n-\delta}>n2^{-\delta-1}\ge n\,e^{-\mathfrak D(N)}\ge n\,e^{-10^{-6}N}\ge n^{0.9}$.

(iv) The first assertion comes from (i). Next $\frac{3(N-T)\log N}N\le\frac{3\,\mathfrak D(N)\log N}N\le v$ for $N\ge2^{63}$. Finally $\delta\le1.5\cdot10^{-6}N\le0.05\,J_n$.
\end{proof}

\begin{lemma}[Target function {\cite[(5.2)(e), proofs of \propw~7.4--7.5]{P08}}]\label{I:l:target}
Let $1\le\gamma\le\gamma_{\max}$ and $0\le y\le N/100$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $B(\gamma,y)\ge e^{-0.1225N}$; hence, for $n\ge n_0(q)$ and $1\le\delta\le2N$, $n^{-3}\le B(\gamma,y)\,\delta^{-3}$.
\item Let $\gamma>y$. Then $e^{-\kappa_\gamma^2/(2\gamma)}=(1+y)^{-1/2}B(\gamma,y)$ and $\frac{\kappa_\gamma^2}{2\gamma}=\frac y2+\frac\gamma8+\frac{y^2}{2\gamma}$. If $0<\cV_1\le\gamma+C_V^+$, with $C_V^+=C_V(q)+1.2$, and $\rho\ge0$, then $\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}\ge\frac{\kappa_\gamma^2}{2\gamma}-\frac98C_V^+$.
\item For real $T,e,g$ with $T+g>0$, $\frac{(T+e)^2}{T+g}=T+2e-g+\frac{(e-g)^2}{T+g}\ge T+2e-g$.
\item Let $\gamma>y$, $0\le\ell\le\sL$, $j$ the base level of the step $\ell$ (with $j\ge\tilde k_\gamma$) and $i\ge0$, and put $\Delta_1=T_j-T_{\tilde k_\gamma}$ and $e_2=(T_{\tilde k_\gamma}-\gamma)-(T_j-m(j))+u_*-i-3.002$. Then $x_i-\kappa_\gamma-1.001=\Delta_1+e_2$ and $\Delta_1+2e_2\ge T_j-\gamma-2(T_j-m(j))+2u_*-2i-4.32$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\gamma\le y$, $B(\gamma,y)\ge e^{-2y}\ge e^{-0.02N}$. If $\gamma>y$, $B(\gamma,y)\ge e^{-y-(\gamma-2y)^2/(8\gamma)}$; for $\gamma\ge2y$, $\frac{(\gamma-2y)^2}{8\gamma}\le\frac\gamma8\le0.1125N$, and for $y<\gamma<2y$, $\frac{(\gamma-2y)^2}{8\gamma}\le\frac{y^2}{8y}=\frac y8$; and $y\le0.01N$. Then $B\delta^{-3}\ge e^{-0.1225N}(2N)^{-3}\ge e^{-3N}=n^{-3}$.

(ii) The identities follow from~\eqref{I:e:B} and $\kappa_\gamma=\frac\gamma2+y$. As $(\kappa_\gamma+\rho)^2\ge\kappa_\gamma^2$ and $\frac1{\gamma+C}\ge\frac1\gamma-\frac C{\gamma^2}$, $\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}\ge\frac{\kappa_\gamma^2}{2\gamma}-\frac{C_V^+\kappa_\gamma^2}{2\gamma^2}$, and $\kappa_\gamma/\gamma=\frac12+\frac y\gamma<\frac32$.

(iii) $(T+e)^2=(T+g)(T+2e-g)+(e-g)^2$.

(iv) By~\eqref{I:e:step}, $x_i=m(j)+y+u_*-\frac\gamma2-i-2.001$ and $\kappa_\gamma+1.001=\frac\gamma2+y+1.001$, so $x_i-\kappa_\gamma-1.001=m(j)+u_*-\gamma-i-3.002=\Delta_1+e_2$. Then $\Delta_1+2e_2=T_j+T_{\tilde k_\gamma}-2\gamma-2(T_j-m(j))+2u_*-2i-6.004$, and $T_{\tilde k_\gamma}\ge\gamma+1+v\ge\gamma+1.69$.
\end{proof}
\subsection{Gaussian tools and the two-sided variance}\label{I:ss:gausstools}

We use the notation of \S\ref{I:ss:scales}; in particular $V_{\le k}(t)=\sum_{\deg P\le2^k}a_P(t)^2$ (see~\eqref{I:e:blocks}) and $\cV_k(t)=\sum_{\deg P\le2^k}a_P(t)^2\frac{\lvert P\rvert}{\lvert P\rvert+1}$.

\begin{lemma}[Centring {\cite[\lemw~4.1]{P08}}]\label{I:l:centring}
For $e\le T_k\le N$, $T_k-\frac34\log T_k\le m(k)\le T_k$.
\end{lemma}

\begin{proof}
As $x\mapsto\log x/x$ decreases on $[e,\infty[$, $\frac34T_k\frac{\log N}N\le\frac34\log T_k$, and $m(k)=T_k-\frac34T_k\frac{\log N}N$.
\end{proof}

\begin{lemma}[Variance profile {\cite[\lemw~4.2]{P08}}]\label{I:l:varprofile}
For every $k\ge1$ and $t\in\RR$, $V_{\le k}(t)\le T_k+1$. If moreover $s(t)>0$, then
\[V_{\le k}(t)\le\frac{T_k}2+\frac{\gamma(t)}2+5 .\]
\end{lemma}

\begin{proof}
Let $\pi_m=N_q(m)q^{-m}$. From $q^m=\sum_{e\mid m}eN_q(e)$, $\pi_m\le1/m$ and, as $eN_q(e)\le q^e$ and $\sum_{e\le m/2}q^e\le\frac32q^{m/2}$, $0\le\frac1m-\pi_m\le2q^{-m/2}/m$; in particular $\sum_{m\ge1}\lvert\pi_m-\frac1m\rvert\le2\sum_{m\ge1}3^{-m/2}\le3$. With $\theta_0=t\log q$ and $\cos^2u=\frac12(1+\cos2u)$,
\[V_{\le k}(t)=\sum_{m\le2^k}\pi_m\cos^2(m\theta_0)=\frac12\sum_{m\le2^k}\pi_m+\frac12\sum_{m\le2^k}\pi_m\cos(m\varphi),\qquad\varphi=2\theta_0 .\]
As $\sum_{m\le2^k}1/m\le1+T_k$, $\sum_m\pi_m\le1+T_k$, so $V_{\le k}(t)\le1+T_k$, and the first sum contributes $\le\frac12(1+T_k)$. Let $s(t)>0$, $x=\dist(\varphi,2\pi\ZZ)=2s(t)\log q\in\,]0,\pi]$ and $a=\lfloor1/x\rfloor$. The terms $m\le a$ of $\sum_{m\le2^k}\cos(m\varphi)/m$ contribute $\le1+\log^+(1/x)$. For $m>a$, the partial sums $\sum_{m=a+1}^i\cos(m\varphi)=\frac{\sin((i+\frac12)\varphi)-\sin((a+\frac12)\varphi)}{2\sin(\varphi/2)}$ have modulus $\le1/\sin(x/2)\le\pi/x$, so Abel summation gives $\bigl\lvert\sum_{a<m\le2^k}\cos(m\varphi)/m\bigr\rvert\le\frac\pi x\cdot\frac1{a+1}\le\pi$. So $\sum_{m\le2^k}\cos(m\varphi)/m\le1+\log^+(1/x)+\pi$ and, by $\sum\lvert\pi_m-\frac1m\rvert\le3$,
\[V_{\le k}(t)\le\frac12(1+T_k)+\frac12\Bigl(4+\pi+\log^+\frac1x\Bigr)\le\frac{T_k}2+\frac12\log^+\frac1x+5 .\]
Finally $2\log q>1$ gives $x>s(t)$, so $\log^+(1/x)\le\gamma(t)$.
\end{proof}

\begin{lemma}[Variance of the increments {\cite[\lemw~4.3]{P08}}]\label{I:l:varinc}
Let $t\in\RR$ and $\tilde k\ge4$, $k\ge\tilde k$ integers with $2^{\tilde k}s(t)\ge5$. Then $V_{\le k}(t)-V_{\le\tilde k}(t)\le\frac{T_k-T_{\tilde k}}2+1$. In particular, if $t\in\cS_\gamma$, or if $s(t)\ge0.999\,e^{-\gamma}$ and $s(t)<1.001\,e^{1-\gamma}$ (when $\gamma\ge2$), then $V_{\le\tilde k_\gamma}(t)\le\gamma+7$ for $\gamma\ge1$.
\end{lemma}

\begin{proof}
With the notation of the previous proof, $V_{\le k}-V_{\le\tilde k}=\frac12\sum_{2^{\tilde k}<m\le2^k}\pi_m+\frac12\sum_{2^{\tilde k}<m\le2^k}\pi_m\cos(m\varphi)$. As $1/m\le\int_{m-1}^mdu/u$, the first term is $\le\frac12(T_k-T_{\tilde k})$. For the second, the partial sums of $\sum_{m>2^{\tilde k}}\cos(m\varphi)$ are $\le\pi/x$, so Abel summation gives $\bigl\lvert\sum_{2^{\tilde k}<m\le2^k}\frac{\cos(m\varphi)}m\bigr\rvert\le\frac\pi{x2^{\tilde k}}\le\frac\pi{2\log3\cdot5}<0.29$; and, as $2^{\tilde k}\ge16$, $\sum_{m>2^{\tilde k}}\lvert\pi_m-\frac1m\rvert\le2\sum_{m>16}3^{-m/2}\le5\cdot10^{-4}$. Hence $V_{\le k}-V_{\le\tilde k}\le\frac12(T_k-T_{\tilde k})+\frac12(0.29+5\cdot10^{-4})$. For the second assertion: for $t\in\cS_\gamma$, $2^{\tilde k_\gamma}s(t)\ge2e>5$ (\S\ref{I:ss:scales}), and for $s(t)\ge0.999e^{-\gamma}$, $2^{\tilde k_\gamma}s(t)\ge0.999\cdot2e>5$; also $\tilde k_\gamma\ge\frac{\gamma+1}v+1>3.8$, so $\tilde k_\gamma\ge4$. Lemma~\ref{I:l:varprofile} gives $V_{\le\tilde k_\gamma}(t)\le\frac12(\gamma+1+2v)+\frac12\gamma(t)+5$ with $\gamma(t)\le\gamma+\log\frac1{0.999}\le\gamma+0.01$; so $V_{\le\tilde k_\gamma}(t)\le\gamma+6.2\le\gamma+7$.
\end{proof}

\begin{lemma}[Two-sided variance {\cite[\lemw~7.3]{P08}}]\label{I:l:twosided}
For $t\in\cS_\gamma$ and every $k\ge\tilde k_\gamma$, $\bigl\lvert\cV_k(t)-\frac{T_k+\gamma(t)}2\bigr\rvert\le C_V(q)$.
\end{lemma}

\begin{proof}
Let $\theta_0=t\log q$, $\varphi=2\theta_0$, $x=\dist(\varphi,2\pi\ZZ)=2s\log q\in\,]0,\pi]$ and $M=2^k$. As in the proof of Lemma~\ref{I:l:varprofile}, $V_{\le k}(t)=\frac12\sum_{m\le M}\pi_m+\frac12\sum_{m\le M}\pi_m\cos(m\varphi)$; as the variance of $a_P\xi_P$ is $a_P^2\frac{\lvert P\rvert}{\lvert P\rvert+1}$, $0\le V_{\le k}(t)-\cV_k(t)\le\sum_m\pi_mq^{-m}\le\sum_m3^{-m}/m<0.41$.

(1) By the proof of Lemma~\ref{I:l:varprofile}, $0\le\frac1m-\pi_m\le2q^{-m/2}/m$; let $\varsigma=\sum_m(\frac1m-\pi_m)$. Then $\sum_{m>M}(\frac1m-\pi_m)\le\sum_{m>16}2q^{-m/2}/m\le5\cdot10^{-4}$ ($M\ge16$, as $k\ge\tilde k_\gamma\ge4$), and $0<\sum_{m\le M}\frac1m-(T_k+\gamma_E)\le\frac1{2M}\le0.032$, where $\gamma_E$ is Euler's constant; so $\bigl\lvert\sum_{m\le M}\pi_m-(T_k+\gamma_E-\varsigma)\bigr\rvert\le0.04$, and, as $0\le\varsigma\le-2\log(1-q^{-1/2})\le1.7227$, $\frac12(\gamma_E-\varsigma)\in[-0.58,0.29]$.

(2) $\sum_{m\le M}\frac{\cos m\varphi}m=-\log(2\sin\frac x2)-\sum_{m>M}\frac{\cos m\varphi}m$; by Abel summation, the last term is $\le\frac\pi{xM}\le0.29$, as $xM\ge2\log q\cdot2^{\tilde k_\gamma}s\ge2\log3\cdot5>10.9$. As $2\sin\frac x2\in[\frac{2x}\pi,x]$, $-\log(2\sin\frac x2)\in[-\log x,-\log x+\log\frac\pi2]$, and $-\log x=\log\frac1s-\log(2\log q)$, with $\lvert\log\frac1s-\gamma(t)\rvert\le0.36$ (it is $0$ if $s\le1$, and $s\le\frac\pi{2\log3}$). Finally $\bigl\lvert\sum_{m\le M}(\frac1m-\pi_m)\cos m\varphi\bigr\rvert\le\sum_m2q^{-m/2}/m\le1.73$.

Gathering, $V_{\le k}(t)=\frac12T_k+\frac12\gamma(t)-\frac12\log(2\log q)+\delta'$ with $\lvert\delta'\rvert\le0.58+0.02+\frac12(0.29+0.46+0.36)+\frac12\cdot1.73\le2.7$; then $\cV_k=V_{\le k}-\delta''$ with $0\le\delta''<0.41$ gives $\bigl\lvert\cV_k-\frac{T_k+\gamma(t)}2\bigr\rvert\le\frac12\log(2\log q)+3.11\le C_V(q)$.
\end{proof}

\begin{lemma}[Tail of a form by moments {\cite[\lemw~4.4]{P08}}]\label{I:l:tailmom}
Let $Z\ge2$ be an integer and $\sW_\lambda=\sum_{\deg P\le Z}\lambda_P\chi_D(P)$ a form (Definition~\ref{I:d:forms}). Let $\sigma^2\ge\sum_P\lambda_P^2$, $z\ge1$ with $\varrho=z^2/(2\sigma^2)\ge1$, and $r=\lceil\varrho\rceil$. If $2rZ\le\frac25n$, then $\PP_D(\lvert\sW_\lambda\rvert\ge z)\le41\sqrt{1+\varrho}\,e^{-\varrho}+q^{-n/11}$.
\end{lemma}

\begin{lemma}[Chernoff-type tail, simple and joint {\cite[\lemw~4.5]{P08}}]\label{I:l:chernoff}
Let $Z\ge2$, $\sW_\lambda=\sum_{\deg P\le Z}\lambda_P\chi_D(P)$ a form, $\sigma^2\ge\sum_P\lambda_P^2$ and $z>0$ with $\varrho=\frac{z^2}{2\sigma^2}\ge10$, $u=\frac z{2\sigma^2}\le N$ and $r=2\lceil16\varrho\rceil$. If $2rZ\le\frac25n$, then $\PP_D(\sW_\lambda>z)\le1.01\,e^{-\varrho}+n^9q^{-n/11}$, and the same holds for $\PP_D(\sW_\lambda<-z)$. Joint version: let $\sW_1$, $\sW_2$ be two such forms, carried by the primes of degree $\le Z_1$ and of degree in $]Z_1,Z_2]$ respectively, with $(z_i,\sigma_i,\varrho_i,u_i,r_i)$ as above and $2r_1Z_1+2r_2Z_2\le\frac25n$; then $\PP_D(\sW_1>z_1,\ \sW_2>z_2)\le1.03\,e^{-\varrho_1-\varrho_2}+2n^9q^{-n/11}$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:tailmom} and~\ref{I:l:chernoff}]
In the model, $\Eloc e^{u\sW_\lambda^\loc}\le e^{u^2\sigma^2/2}$, so $\Ploc(\lvert\sW_\lambda^\loc\rvert>x)\le2e^{-x^2/(2\sigma^2)}$ and $\Eloc(\sW_\lambda^\loc)^{2r}\le2\,r!\,(2\sigma^2)^r$. Lemma~\ref{I:l:comp} (with $\cQ^2=1$) transfers the moment of order $2r$, of degree $2rZ\le\frac25n$, and Markov's inequality with $r!\le e\sqrt r(r/e)^r$ gives Lemma~\ref{I:l:tailmom}. For Lemma~\ref{I:l:chernoff}, $\ind_{\sW_\lambda>z}\le\exp_r(u\sW_\lambda)^2/\exp_r(uz)^2$, a polynomial with non-negative coefficients summing to $\le e^{2u}\le n^2$; Lemma~\ref{I:l:comp} transfers it, and Lemma~\ref{I:l:taylorbis}(i)--(ii) with $\varkappa=4\varrho$ bounds the model by $(1+3e^{-4\varrho})e^\varrho/((1-e^{-24\varrho})^2e^{2\varrho})$. In the joint version, the product of the two majorants is transferred at once, and $\sW_1^\loc$, $\sW_2^\loc$ are independent. See \cite[\S4.2]{P08}.
\end{idea}

\begin{lemma}[Sampling {\cite[\lemw~4.6]{P08}}]\label{I:l:sampling}
Let $\Theta$ be a real trigonometric polynomial of degree $\le d$ in $t\log q$. Then $\sup_\RR\lvert\Theta\rvert\le\frac54\max_{0\le l\le16d}\bigl\lvert\Theta\bigl(\frac{2\pi l}{(16d+1)\log q}\bigr)\bigr\rvert$.
\end{lemma}

\begin{proof}
Lemma~\ref{I:l:oversampling} with $R=16d+1$: $\pi d/(16d+1)<\pi/16$ and $(1-\pi/16)^{-1}<1.25$.
\end{proof}
\subsection{The windowed tube and its twists}\label{I:ss:tube}

This subsection constructs twists $\cQ_I^2$ that bound the indicator of the tube from above, and establishes their properties (Theorem~\ref{I:t:twists}). We use the notation of \S\S\ref{I:ss:fourth}--\ref{I:ss:gausstools}.

\textbf{Standing assumptions.} $n\ge n_0(q)$, $y_0(q)\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$, and $(\ell,k)$ is an \emph{admissible pair}: either $0\le\ell<\sL$ and $k\in I_{\ell+1}$ (so $J_\ell<k$ and $J_n-k\ge\delta_{\ell+1}\ge\underline\delta_q$), or $(\ell,k)=(\sL,J_\sL)$ (the \emph{final case}: $J_\ell=k$ and $J_n-k=\delta_\sL\in[\underline\delta_q,\overline\delta_q]$). At the step $\ell=0$, $J_0$, $\delta_0$ and $I_1$ are read $J_0^\gamma$, $\delta_0^\gamma$ and $I_1^\gamma$ (convention (C) of \S\ref{I:ss:scales}); the only properties of $J_0^\gamma$ and $\delta_0^\gamma$ used here are $J_0^\gamma<k$ for $k\in I_1^\gamma$ and $\delta_0^\gamma\ge\lceil J_n/11\rceil\ge11841$ (Lemma~\ref{I:l:base}). In all cases $k\ge\lfloor J_n/2\rfloor+1$, so $2^{-k}\le n^{-1/2}$. The windows bear on the blocks $j\le J_\ell$; a function of $(\chi(P))_{\deg P\le2^{J_\ell}}$ is a function of $(\chi(P))_{P\in\cP_{\le2^k}}$, as required for a twist at scale $k$.

\textbf{Notation and parameters.} For $j\ge0$, let $\underline m_j$ be the least degree of a prime of $\cD_j$ ($\underline m_0=1$, $\underline m_j=2^{j-1}+1$ for $j\ge1$), and $V^\loc_j=\Var Y_j^\loc=\sum_{P\in\cD_j}a_P^2\frac{\lvert P\rvert}{\lvert P\rvert+1}$; thus $\cV_k=\sum_{j\le k}V^\loc_j$. By~\eqref{I:e:Nq},
\begin{equation}\label{I:e:Vsup}
V^\loc_j\le\sum_{m=\underline m_j}^{2^j}\frac1m\le1,\qquad\sum_{P\in\cD_j}\lvert a_P\rvert\le3\,q^{2^j/2},\qquad\Eloc e^{uY_j^\loc}\le e^{u^2/2}\ \ (u\in\RR).
\end{equation}
The $Y_j^\loc$ are symmetric and independent. For $\gamma$, $y$ given, let $k_\gamma^\sharp=\max\{\tilde k_\gamma,\lceil\frac y{4v}\rceil\}$: it is the first $k\ge\tilde k_\gamma$ with $T_k\ge y/4$, i.e.\ where the barriers are finite, and the starting scale of the tube below. If $\gamma>y$, then $k_\gamma^\sharp=\tilde k_\gamma$. One has $k_\gamma^\sharp\ge2885$ and $k_\gamma^\sharp\le0.9J_n+5$. Let
\begin{equation}\label{I:e:head}
j_q=\min\bigl\{j\ge2:\ q^{\underline m_j/2}\ge2^{5000}\bigr\};
\end{equation}
as $\underline m_j$ increases with $j$, $q^{\underline m_j/2}<2^{5000}$ for $2\le j<j_q$. The blocks $j<j_q$ form the \emph{atomic head}; they are \emph{atomic}, the others \emph{windowed}. Let $\mathfrak d_j=\min\{j,J_n-j\}$. For $j\ge j_q$, put
\begin{equation}\label{I:e:Aj}
\mathsf A_j=\min\bigl\{3q^{2^j/2},\lceil3\sqrt N\rceil\bigr\}\ \ (j\le k_\gamma^\sharp),\qquad\mathsf A_j=100\,\mathfrak d_j\ \ (k_\gamma^\sharp<j\le J_\ell),
\end{equation}
\begin{equation}\label{I:e:Deltaj}
\widetilde\Delta_j=\max\bigl\{2^{20},\ \mathfrak d_j^{\,4},\ \lceil(4\mathsf A_j)^{1/100}\rceil\bigr\},
\end{equation}
and the grid $\Gamma_j=\widetilde\Delta_j^{-1}\ZZ\cap[-\mathsf A_j-1,\mathsf A_j]$. For $j<j_q$, the atomic grid $\Gamma_j^{\mathrm{at}}$ is the (finite) set of values of $Y_j^\loc$. Then $\widetilde\Delta_j^{120}\ge(4\mathsf A_j)^{1.2}\ge4\mathsf A_j$ and the total tolerance is
\begin{equation}\label{I:e:tol}
\sum_{j\ge j_q}\widetilde\Delta_j^{-1}\le30\cdot2^{-20}+2\sum_{d\ge32}d^{-4}\le10^{-3} .
\end{equation}
For $k_\gamma^\sharp<j\le J_\ell$, $\mathfrak d_j\ge2885$ (as $j>k_\gamma^\sharp\ge2885$ and $J_n-j\ge11841$), so $(400\,\mathfrak d_j)^{1/100}\le\mathfrak d_j^{\,4}$ and $\widetilde\Delta_j=\mathfrak d_j^{\,4}$: $\widetilde\Delta_j^{200}=\mathfrak d_j^{800}$, the exponent of Lemma~\ref{I:l:scales}(ii).

\begin{lemma}[Cut-off on the tube {\cite[Fact~6.1]{P08}}]\label{I:l:cut}
For $k_\gamma^\sharp<j\le J_\ell$, if $\Psi_{2^{j-1}}$ and $\Psi_{2^j}$ both lie in $]a_\gamma,b_\gamma]$ (at the scales $j-1$ and $j$), then $\lvert Y_j\rvert\le100\,\mathfrak d_j-2\le\mathsf A_j-2$.
\end{lemma}

\begin{proof}
Let $w(k)=(U_y-L_y)(k)$ be the width of the tube. The increment $Y_j=\Psi_{2^j}-\Psi_{2^{j-1}}$ satisfies $-b_\gamma(j-1)+a_\gamma(j)<Y_j\le b_\gamma(j)-a_\gamma(j-1)$, i.e.\ $-w(j-1)-\alpha<Y_j\le w(j)+\alpha$ with $\alpha=\lvert a_\gamma(j)-a_\gamma(j-1)\rvert$; as $a_\gamma=m+L_y-\gamma/2$, $m$ varies by $\le v$ from one scale to the next and $L_y$ by $\le20v$, so $\alpha\le15$; and, for $T_j>N/2$, $w(j-1)\le w(j)+20v+0.35\le w(j)+14.3$ (while $w(j-1)\le w(j)$ for $T_j\le N/2$). So $\lvert Y_j\rvert\le w(j)+30\le20\,\mathfrak d'_j+10^3\log\mathfrak d'_j+30$ with $\mathfrak d'_j=\min\{T_j,N-T_j\}\le\mathfrak d_j+1$, and $20(\mathfrak d_j+1)+10^3\log(\mathfrak d_j+1)+30\le100\,\mathfrak d_j-2$ as soon as $\mathfrak d_j\ge2885$.
\end{proof}

\textbf{The window kernel.} For $\Delta\ge3$, let $G_\Delta$ be the entire function of Lemma~\ref{I:l:ingham}(b) below, and let $F_\Delta$ be its Taylor polynomial of degree $\Delta^{200}$ at $0$, $F_\Delta(x)=\sum_{i\le\Delta^{200}}\frac{G_\Delta^{(i)}(0)}{i!}x^i$, with $G_\Delta^{(i)}(0)=\int(2\pi\mathrm i\xi)^i\widehat{G_\Delta}(\xi)\,d\xi\in\RR$ (this is the polynomial $\mathcal D_{\Delta,A}$ of \cite{ABR1}, with $A=20$).

\begin{lemma}[Ingham's function and the window kernel {\cite[\lemw~6.2]{P08}}]\label{I:l:ingham}\mbox{}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Let $F=F_0/\lVert F_0\rVert_1$, where
\[F_0(x)=\prod_{i\ge1}\Bigl(\frac{\sin(\pi a'_ix)}{\pi a'_ix}\Bigr)^2,\qquad a'_i=\frac5{(i+150)\log^2(i+150)} .\] The product converges uniformly on compact sets; $0\le F_0\le1$; $\lVert F_0\rVert_1\ge22$; $\widehat{F_0}$ is continuous, non-negative and supported in $[-1,1]$; and, for $v\in\RR$ and $V\ge0$,
\begin{gather*}F_0(v)\le e^{302}\exp\Bigl(-\frac{\lvert v\rvert}{\log^2(\lvert v\rvert+10)}\Bigr),\\ \int_{\lvert v\rvert\ge V}F\le e^{310}\exp\Bigl(-\frac V{2\log^2(10+V)}\Bigr).\end{gather*}
\item For $\Delta\ge3$, let $G_\Delta(x)=\int_{-\Delta^{-20}}^{\Delta^{-1}+\Delta^{-20}}\Delta^{40}F(\Delta^{40}(x-u))\,du$. Then $G_\Delta$ is the restriction to $\RR$ of an entire function, $0\le G_\Delta\le1$, $\int G_\Delta=\Delta^{-1}+2\Delta^{-20}$, $\widehat{G_\Delta}$ is supported in $[-\Delta^{40},\Delta^{40}]$, $\int\lvert\widehat{G_\Delta}\rvert\le2\Delta^{40}$ and
\[\ind_{[0,1/\Delta]}\le(1+e^{2^{215}}e^{-\Delta^{19}})G_\Delta,\qquad G_\Delta\le\ind_{[-\Delta^{-10},\Delta^{-1}+\Delta^{-10}]}+e^{2^{215}}e^{-\Delta^{19}} .\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Window polynomial {\cite[\lemw~6.3]{P08}}]\label{I:l:window}
Let $\Delta\ge3$, $\varepsilon'_\Delta=3e^{-\Delta^{200}}$ and $\varepsilon_\Delta=5(e^{2^{215}}+1)e^{-\Delta^{19}}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert G_\Delta(x)-F_\Delta(x)\rvert\le e^{-\Delta^{200}}$ for $\lvert x\rvert\le\Delta^{120}$;
\item $\lvert F_\Delta(x)\rvert\le2\Delta^{40}e^{2\pi\Delta^{40}\lvert x\rvert}$ for every $x$, and the coefficient of $x^i$ has modulus $\le2(2\pi)^i\Delta^{40(i+1)}/i!$;
\item for $\lvert x\rvert\le\Delta^{120}$, $F_\Delta(x)^2\le1+\varepsilon'_\Delta$ and $F_\Delta(x)^2\le\ind_{[-\Delta^{-10},\Delta^{-1}+\Delta^{-10}]}(x)+\varepsilon_\Delta$;
\item if $e^{2^{215}}e^{-\Delta^{19}}\le1$ (e.g.\ $\Delta\ge2^{20}$), then $1\le(1+\varepsilon_\Delta)F_\Delta(x)^2$ for $x\in[0,\Delta^{-1}]$;
\item for $x$ with $d(x)=\dist(x,[0,\Delta^{-1}])\ge2\Delta^{-20}$ and $V=\Delta^{40}d(x)/2$, $G_\Delta(x)\le e^{310}\exp(-V/(2\log^2(10+V)))$; in particular, for $\Delta\ge2^{20}$, $10^{-3}r'\ge4/\Delta$ and $r'\le\Delta^{100}$, $\sup_{\lvert x\rvert\ge10^{-3}r'}G_\Delta(x)\le e^{310}e^{-\Delta^{30}r'}$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Hölder interpolation of a windowed block {\cite[\lemw~6.4]{P08}}]\label{I:l:holderint}
Let $\Delta\ge3$, $Y$ a real random variable with $\EE e^{uY}\le e^{u^2/2}$ ($u\in\RR$), $u_0\in\RR$ with $\lvert u_0\rvert\le\Delta^{120}/2$ and $\mathfrak q=F_\Delta(Y-u_0)^2$. For every $p\in[1,2]$, $\EE\mathfrak q^{\,p}\le(1+\varepsilon'_\Delta)^{p-1}\EE\mathfrak q+e^{-\Delta^{240}/21}$.
\end{lemma}

\begin{lemma}[Lower bound for the variance of a block {\cite[\lemw~6.5]{P08}}]\label{I:l:Vmin}
For $j\ge2$ with $q^{\underline m_j/2}\ge2^{2500}$ (in particular for every $j\ge j_q$) and every $t\in\RR$, $V^\loc_j\ge0.015$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:ingham}--\ref{I:l:Vmin}]
$F_0$ is Ingham's function \cite{Ing34}: each factor is the square of the Fourier transform of an interval of length $a'_i$, so $\widehat{F_0}$ is a convolution supported in $[-\sum_ia'_i,\sum_ia'_i]\subset[-1,1]$, and the decay comes from $\sum_ia'_i<\infty$ with $a'_i$ barely summable. $G_\Delta=\ind_I*F_{\Delta^{40}}$ with $I=[-\Delta^{-20},\Delta^{-1}+\Delta^{-20}]$ and $F_B(x)=BF(Bx)$, whence the support of $\widehat{G_\Delta}$, the bound on $\int\lvert\widehat{G_\Delta}\rvert$ and, by the tail of $F$, the sandwich; $G_\Delta$ is the function $G^+_{\Delta,20}$ of \cite[\lemw~1]{ABR2}, a slight modification of \cite[\lemw~6]{ABR1}. The Taylor remainder of order $\Delta^{200}$ of $G_\Delta$ is controlled by $\lvert G_\Delta^{(i)}(0)\rvert\le2\Delta^{40}(2\pi\Delta^{40})^i$. Lemma~\ref{I:l:holderint} splits $\lvert Y-u_0\rvert\le\Delta^{120}$, where $F_\Delta^2\le1+\varepsilon'_\Delta$, from its complement, of sub-Gaussian probability. Lemma~\ref{I:l:Vmin} reduces to $V^*_j(\varphi)=\sum_{m=\underline m_j}^{2^j}\frac{\cos^2(m\varphi)}m$, since the weights $N_q(m)/(q^m+1)$ are $\ge\frac{1-10^{-9}}m$; for $2\le j\le11$, a grid minimisation gives $V^*_j\ge0.026$, and for $j\ge12$ Abel summation and a series-integral comparison with $\min_{x>0}(\mathrm{Ci}(2x)-\mathrm{Ci}(x))\ge-0.56955$ give $V^*_j\ge0.05$. See \cite[\S\S6.1.2--6.1.4]{P08}.
\end{idea}

\begin{lemma}[Atomic head and Fourier condition {\cite[\lemw~6.6]{P08}}, {\cite[\S2.1]{P10}}]\label{I:l:head}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $j\ge j_q$ and $n\ge n_0(q)$, $8\,\widetilde\Delta_j^{40}\le q^{\underline m_j/2}$.
\item For $2\le j<j_q$, $q^{\underline m_j}<2^{10000}$; and $j_q\le14$.
\item Let $(\ell,k)$ be admissible, $e\in[d_{\min},e_{\max}]$ and $\nu$ as in~(S) (relative to $k$); let $\mathsf s_j^2=\sum_{P\in\cD_j}\nu(\deg P)^2a_P^2$, $\upsilon_j=(q^{\underline m_j}-1)^{-1}$, $\sigma_j=\mathsf s_j+\upsilon_j$ and $p_j=1+\sigma_j$ (as in the idea of Lemma~\ref{I:l:holder}), and $\Xi_j=\exp\bigl(\frac{\sigma_j}{p_j}\sum_{P\in\cD_j}\log(\lvert P\rvert+1)\bigr)$. Then $\prod_{j<j_q}\Xi_j\le(q+1)^6e^{2^{10020}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Three cases, according to the term that realises the maximum in~\eqref{I:e:Deltaj}. If $\widetilde\Delta_j=2^{20}$: $8\cdot2^{800}=2^{803}\le2^{5000}\le q^{\underline m_j/2}$. If $\widetilde\Delta_j=\mathfrak d_j^{\,4}\ge2^{20}$: $\mathfrak d_j\ge32$, so $j\ge32$, $\mathfrak d_j\le j$ and $8j^{160}\le3^{2^{j-2}}\le q^{\underline m_j/2}$ (for $j=32$, $2^{803}\le3^{2^{30}}$, and the ratio increases with $j$). If $\widetilde\Delta_j=\lceil(4\mathsf A_j)^{1/100}\rceil\ge2$: $\widetilde\Delta_j\le2(4\mathsf A_j)^{1/100}$. In the regime $\mathsf A_j=3q^{2^j/2}$, $4\mathsf A_j\le12\,q^{2^{j-1}}$, so $8\widetilde\Delta_j^{40}\le2^{44.5}q^{0.2\cdot2^j}$, and $q^{\underline m_j/2-0.2\cdot2^j}=q^{0.05\cdot2^j+0.5}\ge q^{0.5}(q^{\underline m_j/2})^{0.2}q^{-0.1}\ge2^{50}$ as $q^{\underline m_j/2}\ge2^{5000}$. In the regime $\mathsf A_j=\lceil3\sqrt N\rceil\le3q^{2^j/2}$, $4\mathsf A_j\le16\sqrt N$, so $8\widetilde\Delta_j^{40}\le2^{43}(4\mathsf A_j)^{0.4}\le2^{44.6}N^{0.2}$; if $N\le2^{1000}$ this is $\le2^{244.6}\le q^{\underline m_j/2}$, and if $N>2^{1000}$, then $N^{0.05}>2^{50}$, so $2^{44.6}N^{0.2}\le N^{1/4}\le q^{\underline m_j/2}$, as $q^{2^{j-1}}\ge\sqrt N$ in this regime.

(ii) By~\eqref{I:e:head}, $q^{\underline m_j/2}<2^{5000}$ for $2\le j<j_q$. For $j=14$, $q^{\underline m_j/2}\ge3^{(2^{13}+1)/2}>2^{6492}$, so $j_q\le14$.

(iii) As $\lvert\nu(i)\rvert\le2000\,i/h_e$, $a_P^2\le\lvert P\rvert^{-1}$ and $\sum_{\deg P=m}\lvert P\rvert^{-1}\le1/m$, $\mathsf s_j^2\le(2000/h_e)^2\sum_{m\le2^j}m\le(2000\cdot2^j/h_e)^2$; with $h_e\ge2^{k+12}$, $\mathsf s_j\le2^{12-k}$ for $j\le13$. Next $\sum_{P\in\cD_j}\log(\lvert P\rvert+1)\le\sum_{m\le2^j}\frac{q^m}m(m\log q+1)\le3\log q\,q^{2^j}$. As $\sigma_j/p_j\le\mathsf s_j+\upsilon_j$, $\log\Xi_j\le \mathsf s_j\sum_{P\in\cD_j}\log(\lvert P\rvert+1)+\upsilon_j\sum_{P\in\cD_j}\log(\lvert P\rvert+1)$.

\emph{Terms in $\mathsf s_j$.} For $j\in\{0,1\}$, $q^{2^j}\le q^2\le n^{1/125}$, as $N\ge250\log q$; with $2^{-k}\le n^{-1/2}$ and $3\log q\le\frac{3N}{250}$, $\mathsf s_j\sum_{P\in\cD_j}\log(\lvert P\rvert+1)\le2^{12-k}\cdot3\log q\cdot q^{2^j}\le50\,N\,n^{-1/2+1/125}\le n^{-1/3}$. For $2\le j<j_q$, $q^{2^j}\le q^{2\underline m_j}<2^{20000}$ by (ii), and $\log q<2311$ (as $q<2^{10000/\underline m_j}\le2^{3334}$), so $\mathsf s_j\sum_{P\in\cD_j}\log(\lvert P\rvert+1)\le2^{12-k}\cdot3\cdot2311\cdot2^{20000}\le2^{20025}n^{-1/2}\le n^{-1/3}$, as $n^{1/6}\ge2^{20025}$.

\emph{Terms in $\upsilon_j$.} For $j=0$, $\upsilon_0\sum_{\deg P=1}\log(\lvert P\rvert+1)=\frac q{q-1}\log(q+1)\le3\log(q+1)$; for $j=1$, $\upsilon_1\sum_{\deg P=2}\log(\lvert P\rvert+1)\le\frac1{q^2-1}\cdot\frac{q^2}2\log(q^2+1)\le3\log(q+1)$. For $2\le j<j_q$, $\upsilon_j\le2q^{-\underline m_j}$ and $2^j-\underline m_j<\underline m_j$, so $\upsilon_j\sum_{P\in\cD_j}\log(\lvert P\rvert+1)\le6\log q\,q^{\underline m_j}<6\cdot2311\cdot2^{10000}<2^{10014}$; the sum over at most $12$ values of $j$ is $\le2^{10018}$.

Summing, $\log\prod_{j<j_q}\Xi_j\le6\log(q+1)+2^{10018}+14\,n^{-1/3}\le6\log(q+1)+2^{10020}$.
\end{proof}

\begin{lemma}[Global cut-off {\cite[\lemw~6.7]{P08}}]\label{I:l:globalcut}
Let $\cG^\dagger=\{\forall t\in\cT_n,\ \forall j\le k_\gamma^\sharp,\ j\ge j_q:\ \lvert Y_j(D;t)\rvert\le\mathsf A_j\}$. For $n\ge n_0(q)$, $\PP_D\bigl((\cG^\dagger)^c\bigr)\le n^{-3}$.
\end{lemma}

\begin{lemma}[Relative local law of a windowed block {\cite[\lemw~6.8]{P08}}]\label{I:l:locallaw}
Let $j\ge j_q$, $n\ge n_0(q)$, $V=V^\loc_j$, $\Delta=\widetilde\Delta_j$ and $\mathsf U_0(j)=\sqrt{V\underline m_j\log q/2}$. For every $u_0\in\RR$ with $\lvert u_0\rvert\le\mathsf U_0(j)$,
\[\bigl\lvert\Eloc G_\Delta(Y_j^\loc-u_0)^2-\EE G_\Delta(\mathcal N(0,V)-u_0)^2\bigr\rvert\le q^{-\underline m_j/20}\,\EE G_\Delta(\mathcal N(0,V)-u_0)^2,\]
and $\EE G_\Delta(\mathcal N(0,V)-u_0)^2\ge e^{-(\lvert u_0\rvert+1)^2/(2V)}/(4\sqrt{2\pi V}\,\Delta)$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:globalcut} and~\ref{I:l:locallaw}]
Lemma~\ref{I:l:globalcut}: if $\mathsf A_j=3q^{2^j/2}$, then $\lvert Y_j\rvert\le\mathsf A_j$ always, by~\eqref{I:e:Vsup}; if $\mathsf A_j=\lceil3\sqrt N\rceil$, Lemma~\ref{I:l:taylorbis}(iii) with $\sigma^2=1$, $u=\mathsf A_j/2$, $\varkappa=2\mathsf A_j^2$ and $r=2\lceil4\varkappa\rceil$ gives a polynomial majorant of $\ind_{\lvert Y_j\rvert>\mathsf A_j}$, of mean $\le3e^{-4.5N}$ in the model, which Lemma~\ref{I:l:comp} transfers (its degree is $o(n)$, as $k_\gamma^\sharp\le0.9J_n+5$); a union bound over $\cT_n$ and $j$ concludes. For Lemma~\ref{I:l:locallaw}, $\Eloc G_\Delta(Y_j^\loc-u_0)^2=\iint\widehat{G_\Delta}(\xi_1)\widehat{G_\Delta}(\xi_2)e^{-2\pi\mathrm iu_0(\xi_1+\xi_2)}\varphi_j(2\pi(\xi_1+\xi_2))\,d\xi_1d\xi_2$, where $\varphi_j$ is the characteristic function of $Y_j^\loc$; on $\lvert\xi\rvert\le2\Delta^{40}$, Lemma~\ref{I:l:head}(i) ($8\Delta^{40}\le q^{\underline m_j/2}$) makes $\varphi_j$ equal to the Gaussian one up to a relative error $q^{-\underline m_j/20}$ (product of $\EE e^{\mathrm iu\xi_P}$ over the $\ge q^{\underline m_j}/(2\underline m_j)$ primes of $\cD_j$, each of coefficient $\le q^{-\underline m_j/2}$). The lower bound comes from $G_\Delta\ge(1+e^{2^{215}}e^{-\Delta^{19}})^{-1}\ind_{[0,1/\Delta]}$. See \cite[\S6.1.4]{P08}.
\end{idea}

\textbf{The tube and its majorant.} Fix $y$, $\gamma$ and $(\ell,k)$ as above. For $\chi=\chi_D$ and $t$ fixed, the \emph{tube} is the event
\[\mathbb T=\mathbb T_\ell^\gamma(y)=\bigl\{\forall k'\in[k_\gamma^\sharp,J_\ell]:\ a_\gamma(k')<\Psi_{2^{k'}}\le b_\gamma(k')\bigr\}\cap\bigl[\{Z_\gamma\le\kappa_\gamma\}\ \text{if}\ \gamma>y\bigr].\]
By definition, $G_\ell^\gamma\subset\mathbb T_\ell^\gamma(y)$: the scales $\tilde k_\gamma\le k'<k_\gamma^\sharp$ carry no constraint, since $T_{k'}<y/4$. Let $\mathbb A=\mathbb A_\ell^\gamma(y)$ be the set of tuples $u=(u_j)_{j\le J_\ell}$ with $u_j\in\Gamma_j^{\mathrm{at}}$ ($j<j_q$), $u_j\in\Gamma_j$ ($j\ge j_q$), such that, with $u_{\le k'}=\sum_{j\le k'}u_j$,
\begin{equation}\label{I:e:tuples}
a_\gamma(k')-1<u_{\le k'}\le b_\gamma(k')+1\quad(k_\gamma^\sharp\le k'\le J_\ell),\qquad\text{and, if}\ \gamma>y,\quad u_{\le\tilde k_\gamma}\le\kappa_\gamma .
\end{equation}
The windows are $\mathfrak q_{j,u}=F_{\widetilde\Delta_j}(Y_j-u)^2$ ($j\ge j_q$) and $\mathfrak q_{j,u}=\ind_{Y_j=u}$ ($j<j_q$), and
\begin{equation}\label{I:e:Q}
\cQ^2=\cQ^2_{\ell,\gamma,y}=\sum_{u\in\mathbb A}\prod_{j\le J_\ell}\mathfrak q_{j,u_j},
\end{equation}
which has form~(P) with $c=u$, $\varsigma_c=1$ and $\mathfrak q_{j,c}=1$ for $J_\ell<j\le k$. Let $\mathcal N=\sum_{u\in\mathbb A}\prod_{j\le J_\ell}(\Eloc\mathfrak q_{j,u_j}^{\,p_j})^{1/p_j}$ and $\mathfrak R=\mathcal N/\Eloc\cQ^2$, with $p_j$ as in Lemma~\ref{I:l:head}(iii).

Figure~\ref{I:f:tube} shows the tube, a tuple of $\mathbb A$ and a window factor.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm,font=\scriptsize]
\fill[black!8] (0,-3.4) rectangle (1.6,4.6);
\node[align=center,font=\tiny] at (0.8,3.9) {atomic\\ head\\ $j<j_q$};
\fill[figbleu!6] plot[domain=4:13,samples=40] (\x,{1.9+0.55*ln(\x-2.5)}) -- plot[domain=13:4,samples=40] (\x,{-1.5-0.12*(\x-4)}) -- cycle;
\draw[->] (0,0) -- (13.8,0) node[right] {$k'$};
\draw[->] (0,-3.4) -- (0,4.8) node[above] {$\Psi_{2^{k'}}$};
\draw[thick,figorange!80!black,domain=4:13,samples=40] plot (\x,{1.9+0.55*ln(\x-2.5)});
\draw[thick,figorange!80!black,domain=4:13,samples=40] plot (\x,{-1.5-0.12*(\x-4)});
\draw[densely dashed,figorange!60!black,domain=4:13,samples=40] plot (\x,{2.6+0.55*ln(\x-2.5)});
\draw[densely dashed,figorange!60!black,domain=4:13,samples=40] plot (\x,{-2.2-0.12*(\x-4)});
\node[figorange!80!black,anchor=west] at (13.05,{1.9+0.55*ln(10.5)}) {$b_\gamma$};
\node[figorange!80!black,anchor=west] at (13.05,{-1.5-0.12*9}) {$a_\gamma$};
\node[figorange!60!black,anchor=west,font=\tiny] at (13.05,{2.6+0.55*ln(10.5)+0.25}) {$b_\gamma+1$};
\node[figorange!60!black,anchor=west,font=\tiny] at (13.05,{-2.2-0.12*9-0.25}) {$a_\gamma-1$};
\foreach \x/\lab in {1.6/{j_q},4/{k^\sharp_\gamma},13/{J_\ell}} {\draw (\x,0.1) -- (\x,-0.1); \node[below,fill=white,inner sep=1pt] at (\x,-0.12) {$\lab$};}
\draw[thick,figbleu] (0,0) -- (1,0.4) -- (2,-0.3) -- (3,0.5) -- (4,0.2) -- (5,0.9) -- (6,0.5) -- (7,1.2) -- (8,0.8) -- (9,1.5) -- (10,1.0) -- (11,1.7) -- (12,1.3) -- (13,1.9);
\draw[thick,figorange,densely dotted] (0,0) -- (1,0.4) -- (2,-0.3) -- (3,0.42) -- (4,0.08) -- (5,0.8) -- (6,0.38) -- (7,1.08) -- (8,0.68) -- (9,1.38) -- (10,0.88) -- (11,1.58) -- (12,1.18) -- (13,1.78);
\foreach \x/\y in {3/0.42,4/0.08,5/0.8,6/0.38,7/1.08,8/0.68,9/1.38,10/0.88,11/1.58,12/1.18,13/1.78} {\fill[figorange] (\x,\y) circle (1.4pt);}
\draw[very thick,figvert!60!black] (13.25,1.5) -- (13.25,2.3);
\draw[figvert!60!black] (13.15,1.5) -- (13.35,1.5) (13.15,2.3) -- (13.35,2.3);
\node[figvert!50!black,anchor=west] at (13.35,1.9) {$I$};
\node[figbleu,anchor=south] at (8.2,2.35) {$\Psi_{2^{k'}}$};
\node[figorange,anchor=north] at (9.6,0.65) {$u_{\le k'}$};
\node at (6.9,-4.5) {(a)};
\begin{scope}[shift={(17.2,-2.2)},x=1.45cm,y=2.3cm]
\draw[->] (-0.9,0) -- (2.0,0) node[right] {$x$};
\draw[->] (0,-0.08) -- (0,1.35) node[above] {$F_{\widetilde\Delta}(x)^2$};
\draw[densely dashed,black!55] (-0.18,0) -- (-0.18,1) -- (1.18,1) -- (1.18,0);
\draw[thick,figbleu,domain=-0.85:1.85,samples=120] plot (\x,{exp(-((abs(\x-0.5)/0.62)^12))});
\draw (1,0.04) -- (1,-0.04) node[below] {$\widetilde\Delta^{-1}$};
\node[below] at (0,-0.04) {$0$};
\node[anchor=west,font=\tiny,black!60] at (1.2,1.06) {$\ind_{[-\widetilde\Delta^{-10},\widetilde\Delta^{-1}+\widetilde\Delta^{-10}]}$};
\node at (0.5,-0.55) {(b)};
\end{scope}
\end{tikzpicture}
\caption{(a) The windowed tube of \S\ref{I:ss:tube}, schematically, for $\gamma\le y$ (no elbow). The tube $\mathbb T$ requires $a_\gamma(k')<\Psi_{2^{k'}}\le b_\gamma(k')$ for $k^\sharp_\gamma\le k'\le J_\ell$, where $T_{k'}\ge y/4$. A path (blue) is replaced by a tuple $u$ (orange): $u_j=Y_j$ on the atomic head, $j<j_q$, and $u_j=\lfloor\widetilde\Delta_jY_j\rfloor/\widetilde\Delta_j\in\Gamma_j$ for $j\ge j_q$. The total error is at most $10^{-3}$ by~\eqref{I:e:tol}, so that $u$ lies in the set $\mathbb A$, defined with the barriers widened by $1$ (dashed); the window $I$ localises the last value $\Psi_{2^{J_\ell}}$. (b) A window factor $\mathfrak q_{j,u_j}=F_{\widetilde\Delta}(Y_j-u_j)^2$, $\widetilde\Delta=\widetilde\Delta_j$, as a function of $x=Y_j-u_j$, schematically: it is at least $(1+\varepsilon_{\widetilde\Delta})^{-1}$ on $[0,\widetilde\Delta^{-1}]$ (Lemma~\ref{I:l:window}(iv)) and at most $\ind_{[-\widetilde\Delta^{-10},\widetilde\Delta^{-1}+\widetilde\Delta^{-10}]}+\varepsilon_{\widetilde\Delta}$ for $\lvert x\rvert\le\widetilde\Delta^{120}$ (Lemma~\ref{I:l:window}(iii)). The products of window factors over the blocks, summed over $\mathbb A$, form the polynomial $\cQ^2$ of~\eqref{I:e:Q}, and $\ind_{\mathbb T}\le(1+10^{-10})\cQ^2$ (Lemma~\ref{I:l:tubemaj}).}\label{I:f:tube}
\end{figure}

\begin{lemma}[Majorant of the tube indicator {\cite[\lemw~6.9]{P08}}]\label{I:l:tubemaj}
For $n\ge n_0(q)$ and every $D$, $t$ with $t\in\cT_n\cap\cS_\gamma$ and $\cG^\dagger$ realised, $\ind_{\mathbb T}\le(1+10^{-10})\,\cQ^2$.
\end{lemma}

\begin{lemma}[(T) and degree budget {\cite[\lemw~6.10]{P08}}, {\cite[\S2.1]{P10}}]\label{I:l:budget}
For $n\ge n_0(q)$, $\cQ^2$ is a twist at scale $k$ in the sense of \S\ref{I:ss:fourth}, satisfying (T) with $C_\cQ=0$ and $W_\cQ=3W'$, where $W'=\sum_{j\le J_\ell}\deg\mathfrak q_{j,\cdot}\le n\,2^{-1011}$; so $W_\cQ\le n\,2^{-1009}\le n/5$.
\end{lemma}

\begin{lemma}[Variant of Lemma~\ref{I:l:holder} without (R) {\cite[\lemw~6.11]{P08}}]\label{I:l:holderR}
Let $\cQ^2$ have form~(P), with windows on the blocks $j\le J_\ell\le k$. For every $e\in[d_{\min},e_{\max}]$ and $\nu$ as in~(S), $\Eloc\bigl[\cQ^2\mathsf T_{\mathrm s}^{(e)}e^{\mathsf G_\nu}\bigr]\le e^{6.62}e^{2\omega_{\mathrm s}^{(e)}}\mathcal N$ and $\Eloc\bigl[\cQ^2e^{\mathsf G_\nu}\bigr]\le e^{0.63}\mathcal N$. Hence $\cQ^2$ satisfies (S) and (S$_{\mathrm s}$) with $K_\cQ=e^{6.62}\max\{1,\mathfrak R\}$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:tubemaj}--\ref{I:l:holderR}]
For Lemma~\ref{I:l:tubemaj}, take $u_j=Y_j$ on the atomic head and $u_j=\lfloor\widetilde\Delta_jY_j\rfloor/\widetilde\Delta_j$ otherwise; Lemmas~\ref{I:l:globalcut} and~\ref{I:l:cut} put $u_j$ in $\Gamma_j$, the tolerance~\eqref{I:e:tol} puts $u$ in $\mathbb A$, and Lemma~\ref{I:l:window}(iv) bounds each window from below, with $\sum_j\varepsilon_{\widetilde\Delta_j}\le10^{-10}$. For Lemma~\ref{I:l:budget}, a windowed factor has degree $2\widetilde\Delta_j^{200}2^j$; the early blocks contribute $\le n2^{-0.05J_n}$, and the tube blocks $\le4.31\,n\,2^{-(\delta_\ell-800\log_2\delta_\ell)}\le4.31\,n\,2^{-1015.79}$ by $\widetilde\Delta_j^{200}=\mathfrak d_j^{800}$ and Lemma~\ref{I:l:scales}; the atomic factors are Lagrange polynomials of $O_q(1)$ degree, at most $3q+3q^2+42\cdot2^{20000}\le6n^{1/125}+42\cdot2^{20000}\le n2^{-1013}$ in total for $n\ge n_0(q)$ \cite[\S2.1]{P10}; the coefficients are controlled by Lemma~\ref{I:l:window}(ii) and $\lvert\mathbb A\rvert\le\prod_j(4\mathsf A_j\widetilde\Delta_j+3)$. Lemma~\ref{I:l:holderR} is the proof of Lemma~\ref{I:l:holder} stopped before (R) is applied to the factor $(\Eloc\mathfrak q_{j,c}^{p_j})^{1/p_j}$. See \cite[\S\S6.1.5--6.1.7]{P08}.
\end{idea}

\textbf{Localisation.} A \emph{window} is an interval $I\subset\RR$ of length $\ge1$; $a_I=\inf I$, $b_I=\sup I$. Let $\mathbb A^I$ be the set of $u\in\mathbb A$ with $a_I-1\le u_{\le J_\ell}\le b_I+1$, and
\[\cQ^2_I=\sum_{u\in\mathbb A^I}\prod_j\mathfrak q_{j,u_j},\qquad\mathcal N_I=\sum_{u\in\mathbb A^I}\prod_j\mathsf E^\sharp_j(u_j),\qquad\mathfrak R_I=\frac{\mathcal N_I}{\Eloc\cQ^2_I},\]
where $\mathsf E_j(u)=\Eloc\mathfrak q_{j,u}$ and $\mathsf E^\sharp_j(u)=(\Eloc\mathfrak q_{j,u}^{\,p_j})^{1/p_j}$. If $\Psi_{2^{J_\ell}}\in I$ and $\mathbb T$ holds, the proof of Lemma~\ref{I:l:tubemaj} gives $\ind_{\mathbb T\cap\{\Psi_{2^{J_\ell}}\in I\}}\le(1+10^{-10})\cQ^2_I$; $\cQ^2_I$ is a sub-sum of~\eqref{I:e:Q}, hence has form~(P), and Lemmas~\ref{I:l:budget} and~\ref{I:l:holderR} hold for $\cQ^2_I$, with $\mathcal N_I$ and $\mathfrak R_I$. For $j\ge j_q$, let $\mathsf U_1(j)=\min\{\mathsf U_0(j),\sqrt{\widetilde\Delta_j}\,V^\loc_j\}$, $\mathsf g_j(u)=\PP(\mathcal N(0,V^\loc_j)\in[u,u+\widetilde\Delta_j^{-1}))$, $\mathsf g^\sharp_j(u)=\PP(\mathcal N(0,p_jV^\loc_j)\in[u,u+\widetilde\Delta_j^{-1}))$,
\[\varepsilon^{\mathrm{pf}}_j=q^{-\underline m_j/20}+4\widetilde\Delta_j^{-8},\qquad\mathsf c_j=\widetilde\Delta_j^{\sigma_j/p_j}(2\pi V^\loc_j)^{\sigma_j/(2p_j)}p_j^{1/2},\qquad\mathsf c'_j=(4\mathsf A_j\widetilde\Delta_j)^{\sigma_j/p_j}\ (\ge1).\]
The \emph{central zone} of $j$ is $\lvert u\rvert\le\mathsf U_1(j)$, the \emph{outer zone} $\lvert u\rvert>\mathsf U_1(j)$.

\textbf{The model walk and the widened tube.} Let $(\mathbb X_j)_{j\le J_\ell}$ be independent, with $\mathbb X_j$ distributed as $Y_j^\loc$ if $j<j_q$ and $\mathbb X_j\sim\mathcal N(0,V^\loc_j)$ otherwise, and let $\mathbb S_{k'}=\sum_{j\le k'}\mathbb X_j$ be the \emph{model walk}; thus $\cV_{k'}=\Var\mathbb S_{k'}$. For a path $(s_{k'})$, a window $I$ and $\rho\ge0$, let
\begin{multline*}\mathbb T_I(\rho)=\bigl\{s:\ a_\gamma(k')-\rho<s_{k'}\le b_\gamma(k')+\rho\ \ (k_\gamma^\sharp\le k'\le J_\ell),\\ s_{J_\ell}\in[a_I-\rho,b_I+\rho],\ \ \bigl[s_{\tilde k_\gamma}\le\kappa_\gamma+\rho\ \text{if}\ \gamma>y\bigr]\bigr\},\end{multline*}
\begin{multline*}\mathbb T_I^+=\bigl\{s:\ a_\gamma(k')<s_{k'}\le b_\gamma(k')\ \ (k_\gamma^\sharp\le k'\le J_\ell),\\ s_{J_\ell}\in[a_I-0.99,b_I+0.99],\ \ \bigl[s_{\tilde k_\gamma}\le\kappa_\gamma\ \text{if}\ \gamma>y\bigr]\bigr\}.\end{multline*}
A path at sup-distance $\le r'$ from a path of $\mathbb T_I(\rho)$ lies in $\mathbb T_I(\rho+r')$, and $\mathbb T_I(0)\subset\mathbb T_I^+\subset\mathbb T_I(1.001)$. Let $\cE^\circ=\{\lvert\mathbb X_j\rvert<\mathsf U_1(j)-1\ \ \forall j\ge j_q\}$, $\Pi_I=\PP(\mathbb S\in\mathbb T_I(0),\ \cE^\circ)$ and $\Pi_I^+=\PP(\mathbb S\in\mathbb T_I^+,\ \cE^\circ)$; so $\Pi_I\le\Pi_I^+\le\PP(\mathbb S\in\mathbb T_I(1.001))$. Let $j=J_\ell$, $\Delta_\cV=\cV_j-\cV_{k_\gamma^\sharp}$, and let $\mathfrak W_j$ be the class of windows
\[\mathfrak W_j=\bigl\{I:\ 1\le\lvert I\rvert\le2,\ \ I\cap\,]a_\gamma(j),b_\gamma(j)]\ne\emptyset,\ \ b_I\le b_\gamma(j),\ \ \inf\bigl(I\cap\,]a_\gamma(j),b_\gamma(j)]\bigr)\ge-4\cV_j\bigr\}\]
with, if $\gamma>y$: \textbf{(A7)} $\Delta_\cV\ge2\cdot10^6$ when $j>\tilde k_\gamma$; \textbf{(A8)} $a_I\le\kappa_\gamma$ when $j=\tilde k_\gamma$ (deep slice, $\ell=0$). The windows $I_i$ of~\eqref{I:e:step} with $0\le i<i_\sharp$ belong to $\mathfrak W_j$ once (A7), (A8) hold.

\begin{lemma}[Almost affine time {\cite[\corw~B.2]{P08}}]\label{I:l:affine}
Let $t\in\cS_\gamma$ and $k_\gamma^\sharp\le k'\le k''\le j$, where $j$ is the base level of a step. Then
\begin{gather*}\Bigl\lvert\cV_{k''}-\cV_{k'}-\frac{T_{k''}-T_{k'}}2\Bigr\rvert\le0.3\cdot2^{-(k'-\tilde k_\gamma)}\min\{1,T_{k''}-T_{k'}\}\le0.3,\\ 0.2\,(T_{k''}-T_{k'})\le\cV_{k''}-\cV_{k'}\le0.8\,(T_{k''}-T_{k'}).\end{gather*}
\end{lemma}

\begin{lemma}[Slope {\cite[\lemw~A.13]{P08}}, {\cite[\S2.3.5, \lemw~2.6]{P10}}]\label{I:l:slope}
Let $\gamma>y$, $\rho=1.001$, $c=\kappa_\gamma+\rho$ and, for a terminal level $j$, $\cV_1=\cV_{\tilde k_\gamma}$ and $\mathsf p(x)=\frac{x-c}{\Delta_\cV}-\frac c{\cV_1}$. If (a) $j=J_\sL$ and $0\le i\le\max\{2\cdot10^5,16\delta_\sL\}$, or (b) $j=J_\ell$ with $1\le\ell<\sL$ and $0\le i<i_*$, then $j>\tilde k_\gamma$, $\Delta_\cV\ge0.044N$ and $\mathsf p(x_i)\ge0.33$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:affine} and~\ref{I:l:slope}]
For $j'>\tilde k_\gamma$, $V^\loc_{j'}=\frac v2+O(0.3\cdot2^{-(j'-\tilde k_\gamma)})$: the cosine sum over the degrees of $\cD_{j'}$ is negligible by Abel summation, since $2^{\tilde k_\gamma}s(t)\ge2e$ \cite[\lemw~B.1]{P08}. For Lemma~\ref{I:l:slope}, Lemma~\ref{I:l:twosided} gives $2\Delta_\cV\ge(T_j-T_{\tilde k_\gamma})-4C_V(q)$ with $T_j-T_{\tilde k_\gamma}\ge0.09N$ and $4C_V(q)\le0.002N$ (here $n\ge n_0(q)$ replaces the bound on $q$ of \cite{P08}), and $x_i-c\ge(T_j-T_{\tilde k_\gamma})-2.5\cdot10^{-5}N$ since $i\le2.4\cdot10^{-5}N$: in case (a) by Lemma~\ref{I:l:finallevel}(ii), and in case (b) as $i<i_*\le16\delta_\ell+1$ \cite[(5.2)(a)]{P08} with $\delta_\ell\le\delta_1\le10^{-6}J_n$ (Lemma~\ref{I:l:scales}(vi)); then $\frac{x_i-c}{\Delta_\cV}\ge2(1-2.8\cdot10^{-4})$ and $\frac c{\cV_1}\le1.668$. See \cite[\lemw~A.13]{P08} and \cite[\lemw~2.6]{P10}.
\end{idea}

\begin{lemma}[Variance gap {\cite[\lemw~3.2(iv)]{P08}}]\label{I:l:vargap}
Let $\gamma>y$ and let $j$ be a base level of the recursion: $j=J_\ell$ with $1\le\ell\le\sL$ (any slice), or $j=J_0^\gamma$ with $\ell=0$ (non-deep slice). Then $j\ge\tilde k_\gamma+m_\flat$, and $\Delta_\cV=\cV_j-\cV_{\tilde k_\gamma}$ satisfies
\begin{gather*}T_j-T_{\tilde k_\gamma}\ge c_\flat\ge4.1588\cdot10^6\quad\Longrightarrow\\ \Delta_\cV\ge\tfrac12c_\flat-0.3\ge\max\{2.0794\cdot10^6;\ 1386.29\log N-0.3\}>2\cdot10^6 .\end{gather*}
For $\ell\ge1$, moreover $\Delta_\cV\ge0.044N$. For a deep slice and $\ell=0$, the base level is the elbow, $j=\tilde k_\gamma$, and $\Delta_\cV=0$.
\end{lemma}

\begin{proof}
\emph{Levels $j=J_0^\gamma$, $\ell=0$, non-deep slice.} $j\ge\tilde k_\gamma+m_\flat$ by~\eqref{I:e:J0g}, so $T_j-T_{\tilde k_\gamma}=(j-\tilde k_\gamma)v\ge c_\flat$.

\emph{Levels $j=J_\ell$, $1\le\ell\le\sL$.} $J_\ell\ge J_1=J_n-\delta_1$, so $T_j\ge T_{J_n}-\delta_1v>N-v-\delta_1v\ge N-0.001N$ (as $\delta_1\le10^{-6}J_n$), and $T_{\tilde k_\gamma}<\gamma+2.39\le0.9N+2.39$; hence $T_j-T_{\tilde k_\gamma}\ge0.09N\ge c_\flat$.

In both cases $j\ge\tilde k_\gamma+m_\flat$, as $T_j-T_{\tilde k_\gamma}\ge c_\flat$ amounts to $j-\tilde k_\gamma\ge m_\flat$. As $\gamma>y$, $k_\gamma^\sharp=\tilde k_\gamma$, and Lemma~\ref{I:l:affine} with $k'=\tilde k_\gamma$, $k''=j$ gives $\Delta_\cV\ge\frac12(T_j-T_{\tilde k_\gamma})-0.3\ge\frac12c_\flat-0.3$, and $\frac12c_\flat\ge\max\{2.0794\cdot10^6;\ 1386.29\log N\}$ by~\eqref{I:e:mflat}. For $\ell\ge1$, $\Delta_\cV\ge0.044N$ is Lemma~\ref{I:l:slope}.
\end{proof}

\begin{proposition}[Gaussian ballot in the tube: ballistic stability (BW), final bound (BU), bound at the base levels (BU$'$) {\cite[\propw~6.12]{P08}}, {\cite[\S2.3.6, \lemw~2.6]{P10}}]\label{I:p:ballot}
Let $t\in\cS_\gamma$. With the absolute constants $C_{\mathrm{BW}}=e^{107}$ and $C_{\mathrm{BU}}=e^{210}$:
\begin{enumerate}[label=,leftmargin=0pt]
\item \textbf{(BW)} for every admissible pair $(\ell,k)$, every $I\in\mathfrak W_{J_\ell}$ and every $\rho\ge0$, $\PP(\mathbb S\in\mathbb T_I(\rho))\le C_{\mathrm{BW}}\,e^{16\rho}(1+\rho)^3\,\Pi^+_I$;
\item \textbf{(BU)} in the final case $(\ell,k)=(\sL,J_\sL)$, with $\rho=1.001$, the windows $I_i$ and the points $x_i$ of~\eqref{I:e:step} at $\ell=\sL$, $\cV=\cV_{J_\sL}$, $\cV_1=\cV_{\tilde k_\gamma}$, and every integer $0\le i\le\max\{2\cdot10^5,16\delta_\sL\}$:
\begin{align*}
\text{(R1)}\ \ \gamma\le y:&\quad\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\,(1+y)(1+i)\,N^{-3/2}\exp\Bigl(-\frac{x_i^2}{2\cV}\Bigr),\\
\text{(R2)}\ \ \gamma>y:&\quad\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\,(1+i)\,\frac{\log(\gamma+2)}{\sqrt\gamma}\,N^{-3/2}\\&\qquad\qquad\times\exp\Bigl(-\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}-\frac{(x_i-\kappa_\gamma-\rho)^2}{2(\cV-\cV_1)}\Bigr);
\end{align*}
\item \textbf{(BU$'$)} for $0\le\ell<\sL$, at the base level $j$ of the step $\ell$, with $\rho=1.001$, $I_i$ and $x_i$ as in~\eqref{I:e:step}, $\cV=\cV_j$, $\vartheta_\ell=N^{-3/2}$ if $\ell\ge1$, $\vartheta_0=1$, the tube $\mathbb T_{I_i}(\rho)$ being stopped at the level $j$, and every integer $0\le i<i_*$ with $x_i\ge0$:
\begin{align*}
\text{(R1$'$)}\ \ \gamma\le y:&\quad\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\,\vartheta_\ell\,(1+y)(1+i)\exp\Bigl(-\frac{x_i^2}{2\cV}\Bigr),\\
\text{(R2$'_{\mathrm{lin}}$)}\ \ \gamma>y,\ j>\tilde k_\gamma:&\quad\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\,\vartheta_\ell\,(1+i)\frac{\log(\gamma+2)}{\sqrt\gamma}\\&\qquad\qquad\times\exp\Bigl(-\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}-2(x_i-\kappa_\gamma-\rho)+2(\cV-\cV_1)\Bigr),\\
\text{(R2$''$)}\ \ \gamma>y,\ j=\tilde k_\gamma:&\quad\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\exp\bigl(-x_i^2/(2\cV)\bigr)\\&\qquad\qquad\text{if}\ 0\le x_i\le\kappa_\gamma+\rho\ (\text{and}\ 0\ \text{if}\ x_i>\kappa_\gamma+\rho).
\end{align*}
\end{enumerate}
\end{proposition}

\begin{lemma}[Tube bounds {\cite[\thmw~A.10, A.12]{P08}}]\label{I:l:tubebounds}
Let $t\in\cS_\gamma$, $\rho=1.001$, $j$ a terminal level (the base level of a step, or $J_\sL$), $i\ge0$ an integer with $x=x_i\ge0$, $c=\kappa_\gamma+\rho$, and $\mathbb T_i^+=\{s:\ s_{k'}\le b_\gamma(k')+\rho\ (k_\gamma^\sharp\le k'\le j),\ s_j\in[x_i,x_i+1+2\rho],\ [s_{\tilde k_\gamma}\le c\ \text{if}\ \gamma>y]\}\supset\mathbb T_{I_i}(\rho)$. Let $\cV=\cV_j$, $\cV_1=\cV_{\tilde k_\gamma}$, $E_c(x)=\frac{c^2}{2\cV_1}+\frac{(x-c)^2}{2\Delta_\cV}$, $E^{\mathrm{lin}}_c(x)=\frac{c^2}{2\cV_1}+2(x-c)-2\Delta_\cV$ and $\mathsf p(x)$ as in Lemma~\ref{I:l:slope}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $\gamma\le y$, $\PP(\mathbb S\in\mathbb T_i^+)\le e^{200}(1+y)(1+i)N^{-3/2}\exp(-x_i^2/(2\cV))$.
\item If $\gamma>y$: (i) $\PP(\mathbb S\in\mathbb T_i^+)\le e^{200}\gamma^{-1/2}\exp(-x^2/(2\cV))$, and it vanishes if $j=\tilde k_\gamma$ and $x>c$; (ii) if $j>\tilde k_\gamma$ and $\mathsf p(x)\ge\frac18$, $\PP(\mathbb S\in\mathbb T_i^+)\le e^{200}(1+i)\frac{\log(\gamma+2)}{\sqrt\gamma}(1+\Delta_\cV)^{-3/2}e^{-E_c(x)}$; (iii) if $j>\tilde k_\gamma$ and $\mathsf p(x)<\frac18$, $\PP(\mathbb S\in\mathbb T_i^+)\le e^{200}\gamma^{-1/2}e^{-E^{\mathrm{lin}}_c(x)}$.
\end{enumerate}
\end{lemma}

\begin{idea}[of Proposition~\ref{I:p:ballot} and Lemma~\ref{I:l:tubebounds}]
Write $\mathbb S_{k'}=H+\mathbb B(\cV_{k'}-\Var H)$, with $H$ the atomic head (of variance $\le11$ and exponential moments $\EE e^{\lambda\lvert H\rvert}\le2e^{154}$ for $\lvert\lambda\rvert\le3.05$) and $\mathbb B$ a Brownian motion independent of $H$. By Lemma~\ref{I:l:affine}, the barrier $b_\gamma$ is, in variance time, a concave curve up to $O(1)$. The ballot estimates of Lemma~\ref{I:l:tubebounds} come from the Brownian bridge below a line, the concavity of the survival probability in the depth, and a curved ballot theorem for the logarithmic correction $10^3\log\min\{T,N-T\}$, as for branching Brownian motion \cite{Bra78} and in \cite{ABR1}. For $\gamma>y$, the optimal path is broken at the elbow $(\cV_1,c)$, of energy $E_c(x)$ (inset of Figure~\ref{I:f:F4}(a)); the regime $\mathsf p(x)<\frac18$ is handled by $\frac{x^2}{2\cV}\ge E^{\mathrm{lin}}_c(x)$. The clauses (BU) and (BU$'$) follow by Lemma~\ref{I:l:slope} and Lemma~\ref{I:l:target}(iii) \cite[\corw~A.14]{P08}; for $i\le\max\{2\cdot10^5,16\delta_\sL\}$ and every $q$, see \cite[\lemw~2.6]{P10}. The clause (BW) \cite[\thmw~B.20]{P08} rests on the log-concavity of the law of the walk in the tube in its terminal position (Prékopa's theorem \cite{Pre73} and the Brascamp--Lieb inequality \cite[\thmw~4.1]{BL76}), which compares the widened tube to $\Pi_I^+$.
\end{idea}

\begin{lemma}[Deletion of blocks {\cite[\lemw~6.13]{P08}}]\label{I:l:deletion}
Let $\mathfrak S\subset\{j\le J_\ell:\ j\ge j_q\}$ and let $\mathbb S^{(-\mathfrak S)}$ be the walk whose increments with index in $\mathfrak S$ are replaced by $0$. For $I\in\mathfrak W_{J_\ell}$ and $\rho\ge0$, $\PP(\mathbb S^{(-\mathfrak S)}\in\mathbb T_I(\rho))\le C_{\mathrm{BW}}\,(5\cdot10^8)^{\lvert\mathfrak S\rvert}e^{16\rho}(1+\rho)^3\,\Pi^+_I$.
\end{lemma}

\begin{lemma}[Profile of a windowed block {\cite[\lemw~6.14]{P08}}]\label{I:l:profile}
Let $j\ge j_q$, $p=p_j\le1.5$ and $n\ge n_0(q)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $u\in\Gamma_j$ with $\lvert u\rvert\le\mathsf U_1(j)$, $\mathsf E_j(u)\ge(1-\varepsilon^{\mathrm{pf}}_j)\,\mathsf g_j(u)$.
\item For $u\in\Gamma_j$ with $\lvert u\rvert\le\mathsf U_1(j)$, $\mathsf E^\sharp_j(u)\le(1+\varepsilon^{\mathrm{pf}}_j)\,\mathsf c_j\,e^{3(\lvert u\rvert+1)/(\widetilde\Delta_jV^\loc_j)}\,\mathsf g^\sharp_j(u)$, and $e^{3(\lvert u\rvert+1)/(\widetilde\Delta_jV^\loc_j)}\le e^{4\widetilde\Delta_j^{-1/2}}$.
\item $\sum_{u\in\Gamma_j,\,\lvert u\rvert>\mathsf U_1(j)}e^{18\lvert u\rvert}(1+\lvert u\rvert)^3\,\mathsf E^\sharp_j(u)\le\mathsf c'_j\bigl(e^{-\underline m_j\log q/40}+e^{-\widetilde\Delta_j/250}\bigr)$.
\end{enumerate}
Moreover $\sum_{j\ge j_q}\varepsilon^{\mathrm{pf}}_j\le10^{-6}$, $\sum_{j\ge j_q}4\widetilde\Delta_j^{-1/2}\le0.52$ and $5\cdot10^8\sum_{j\ge j_q}(e^{-\underline m_j\log q/40}+e^{-\widetilde\Delta_j/250})\le e^{-100}$.
\end{lemma}

\begin{lemma}[Bound on $\mathfrak R_I$ {\cite[\lemw~6.15]{P08}}, {\cite[\S2.3.6]{P10}}]\label{I:l:ratio}
There is an absolute constant $C_\diamond=e^{330}$ such that, for every admissible pair $(\ell,k)$ and every $I\in\mathfrak W_{J_\ell}$, $\Eloc\cQ^2_I\ge\frac12\Pi^+_I$ and
\[\mathfrak R_I\le C_\diamond\,C_{\mathrm{BW}}\,(1+J_n-k)^{10}\prod_{j<j_q}\Xi_j\]
(the exponent is $5$ if $k\in I_{\ell+1}$, $\ell<\sL$), uniformly in the cut-off $e\in[d_{\min},e_{\max}]$ and in the function $\nu$ of (S), (S$_{\mathrm s}$): the proof uses on $\sigma_j$ only $\sigma_j\le0.4932\cdot2^{j-k}+2q^{-\underline m_j}$. In the final case, $J_n-k=\delta_\sL\le\overline\delta_q$, so $(1+J_n-k)^{10}\le(1+\overline\delta_q)^{10}$ depends only on $q$.
\end{lemma}

\begin{lemma}[Majorant of the denominator {\cite[\lemw~6.16]{P08}}]\label{I:l:denominator}
Under the assumptions of Lemma~\ref{I:l:ratio}, $\Eloc\cQ^2_I\le C^\flat\,\PP(\mathbb S\in\mathbb T_I(1.001))$, with $C^\flat=e^{0.53}(1+2e^{-152}e^{232}C_{\mathrm{BW}})\le e^{189}\le e^{240}$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:deletion}--\ref{I:l:denominator}]
Deletion: the deleted increments are independent of the rest and $\PP(\lvert\mathbb X_j\rvert\le1)\ge0.68$; if they are $\le1$, the full walk lies in $\mathbb T_I(\rho+\lvert\mathfrak S\rvert)$, and (BW) applies, with $8e^{16}/0.68\le5\cdot10^8$. Profile: in the central zone, Lemma~\ref{I:l:locallaw} compares the window to the Gaussian, and Lemma~\ref{I:l:holderint} bounds the $L^{p_j}$ norm, whence the factor $\mathsf c_j$ and the inflated variance $p_jV^\loc_j$; the outer zone has Gaussian tails. Ratio: numerator and denominator are sums over $u\in\mathbb A^I$ of products over the blocks; block by block, Lemma~\ref{I:l:profile} turns $\mathsf E^\sharp_j$ into the Gaussian weight of variance $p_jV^\loc_j$, the product of the $\mathsf c_j$ and the inflation of the variances cost $O((1+J_n-k)^{10})$ because $\sigma_j$ decays like $2^{j-k}$, the outer zones are absorbed by deletion (Lemma~\ref{I:l:deletion}) and (BW), the atomic head gives $\prod_j\Xi_j$, and the denominator is bounded below by $\frac12\Pi^+_I$ (Step~1). In the final case, $k=J_\sL\ge0.95J_n$ and no block has $\mathfrak d_j\le32$, as $J_n-j\ge\delta_\sL\ge11841$ \cite[\S2.3.6]{P10}. Denominator: Lemma~\ref{I:l:window}(iii) bounds each window by the indicator of a slightly enlarged one, plus $\varepsilon_{\widetilde\Delta_j}$, and (BW) controls the enlargement. See \cite[\S\S6.2.2--6.2.4]{P08}.
\end{idea}

\begin{theorem}[Twists of the tube {\cite[\thmw~6.17]{P08}}, {\cite[\S2.3.1, \lemw~2.3]{P10}}]\label{I:t:twists}
Let $(\ell,k)$ be an admissible pair (so $d_{\max}=J_n-k\ge\underline\delta_q$), $t\in\cS_\gamma\cap\cT_n$ and $I\in\mathfrak W_{J_\ell}$. There is a function $\cQ^2_I$ of $(\chi(P))_{\deg P\le2^{J_\ell}}$ and a global event $\cG^\dagger$ such that:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item (\emph{majorant of the indicator}) $\PP_D((\cG^\dagger)^c)\le n^{-3}$ and, on $\cG^\dagger$, for every $t\in\cT_n\cap\cS_\gamma$, $\ind\{\Psi_{2^{J_\ell}}(t)\in I\}\,\ind\{\mathbb T\ \text{holds}\}\le(1+10^{-10})\,\cQ^2_I(t)$, where $\mathbb T$ is the tube ($a_\gamma<\Psi_{2^{k'}}\le b_\gamma$ for $k_\gamma^\sharp\le k'\le J_\ell$, and $\Psi_{2^{\tilde k_\gamma}}\le\kappa_\gamma$ if $\gamma>y$);
\item (\emph{twist}) $\cQ^2_I$ has form~(P) and satisfies (T) with $C_\cQ=0$ and $W_\cQ\le n2^{-1009}\le n/5$;
\item (\emph{constant}) $\cQ^2_I$ satisfies (S) and (S$_{\mathrm s}$) at every cut-off $e\in[d_{\min},e_{\max}]$ with
\[K_\cQ\le e^{6.62}C_\diamond C_{\mathrm{BW}}(1+J_n-k)^{10}(q+1)^6e^{2^{10020}}\le e^{444}(1+J_n-k)^{10}(q+1)^6e^{2^{10020}}\le e^{2^{d_{\max}-12}} ;\]
\item (\emph{normalisation}) $\Eloc\cQ^2_I\ge\frac12\Pi^+_I$ and $\Eloc\cQ^2_I\le C^\flat\,\PP(\mathbb S\in\mathbb T_I(1.001))$, with the absolute constant $C^\flat\le e^{240}$, where $\mathbb S$ is the model walk (hard elbow included).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Lemma~\ref{I:l:globalcut}, Lemma~\ref{I:l:tubemaj} and the localisation paragraph. (b) Lemma~\ref{I:l:budget}, applied to the sub-sum $\cQ^2_I$. (c) Lemma~\ref{I:l:holderR} gives $K_\cQ=e^{6.62}\max\{1,\mathfrak R_I\}$; Lemma~\ref{I:l:ratio} gives $\mathfrak R_I\le C_\diamond C_{\mathrm{BW}}(1+J_n-k)^{10}\prod_{j<j_q}\Xi_j$, and Lemma~\ref{I:l:head}(iii) gives $\prod_{j<j_q}\Xi_j\le(q+1)^6e^{2^{10020}}$. As $C_\diamond C_{\mathrm{BW}}=e^{437}$ and $e^{6.62+437}\le e^{444}$, $K_\cQ\le e^{444}(1+d_{\max})^{10}(q+1)^6e^{2^{10020}}$. As $d_{\max}=J_n-k\ge\delta_\sL\ge\underline\delta_q$ (Lemma~\ref{I:l:scales}(i), (iv)), Lemma~\ref{I:l:twistconst} gives the last inequality. (d) Lemmas~\ref{I:l:ratio} and~\ref{I:l:denominator}.
\end{proof}

\section{Proof of the upper bound on the period}\label{I:sec:period}

This section proves the four propositions of \S\ref{I:ss:scales}: \S\ref{I:ss:initial} proves Proposition~\ref{I:p:initial} (initial step) and \S\ref{I:ss:recursion} proves Proposition~\ref{I:p:recursion} (recursion); the final step and the zones II and III are treated in \S\S5.3--5.4. The standing assumptions of \S\ref{I:sec:scales} hold. The functions $\Psi_{2^k}(D;\cdot)$ and $s$ are $2\fp$-periodic; we view them on $\RR/2\fp\ZZ$, where $0\le s\le\frac\fp2<2$. We write $\Psi_{2^k}(t)$ for $\Psi_{2^k}(D;t)$ when $D$ is fixed, and, in proofs, $\varrho_*:=\frac{\kappa_\gamma^2}{2\gamma}=\frac y2+\frac\gamma8+\frac{y^2}{2\gamma}$ (Lemma~\ref{I:l:target}(ii)).

\subsection{The initial step on a slice}\label{I:ss:initial}

This subsection proves Proposition~\ref{I:p:initial}(a) and~(b); assertion~(c) is Lemma~\ref{I:l:Gk}. Throughout, $8000\le y\le N/100$.

\textbf{Active scales.} For a non-deep slice, $k\in I_0^\gamma$ implies $k\le J_0^\gamma\le J_0+m_\flat$ (Lemma~\ref{I:l:base}(i)), hence (Lemma~\ref{I:l:base}(ii))
\begin{equation}\label{I:e:I0}
2^k\le e^{c_\flat}\sqrt n\le n^{0.51},\qquad T_k\le\frac N2+c_\flat\le0.51\,N .
\end{equation}
If $J_0^\gamma=J_0$ (in particular if $\gamma\le y$), then $2^k\le\sqrt n$ and $T_k\le N/2$; only the hinge slices ($J_0^\gamma>J_0$, hence $\gamma>\frac N2-c_\flat-3.1>y$) have scales $k\in\,]J_0,J_0^\gamma]$, for which $\frac N2<T_k\le\frac N2+c_\flat$ and $N-T_k\ge0.49N$. For a deep slice, $I_0^\gamma=\{k_\gamma\}$, $k_\gamma=\tilde k_\gamma$ and $T_{k_\gamma}<\gamma+2.4\le0.9N+2.4$ by~\eqref{I:e:deep}; then $2^{k_\gamma}\le e^{2.4}n^{0.9}\le n^{0.91}$. A scale $k$ is \emph{active} if $T_k\ge y/4$; otherwise $U_y(k)=+\infty$, $L_y(k)=-\infty$ and the constraints are void. For an active $k\le J_0^\gamma$ (non-deep slice),
\begin{equation}\label{I:e:range}
2000\le\frac y4\le T_k\le0.51\,N,\qquad y\le4T_k,\qquad T_k+y\le5\,T_k .
\end{equation}
If $y<\gamma$ and $k\ge\tilde k_\gamma$, then $T_k\ge T_{\tilde k_\gamma}\ge\gamma+1.69>y$: all the scales of $I_0^\gamma$ are active, and $T_k+y\le2T_k$.

\begin{lemma}[Floor, non-deep slices {\cite[\lemw~4.7]{P08}}]\label{I:l:floor}
For $n\ge n_0(q)$ and $4000\le y\le N$,
\[\PP_D\bigl(\exists k\le J_0+m_\flat\ \text{with}\ T_k\ge y/4,\ \exists t\in\RR:\ \Psi_{2^k}(D;t)\le m(k)+L_y(k)\bigr)\le2\,e^{-3y} .\]
For a non-deep slice, every $k\in I_0^\gamma$ satisfies $k\le J_0+m_\flat$.
\end{lemma}

\begin{proof}
Let $k$ be such a scale and $T=T_k$; then $T\le T_{J_0}+c_\flat\le\frac N2+c_\flat\le0.51N$, so~\eqref{I:e:I0} holds, and $1000\le y/4\le T$, $y\le4T$. By Lemma~\ref{I:l:centring}, $m(k)\le T$. If $T\le N/2$, then $L_y(k)=y-20T$ and, as $y\le4T$, $\Psi_{2^k}(t)\le m(k)+L_y(k)$ implies $\Psi_{2^k}(t)\le y-19T\le-15T$. If $N/2<T\le0.51N$, then $L_y(k)=y-20(N-T)$ and $\Psi_{2^k}(t)\le T+y-20(N-T)=21T+y-20N\le-15T$, as $36T+y\le36\cdot0.51N+N\le19.4N\le20N$. In both cases $\lVert\Psi_{2^k}(D;\cdot)\rVert_\infty\ge15T$. Lemma~\ref{I:l:sampling}, with $d=2^k$ and $16\cdot2^k+1\le17e^T$ nodes, gives a node $\tau$ with $\lvert\Psi_{2^k}(\tau)\rvert\ge12T$.

At each node we apply Lemma~\ref{I:l:tailmom} with $Z=2^k$, $\lambda_P=a_P(\tau)$, $\sigma^2=T+1\ge V_{\le k}(\tau)$ (Lemma~\ref{I:l:varprofile}) and $z=12T$: then $\varrho=\frac{72T^2}{T+1}\ge71T$ ($T\ge71$). As $\varrho\le72T\le37N$, $2rZ\le(74N+2)\,n^{0.51}\le\frac25n$ for $n\ge n_0(q)$. As $\sqrt{1+\varrho}\le e^{\varrho/2}$, each node has probability $\le41e^{-35T}+q^{-n/11}$, and
\[\PP_D\bigl(\lVert\Psi_{2^k}(D;\cdot)\rVert_\infty\ge15T\bigr)\le17\,e^T\bigl(41e^{-35T}+q^{-n/11}\bigr)\le700\,e^{-34T}+17\,n^{0.51}q^{-n/11} .\]
As $T\ge1000$ and $T\ge y/4$, $700\,e^{-34T}\le e^{-33T}\le e^{-8y}2^{-k}$. Summing over the $\le J_n$ scales $k$ (with $\sum_k2^{-k}\le1$), the probability of the statement is $\le e^{-8y}+17J_n\,n^{0.51}q^{-n/11}$, and $17J_n\,n^{0.51}q^{-n/11}\le n^{-3}=e^{-3N}\le e^{-3y}$ for $n\ge n_0(q)$.
\end{proof}

\textbf{The derivative.} For $k\ge1$, let $\mathcal J_k=\bigl\{\lVert\partial_t\Psi_{2^k}(D;\cdot)\rVert_\infty\le5\,(\log q)\,2^k\sqrt{T_k+y}\bigr\}$.

\begin{lemma}[Derivative {\cite[\lemw~4.8]{P08}}]\label{I:l:deriv}
For $n\ge n_0(q)$, $8000\le y\le N/100$ and every integer $k$ with $y/4\le T_k\le0.9N+2.4$,
\[\PP_D(\mathcal J_k^{\mathrm c})\le700\,e^{-3T_k-4y}+17\,n^{0.91}q^{-n/11} .\]
\end{lemma}

\begin{proof}
Let $T=T_k$. We have\[\partial_t\Psi_{2^k}=-(\log q)\sum_{\deg P\le2^k}(\deg P)\,\chi_D(P)\,\lvert P\rvert^{-1/2}\sin(t\deg P\log q) .\]Let\[\mathsf D(t)=\frac1{(\log q)2^k}\partial_t\Psi_{2^k}(D;t)=\sum_P\lambda_P(t)\chi_D(P),\qquad\lambda_P(t)=-\frac{\deg P}{2^k}\lvert P\rvert^{-1/2}\sin(t\deg P\log q) :\]it is a real trigonometric polynomial of degree $\le2^k$ in $t\log q$, and $\lvert\lambda_P\rvert\le\lvert P\rvert^{-1/2}$. As $N_q(m)q^{-m}\le1/m$ (proof of Lemma~\ref{I:l:varprofile}), $\sum_P\lambda_P(t)^2\le\sum_{m\le2^k}\frac m{4^k}\le1$. By Lemma~\ref{I:l:sampling}, $\lVert\mathsf D\rVert_\infty$ is at most $\frac54$ times its maximum over $16\cdot2^k+1\le17e^T$ nodes; it suffices to have $\lvert\mathsf D(\tau)\rvert\le4\sqrt{T+y}$ at each node. Lemma~\ref{I:l:tailmom} with $Z=2^k$, $\sigma^2=1$ and $z=4\sqrt{T+y}$ gives $\varrho=8(T+y)\le8(0.9N+2.4+0.01N)\le8.3N$, so $2rZ\le(16.6N+2)\,e^{2.4}n^{0.9}\le\frac25n$ for $n\ge n_0(q)$. Each node has probability $\le41\sqrt{1+\varrho}\,e^{-\varrho}+q^{-n/11}\le41e^{-4(T+y)}+q^{-n/11}$, and there are $\le17e^T\le17\,e^{2.4}n^{0.9}\le17n^{0.91}$ nodes.
\end{proof}

\begin{lemma}[Reduction to nodes {\cite[\lemw~4.9]{P08}}]\label{I:l:nodes}
Let $8000\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$ and $k\ge\tilde k_\gamma$ an integer with $y/4\le T_k\le0.9N+2.4$. Let $T=T_k$, $R=\lceil5\pi\,2^k\sqrt{T+y}\,\rceil$ and
\[\cT^\gamma_k=\Bigl\{\tau=\frac{2\pi l}{R\log q}:\ 0\le l<R,\ s(\tau)\ge0.999\,e^{-\gamma}\ \text{and, if}\ \gamma\ge2,\ s(\tau)<1.001\,e^{1-\gamma}\Bigr\}.\]
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert\cT^\gamma_k\rvert\le28\,(\log q)\,e^{T-\gamma}\sqrt{T+y}$ if $\gamma\ge2$, and $\lvert\cT^\gamma_k\rvert\le39\,(\log q)\,e^{T-\gamma}\sqrt{T+y}$ if $\gamma=1$.
\item On $\mathcal J_k$, for every $t^*\in\cS_\gamma$ there is $\tau\in\cT^\gamma_k$ with $\lvert\Psi_{2^k}(t^*)-\Psi_{2^k}(\tau)\rvert\le1$; if moreover $\mathcal J_{\tilde k_\gamma}$ holds, the same $\tau$ satisfies $\lvert Z_\gamma(t^*)-Z_\gamma(\tau)\rvert\le1$.
\item For $\tau\in\cT^\gamma_k$: $2^{\tilde k_\gamma}s(\tau)\ge5$, $\gamma(\tau)\le\gamma+0.01$ and, by Lemmas~\ref{I:l:varprofile} and~\ref{I:l:varinc},
\[V_{\le k}(\tau)\le\tfrac12(T+\gamma+11),\qquad V_{\le\tilde k_\gamma}(\tau)\le\gamma+7,\qquad V_{\le k}(\tau)-V_{\le\tilde k_\gamma}(\tau)\le\frac{T-T_{\tilde k_\gamma}}2+1 .\]
\end{enumerate}
\end{lemma}

\begin{proof}
As $\sqrt{T+y}\ge\sqrt{8000}>89$, $\log q\ge\log3$ and $2^ke^{-\gamma}\ge2^{\tilde k_\gamma}e^{-\gamma}\ge2e$, the half step satisfies
\[\frac\pi{R\log q}\le\frac1{5(\log q)\,2^k\sqrt{T+y}}\le0.003\cdot2^{-k}\le\frac{0.003}{2e}\,e^{-\gamma}\le0.0006\,e^{-\gamma} .\]
(ii) Let $t^*\in\cS_\gamma$ and $\tau$ a node with $\lvert t^*-\tau\rvert\le\frac\pi{R\log q}$. On $\mathcal J_k$, $\lvert\Psi_{2^k}(t^*)-\Psi_{2^k}(\tau)\rvert\le\frac\pi{R\log q}\cdot5(\log q)2^k\sqrt{T+y}=\frac{5\pi\,2^k\sqrt{T+y}}R\le1$. On $\mathcal J_{\tilde k_\gamma}$, likewise $\lvert Z_\gamma(t^*)-Z_\gamma(\tau)\rvert\le\frac{5\pi2^{\tilde k_\gamma}\sqrt{T_{\tilde k_\gamma}+y}}R\le1$, as $2^{\tilde k_\gamma}\sqrt{T_{\tilde k_\gamma}+y}\le2^k\sqrt{T+y}$. As $s$ is $1$-Lipschitz, $\lvert s(\tau)-s(t^*)\rvert\le0.0006\,e^{-\gamma}$; and $e^{-\gamma}\le s(t^*)<e^{1-\gamma}$ if $\gamma\ge2$, $s(t^*)\ge e^{-1}$ if $\gamma=1$. Hence $s(\tau)\ge0.999\,e^{-\gamma}$ and, if $\gamma\ge2$, $s(\tau)<e^{1-\gamma}+0.0006\,e^{-\gamma}\le1.001\,e^{1-\gamma}$.

(i) If $\gamma\ge2$, the set $\{s<a\}$, $a=1.001\,e^{1-\gamma}=2.721\,e^{-\gamma}$, is the union of two arcs of length $2a$, each containing at most $\frac{2a\,R\log q}{2\pi}+1$ nodes; with $R\le5\pi2^k\sqrt{T+y}+1$,
\[\lvert\cT^\gamma_k\rvert\le\frac{2a}\pi\,R\log q+2\le27.21\,(\log q)\,e^{T-\gamma}\sqrt{T+y}+1.74\log q+2 .\]
As $e^{T-\gamma}\sqrt{T+y}\ge2e\sqrt{8000}>485$ and $2\le1.83\log q$, the additive terms are $\le0.01\,(\log q)\,e^{T-\gamma}\sqrt{T+y}$, whence $28$. If $\gamma=1$, $\lvert\cT^\gamma_k\rvert\le R\le15.71\,e^T\sqrt{T+y}+1\le39\,(\log q)\,e^{T-1}\sqrt{T+y}$, as $15.71\,e/\log3<38.9$.

(iii) For $\tau\in\cT^\gamma_k$: $2^{\tilde k_\gamma}s(\tau)\ge0.999\cdot2e>5$ and $\gamma(\tau)\le\gamma+\log\frac1{0.999}\le\gamma+0.01$. Lemma~\ref{I:l:varprofile} gives $V_{\le k}(\tau)\le\frac12(T+\gamma+0.01+10)$, and Lemma~\ref{I:l:varinc} gives the other two inequalities.
\end{proof}

Figure~\ref{I:f:nodes} illustrates Lemma~\ref{I:l:nodes}(ii).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=1.05cm,font=\scriptsize]
\fill[figbleu!6] (1.0,0) rectangle (12.6,3.45);
\draw[->] (0.4,0) -- (13.2,0) node[right] {$t$};
\node[anchor=north west,figbleu!80!black] at (1.0,3.45) {$\cS_\gamma$};
\draw[thick,figorange!80!black] (1.0,2.55) -- (12.6,2.55) node[right] {$b_\gamma(k)$};
\draw[densely dashed,figorange!80!black] (1.0,1.55) -- (12.6,1.55) node[right] {$b_\gamma(k)-1$};
\draw[thick,figbleu,smooth] plot coordinates {(1.00,0.644) (1.20,0.702) (1.40,0.773) (1.60,0.838) (1.80,0.880) (2.00,0.889) (2.20,0.860) (2.40,0.795) (2.60,0.706) (2.80,0.607) (3.00,0.517) (3.20,0.457) (3.40,0.443) (3.60,0.488) (3.80,0.596) (4.00,0.767) (4.20,0.990) (4.40,1.247) (4.60,1.519) (4.80,1.783) (5.00,2.018) (5.20,2.207) (5.40,2.339) (5.60,2.410) (5.80,2.427) (6.00,2.399) (6.20,2.343) (6.40,2.279) (6.60,2.225) (6.80,2.197) (7.00,2.204) (7.20,2.249) (7.40,2.328) (7.60,2.430) (7.80,2.537) (8.00,2.630) (8.20,2.689) (8.40,2.699) (8.60,2.648) (8.80,2.532) (9.00,2.354) (9.20,2.127) (9.40,1.867) (9.60,1.596) (9.80,1.337) (10.00,1.109) (10.20,0.929) (10.40,0.806) (10.60,0.743) (10.80,0.731) (11.00,0.761) (11.20,0.813) (11.40,0.869) (11.60,0.912) (11.80,0.926) (12.00,0.903) (12.20,0.842) (12.40,0.749)};
\node[figbleu,anchor=west] at (1.05,1.05) {$\Psi_{2^k}$};
\foreach \x in {1.4,2.2,3.0,3.8,4.6,5.4,6.2,7.0,7.8,8.6,9.4,10.2,11.0,11.8} {\fill[black!70] (\x,0) circle (1.3pt);}
\node[anchor=north] at (2.2,-0.12) {nodes $\cT^\gamma_k$};
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (10.2,-0.12) -- (11.0,-0.12);
\node[anchor=north] at (10.6,-0.25) {$\frac{2\pi}{R\log q}$};
\draw[densely dotted,black!60] (8.34,0) -- (8.34,2.702);
\draw[densely dotted,black!60] (8.6,0) -- (8.6,2.648);
\fill[figbleu] (8.34,2.702) circle (1.7pt);
\fill[black] (8.6,2.648) circle (1.7pt);
\node[anchor=north east] at (8.34,-0.08) {$t^*$};
\node[anchor=north west] at (8.6,-0.08) {$\tau$};
\node[anchor=south,align=center] at (8.34,3.5) {$\Psi_{2^k}(t^*)>b_\gamma(k)$};
\node[anchor=west,align=left] at (9.3,2.95) {on $\mathcal J_k$: $\lvert\Psi_{2^k}(t^*)-\Psi_{2^k}(\tau)\rvert\le1$};
\end{tikzpicture}
\caption{Reduction to nodes (Lemma~\ref{I:l:nodes}), schematically. On the slice $\cS_\gamma$, the nodes $\tau\in\cT^\gamma_k$ are spaced by $\frac{2\pi}{R\log q}$. On the event $\mathcal J_k$ of Lemma~\ref{I:l:deriv}, the slope of $\Psi_{2^k}$ is at most $5(\log q)\,2^k\sqrt{T_k+y}$, and $R\ge5\pi\,2^k\sqrt{T_k+y}$: between a point $t^*$ and its nearest node $\tau$, $\Psi_{2^k}$ moves by at most $1$. If $\Psi_{2^k}(t^*)>b_\gamma(k)$, then $\Psi_{2^k}(\tau)>b_\gamma(k)-1$. The union bound runs over the nodes only, and there are at most $39\,(\log q)\,e^{T_k-\gamma}\sqrt{T_k+y}$ of them.}
\label{I:f:nodes}
\end{figure}

\textbf{The upper barrier at an active scale.} Let $k$ be active, with $T=T_k\le0.51N$ (non-deep slice, $k\le J_0^\gamma$). Then $m(k)+U_y(k)\ge T+y+999.25\log T-10^{-8}$. If $T\le N/2$, this is Lemma~\ref{I:l:centring} with $U_y(k)=y+10^3\log T$. If $\frac N2<T\le\frac N2+c_\flat$ (scales $k\in\,]J_0,J_0^\gamma]$ of a hinge slice), then $U_y(k)=y+10^3\log(N-T)$ and $N-T\ge\frac N2-c_\flat\ge T-2c_\flat$, so $\log(N-T)\ge\log T+\log\bigl(1-\frac{2c_\flat}T\bigr)\ge\log T-\frac{4c_\flat}T$, with $10^3\cdot\frac{4c_\flat}T\le\frac{1.7\cdot10^{10}}{4\cdot10^{18}}\le10^{-8}$ (as $T>\frac N2\ge2^{62}$). As $\log T\ge1$,
\begin{equation}\label{I:e:ybar}
m(k)+U_y(k)-1\ge T+\bar y_k,\qquad\bar y_k:=y+998\log T\le11\,T,\qquad T+\bar y_k\le12\,T
\end{equation}
(as $y\le4T$, $998\log T\le7T$ for $T\ge1000$, and $1.25\log T-1-10^{-8}\ge0$). Hence $b_\gamma(k)-1\ge T+\bar y_k-\frac\gamma2$.

\begin{lemma}[Upper barrier, $\gamma\le y$ (R1) {\cite[\lemw~4.10]{P08}}]\label{I:l:barR1}
For $n\ge n_0(q)$, $8000\le y\le N/100$ and $1\le\gamma\le y$ (non-deep slice),
\[\PP_D\bigl(\exists t\in\cS_\gamma,\ \exists k\in I_0^\gamma:\ \Psi_{2^k}(D;t)>b_\gamma(k)\bigr)\le\bigl(5\cdot10^4e^{253}\log q+1\bigr)\,e^{\gamma-2y} .\]
\end{lemma}

\begin{proof}
For $\gamma\le y$, $J_0^\gamma=J_0$ by Lemma~\ref{I:l:base}(i), so $T_k\le N/2$ and $2^k\le\sqrt n$ on $I_0^\gamma$. Let $k\in I_0^\gamma$ be active, $T=T_k$ and $Y'=\bar y_k-\frac\gamma2$. By~\eqref{I:e:range} and~\eqref{I:e:ybar}, $\frac y2\le Y'\le11T$.

\emph{Reduction.} By Lemma~\ref{I:l:nodes}(ii) and Lemma~\ref{I:l:deriv}, if some $t^*\in\cS_\gamma$ has $\Psi_{2^k}(t^*)>b_\gamma(k)$, then, outside $\mathcal J_k^{\mathrm c}$, some $\tau\in\cT^\gamma_k$ has $\Psi_{2^k}(\tau)>b_\gamma(k)-1\ge T+Y'$. By (i), $\lvert\cT^\gamma_k\rvert\le39\log q\,e^{T-\gamma}\sqrt{5T}\le90\,(\log q)\,e^{T-\gamma}\sqrt T$ (as $T+y\le5T$).

\emph{Probability at a node.} By (iii), $V_{\le k}(\tau)\le\frac12(T+\gamma+11)$. We apply Lemma~\ref{I:l:tailmom} with $Z=2^k$, $\sigma^2=\frac12(T+\gamma+11)$ and $z=T+Y'$: $\varrho=\frac{(T+Y')^2}{T+\gamma+11}$. As $T\le T+\gamma+11\le6T$ (since $\gamma\le y\le4T$), $T/6\le\varrho\le144\,T\le72N$; so $\varrho\ge1$, $2rZ\le(144N+2)\sqrt n\le\frac25n$, and $\sqrt{1+\varrho}\le12.01\sqrt T$. Each node has probability $\le492.5\sqrt T\,e^{-\varrho}+q^{-n/11}$.

\emph{Exponent.} Let $c=11$. Multiplying by $T+\gamma+c$ and expanding gives the identity
\[T-\gamma-\frac{(T+Y')^2}{T+\gamma+c}=-2Y'-\frac{(Y'-\gamma)^2}{T+\gamma+c}+c\,\frac{T-\gamma+2Y'}{T+\gamma+c} .\]
The last term is $\le c\,(1+2Y'/T)\le23\,c=253$ (as $Y'\le11T$), and the second is $\le0$. As $-2Y'=-2y-1996\log T+\gamma$, $T-\gamma-\varrho\le-2y+\gamma-1996\log T+253$.

\emph{Sum.} The sum of the probabilities over the nodes of $\cT^\gamma_k$ is
\[\le90\cdot492.5\,(\log q)\,T\,e^{T-\gamma-\varrho}+\lvert\cT^\gamma_k\rvert\,q^{-n/11}\le5\cdot10^4e^{253}(\log q)\,e^{\gamma-2y}\,T^{-1995}+n\,q^{-n/11} .\]
The $T_k$, $k\in I_0^\gamma$, are distinct multiples of $v$ larger than $2000$, so $\sum_kT_k^{-1995}\le1$. Lemma~\ref{I:l:deriv} gives $\PP_D(\mathcal J_k^{\mathrm c})\le700\,e^{-3T_k-4y}+17n^{0.91}q^{-n/11}$ for each active $k$, and $\sum_k700\,e^{-3T_k-4y}\le e^{-4y}$. In total, the probability is $\le5\cdot10^4e^{253}(\log q)\,e^{\gamma-2y}+e^{-4y}+2J_n\,n\,q^{-n/11}\le(5\cdot10^4e^{253}\log q+1)\,e^{\gamma-2y}$, as $e^{-4y}\le\frac12e^{\gamma-2y}$ and $2J_n\,n\,q^{-n/11}\le n^{-3}\le\frac12e^{-2y}$.
\end{proof}

\begin{lemma}[Upper barrier under the elbow, $\gamma>y$ (R2) {\cite[\lemw~4.11]{P08}}]\label{I:l:barR2}
For $n\ge n_0(q)$, $8000\le y\le N/100$ and $y<\gamma\le\gamma_{\max}$ with $\cS_\gamma$ non-deep,
\[\PP_D\bigl(\exists t\in\cS_\gamma:\ Z_\gamma(t)\le\kappa_\gamma\ \text{and}\ \exists k\in I_0^\gamma:\ \Psi_{2^k}(D;t)>b_\gamma(k)\bigr)\le3\cdot10^6\,(\log q)\,e^{-\kappa_\gamma^2/(2\gamma)} .\]
\end{lemma}

\begin{proof}
\emph{Notation.} Let $k\in I_0^\gamma$, $T=T_k$, $\tilde T=T_{\tilde k_\gamma}\in[\gamma+1.69,\gamma+2.39[$, $\kappa=\kappa_\gamma$, $\Delta'=T-\gamma\ge1.69$ and $\Delta=T-\tilde T\in\,]\Delta'-2.39,\Delta'-1.69]$; let $\sigma_1^2=\gamma+7$ and $\sigma_2^2=\frac\Delta2+1$, so that $2\sigma_2^2=\Delta+2\le\Delta'+0.31$; finally $h=998\log T-1\ge8968$ and $T+y\le2T$.

\emph{Reduction.} By Lemma~\ref{I:l:nodes}(ii), outside $\mathcal J_k^{\mathrm c}\cup\mathcal J_{\tilde k_\gamma}^{\mathrm c}$, if some $t^*\in\cS_\gamma$ has $Z_\gamma(t^*)\le\kappa$ and $\Psi_{2^k}(t^*)>b_\gamma(k)$, then some node $\tau\in\cT^\gamma_k$ has $Z:=Z_\gamma(\tau)\le\kappa+1$ and $\Psi_{2^k}(\tau)>b_\gamma(k)-1\ge T+\bar y_k-\frac\gamma2$; that is, with $X:=\Psi_{2^k}(\tau)-Z$,
\[X>T+y+998\log T-\frac\gamma2-Z=(\kappa-Z)+\Delta'+h+1 .\]
By Lemma~\ref{I:l:nodes}(i), $\lvert\cT^\gamma_k\rvert\le28\log q\,e^{\Delta'}\sqrt{2T}\le40\,(\log q)\sqrt T\,e^{\Delta'}$. By Lemma~\ref{I:l:nodes}(iii), $Z$ is a form with variance majorant $\sigma_1^2$ (primes of degree $\le2^{\tilde k_\gamma}$) and $X$ a form with variance majorant $\sigma_2^2$ (primes of degree in $]2^{\tilde k_\gamma},2^k]$); the two sets of primes are disjoint.

\emph{Cells.} For $x\in\NN$, the cell $x$ is $\{Z\in\,]\kappa-x,\kappa+1-x]\}$, on which $X>\Delta'+h+x$; let $x_1=\lceil\kappa\rceil$. In the cell $x_1$ (or beyond), only $X>\Delta'+h+x_1$ is used. Let $x_2=\lfloor\kappa-8\sigma_1\rfloor$. The event is contained in
\[\bigcup_{0\le x<x_2}\{Z>\kappa-x,\ X>\Delta'+h+x\}\ \cup\ \bigcup_{x_2\le x\le x_1}\{X>\Delta'+h+x\} .\]

\emph{The conditions of Lemma~\ref{I:l:chernoff}.} For $x<x_2$: $\varrho_1=\frac{(\kappa-x)^2}{2\sigma_1^2}\ge32$, $\varrho_1\le\frac{\kappa^2}{2\gamma}\le1.125\,\gamma$ (as $\kappa\le\frac32\gamma$), $u_1=\frac{\kappa-x}{2\sigma_1^2}\le\frac34$ and $r_1\le36\gamma+4$. For $x\le x_1$: $\varrho_2=\frac{(\Delta'+h+x)^2}{\Delta+2}\ge\frac{(\Delta'+h)^2}{\Delta'+0.31}\ge\Delta'+2h-0.31\ge10$ (see (i) below) and, as $\Delta+2\ge\max\{2,\Delta'-0.39\}$ and $\Delta'+h+x\le N$, $\varrho_2\le N^2/2$, $u_2=\frac{\Delta'+h+x}{\Delta+2}\le N$ and $r_2\le16N^2+4$. The total weight satisfies
\[2r_1\,2^{\tilde k_\gamma}+2r_2\,2^k\le(72\gamma+8)\,e^{\gamma+2.4}+(32N^2+8)\,n^{0.51}\le400N^2\,n^{0.51}\le\frac25n ,\]
as $\gamma\le\frac N2-1.69$ (non-deep slice: $(72\gamma+8)e^{\gamma+2.4}\le100N\sqrt n$) and $2^k\le n^{0.51}$ by~\eqref{I:e:I0}.

\emph{The exponent.} Let $\widetilde B=\kappa+\Delta'+h$ and, for $a\in\RR$, $E(a)=-\frac{a^2}{2\sigma_1^2}-\frac{(\widetilde B-a)^2}{2\sigma_2^2}$, a concave function of $a$. For the cell $x$ (joint version), the exponent is $-\varrho_1-\varrho_2=E(\kappa-x)$. Three facts.

(i) \emph{Value at the top.} $\frac{\kappa^2}{2\sigma_1^2}=\varrho_*\frac\gamma{\gamma+7}\ge\varrho_*-\frac{7\varrho_*}{\gamma+7}\ge\varrho_*-7.9$, as $\varrho_*\le1.125\,\gamma$. By the identity $(A+h)^2=(A+c)(A+2h-c)+(h-c)^2$ with $A=\Delta'$ and $c=0.31$, $\frac{(\Delta'+h)^2}{2\sigma_2^2}\ge\frac{(\Delta'+h)^2}{\Delta'+0.31}\ge\Delta'+2h-0.31$. Hence
\[\Delta'+E(\kappa)\le-\varrho_*+7.9-2h+0.31=-\varrho_*-1996\log T+10.21 .\]
(ii) \emph{Slope.} $E'(\kappa)=-\frac\kappa{\sigma_1^2}+\frac{\Delta'+h}{\sigma_2^2}\ge-\frac\kappa\gamma+\frac{2(\Delta'+h)}{\Delta'+0.31}\ge-\frac32+2=\frac12$. Indeed $\kappa/\gamma=\frac12+\frac y\gamma\le\frac32$ \emph{because $\gamma>y$} (this is the only use of $\gamma>y$), and $h\ge0.31$.

(iii) \emph{Sum over the cells.} As $E'$ decreases, $E'\ge\frac12$ on $]-\infty,\kappa]$, so $E(\kappa-x)\le E(\kappa)-\frac x2$ and
\[\sum_{0\le x<x_2}1.03\,e^{E(\kappa-x)}\le\frac{1.03}{1-e^{-1/2}}\,e^{E(\kappa)}\le2.62\,e^{E(\kappa)} .\]
For $x\ge x_2$ we use the tail of $X$ alone (Lemma~\ref{I:l:chernoff}, simple version): by (i), $\varrho_2(x)\ge\Delta'+2(h+x)-0.31$, so
\[\sum_{x\ge x_2}1.01\,e^{-\varrho_2(x)}\le\frac{1.01}{1-e^{-2}}\,e^{-\Delta'-2h+0.31-2x_2}\le1.17\,e^{-\Delta'-2h+0.31-(\gamma+2y)+16\sqrt{\gamma+7}+2},\]
and $\gamma+2y-16\sqrt{\gamma+7}-2\ge\varrho_*$ (as $\varrho_*\le\frac\gamma8+y$ for $\gamma>y$, and $\frac78\gamma+y\ge16\sqrt{\gamma+7}+2$ for $\gamma>8000$).

\emph{Conclusion for $k$.} Let $\mathcal X_\gamma=\mathcal J_{\tilde k_\gamma}^{\mathrm c}\cup\bigcup_{k\in I_0^\gamma}\mathcal J_k^{\mathrm c}$ be the exceptional event of the reduction; it is treated \emph{once}, below. Outside $\mathcal X_\gamma$, with the number of nodes, the cells and the errors $2n^9q^{-n/11}$ (at most $N+1$ applications of Lemma~\ref{I:l:chernoff} per node), the probability of the event of the statement at the scale $k$ is
\begin{multline*}\le40\log q\,\sqrt T\,e^{\Delta'}\bigl(2.62\,e^{E(\kappa)}+1.17\,e^{-\Delta'-2h+2.31-\varrho_*}\bigr)\\+2(N+1)\,n^{10}q^{-n/11} .\end{multline*}
By (i),\[40\log q\sqrt T\,e^{\Delta'}\cdot2.62\,e^{E(\kappa)}\le105\,e^{10.21}(\log q)\,\sqrt T\,T^{-1996}e^{-\varrho_*}\le2.85\cdot10^6(\log q)\,T^{-1995.5}\,e^{-\varrho_*},\]and the second term is smaller: as $e^{-2h}=e^2\,T^{-1996}$, it contributes at most\[47\,e^{4.31}(\log q)\sqrt T\,T^{-1996}e^{-\varrho_*},\qquad47\,e^{4.31}<3.6\cdot10^3 .\]

We sum over $k\in I_0^\gamma$: $\sum_kT_k^{-1995.5}\le1$ ($T_k\ge8000$). The exceptional event is counted once: by Lemma~\ref{I:l:deriv} (the $T_k$, $k\ge\tilde k_\gamma$, are $T_{\tilde k_\gamma}+iv$, and $T_{\tilde k_\gamma}\ge\gamma+1.69$),
\begin{multline*}\PP_D(\mathcal X_\gamma)\le\PP_D(\mathcal J_{\tilde k_\gamma}^{\mathrm c})+\sum_k\PP_D(\mathcal J_k^{\mathrm c})\\\le700\cdot\frac{15}7\,e^{-3(\gamma+1.69)-4y}+(J_n+2)\,17\,n^{0.91}q^{-n/11}\le10\,e^{-3\gamma-4y}+n^{-3},\end{multline*}
and $2(N+1)J_n\,n^{10}q^{-n/11}\le n^{-3}$, with $10\,e^{-3\gamma-4y}+2n^{-3}\le e^{-\varrho_*}$ (as $3\gamma+4y\ge\varrho_*+8000$ and $\varrho_*\le N$). In total, the probability is $\le2.85\cdot10^6(\log q)\,e^{-\varrho_*}+e^{-\varrho_*}\le3\cdot10^6(\log q)\,e^{-\varrho_*}$.
\end{proof}

\begin{lemma}[Failure of the elbow {\cite[\lemw~4.12]{P08}}]\label{I:l:elbow}
For $n\ge n_0(q)$, $8000\le y\le N/100$ and $y<\gamma\le\gamma_{\max}$ (deep slice or not),
\[\PP_D\bigl(\exists t\in\cS_\gamma:\ Z_\gamma(t)>\kappa_\gamma\bigr)\le10^7(\log q)\sqrt\gamma\;e^{-\kappa_\gamma^2/(2\gamma)}+e^{-\kappa_\gamma^2/(2\gamma)} .\]
\end{lemma}

\begin{proof}
Let $\tilde T=T_{\tilde k_\gamma}\in[\gamma+1.69,\gamma+2.39[$; then $y/4\le\tilde T\le0.9N+2.4$, so Lemmas~\ref{I:l:deriv} and~\ref{I:l:nodes} apply to $k=\tilde k_\gamma$. Outside $\mathcal J_{\tilde k_\gamma}^{\mathrm c}$, if some $t^*\in\cS_\gamma$ has $Z_\gamma(t^*)>\kappa$, then some node $\tau\in\cT^\gamma_{\tilde k_\gamma}$ has $Z_\gamma(\tau)>\kappa-1$. As $e^{\tilde T-\gamma}<e^{2.39}<10.9$ and $\tilde T+y\le2\tilde T\le2(\gamma+2.39)$, there are $\le28\cdot10.9\cdot1.415\,(\log q)\sqrt\gamma\le600\,(\log q)\sqrt\gamma$ nodes. By Lemma~\ref{I:l:nodes}(iii), $V_{\le\tilde k_\gamma}(\tau)\le\gamma+7=:\sigma^2$. Lemma~\ref{I:l:chernoff} (simple version) with $z=\kappa-1$ gives $u=\frac{\kappa-1}{2(\gamma+7)}\le\frac34$ and
\[\varrho=\frac{(\kappa-1)^2}{2(\gamma+7)}\ge\frac{\kappa^2}{2(\gamma+7)}-\frac\kappa{\gamma+7}\ge\varrho_*-7.9-1.5=\varrho_*-9.4\ \ (\ge10),\qquad\varrho\le1.125\,\gamma ,\]
$r\le36\gamma+4$ and $2r\,2^{\tilde k_\gamma}\le(72\gamma+8)\,e^{\gamma+2.4}\le\frac25n$ (also for $\gamma\le0.9N$: $e^{\gamma+2.4}\le12n^{0.9}$). Each node has probability $\le1.01\,e^{9.4}e^{-\varrho_*}+n^9q^{-n/11}$, and
\[\PP_D(\ldots)\le600\cdot1.01\cdot e^{9.4}(\log q)\sqrt\gamma\,e^{-\varrho_*}+\PP_D(\mathcal J_{\tilde k_\gamma}^{\mathrm c})+n^{-3}\le10^7(\log q)\sqrt\gamma\,e^{-\varrho_*}+e^{-\varrho_*},\]
as $600\cdot1.01\cdot e^{9.4}<7.4\cdot10^6$, $\PP_D(\mathcal J^{\mathrm c}_{\tilde k_\gamma})\le700e^{-3\gamma-4y}+17n^{0.91}q^{-n/11}$ and $\varrho_*\le N$.
\end{proof}

\begin{lemma}[Deep slices {\cite[\lemw~4.13]{P08}}]\label{I:l:deepslice}
Let $\cS_\gamma$ be deep ($\gamma_{\max}\ge\gamma>\frac N2-2.4$), $n\ge n_0(q)$ and $8000\le y\le N/100$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $k_\gamma=\tilde k_\gamma$, $I_0^\gamma=\{k_\gamma\}$ and, for every $t\in\cS_\gamma$, $\{\Psi_{2^{k_\gamma}}(D;t)>b_\gamma(k_\gamma)\}\subset\{Z_\gamma(t)>\kappa_\gamma\}$.
\item $\PP_D\bigl(\exists t\in\cS_\gamma:\ \Psi_{2^{k_\gamma}}(D;t)\le m(k_\gamma)+L_y(k_\gamma)\bigr)\le700(\log q)\,N^{1/2}\,e^{-0.55N}+e^{-1.4N}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{I:e:deep} and~\eqref{I:e:ktilde}, $k_\gamma=\tilde k_\gamma$ and $T:=T_{k_\gamma}\in[\gamma+1.69,\gamma+2.39[$, with $\frac N2<T\le0.9N+2.4$. Then $U_y(k_\gamma)=y+10^3\log(N-T)$ and, by Lemma~\ref{I:l:centring},
\[b_\gamma(k_\gamma)\ge T-\tfrac34\log T+y+10^3\log(N-T)-\frac\gamma2\ge\kappa_\gamma+1.69+10^3\log(0.09N)-\tfrac34\log N>\kappa_\gamma ,\]
as $N-T\ge0.1N-2.4\ge0.09N$. As $Z_\gamma=\Psi_{2^{k_\gamma}}$, the inclusion follows.

(ii) By Lemma~\ref{I:l:centring}, $m(k)\le T$; with $L_y(k)=y-20(N-T)$ and $T\le0.9N+2.4$, $m(k)+L_y(k)\le21T-20N+y\le-1.08N$ for $N\ge10^4$. Outside $\mathcal J_{k_\gamma}^{\mathrm c}$ (Lemma~\ref{I:l:deriv} with $k=k_\gamma$, $T\ge N/2\ge y/4$), some node $\tau\in\cT^\gamma_{k_\gamma}$ therefore has $\Psi_{2^{k_\gamma}}(\tau)\le-1.08N+1\le-N$. By Lemma~\ref{I:l:nodes}(iii), $V_{\le k_\gamma}(\tau)\le\gamma+7$. Lemma~\ref{I:l:chernoff} (simple version, for $-\Psi_{2^{k_\gamma}}(\tau)$) with $z=N$ and $\sigma^2=\gamma+7$ gives $\varrho=\frac{N^2}{2(\gamma+7)}\ge\frac{N^2}{1.8N+14}\ge0.55N$, $u\le N$ and $\varrho\le N$ (as $\gamma>\frac N2-2.4$); so $r\le32N+4$ and $2r2^{k_\gamma}\le(64N+8)\cdot12n^{0.9}\le\frac25n$. Each node has probability $\le1.01e^{-0.55N}+n^9q^{-n/11}$, and there are $\le28\cdot10.9\cdot\sqrt N\log q\le700\log q\sqrt N$ nodes ($T+y\le N$). Finally $\PP_D(\mathcal J_{k_\gamma}^{\mathrm c})\le700e^{-3T-4y}+17n^{0.91}q^{-n/11}\le e^{-1.4N}$.
\end{proof}

\subsubsection{Proof of Proposition~\ref{I:p:initial}(a) and (b)}\label{I:sss:proofinitial}

\begin{proof}
Let $n\ge n_0(q)$ and $8000\le y\le N/100$.

\emph{(a) The slice $\cS_\gamma$, $1\le\gamma\le\gamma_{\max}$ (events on real $t$).} \emph{Case $\gamma\le y$.} The slice is not deep ($\gamma\le N/100$), $J_0^\gamma=J_0$ (Lemma~\ref{I:l:base}(i)), and no elbow condition is imposed. Lemma~\ref{I:l:barR1} gives the bound $(5\cdot10^4e^{253}\log q+1)\,e^{\gamma-2y}=(5\cdot10^4e^{253}\log q+1)\,\beta(\gamma,y)$.

\emph{Case $y<\gamma\le\gamma_{\max}$, non-deep slice (hinge or not).} The event of (a) is contained in the union of ``the elbow fails'' and ``the elbow holds and the barrier is violated at some $k\in I_0^\gamma$''. Lemmas~\ref{I:l:elbow} and~\ref{I:l:barR2} give
\[\bigl(10^7(\log q)\sqrt\gamma+1\bigr)e^{-\varrho_*}+3\cdot10^6(\log q)\,e^{-\varrho_*}\le K\sqrt\gamma\,e^{-\varrho_*}=K\beta(\gamma,y) .\]
\emph{Case $y<\gamma\le\gamma_{\max}$, deep slice.} By Lemma~\ref{I:l:deepslice}(i), a violation of the barrier at $k_\gamma$ implies the failure of the elbow, and Lemma~\ref{I:l:elbow} gives $(10^7\log q\sqrt\gamma+1)e^{-\varrho_*}\le K\beta(\gamma,y)$.

In all cases, (a) holds with $K=1.4\cdot10^7\log q+5\cdot10^4e^{253}\log q+3$, which depends only on $q$.

\emph{(b) The global floor.} For a real $t$ with $s(t)\ge e^{-\gamma_{\max}}$, let $\gamma=\hat\gamma(t)$. If $\cS_\gamma$ is not deep, then $I_0^\gamma\subset\{k\le J_0^\gamma\}\subset\{k\le J_0+m_\flat\}$ (Lemma~\ref{I:l:base}(i)); as a scale that is not active imposes no constraint, the event ``$\Psi_{2^k}(D;t)\le m(k)+L_y(k)$ for some $k\in I_0^\gamma$'' is contained in the event of Lemma~\ref{I:l:floor}, of probability $\le2e^{-3y}$ (Lemma~\ref{I:l:floor} bears on every real $t$ and every $k\le J_0+m_\flat$ with $T_k\ge y/4$). If $\cS_\gamma$ is deep, we use Lemma~\ref{I:l:deepslice}(ii) and a union bound over the at most $N$ deep slices:
\[N\bigl(700(\log q)N^{1/2}e^{-0.55N}+e^{-1.4N}\bigr)\le2.8\,N^{5/2}e^{-0.55N}+Ne^{-1.4N}\le e^{-N/2} ,\]
because $\log q\le\frac N{250}$, $2.8\,N^{5/2}e^{-0.05N}\le\frac12$ and $Ne^{-0.9N}\le\frac12$ for $N\ge2^{63}$ \cite[\S2.3.4]{P10}. The two probabilities add up to $2e^{-3y}+e^{-N/2}$, which proves~(b).
\end{proof}

\subsubsection{The upper barrier at late scales}\label{I:sss:late}

Keep $8000\le y\le N/100$ and $1\le\gamma\le\gamma_{\max}$. A scale $k$ is \emph{late} if
\[\text{(L1)}\ \ \tfrac N2<T_k,\qquad\text{(L2)}\ \ J_n-k\ge11841,\qquad\text{(L3)}\ \ k\ge\tilde k_\gamma .\]
For a late $k$, $\min\{T_k,N-T_k\}=N-T_k$, so $U_y(k)=y+10^3\log(N-T_k)$ and $b_\gamma(k)=m(k)+y+10^3\log(N-T_k)-\frac\gamma2$. Moreover
\begin{equation}\label{I:e:late}
\begin{array}{ll}
\text{(T1)}&2^k\le n\,2^{-(J_n-k)},\quad T_k\le N,\quad N-T_k\ge(J_n-k)\,v\ge8207 ;\\[1mm]
\text{(T2)}&T_k-m(k)\le\tfrac34\log N,\quad e^{2(T_k-m(k))}\le N^{3/2} ;\\[1mm]
\text{(T3)}&10^3\log(N-T_k)\le10^3\log N\le0.002\,N,\quad T_k+y\le1.01\,N ,
\end{array}
\end{equation}
by $2^{J_n}\le n$, $T_{J_n}\le N$, $11841\,v>8207$, $N\ge2^{63}$ and $y\le N/100$. If moreover $J_n-k\ge\delta_1$ (the case of every $k\in I_1^\gamma$), then, as $\delta_1\ge800\log_2(0.72N)+1000\ge800\log_2N+600$ and $\delta_1\ge(0.72N)^{1/400}$ ($\delta_0\ge0.72N$),
\begin{equation}\label{I:e:late1}
\text{(T1$'$)}\ \ 2^k\le n\,2^{-\delta_1}\le n\,2^{-600}N^{-800},\qquad N-T_k\ge\delta_1\,v\ge0.693\,\delta_1 .
\end{equation}

\begin{lemma}[Capped Chernoff tail {\cite[\lemw~4.14]{P08}}]\label{I:l:capped}
Let $n\ge n_0(q)$ and let $Z$, $\sW_\lambda$, $\sigma$, $z$, $\varrho$, $u$ be as in Lemma~\ref{I:l:chernoff}, with moreover $\sigma^2\ge1$. Let $\varrho'=\min\{\varrho,3N\}$ and $r'=2\lceil16\varrho'\rceil$, and assume $\varrho\ge10$, $u\le N$ if $\varrho\le3N$, and $2r'Z\le\frac25n$. Then $\PP_D(\sW_\lambda>z)\le1.01\,e^{-\varrho'}+n^9q^{-n/11}$. The joint version holds likewise: if $2r_1'Z_1+2r_2'Z_2\le\frac25n$, then $\PP_D(\sW_1>z_1,\ \sW_2>z_2)\le1.03\,e^{-\varrho_1'-\varrho_2'}+2n^9q^{-n/11}$.
\end{lemma}

\begin{lemma}[Derivative at late scales {\cite[\lemw~4.15]{P08}}]\label{I:l:derivlate}
For $n\ge n_0(q)$, $8000\le y\le N/100$ and a late $k$ with $J_n-k\ge\delta_1$, $\PP_D(\mathcal J_k^{\mathrm c})\le700\,e^{-3T_k-4y}+17\,n\,q^{-n/11}$.
\end{lemma}

\begin{lemma}[Reduction to nodes at late scales {\cite[\lemw~4.16]{P08}}]\label{I:l:nodeslate}
Let $k$ be late, and let $R$ and $\cT^\gamma_k$ be as in Lemma~\ref{I:l:nodes}. Then the assertions (i)--(iii) of Lemma~\ref{I:l:nodes} hold, and $\lvert\cT^\gamma_k\rvert\le40\,(\log q)\,e^{T_k-\gamma}\sqrt N$ ($\gamma\ge1$), $\lvert\cT^\gamma_k\rvert\le29\,(\log q)\,e^{T_k-\gamma}\sqrt N$ ($\gamma\ge2$).
\end{lemma}

\begin{lemma}[Late upper barrier, $\gamma\le y$ {\cite[\lemw~4.17]{P08}}]\label{I:l:lateR1}
For $n\ge n_0(q)$, $8000\le y\le N/100$, $1\le\gamma\le y$ and $k\in I_1^\gamma$,
\[\PP_D\bigl(\exists t\in\cS_\gamma:\ \Psi_{2^k}(D;t)>b_\gamma(k)\bigr)\le4\cdot10^7(\log q)\,N^2\,e^{\gamma-2y}\,(N-T_k)^{-2000}+n^{-1.4} .\]
\end{lemma}

\begin{lemma}[Late upper barrier under the elbow, $\gamma>y$ {\cite[\lemw~4.18]{P08}}]\label{I:l:lateR2}
For $n\ge n_0(q)$, $8000\le y\le N/100$, $y<\gamma\le\gamma_{\max}$ (deep slice or not) and $k\in I_1^\gamma$ (so $k>\tilde k_\gamma$),
\begin{multline*}\PP_D\bigl(\exists t\in\cS_\gamma:\ Z_\gamma(t)\le\kappa_\gamma\ \text{and}\ \Psi_{2^k}(D;t)>b_\gamma(k)\bigr)\\\le2\cdot10^7(\log q)\,N^2\,e^{-\kappa_\gamma^2/(2\gamma)}\,(N-T_k)^{-2000}+5\,e^{-3\gamma-4y}+n^{-1.4} ,\end{multline*}
where $5\,e^{-3\gamma-4y}$ bounds $\PP_D(\mathcal J_{\tilde k_\gamma}^{\mathrm c})$, an event that does not depend on $k$.
\end{lemma}

\begin{lemma}[Polynomial budget {\cite[\lemw~4.19]{P08}}]\label{I:l:polybudget}
For $n\ge n_0(q)$, $N^2(0.693\,\delta_1)^{-1999}\le10^{-6}$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:capped}--\ref{I:l:polybudget}]
Lemma~\ref{I:l:capped}: if $\varrho>3N$, apply Lemma~\ref{I:l:chernoff} to the lower threshold $\sigma\sqrt{6N}<z$, for which $\varrho=3N$ and $u\le\sqrt{1.5N}\le N$. Lemmas~\ref{I:l:derivlate}--\ref{I:l:lateR2} repeat the proofs of Lemmas~\ref{I:l:deriv}, \ref{I:l:nodes}, \ref{I:l:barR1} and~\ref{I:l:barR2} at a late scale: (T1$'$) replaces~\eqref{I:e:I0} in the weight conditions, (T3) bounds $\sqrt{T_k+y}\le1.005\sqrt N$ in the counts of nodes, and the variance bounds of Lemma~\ref{I:l:nodes}(iii) are unchanged. The threshold at a node is now $T_k+Y'$ with $Y'=y-\frac\gamma2-1+10^3\log(N-T_k)-(T_k-m(k))$; the same algebraic identities give the exponent $-2y+\gamma$ (or $-\varrho_*$) times $(N-T_k)^{-2000}e^{2(T_k-m(k))}$, and (T2) turns $e^{2(T_k-m(k))}$ into $N^{3/2}$. In Lemma~\ref{I:l:lateR2}, the margin $h=10^3\log(N-T_k)-(T_k-m(k))-2\ge3291$ follows from (T1$'$), (T2) and the two lower bounds on $\delta_1$ above (T1$'$): the first if $\log_2N\le9200$, the second beyond; and the exponents above $3N$ are capped by Lemma~\ref{I:l:capped}; the capped cells contribute $\le42(\log q)N^{3/2}n^{-2}\le n^{-1.9}$, which holds for $n\ge n_0(q)$ because $42(\log q)N^{3/2}\le0.17N^{5/2}\le n^{0.1}$ \cite[\S2.3.4]{P10}. Lemma~\ref{I:l:polybudget} follows from the two lower bounds on $\delta_1$ above (T1$'$). See \cite[\S4.7]{P08}.
\end{idea}

\begin{proposition}[Global failure of the upper barrier at the step $\ell=0$ {\cite[\propw~4.20]{P08}}]\label{I:p:B0}
Let $n\ge n_0(q)$, $8000\le y\le N/100$ and $1\le\gamma\le\gamma_{\max}$, and let $\cB^*_0(\gamma)$ be the event: there are $t\in\cS_\gamma$ (with $Z_\gamma(t)\le\kappa_\gamma$ if $\gamma>y$) and $k\in I_1^\gamma$ such that $\Psi_{2^k}(D;t)>b_\gamma(k)$. Then
\begin{multline*}\PP_D\bigl(\cB^*_0(\gamma)\bigr)\le10^5(\log q)\,N^2\,(0.693\,\delta_1)^{-1999}\,B(\gamma,y)+n^{-1.3}+5\,e^{-3\gamma-4y}\ind_{\gamma>y}\\\le(10^5\log q+1)\,B(\gamma,y)\,\varepsilon_0^\gamma .\end{multline*}
\end{proposition}

\begin{proof}
\emph{The scales of $I_1^\gamma$ are late.} As $J_0^\gamma\ge J_0$, every $k\in I_1^\gamma$ satisfies $k\ge J_0+1\ge\frac{J_n+1}2$, so $T_k\ge\frac12T_{J_n}+\frac12v>\frac12(N-v)+\frac12v=\frac N2$ (as $T_{J_n}>N-v$): (L1). Next $J_n-k\ge\delta_1\ge\delta_\sL\ge11841$ (Lemma~\ref{I:l:scales}(i)): (L2); and $k>J_0^\gamma\ge k_\gamma\ge\tilde k_\gamma$: (L3), strictly.

\emph{Sum over $k$.} The $N-T_k$, $k\in I_1^\gamma$, are $\ge d_\circ:=\delta_1v\ge8207$ and spaced by $v$, so $\sum_k(N-T_k)^{-2000}\le d_\circ^{-2000}+\int_0^\infty(d_\circ+xv)^{-2000}dx\le d_\circ^{-1999}/1000$. We sum Lemma~\ref{I:l:lateR1} ($\gamma\le y$) or Lemma~\ref{I:l:lateR2} ($\gamma>y$) over $k$, with $e^{\gamma-2y}\le B$, $e^{-\varrho_*}\le B$, $\lvert I_1^\gamma\rvert\le2N$ and $4\cdot10^7(\log q)/1000\le10^5\log q$. The term $5e^{-3\gamma-4y}$ of Lemma~\ref{I:l:lateR2} bounds the probability of an event that does not depend on $k$; in the union over $k$ it is counted once, and not $\lvert I_1^\gamma\rvert$ times. This gives the first inequality.

\emph{Second inequality.} By Lemma~\ref{I:l:polybudget}, the first term is $\le10^5(\log q)\,B\,\varepsilon_0^\gamma$, as $\varepsilon_0^\gamma=10^{-6}$. Next $B(\gamma,y)\ge e^{-0.1225N}$ (Lemma~\ref{I:l:target}(i)), so $n^{-1.3}=e^{-1.3N}\le\frac12B\,\varepsilon_0^\gamma$. Finally, for $\gamma>y$, $3\gamma+4y-\varrho_*\ge2.875\gamma+3y\ge47000$, so $5e^{-3\gamma-4y}\le5\,e^{-47000}B\le\frac12B\,\varepsilon_0^\gamma$.
\end{proof}

\subsection{The recursion on a slice}\label{I:ss:recursion}

This subsection proves Proposition~\ref{I:p:recursion}. We work under the standing assumptions of the step $\ell$ (\S\ref{I:ss:scales}), now with $\ell<\sL$, and with the notation~\eqref{I:e:step}. The constants $K$, $K_{\mathrm{sc}},\dots$ depend only on $q$. Theorem~\ref{I:t:twists} is written with the last level of the tube denoted $J_\ell$; at the step $\ell=0$ it is read with $J_0^\gamma$ in place of $J_0$ (convention~(C) of \S\ref{I:ss:scales}).

\textbf{Notation of the step.} Let $j$ be the base level and $\delta=J_n-j=\delta_\ell^\gamma$. For $k\in I_{\ell+1}$, let $X_k=\Psi_{2^k}-\Psi_{2^j}=\sum_{2^j<\deg P\le2^k}a_P\chi(P)$. For $0\le i<i_\sharp$, the bound $\inf I_i\ge-4\cV_j$ of \S\ref{I:ss:scales} puts the window $I_i$ in the class $\mathfrak W_j$ of the clause (BW) (Lemma~\ref{I:l:tubetw} below). The following facts hold:
\begin{equation}\label{I:e:facts}
\begin{array}{ll}
\text{(a)}&(\delta-1)v\le\min\{T_j,N-T_j\}\le(\delta+1)v,\quad\min\{T_j,N-T_j\}\ge8316,\\&w_*\le22\min\{T_j,N-T_j\}\le16\,\delta,\quad i_*\le16\delta+1 ;\\[1mm]
\text{(b)}&ne^{-T_j}=n2^{-j}<2^{\delta+1} ;\\[1mm]
\text{(c)}&\text{for}\ k\in I_{\ell+1}:\ 2^{10}d_{\mathrm s}\le2^k\le n/2^{1000},\quad2^ks\ge2e,\\&\max\{1,\min\{n,\tfrac1s\}/2^k\}=1,\quad\min\{n,\tfrac1s\}^2\le e^{2\gamma} ;\\[1mm]
\text{(d)}&\lvert\cS_\gamma\cap\cT_n\rvert\le6C_G\,ne^{-\gamma} ;\\[1mm]
\text{(e)}&B(\gamma,y)\ge e^{-0.1225N},\ \text{so}\ n^{-3}\le B(\gamma,y)\,\delta^{-3} ;\\[1mm]
\text{(f)}&\text{for}\ k\in I_{\ell+1}:\ T_k\ge N/2,\quad N-T_j=(N-T_k)+(T_k-T_j),\\&\tfrac32\log N-2(T_k-m(k))=\tfrac32\tfrac{\log N}N(N-T_k)\le10^{-17}(N-T_k) .
\end{array}
\end{equation}

\begin{proof}
(a) If $T_j>N/2$, then $\min\{T_j,N-T_j\}=N-T_j\in[\delta v,(\delta+1)v[$, as $T_{J_n}\le N<T_{J_n}+v$. Otherwise $\ell=0$ and $j=J_0$ (if $J_0^\gamma>J_0$, then $T_{J_0^\gamma}>\frac N2$ by Lemma~\ref{I:l:base}(ii) for a non-deep slice, and $T_{\tilde k_\gamma}>\frac N2$ for a deep slice, as $\tilde k_\gamma\ge J_0+1$ by~\eqref{I:e:deep}); then $\min\{T_j,N-T_j\}=T_{J_0}$ and $\delta=\lceil J_n/2\rceil$, whence the bounds. Next $\delta\ge12001$ gives $\min\{T_j,N-T_j\}\ge8316$, $u_*\le2\min\{T_j,N-T_j\}$ (as $10^3\log8316=9026\le2\cdot8316$ and $(\log x)/x$ decreases), and $w_*\le22\min\{T_j,N-T_j\}\le22(\delta+1)v\le16\delta$. (b) $n<2^{J_n+1}$. (c) $k>j\ge k_0$ gives $2^k\ge2^{10}d_{\mathrm s}$, and $k\le J_n-11841$ gives $2^k\le n/2^{1000}$; $2^{\tilde k_\gamma}s\ge2e$ (\S\ref{I:ss:scales}) and $k\ge\tilde k_\gamma$; finally $\min\{n,1/s\}\le1/s\le2^k/(2e)$, and $1/s\le e^\gamma$ on $\cS_\gamma$. (d) Proposition~\ref{I:p:grid}(iii), with $e^\gamma\le n^{0.9}$. (e) Lemma~\ref{I:l:target}(i), as $\delta\le J_n\le2N$. (f) $k>j\ge J_0$ (for $\ell=0$, $j=J_0^\gamma\ge J_0$) gives $k\ge J_0+1\ge\frac{J_n+1}2$, hence $T_k\ge\frac12T_{J_n}+\frac12v>\frac N2$; then $\min\{T_k,N-T_k\}=N-T_k$. Finally $\frac{3\log N}{2N}\le\frac{3\cdot63v}{2\cdot2^{63}}\le10^{-17}$, as $(\log x)/x$ decreases.
\end{proof}

\textbf{Decomposition.} By the definition~\eqref{I:e:Gell}, $G_{\ell+1}^\gamma=G_\ell^\gamma\cap\{(\cA),(\cB),(\cC),(\cE)\}$, where, for $k$ ranging over $I_{\ell+1}$,
\[(\cA)\ \lvert X_k\rvert\le10^3\delta,\qquad(\cB)\ \Psi_{2^k}\le b_\gamma(k),\qquad(\cC)\ \Psi_{2^k}>a_\gamma(k),\qquad(\cE)\ \cG_k(t)\ \text{holds} .\]
Let $G_\ell^{\gamma,\sharp}=G_\ell^\gamma\cap\{\Psi_{2^j}(t)\ge1-4\cV_j\}$; for $\ell\ge1$, $G_\ell^{\gamma,\sharp}=G_\ell^\gamma$, as $\Psi_{2^j}>a_*>0$ on $G_\ell^\gamma$. Let $\mathfrak F_\cA,\mathfrak F_\cB,\mathfrak F_\cC,\mathfrak F_\cE\subset G_\ell^{\gamma,\sharp}$ be the sets of $t\in G_\ell^{\gamma,\sharp}$ where the corresponding condition fails for at least one $k\in I_{\ell+1}$. Then $G_\ell^{\gamma,\sharp}\setminus G_{\ell+1}^\gamma=\mathfrak F_\cA\cup\mathfrak F_\cB\cup\mathfrak F_\cC\cup\mathfrak F_\cE$; the complement $G_\ell^\gamma\setminus G_\ell^{\gamma,\sharp}$ (the low tail, empty for $\ell\ge1$) is treated in Proposition~\ref{I:p:lowtail} below. Figure~\ref{I:f:F4}(b) shows the step $\ell$ and the conditions $(\cA)$, $(\cB)$, $(\cC)$, $(\cE)$; their failures are bounded by Propositions~\ref{I:p:failE} ($\cE$), \ref{I:p:failA} ($\cA$), \ref{I:p:failC} ($\cC$) and~\ref{I:p:failB} ($\cB$) below.

\subsubsection{Tools}\label{I:sss:rectools}

\begin{lemma}[Tube and twists {\cite[\lemw~5.3]{P08}}, {\cite[\S2.3.1]{P10}}]\label{I:l:tubetw}
For $0\le i<i_\sharp$ there is a function $\cQ_i^2$ of $(\chi(P))_{\deg P\le2^j}$ such that, with the global event $\cG^\dagger$ of Theorem~\ref{I:t:twists} ($\PP_D((\cG^\dagger)^{\mathrm c})\le n^{-3}$), for every $t\in\cS_\gamma\cap\cT_n$ and on $\cG^\dagger$,
\[\ind\bigl\{t\in G_\ell^\gamma,\ \Psi_{2^j}(t)\in I_i\bigr\}\le(1+10^{-10})\,\cQ_i^2(t),\qquad\ind\{t\in G_\ell^{\gamma,\sharp}\}\le(1+10^{-10})\sum_{0\le i<i_\sharp}\cQ_i^2(t) .\]
For every $k\in I_{\ell+1}$, $\cQ_i^2$ is a twist at scale $k$, with $C_\cQ=0$, $W_\cQ\le n2^{-1009}$ and $K_\cQ\le K_\cQ^\sharp(k):=e^{444}(1+J_n-k)^{10}(q+1)^6e^{2^{10020}}\le e^{2^{J_n-k-12}}$; finally $\Eloc\cQ_i^2\le C^\flat\,\PP(\mathbb S\in\mathbb T_{I_i}(1.001))$, with $C^\flat\le e^{240}$.
\end{lemma}

\begin{proof}
This is Theorem~\ref{I:t:twists}(a)--(d) with $I=I_i$ (of length $1$) and the convention~(C), once $I_i\in\mathfrak W_j$ is checked for $0\le i<i_\sharp$: $\lvert I_i\rvert=1$; $b_{I_i}=b_*-i\le b_*$; $I_i$ meets $]a_*,b_*]$ ($b_*-i_*\le a_*<b_*-i_*+1$); $\inf(I_i\cap\,]a_*,b_*])\ge b_*-i-1\ge b_*-i_\sharp\ge-4\cV_j$ (definition of $i_\sharp$); if $\gamma>y$ and $j>\tilde k_\gamma$, (A7) holds, as $\Delta_\cV\ge2\cdot10^6$ by Lemma~\ref{I:l:vargap}; if $j=\tilde k_\gamma$ (deep slice, $\ell=0$), (A8) requires $a_{I_i}\le\kappa_\gamma$, and the windows with $a_{I_i}>\kappa_\gamma$ contain no $\Psi_{2^j}(t)$ with $t\in G_0^\gamma$ (as $G_0^\gamma\subset\cK_\gamma$ and $\Psi_{2^j}=Z_\gamma\le\kappa_\gamma$ there): for them we put $\cQ_i^2:=0$. The constant $K_\cQ^\sharp(k)$ depends neither on $I$ nor on $i$: Lemma~\ref{I:l:ratio} uses only the clause (BW), for $I\in\mathfrak W_j$, with the absolute constant $C_{\mathrm{BW}}$; the width $w_*$ of the tube enters only through Lemma~\ref{I:l:cut} at the level $j$, which does not depend on $I$. The bound $K_\cQ^\sharp(k)\le e^{2^{J_n-k-12}}$ is Lemma~\ref{I:l:twistconst}, with $J_n-k\ge\delta_{\ell+1}\ge\delta_\sL\ge\underline\delta_q$ (Lemma~\ref{I:l:scales}(i), (iv)). By definition $G_\ell^\gamma\subset\mathbb T$ (\S\ref{I:ss:tube}). The second inequality follows by summing over $i<i_\sharp$: these windows cover $]a_*,b_*]\cap[1-4\cV_j,\infty[$, and $\Psi_{2^j}(t)\in\,]a_*,b_*]$ on $G_\ell^\gamma$.
\end{proof}

\begin{lemma}[Taylor square of an increment {\cite[\lemw~5.4]{P08}}]\label{I:l:tayinc}
Let $k\in I_{\ell+1}$, $0\le i<i_\sharp$, $\cQ^2=\cQ_i^2$, $X=X_k$, $\zeta\in[-2,2]$, $\varkappa=2100\,\delta$, $r=2\lceil4\varkappa\rceil$ and $\cQ'^2=\cQ^2\exp_r(\zeta X)^2$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Eloc\bigl[\exp_r(\zeta X)^2\bigr]\le(1+3e^{-\varkappa})\,e^{\zeta^2(T_k-T_j)+2\zeta^2}$ and $\Eloc\cQ'^2=\Eloc\cQ^2\cdot\Eloc\exp_r(\zeta X)^2$;
\item for $\lvert x\rvert\le\varkappa$, $(1-e^{-6\varkappa})e^x\le\exp_r(x)\le(1+e^{-6\varkappa})e^x$;
\item $\cQ'^2$ is a twist at scale $k$, with $C_{\cQ'}=7\cdot10^4$, $W_{\cQ'}\le W_\cQ+2r\,2^k\le n/5$ and $K_{\cQ'}\le e^{2.1}K_\cQ$.
\end{enumerate}
\end{lemma}

\begin{idea}
By Lemma~\ref{I:l:varinc} ($2^js\ge5$), $X$ is a linear form of variance $\le\frac12(T_k-T_j)+1$, so $\zeta X$ has variance $\le1.4\,\delta+4$ and $\varkappa\ge\max\{20,8\zeta^2(\frac12(T_k-T_j)+1)\}$. Then (i) and (ii) are Lemma~\ref{I:l:taylorbis}(i)--(ii) and the bound on the remainder of the truncated exponential; the factorisation in (i) holds because $\cQ^2$ depends only on the $\xi_P$ with $\deg P\le2^j$ and $X$ only on those with $2^j<\deg P\le2^k$. In (iii), the degree is $2r\,2^k\le n2^{-900}$, by~\eqref{I:e:facts}(c) and Lemma~\ref{I:l:scales}(ii); the mass follows from the coefficients $\le2^i/i!$ of $\exp_r(x)^2$ and from $\sum_P\lvert a_P\rvert\le3q^{2^k/2}$, which gives (T) with $C_{\cQ'}=7\cdot10^4$. For (S), $\mathsf G_\nu$ splits into its parts on $\deg P\le2^j$ and on $2^j<\deg P\le2^k$; by independence the first factor is bounded by (S) for $\cQ^2$, and the second is $\le e^{2.1}\Eloc\exp_r(\zeta X)^2$: on $\{\lvert\zeta X\rvert\le\varkappa\}$ by (ii) and Lemma~\ref{I:l:stab} for the form $2\zeta X$ (with $\mathfrak N(2\zeta X)^2\le16$), outside by Cauchy--Schwarz and the sub-Gaussian tail, together with $\Eloc\exp_r(\zeta X)^2\ge(1-e^{-6\varkappa})^2(1-2e^{-\varkappa})\Eloc e^{2\zeta X}$. (S$_{\mathrm s}$) follows in the same way, as $\mathsf T_{\mathrm s}^{(e)}$ bears only on degrees $\le2^{j_{\mathrm s}}\le2^j$. See \cite[\S5.3]{P08}.
\end{idea}

\begin{lemma}[Form of the ballot at the base level {\cite[\lemw~5.5]{P08}}]\label{I:l:ballotform}
For $0\le\ell<\sL$ and $0\le i<i_\sharp$, with $K_{\mathrm{sc}}=K_{\mathrm{sc}}(q)$,
\begin{equation}\label{I:e:star}
\Eloc\cQ_i^2\le K_{\mathrm{sc}}\,\vartheta_\ell\,(1+i)\,e^{2i}\,B(\gamma,y)\,\exp\bigl(\gamma-T_j-2u_*+2(T_j-m(j))\bigr) .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{I:l:tubetw}, $\Eloc\cQ_i^2\le C^\flat\PP(\mathbb S\in\mathbb T_{I_i}(\rho))\le C^\flat$, with $\rho=1.001$; we shall choose $K_{\mathrm{sc}}\ge C^\flat$.

\emph{Preliminary case: $x_i<0$ ((BU$'$) is not used).} Then $i>b_*-1-\rho$ gives $2i\ge2b_*-4.002$, with $2b_*=2m(j)+2y+2u_*-\gamma$; the terms $m(j)$ and $u_*$ cancel and
\[2i+\gamma-T_j-2u_*+2(T_j-m(j))\ge T_j+2y-4.002 .\]
By~\eqref{I:e:B}, $\log B(\gamma,y)\ge\gamma-2y$ if $\gamma\le y$, and $\log B(\gamma,y)\ge-\frac{\kappa_\gamma^2}{2\gamma}\ge-y-\frac\gamma8$ if $\gamma>y$. With $\vartheta_\ell\ge N^{-3/2}$, $1+i\ge1$, $T_j\ge\frac N2-1$ (\S\ref{I:ss:scales}), $\gamma\le0.9N$ and $N\ge2^{63}$, the logarithm of the right-hand side of~\eqref{I:e:star}, divided by $K_{\mathrm{sc}}$, is therefore
\begin{gather*}\ge T_j+\gamma-4.002-\tfrac32\log N\ \ (\gamma\le y),\\\ge T_j+y-\tfrac\gamma8-4.002-\tfrac32\log N\ge0.38N-4003-\tfrac32\log N\ \ (\gamma>y),\end{gather*}
and both are $\ge0$ ($\frac32\log N\le10^{-3}N$). The right-hand side of~\eqref{I:e:star} is thus $\ge K_{\mathrm{sc}}\ge C^\flat\ge\Eloc\cQ_i^2$: \eqref{I:e:star} is trivial.

\emph{From now on $x_i\ge0$, and we apply (BU$'$) (Proposition~\ref{I:p:ballot}).}

\emph{Case (R1$'$).} Let $e=x_i-T_j=u_*+y-\frac\gamma2-i-2.001-(T_j-m(j))$. By Lemma~\ref{I:l:twosided}, $2\cV=T_j+g$ with $g\le\gamma+2C_V(q)$ and $T_j+g>0$; Lemma~\ref{I:l:target}(iii) gives
\[\frac{x_i^2}{2\cV}=\frac{(T_j+e)^2}{T_j+g}\ge T_j+2e-g\ge T_j+2y+2u_*-2\gamma-2i-2(T_j-m(j))-4.002-2C_V(q) .\]
Hence $\exp(-x_i^2/2\cV)\le e^{4.002+2C_V(q)}e^{-T_j}e^{2\gamma-2y-2u_*}e^{2i}e^{2(T_j-m(j))}$, and $(1+y)e^{2\gamma-2y}=e^\gamma B(\gamma,y)$.

\emph{Case (R2$'_{\mathrm{lin}}$).} This is the computation of Lemma~\ref{I:l:target}(iv) at the level $j$. With $\Delta_1=T_j-T_{\tilde k_\gamma}\ge0$, Lemma~\ref{I:l:twosided} gives $2(\cV-\cV_1)=\Delta_1+g_2$ with $\lvert g_2\rvert\le4C_V(q)$, and $x_i-\kappa_\gamma-\rho=\Delta_1+e_2$. The exponent of (R2$'_{\mathrm{lin}}$) is therefore $-\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}-(\Delta_1+2e_2-g_2)$, with $\Delta_1+2e_2-g_2\ge T_j-\gamma-2(T_j-m(j))+2u_*-2i-4.32-4C_V(q)$ by Lemma~\ref{I:l:target}(iv), and $\frac{(\kappa_\gamma+\rho)^2}{2\cV_1}\ge\frac{\kappa_\gamma^2}{2\gamma}-\frac98C_V^+$ by Lemma~\ref{I:l:target}(ii) ($\cV_1\le\gamma+C_V^+$ by Lemma~\ref{I:l:twosided}). So the right-hand side of (R2$'_{\mathrm{lin}}$) is $\le C_{\mathrm{BU}}\vartheta_\ell(1+i)\frac{\log(\gamma+2)}{\sqrt\gamma}e^{\frac98C_V^++4.32+4C_V(q)}e^{-\kappa_\gamma^2/2\gamma}e^{-T_j+\gamma}e^{-2u_*}e^{2i}e^{2(T_j-m(j))}$, and $e^{-\kappa_\gamma^2/2\gamma}\frac{\log(\gamma+2)}{\sqrt\gamma}=B(\gamma,y)\frac{\log(\gamma+2)}{\sqrt{\gamma(1+y)}}\le B(\gamma,y)$.

\emph{Case (R2$''$).} Here $j=\tilde k_\gamma$, $T_j\in[\gamma+1.69,\gamma+2.39[$, $\cV\in[\gamma-C_V(q)+0.3,\gamma+C_V^+]$ (Lemma~\ref{I:l:twosided}: $\cV\in\frac{T_j+\gamma(t)}2\pm C_V(q)$, with $\gamma(t)>\gamma-1$), and $(\kappa_\gamma+\rho)/\cV\le\frac53$, because $\kappa_\gamma\le\frac32\gamma$ and $\cV\ge\gamma-C_V(q)+0.3\ge0.9\gamma+11$ (as $C_V(q)+11\le\gamma/10$ for $\gamma>y\ge y_0(q)$, and $\frac{1.5\gamma+1.001}{0.9\gamma+11}<\frac53$). Two cases for $x_i\ge0$ (the case $x_i<0$ is the preliminary case).

(a) \emph{$x_i>\kappa_\gamma+\rho$}: the probability vanishes.

(b) \emph{$0\le x_i\le\kappa_\gamma+\rho$.} Let $s'=\kappa_\gamma+\rho-x_i\ge0$. As $x_i=b_*-i-1-\rho$, we have $i=s'+i_c$ with $i_c:=b_*-\kappa_\gamma-1-2\rho$, and $b_*-\kappa_\gamma=T_j-\gamma-(T_j-m(j))+u_*\ge u_*-(T_j-m(j))+1.69$, so $i_c\ge u_*-(T_j-m(j))-1.32$. By $(\kappa_\gamma+\rho)/\cV\le\frac53$ and $\cV\le\gamma+C_V^+$ (Lemma~\ref{I:l:target}(ii) with $\cV$ in place of $\cV_1$),
\[\frac{x_i^2}{2\cV}\ge\frac{(\kappa_\gamma+\rho)^2}{2\cV}-\frac53\,s'\ge\frac{\kappa_\gamma^2}{2\gamma}-\frac98C_V^+-\frac53\,s' .\]
We have $e^{-\kappa_\gamma^2/2\gamma}=B(\gamma,y)(1+y)^{-1/2}\le B(\gamma,y)$. It remains to compare $e^{5s'/3}$ with $e^{2i}\exp(\gamma-T_j-2u_*+2(T_j-m(j)))$: with $i=s'+i_c$, $i_c\ge u_*-(T_j-m(j))-1.32$ and $\gamma-T_j\ge-2.39$,
\[2i+\gamma-T_j-2u_*+2(T_j-m(j))-\tfrac53\,s'\ge\tfrac13\,s'+2\bigl(i_c-u_*+(T_j-m(j))\bigr)-2.39\ge\tfrac13\,s'-5.03\ge-5.03 .\]
So the right-hand side of (R2$''$) is $\le C_{\mathrm{BU}}e^{\frac98C_V^++5.03}\,B\,e^{2i}\exp(\gamma-T_j-2u_*+2(T_j-m(j)))$, which is~\eqref{I:e:star} with $\vartheta_0=1$ and $1+i\ge1$, once $K_{\mathrm{sc}}\ge C^\flat C_{\mathrm{BU}}e^{\frac98C_V^++5.03}$.

In all cases we take $K_{\mathrm{sc}}:=C^\flat C_{\mathrm{BU}}\,e^{\frac98C_V^++4.32+4C_V(q)+5.03}$ ($\ge C^\flat$): the three cases (R1$'$), (R2$'_{\mathrm{lin}}$), (R2$''$) give the factors $e^{4.002+2C_V(q)}$, $e^{\frac98C_V^++4.32+4C_V(q)}$ and $e^{\frac98C_V^++5.03}$, all bounded by this choice.
\end{proof}

\subsubsection{Failure of \texorpdfstring{$(\cE)$}{(E)}: the mass bounds and Corollary~\ref{I:c:load}}\label{I:sss:failE}

Fix $t\in\cS_\gamma\cap\cT_n$. For $k\in I_{\ell+1}$, let $\mathfrak F_\cA(k),\mathfrak F_\cB(k),\mathfrak F_\cC(k),\mathfrak F_\cE(k)$ be the sets of $D$ for which $t\in G_\ell^{\gamma,\sharp}$ and the corresponding condition fails \emph{at the scale $k$}.

\begin{lemma}[Initial masses {\cite[\lemw~5.6]{P08}}]\label{I:l:masses}
For $0\le i<i_\sharp$,
\[\Eloc\cQ_i^2\le\mathfrak M_i:=K_{\mathrm{sc}}\,\vartheta_\ell N^{3/2}\,(1+i)\,e^{2i}\,2^{\delta+1}\,B(\gamma,y)\,\frac{e^\gamma}n,\qquad\vartheta_\ell N^{3/2}\le37\,\delta^{3/2},\]
and $\sum_{0\le i<i_\sharp}\mathfrak M_i\le K_{\mathrm{sc}}\,e^{34\delta}\,B(\gamma,y)\,\frac{e^\gamma}n$.
\end{lemma}

\begin{proof}
We start from~\eqref{I:e:star} and bound $e^{-T_j}=2^{-j}<2^{\delta+1}/n$ by~\eqref{I:e:facts}(b), $e^{2(T_j-m(j))}=N^{\frac32T_j/N}\le N^{3/2}$ (as $T_j\le N$), and $e^{-2u_*}\le1$. For $\ell\ge1$, $\vartheta_\ell N^{3/2}=1$. For $\ell=0$, $\delta=\delta_0^\gamma\ge\lceil J_n/11\rceil$ and $J_n\ge\log_2n-1\ge N$, so $N\le11\delta$ and $N^{3/2}\le37\delta^{3/2}$. Finally $\sum_{i<i_*}(1+i)e^{2i}\le i_*^2e^{2i_*}\le(16\delta+1)^2e^{32\delta+2}$, $2^{\delta+1}\le2e^{0.7\delta}$, and $2e^2\cdot37\,(16\delta+1)^2\delta^{3/2}\le e^{0.3\delta}$ for $\delta\ge12001$.
\end{proof}

\begin{proposition}[Failure of $(\cE)$ {\cite[\propw~5.7]{P08}}]\label{I:p:failE}
For $t\in\cS_\gamma\cap\cT_n$ and $n\ge n_0(q)$, with $\mathfrak F_\cE=\bigcup_{k\in I_{\ell+1}}\mathfrak F_\cE(k)$,
\[\PP_D\bigl(\mathfrak F_\cE\cap\cG^\dagger\bigr)\le K\,B(\gamma,y)\,\frac{e^\gamma}n\,\delta^{-3}+20\,\delta^2q^{-n/12} .\]
\end{proposition}

\begin{proof}
By Lemma~\ref{I:l:tubetw}, on $\cG^\dagger$, $\ind_{\mathfrak F_\cE(k)}\le(1+10^{-10})\sum_{i<i_\sharp}\cQ_i^2\,\ind_{\cG_k(t)^{\mathrm c}}$. For each $k$ and $i$, $\cQ_i^2$ is a twist at scale $k$ with $K_\cQ\le e^{2^{J_n-k-12}}$; Corollary~\ref{I:c:load} (with $d_{\max}=J_n-k$) gives
\[\EE_D\bigl[\cQ_i^2\ind_{\cG_k(t)^{\mathrm c}}\bigr]\le e^{-2^{J_n-k-12}}\Eloc\cQ_i^2+q^{-n/12} .\]
As $J_n-k\ge\delta_{\ell+1}$ and $2^{\delta_{\ell+1}}\ge2^{1000}\delta^{800}$ (Lemma~\ref{I:l:scales}(ii), with $\delta\le\delta_\ell$), $e^{-2^{J_n-k-12}}\le\exp(-2^{988}\delta^{800})$. Summing over the $\le\delta$ values of $k$ and over $i$, with Lemma~\ref{I:l:masses},
\[\PP_D(\mathfrak F_\cE\cap\cG^\dagger)\le1.01\,\delta\,e^{-2^{988}\delta^{800}}K_{\mathrm{sc}}e^{34\delta}B\frac{e^\gamma}n+1.01\,\delta(16\delta+1)q^{-n/12},\]
and $\delta\,e^{34\delta-2^{988}\delta^{800}}\le\delta^{-3}$.
\end{proof}

\subsubsection{Failure of \texorpdfstring{$(\cA)$}{(A)}: a Taylor square of constant slope}\label{I:sss:failA}

\begin{proposition}[Failure of $(\cA)$ {\cite[\propw~5.8]{P08}}]\label{I:p:failA}
For $t\in\cS_\gamma\cap\cT_n$ and $n\ge n_0(q)$, with $\mathfrak F_\cA=\bigcup_{k\in I_{\ell+1}}\mathfrak F_\cA(k)$,
\[\PP_D\bigl(\mathfrak F_\cA\cap\cG^\dagger\bigr)\le K\,B(\gamma,y)\,\frac{e^\gamma}n\,\delta^{-3}+70\,\delta^2q^{-n/11} .\]
\end{proposition}

\begin{proof}
Let $k\in I_{\ell+1}$, $z=10^3\delta$, $\varkappa=2100\delta$ and $r=2\lceil4\varkappa\rceil$. By Lemma~\ref{I:l:taylorbis}(iii) (first assertion; $\exp_r>0$ as $r$ is even), $\ind_{\lvert X_k\rvert>z}\le\sum_\pm\exp_r(\pm2X_k)^2/\exp_r(2z)^2$. As $2z=2000\delta\le\varkappa$, Lemma~\ref{I:l:tayinc}(ii) gives $\exp_r(2z)^2\ge\frac12e^{4000\delta}$. By Lemma~\ref{I:l:tubetw}, on $\cG^\dagger$,
\[\ind_{\mathfrak F_\cA(k)}\le2.01\,e^{-4000\delta}\sum_{i<i_\sharp}\sum_\pm\cQ_{i,\pm}'^2,\qquad\cQ_{i,\pm}'^2:=\cQ_i^2\exp_r(\pm2X_k)^2 .\]
By Lemma~\ref{I:l:tayinc}(iii) ($\zeta=\pm2$), $\cQ_{i,\pm}'^2$ is a twist at scale $k$, a polynomial in the $\chi(P)$, $\deg P\le2^k$, of degree $W\le n/5$ and mass $\le n^Cq^{W/2}$ with $C=7\cdot10^4$; Lemma~\ref{I:l:comp} (with no form) gives $\lvert\EE_D\cQ_{i,\pm}'^2-\Eloc\cQ_{i,\pm}'^2\rvert\le q^{-n/11}$. By Lemma~\ref{I:l:tayinc}(i), $\Eloc\cQ_{i,\pm}'^2\le2e^{4(T_k-T_j)+8}\Eloc\cQ_i^2\le2e^8e^{2.78\delta}\mathfrak M_i$. Summing over $\pm$, $i$ and $k$ (at most $\delta$ values),
\[\PP_D(\mathfrak F_\cA\cap\cG^\dagger)\le8.1\,e^8K_{\mathrm{sc}}\,\delta\,e^{-3963\delta}\,B\frac{e^\gamma}n+4.1\,\delta(16\delta+1)\,q^{-n/11},\]
the exponent being $-4000+2.78+34\le-3963$ ($e^{-4000\delta}$ comes from the indicator, $e^{2.78\delta}$ from $e^{4(T_k-T_j)}$, $e^{34\delta}$ from $\sum_i\mathfrak M_i$); and $\delta\,e^{-3963\delta}\le\delta^{-3}$.
\end{proof}

\subsubsection{Failure of \texorpdfstring{$(\cC)$}{(C)}: fourth moment, twist and optimal slope}\label{I:sss:failC}

\begin{lemma}[Exponent balance {\cite[\lemw~5.9]{P08}}]\label{I:l:balance}
Let $k\in I_{\ell+1}$ and $0\le i<i_\sharp$. For $\psi\in[0,4]$, let
\begin{multline*}
\Upsilon(\psi)=3\log N+\log\vartheta_\ell+(N-T_j)+\Bigl(\frac{\psi^2}4-\psi\Bigr)(T_k-T_j)-(2-\psi)(T_j-m(j))-\psi\,(T_k-m(k))\\-20\psi\,(N-T_k)+(2-\psi)u_*-(2-\psi)\,i+\psi .
\end{multline*}
Then some $\psi=\psi(k,i)\in[0,4]$ satisfies $\Upsilon(\psi)\le-38.9\,(N-T_k)+4$.
\end{lemma}

\begin{idea}
Let $E'=(T_k-T_j)+\bigl((T_k-m(k))-(T_j-m(j))\bigr)+20(N-T_k)+u_*-i$. Then $\Upsilon(\psi)-\psi$ is the quadratic polynomial $3\log N+\log\vartheta_\ell+(N-T_j)-2(T_j-m(j))+2(u_*-i)-\psi E'+\frac{\psi^2}4(T_k-T_j)$. One takes $\psi=0$ if $E'<0$, $\psi=2E'/(T_k-T_j)$ if $0\le E'\le2(T_k-T_j)$, and $\psi=4$ otherwise; in the three cases $\Upsilon(\psi)-\psi\le R:=3\log N+\log\vartheta_\ell+(N-T_j)-(T_k-T_j)-40(N-T_k)-2(T_k-m(k))$ (in the middle case the difference is $-(E'-(T_k-T_j))^2/(T_k-T_j)$). For $k\in I_{\ell+1}$, \eqref{I:e:facts}(f) gives $R\le-38.9(N-T_k)$; for $\ell=0$ it also uses $\frac32\log N\le0.004(N-T_k)$, as $N-T_k\ge\delta_1v\ge495\log N$, with $\delta_1$ the term of the sequence of \S\ref{I:ss:scales}. See \cite[\S5.6]{P08}.
\end{idea}

\begin{proposition}[Failure of $(\cC)$ {\cite[\propw~5.10]{P08}}]\label{I:p:failC}
Let $\mathfrak F_\cC^\flat(k)\subset\mathfrak F_\cC(k)$ be the set of $D$ for which, at the scale $k$, $\cG_k(t)$ holds and $\lvert X_k\rvert\le10^3\delta$. For $t\in\cS_\gamma\cap\cT_n$ and $n\ge n_0(q)$,
\[\PP_D\Bigl(t\in\cW(y)\cap\bigcup_{k\in I_{\ell+1}}\mathfrak F_\cC^\flat(k)\ \text{and}\ \cG^\dagger\Bigr)\le K\,B(\gamma,y)\,\frac{e^\gamma}n\,\delta^{-3}+20\,n^{200}\delta^2q^{-n/12} .\]
\end{proposition}

\begin{proof}
\emph{Step 1: a majorant of the indicator.} Let $k\in I_{\ell+1}$, $0\le i<i_\sharp$, $\psi\in[0,4]$ (chosen in Step~3), $\zeta=(4-\psi)/2\in[0,2]$ and $z_0=a_\gamma(k)-v_i+1$. On $\{\Psi_{2^j}\in I_i\}\cap\{\Psi_{2^k}\le a_\gamma(k)\}$ we have $\Psi_{2^j}\le v_i$ and $X_k<z_0$, so
\[e^{4\Psi_{2^k}}=e^{4\Psi_{2^j}}e^{4X_k}\le e^{4v_i}\,e^{\psi z_0}\,e^{(4-\psi)X_k} .\]
On $\{\lvert X_k\rvert\le10^3\delta\}$, $\lvert\zeta X_k\rvert\le2000\delta\le\varkappa$ and, by Lemma~\ref{I:l:tayinc}(ii), $e^{(4-\psi)X_k}=e^{2\zeta X_k}\le(1-e^{-6\varkappa})^{-2}\exp_r(\zeta X_k)^2$. On $\cW(y)$, $\lvert L(\frac12+it,\chi_D)\rvert^4(e^ynN^{-3/4})^{-4}\ge1$. So, on $\cG^\dagger$, with $\cQ_i'^2:=\cQ_i^2\exp_r(\zeta X_k)^2$ and $L=L(\frac12+it,\chi_D)$,
\[\ind\{t\in\cW\cap\mathfrak F_\cC^\flat(k)\}\le1.01\,\frac{N^3}{e^{4y}n^4}\sum_{i<i_\sharp}e^{4v_i+\psi z_0}\,\ind_{\cG_k(t)}\,\cQ_i'^2\,\lvert L\rvert^4e^{-4\Psi_{2^k}} .\]

\emph{Step 2: expectation.} By Lemma~\ref{I:l:tayinc} (with $\zeta\in[0,2]$), $\cQ_i'^2$ is a twist at scale $k$ with $C_{\cQ'}=7\cdot10^4$ and $K_{\cQ'}\le e^{2.1}K_\cQ^\sharp(k)$, and $\Eloc\cQ_i'^2\le2e^{(4-\psi)^2(T_k-T_j)/4+(4-\psi)^2/2}\Eloc\cQ_i^2$. Proposition~\ref{I:p:fourth}, with~\eqref{I:e:facts}(c), gives
\[\EE_D\bigl[\ind_{\cG_k}\cQ_i'^2\lvert L\rvert^4e^{-4\Psi_{2^k}}\bigr]\le C_0\Bigl(\frac n{2^k}\Bigr)^4e^{2\gamma}\Eloc\cQ_i'^2+q^{-n/12},\qquad C_0\le K_{\mathrm{fm}}(1+\delta)^{10},\]
where\[K_{\mathrm{fm}}=C\,e^{2.1+444+5.5\cdot2^{380}}(q+1)^6e^{2^{10020}}\]depends only on $q$ (no logarithm appears, as $\max\{1,\min\{n,1/s\}/2^k\}=1$ by~\eqref{I:e:facts}(c)).

\emph{Step 3: the exponents.} By~\eqref{I:e:star}, the logarithm of\[\frac{N^3}{e^{4y}n^4}\,e^{4v_i+\psi z_0}\,e^{4N-4T_k}e^{2\gamma}\,e^{(4-\psi)^2(T_k-T_j)/4}\,\Eloc\cQ_i^2\]equals, up to $\log B+\log K_{\mathrm{sc}}+\log(1+i)+(4-\psi)^2/2$,
\[-N+\gamma+\Upsilon(\psi),\]
with $\Upsilon$ as in Lemma~\ref{I:l:balance}. We used $v_i=b_*-i$, $b_*=m(j)+y+u_*-\frac\gamma2$, $z_0=a_\gamma(k)-b_*+i+1=(T_k-T_j)-\bigl((T_k-m(k))-(T_j-m(j))\bigr)-20(N-T_k)-u_*+i+1$ and $T_k=T_j+(T_k-T_j)$. (The coefficients of $y$ and of $N$ cancel; $T_j$ enters through $4T_j-4T_k-T_j=-4(T_k-T_j)-N+(N-T_j)$; the coefficient of $\gamma$ is $-2+2+1$; and $T_k-T_j$ receives $-4+\psi+(4-\psi)^2/4=\psi^2/4-\psi$.) We choose $\psi=\psi(k,i)$ as in Lemma~\ref{I:l:balance}, and obtain
\[\EE_D\bigl[\text{term}(k,i)\bigr]\le K\,(1+\delta)^{10}(1+i)\,B\,\frac{e^\gamma}n\,e^{-38.9(N-T_k)}+n^{200}q^{-n/12},\]
the last term coming from the $q^{-n/12}$ of Proposition~\ref{I:p:fourth}, multiplied by $e^{4v_i+\psi z_0}N^3e^{-4y}n^{-4}\le n^{200}$.

\emph{Step 4: summation.} We have $N-T_k\ge(J_n-k)v\ge\delta_{\ell+1}v$ and $2^{\delta_{\ell+1}}\ge2^{1000}\delta^{800}$, so $e^{-38.9(N-T_k)}\le2^{-38.9(J_n-k)}$ and $\sum_{k\in I_{\ell+1}}e^{-38.9(N-T_k)}\le2\cdot2^{-38.9\delta_{\ell+1}}\le2^{-38899}\delta^{-31120}$. Summing over $i<i_\sharp\le i_*\le16\delta+1$, with $1+i\le16\delta+1$, the factor of $K\,B\,e^\gamma/n$ is\[\sum_{k,i}(1+\delta)^{10}(1+i)\,e^{-38.9(N-T_k)}\le2^{-38899}(1+\delta)^{10}(16\delta+1)^2\,\delta^{-31120}\le\delta^{12}\cdot\delta^{-31120}\le\delta^{-3},\]as $(1+\delta)^{10}(16\delta+1)^2\le256.3\,\delta^{12}$ for $\delta\ge12001$.
\end{proof}

\subsubsection{Failure of \texorpdfstring{$(\cB)$}{(B)}}\label{I:sss:failB}

It remains to bound the failure of the upper barrier $\Psi_{2^k}\le b_\gamma(k)$, $k\in I_{\ell+1}$; we bound it globally. Let $\cB^*_\ell(\gamma)$ be the event: \emph{there are $t\in\cS_\gamma$ (real; with $Z_\gamma(t)\le\kappa_\gamma$ if $\gamma>y$) and $k\in I_{\ell+1}$ such that $\Psi_{2^k}(D;t)>b_\gamma(k)$}. For $\ell=0$, it is the event of Proposition~\ref{I:p:B0}.

\begin{lemma}[Inclusion {\cite[\lemw~5.11]{P08}}]\label{I:l:inclB}
For every $t\in\cS_\gamma$, $\{t\in G_\ell^\gamma\}\cap\mathfrak F_\cB(t)\subset\cB^*_\ell(\gamma)$.
\end{lemma}

\begin{proof}
If $t\in G_\ell^\gamma$ and $\Psi_{2^k}(D;t)>b_\gamma(k)$ for some $k\in I_{\ell+1}$, then, for $\gamma>y$, the elbow $Z_\gamma(t)\le\kappa_\gamma$ holds, as $G_\ell^\gamma\subset\cK_\gamma$ by~\eqref{I:e:Gell}.
\end{proof}

\textbf{Levels $\ell\ge1$: the relaxed tube.} Until Proposition~\ref{I:p:Bell} below, we fix $1\le\ell<\sL$; the base level is $j=J_\ell$, $\delta=\delta_\ell\ge12001$, $i_\sharp=i_*$ and $G_\ell^{\gamma,\sharp}=G_\ell^\gamma$.

\begin{corollary}[Majorant of the relaxed tube {\cite[\corw~5.12]{P08}}]\label{I:c:relaxed}
For $1\le\ell<\sL$, the base level $j=J_\ell$, $0\le i<i_*$ and $\rho\ge0$,
\[\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BW}}\,e^{16\rho}(1+\rho)^3\,\PP\bigl(\mathbb S\in\mathbb T_{I_i}(1.001)\bigr) .\]
If moreover $x_i\ge0$, the clauses (R1$'$) and (R2$'_{\mathrm{lin}}$) hold for $\mathbb T_{I_i}(\rho)$, with $C_{\mathrm{BU}}$ replaced by $C_{\mathrm{BU}}C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3\le C_{\mathrm{BU}}C_{\mathrm{BW}}e^{19\rho}$, the $x_i$ being those of $\rho=1.001$.
\end{corollary}

\begin{proof}
\emph{Class.} $I_i\in\mathfrak W_{J_\ell}$: $\lvert I_i\rvert=1$; $I_i$ meets $]a_*,b_*]$; $b_{I_i}=b_*-i\le b_*$; $a_*>0\ge-4\cV_j$ for $\ell\ge1$; and, if $\gamma>y$, (A7) follows from Lemma~\ref{I:l:slope} ($\Delta_\cV\ge0.044N$). \emph{Comparison.} The clause (BW) of Proposition~\ref{I:p:ballot} gives $\PP(\mathbb S\in\mathbb T_{I_i}(\rho))\le C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3\Pi^+_{I_i}$, and $\Pi^+_{I_i}\le\PP(\mathbb S\in\mathbb T_{I_i}^+)\le\PP(\mathbb S\in\mathbb T_{I_i}(1.001))$, as $\mathbb T_{I_i}^+\subset\mathbb T_{I_i}(1.001)$. \emph{Conclusion.} Apply (BU$'$) at $\rho=1.001$, and $(1+\rho)^3\le e^{3\rho}$.
\end{proof}

\textbf{The relaxed tube and its twist.} Let $\rho_{\max}=1.02\,\delta+4$. For the tube blocks $k_\gamma^\sharp<j'\le J_\ell$, the grids are widened:
\[\Gamma_{j'}^+:=\widetilde\Delta_{j'}^{-1}\ZZ\cap\bigl[-\mathsf A_{j'}-1-2\rho_{\max},\ \mathsf A_{j'}+2\rho_{\max}\bigr] ;\]
the grids of the other blocks are those of \S\ref{I:ss:tube}. For $0\le\rho\le\rho_{\max}$ and an interval $I$, let $\mathbb A^I(\rho)$ be the set of tuples $u=(u_{j'})_{j'\le J_\ell}$ (with $u_{j'}\in\Gamma_{j'}^+$ for the tube blocks) such that
\begin{gather*}a_\gamma(k)-1-\rho<u_{\le k}\le b_\gamma(k)+1+\rho\ \ (k_\gamma^\sharp\le k\le J_\ell),\\a_I-1-\rho\le u_{\le J_\ell}\le b_I+1+\rho,\qquad u_{\le\tilde k_\gamma}\le\kappa_\gamma+\rho\ \text{if}\ \gamma>y\end{gather*}
(the definition of $\mathbb A$ and $\mathbb A^I$ in \S\ref{I:ss:tube}, with the barriers, the window and the elbow widened by $\rho$), and
\[\cQ^2_{I,\rho}:=\sum_{u\in\mathbb A^I(\rho)}\ \prod_{j'\le J_\ell}\mathfrak q_{j',u_{j'}} .\]
The weights are $1$. Let $\cQ^2_I$ be the twist of Theorem~\ref{I:t:twists} (grids $\Gamma_{j'}$, $\rho=0$), that of Lemmas~\ref{I:l:tubetw} and~\ref{I:l:ballotform}; as $\cQ^2_{I,0}$ sums non-negative terms over more tuples, $\cQ^2_{I,0}\ge\cQ^2_I$. For $I=I_i$ we write $\cQ^2_{i,\rho}$. The relaxed tube is $\mathbb T(\rho)=\{a_\gamma(k)-\rho<\Psi_{2^k}\le b_\gamma(k)+\rho\ \ (k_\gamma^\sharp\le k\le J_\ell)\}\cap\{Z_\gamma\le\kappa_\gamma+\rho\ \text{if}\ \gamma>y\}$, and $I(\rho)=[a_I-\rho,b_I+\rho]$.

\textbf{(M1) The relaxed majorant.} \emph{On $\cG^\dagger$, for $t\in\cT_n\cap\cS_\gamma$ and $0\le\rho\le\rho_{\max}$, $\ind\{\mathbb T(\rho),\ \Psi_{2^{J_\ell}}\in I(\rho)\}\le(1+10^{-10})\,\cQ^2_{I,\rho}$.} The proof is that of Lemma~\ref{I:l:tubemaj}, with one change: Lemma~\ref{I:l:cut} is relaxed. If $\Psi_{2^{j'-1}}$ and $\Psi_{2^{j'}}$ lie in $]a_\gamma-\rho,b_\gamma+\rho]$, then $\lvert Y_{j'}\rvert\le(b_\gamma(j')+\rho)-(a_\gamma(j'-1)-\rho)\le\mathsf A_{j'}-2+2\rho$, so $u_{j'}=\lfloor\widetilde\Delta_{j'}Y_{j'}\rfloor/\widetilde\Delta_{j'}\in\Gamma_{j'}^+$. The rounding is at most $10^{-3}$ by~\eqref{I:e:tol} (the finenesses $\widetilde\Delta_{j'}$ do not change), so $u\in\mathbb A^I(\rho)$; the rest is unchanged. Lemma~\ref{I:l:budget} ((T) and the degree budget) holds for $\cQ^2_{I,\rho}$ (widened grids, same finenesses).

\begin{lemma}[Relaxed twist {\cite[\lemw~5.13]{P08}}]\label{I:l:relaxtw}
For $1\le\ell<\sL$, $0\le\rho\le\rho_{\max}$ and $I\in\mathfrak W_{J_\ell}$,
\[\Eloc\cQ^2_{I,\rho}\le C_{\mathrm{rel}}\,C_{\mathrm{BW}}\,e^{16\rho}(1+\rho)^3\,\Eloc\cQ^2_I,\qquad C_{\mathrm{rel}}:=2e^{0.53}e^{16.016}\cdot8.013\cdot(1+2e^{-152})\le e^{19.321} .\]
\end{lemma}

\begin{idea}
It is the proof of Lemma~\ref{I:l:denominator} (that of Lemma~\ref{I:l:ratio} with $p_j\equiv1$), with one change: the rounded model walk satisfies $\{(\lfloor\widetilde\Delta_{j'}\mathbb X_{j'}\rfloor/\widetilde\Delta_{j'})_{j'}\in\mathbb A^I(\rho)\}\subset\{\mathbb S\in\mathbb T_I(\rho+1.001)\}$, as the margins of $\mathbb A^I(\rho)$ are $1+\rho$ (elbow $\kappa_\gamma+\rho$) and the rounding is $\le10^{-3}$. For $p_j\equiv1$, $\sigma_j=0$: no coupling occurs, and the constant of the comparison is $C_{\mathrm{BW}}e^{16.016}\cdot8.013$ ($2.001^3\le8.013$) instead of $e^{232}C_{\mathrm{BW}}$. The central part is bounded by Lemma~\ref{I:l:profile}(ii) with $p=1$ by $e^{0.53}\PP(\mathbb S\in\mathbb T_I(\rho+1.001))$; the outer zones by Lemma~\ref{I:l:deletion} at $\rho+s+1.001$ and Lemma~\ref{I:l:profile}(iii), with a factor $2e^{-152}$; then (BW) at $\rho+1.001$ and $\Pi_I^+\le2\Eloc\cQ^2_I$ (Theorem~\ref{I:t:twists}(d)). See \cite[\S5.8]{P08}.
\end{idea}

By Lemmas~\ref{I:l:relaxtw} and~\ref{I:l:ballotform} (preliminary case $x_i<0$ included), for $0\le i<i_*$ and $0\le\rho\le\rho_{\max}$,
\begin{equation}\label{I:e:starrho}
\Eloc\cQ^2_{i,\rho}\le C_{\mathrm{rel}}C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3\cdot K_{\mathrm{sc}}\,\vartheta_\ell\,(1+i)\,e^{2i}\,B\,e^{\gamma-T_j-2u_*+2(T_j-m(j))} :
\end{equation}
the relaxed form of~\eqref{I:e:star}, whose cost is linear in $\rho$ in the exponent. For the model walk, Corollary~\ref{I:c:relaxed} has the same factor $C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3$.

\textbf{Levels $\ell\ge1$: oscillation in a cell.} For a block $j'$, let $Y'_{j'}(t)=(2^{j'}\log q)^{-1}\partial_tY_{j'}(t)=\sum_{P\in\cD_{j'}}\tilde a_P(t)\chi(P)$, with $\tilde a_P(t)=-\frac{\deg P}{2^{j'}}\lvert P\rvert^{-1/2}\sin(t\deg P\log q)$, so that $\lvert\tilde a_P\rvert\le\lvert P\rvert^{-1/2}$; in the model, $\xi_P$ replaces $\chi(P)$. Let $c_{\mathrm{cell}}>0$ (fixed below Theorem~\ref{I:t:osc}) and $\mathsf h_k=2^{-k}/(c_{\mathrm{cell}}\log q)$. For $a\in\{1,2\}$, the oscillation is
\[\mathrm{osc}_a(t)=\sup_{\lvert t'-t\rvert\le a\mathsf h_k}\ \max_{i'\le k}\bigl\lvert\Psi_{2^{i'}}(t')-\Psi_{2^{i'}}(t)\bigr\rvert .\]
Let $\mathsf k_N=\lceil\log_2N\rceil$. A block $j'\le k$ is \emph{late} if $j'\ge k-\mathsf k_N$, and \emph{early} otherwise. Let
\[\mathfrak O_{j'}=\int_{\lvert t'-t\rvert\le a\mathsf h_k}\lvert\partial_tY_{j'}(t')\rvert\,dt',\qquad O^{\mathrm{late}}_a=\sum_{\text{late}}\mathfrak O_{j'},\qquad O^{\mathrm{early}}_a=\sum_{\text{early}}\mathfrak O_{j'} .\]
For $\ell\ge1$, the late blocks satisfy $j'\ge J_n-\delta-\mathsf k_N\ge0.99J_n$. The late windowed blocks ($j'\le J_\ell$) have $\mathfrak d_{j'}=\min\{j',J_n-j'\}=J_n-j'\in[\delta,\delta+\mathsf k_N]$, $\mathsf A_{j'}=100\,\mathfrak d_{j'}$ and $\widetilde\Delta_{j'}=\mathfrak d_{j'}^{\,4}$ (\S\ref{I:ss:tube}), and $V^\loc_{j'}\in[0.19,0.5]$: Lemma~\ref{I:l:affine} with $k'=j'-1$, $k''=j'$ gives $\lvert V^\loc_{j'}-\frac v2\rvert\le0.3\cdot2^{-(j'-1-\tilde k_\gamma)}\le10^{-6}$, as $j'-1-\tilde k_\gamma\ge0.99J_n-1-(J_n-\lceil J_n/11\rceil)$ (Lemma~\ref{I:l:base}(ii)). As $N_q(m)\le q^m/m$, every block $j'\ge0$ has $\sum_P\tilde a_P^2\le4^{-j'}\sum_mm\le1$ (sum over the degrees $m$ of $\cD_{j'}$) and $\sum_P\lvert a_P\tilde a_P\rvert\le\frac12$ ($j'\ge1$); for $j'\ge6$,
\[\sum_P\tilde a_P^2\le\tfrac38+2^{-j'-2}\le0.38,\qquad V'_{j'}:=\Var Y'^{\loc}_{j'}=\sum_P\frac{\lvert P\rvert}{\lvert P\rvert+1}\tilde a_P^2\le0.38 .\]
The bound $\sum_P\tilde a_P^2\le0.38$ is the Hoeffding constant used below; the late blocks have $j'\ge0.99J_n\ge6$.

Figure~\ref{I:f:cell} shows the cells and the blocks.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
\draw[->] (-2.6,0) -- (11.8,0) node[right] {$t$};
\fill[figbleu!12] (2.0,-0.1) rectangle (4.4,0.1);
\foreach \x in {-0.4,2.0,4.4,6.8,9.2} {\fill[black!70] (\x,0) circle (1.4pt);}
\node[anchor=north] at (2.0,-0.12) {$\tau$};
\node[anchor=north] at (4.4,-0.12) {$\tau^+$};
\fill[figbleu] (3.4,0) circle (1.6pt);
\node[anchor=north,figbleu] at (3.4,-0.12) {$t$};
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (2.0,-0.55) -- (4.4,-0.55);
\node[anchor=north] at (3.2,-0.68) {$\tau^+-\tau\le\mathsf h_k$};
\draw[|-|,thick,figorange!80!black] (-0.6,0.55) -- (4.6,0.55);
\node[anchor=south,figorange!80!black] at (2.0,0.6) {$\mathrm{osc}_1(\tau)$: $\lvert t'-\tau\rvert\le\mathsf h_k$};
\draw[|-|,thick,figvert!60!black] (-1.8,1.25) -- (8.6,1.25);
\node[anchor=south,figvert!50!black] at (3.4,1.3) {$\mathrm{osc}_2(t)$: $\lvert t'-t\rvert\le2\mathsf h_k$};
\node[anchor=west,align=left] at (8.8,0.75) {$\mathrm{osc}_1(\tau)\le2\,\mathrm{osc}_2(t)$};
\node at (4.6,-1.45) {(a)};
\begin{scope}[shift={(0.6,-5.6)}]
\draw[->] (-0.5,0) -- (11.0,0) node[right] {$j'$};
\fill[figgris] (-0.20,0) rectangle (0.20,0.009);
\fill[figgris] (0.42,0) rectangle (0.82,0.013);
\fill[figgris] (1.04,0) rectangle (1.44,0.019);
\fill[figgris] (1.66,0) rectangle (2.06,0.027);
\fill[figgris] (2.28,0) rectangle (2.68,0.037);
\fill[figgris] (2.90,0) rectangle (3.30,0.053);
\fill[figgris] (3.52,0) rectangle (3.92,0.075);
\fill[figgris] (4.14,0) rectangle (4.54,0.106);
\fill[figgris] (4.76,0) rectangle (5.16,0.150);
\fill[figgris] (5.38,0) rectangle (5.78,0.212);
\fill[figbleu] (6.00,0) rectangle (6.40,0.300);
\fill[figbleu] (6.62,0) rectangle (7.02,0.424);
\fill[figbleu] (7.24,0) rectangle (7.64,0.600);
\fill[figbleuclair] (7.86,0) rectangle (8.26,0.849);
\fill[figbleuclair] (8.48,0) rectangle (8.88,1.200);
\fill[figbleuclair] (9.10,0) rectangle (9.50,1.697);
\fill[figbleuclair] (9.72,0) rectangle (10.12,2.400);
\draw (0.00,0.08) -- (0.00,-0.08) node[below] {$0$};
\draw (6.20,0.08) -- (6.20,-0.08) node[below] {$k-\mathsf k_N$};
\draw (7.44,0.08) -- (7.44,-0.08) node[below] {$J_\ell$};
\draw (9.92,0.08) -- (9.92,-0.08) node[below] {$k$};
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.2,0.55) -- (5.78,0.55);
\node[anchor=south,align=center] at (2.79,0.7) {early blocks\\$O^{\mathrm{early}}_a\le\frac14$ outside $\cE_{\mathrm{osc}}$};
\draw[decorate,decoration={brace,amplitude=4pt}] (6.00,0.85) -- (7.64,0.85);
\node[anchor=south] at (6.82,1.0) {windowed};
\draw[decorate,decoration={brace,amplitude=4pt}] (7.86,2.6) -- (10.12,2.6);
\node[anchor=south] at (8.99,2.75) {non-windowed};
\draw[decorate,decoration={brace,amplitude=4pt}] (6.00,3.3) -- (10.12,3.3);
\node[anchor=south] at (8.06,3.45) {late blocks: $O^{\mathrm{late}}_a$};
\node[anchor=west] at (-0.3,2.3) {heights: the weights $2^{(j'-k)/2}$};
\node at (5.0,-1.0) {(b)};
\end{scope}
\end{tikzpicture}
\caption{Oscillation in a cell (Theorem~\ref{I:t:osc} and the proof of Proposition~\ref{I:p:Bell}), schematically. (a) A point $t$ lies in the cell $[\tau,\tau^+[$ of a node $\tau\in\cT^{\mathrm{cell}}_k$, with $\tau^+-\tau\le\mathsf h_k$; as $[\tau-\mathsf h_k,\tau+\mathsf h_k]\subset[t-2\mathsf h_k,t+2\mathsf h_k]$, $\mathrm{osc}_1(\tau)\le2\,\mathrm{osc}_2(t)$. (b) The blocks $j'\le k$, with the weights $2^{(j'-k)/2}$ of the proof of Theorem~\ref{I:t:osc}, whose sum is at most $3.4142$. Outside $\cE_{\mathrm{osc}}$, the early blocks ($j'<k-\mathsf k_N$, grey) carry at most $\frac14$ of oscillation (Theorem~\ref{I:t:osc}(iii)). The late blocks are controlled by their moments (Theorem~\ref{I:t:osc}(ii)): the late windowed blocks ($j'\le J_\ell$, dark; drawn in the case $k-\mathsf k_N\le J_\ell$, otherwise every late block is non-windowed) by Lemmas~\ref{I:l:LLtilt}--\ref{I:l:shift}, the other late blocks (light) by Step~4 of its proof (Hoeffding's inequality, under the tilt by the Taylor square if $\zeta\ne0$).}
\label{I:f:cell}
\end{figure}

\begin{theorem}[Oscillation in a cell {\cite[\thmw~5.14]{P08}}]\label{I:t:osc}
Let $1\le\ell<\sL$, $r_{\max}=\delta_\ell$, $k\in I_{\ell+1}$, $t\in\cS_\gamma\cap\cT_n$, $I=I_i$ ($0\le i<i_*$), $0\le\rho\le r_{\max}+2$, $1\le r\le r_{\max}$, $a\in\{1,2\}$, $\zeta\in[-2,2]$, $\varkappa=2100\delta$, $r_T=2\lceil4\varkappa\rceil$, and $\mathfrak T=\cQ^2_{I,\rho}(t)\exp_{r_T}(\zeta X_k(t))^2$ (the Taylor square of Lemma~\ref{I:l:tayinc}; $\zeta=0$ gives $\mathfrak T=\cQ^2_{I,\rho}(t)$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\mathrm{osc}_a(t)\le O^{\mathrm{late}}_a(t)+O^{\mathrm{early}}_a(t)$ everywhere;
\item there is a polynomial $\mathfrak P_{a,r}\ge(O^{\mathrm{late}}_a)^{2r}$ in the $\chi(P)$ (everywhere) such that
\[\Eloc\bigl[\mathfrak T\,\mathfrak P_{a,r}\bigr]\le\Bigl(\frac{C'_{\mathrm{osc}}a^2r}{c_{\mathrm{cell}}^2}\Bigr)^r\,C_{\mathrm{late}}\,C_{\mathrm{BW}}\,e^{16\rho}(1+\rho)^3\,\Eloc\bigl[\cQ^2_I\exp_{r_T}(\zeta X_k)^2\bigr],\]with $C'_{\mathrm{osc}}=139.9$ and $C_{\mathrm{late}}=e^{37.10}$,
and the same bound holds for $\EE_D[\mathfrak T\,\mathfrak P_{a,r}]$, up to an additive term $q^{-n/12}n^C$;
\item with $c_{\mathrm{cell}}^2:=\frac{16}9C'_{\mathrm{osc}}e^{48}=248.7\,e^{48}$, $\PP_D\bigl(O^{\mathrm{early}}_a(t)>\frac14\bigr)\le e^{-300N}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: (i) and the majorant polynomial.} We have $\lvert\Psi_{2^{i'}}(t')-\Psi_{2^{i'}}(t)\rvert\le\sum_{j'\le i'}\lvert Y_{j'}(t')-Y_{j'}(t)\rvert\le\sum_{j'\le k}\mathfrak O_{j'}$: the supremum of the derivative is absorbed by the integral over the symmetric interval; this is (i). With the weights $\omega_{j'}=2^{(j'-k)/2}$, Hölder's inequality gives $(\sum\mathfrak O_{j'})^{2r}\le(\sum\omega)^{2r-1}\sum\omega_{j'}^{1-2r}\mathfrak O_{j'}^{2r}$, and $\mathfrak O_{j'}^{2r}\le(2^{j'}\log q)^{2r}(2a\mathsf h_k)^{2r-1}\int Y'_{j'}(t')^{2r}dt'$. Let
\[\mathfrak P_{a,r}=\Bigl(\sum_{\text{late}}\omega\Bigr)^{2r-1}\sum_{\text{late}}\omega_{j'}^{1-2r}(2^{j'}\log q)^{2r}(2a\mathsf h_k)^{2r-1}\int_{\lvert t'-t\rvert\le a\mathsf h_k}Y'_{j'}(t')^{2r}dt'\ \ge\ (O^{\mathrm{late}}_a)^{2r} :\]
it is a non-negative polynomial in the $\chi(P)$, of degree $\le2r\,2^k$. \emph{Transfer.} At fixed $t'$, $\mathfrak T\,Y'_{j'}(t')^{2r}$ is a polynomial in the $\chi(P)$, $\deg P\le2^k$, of weight $\le n/5+2r2^k\le\frac25n$, as $2r2^k/n\le2\delta\,2^{-\delta_{\ell+1}}\le2^{-11826}$; its mass is $\le n^Cq^{W/2}$ (for $Y'_{j'}$, $\sum_P\lvert\tilde a_P\rvert\le3q^{2^{j'}/2}$, and $9^r\le9^{2N}$). Lemma~\ref{I:l:comp} applies at fixed $t'$, and we integrate in $t'$ (Fubini): $\EE_D$ and $\Eloc$ differ by at most $q^{-n/12}n^C$. \emph{Mean per block.} $\Eloc[\mathfrak T\mathfrak O_{j'}^{2r}]\le(2a2^{j'-k}/c_{\mathrm{cell}})^{2r}\sup_{t'}\Eloc[\mathfrak T\,Y'_{j'}(t')^{2r}]$. If $\sup_{t'}\Eloc[\mathfrak T\,Y'_{j'}(t')^{2r}]\le\mathfrak K\cdot(3r)^r$ for every late block $j'$, then, as $\omega_{j'}^{1-2r}\omega_{j'}^{4r}=\omega_{j'}^{1+2r}\le\omega_{j'}$,
\begin{gather*}\Eloc[\mathfrak T\,\mathfrak P_{a,r}]\le\Bigl(\sum\omega\Bigr)^{2r}\Bigl(\frac{4a^2}{c_{\mathrm{cell}}^2}\Bigr)^r(3r)^r\,\mathfrak K,\\\sum_{i'\ge0}2^{-i'/2}=3.4142,\qquad C'_{\mathrm{osc}}=3.4142^2\cdot4\cdot3=139.9 .\end{gather*}
It remains to establish $\mathfrak K=C_{\mathrm{late}}C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3\Eloc[\cQ^2_I\exp_{r_T}(\zeta X_k)^2]$: this is done in Steps~3--6.

\emph{Step 2: early blocks; proof of (iii).} By Hoeffding's inequality \cite{Hoe63}, $\sum_P\tilde a_P^2\le1$ gives $\Eloc Y'^{2p}_{j'}\le2p!\,2^p$. For $j'<k-\mathsf k_N$, $\omega_{j'}\le2^{-\mathsf k_N/2}$ and $\sum_{\text{early}}\omega\le3.4142\cdot2^{-\mathsf k_N/2}$; the reduction of Step~1 (with $\omega_{j'}^{1+2p}\le\omega_{j'}2^{-p\mathsf k_N}$) gives $\Eloc(O^{\mathrm{early}}_a)^{2p}\le2\bigl(11.66\cdot4a^2\cdot2\cdot p\cdot2^{-2\mathsf k_N}/c_{\mathrm{cell}}^2\bigr)^p$. We take $p=\lceil7N\rceil$. As $2^{\mathsf k_N}\ge N$, Markov's inequality at order $2p$ and threshold $\frac14$ gives, for $a\le2$,
\[\Ploc\bigl(O^{\mathrm{early}}_a>\tfrac14\bigr)\le2\Bigl(\frac{16\cdot11.66\cdot32\,(7+1/N)}{N\,c_{\mathrm{cell}}^2}\Bigr)^{7N}\le e^{-605N} ;\]
indeed $\log41790-\log N-\log c_{\mathrm{cell}}^2\le10.65-43.66-53.51\le-86.5$. The polynomial majorant has degree $2p\,2^{k-\mathsf k_N}\le15\cdot2^k\le n2^{-11837}$; Lemma~\ref{I:l:comp} (with the twist $1$) adds $q^{-n/12}n^C$, multiplied by $16^p\le n^{20}$. So $\PP_D(O^{\mathrm{early}}_a(t)>\frac14)\le e^{-605N}+n^{20+C}q^{-n/12}\le e^{-300N}$ for $n\ge n_0(q)$. \emph{Union.} Let $\cE_{\mathrm{osc}}=\{\exists t\in\cT_n,\ \exists k\in I_{\ell+1},\ \exists a\in\{1,2\}:\ O^{\mathrm{early}}_a(t)>\frac14\}$. There are at most $4n\cdot\delta\cdot2$ triples, so $\PP_D(\cE_{\mathrm{osc}})\le8n\delta\,e^{-300N}\le n^{-4}B$, as $B\ge e^{-0.1225N}$ by~\eqref{I:e:facts}(e). The blocks whose window is far (the blocks $j'\le k_\gamma^\sharp$, or with a low value of $\mathfrak d_{j'}$) are all early: no relative estimate is needed for them.

\emph{Step 3: the common factor.} $\cQ^2_{I,\rho}=\sum_u\prod_{j'}\mathfrak q_{j',u_{j'}}$ has weights $1$; in the model the blocks are independent; $\exp_{r_T}(\zeta X_k)^2$ depends only on the blocks of $]J_\ell,k]$, and $\cQ^2_{I,\rho}$ only on the blocks $\le J_\ell$. So, for a late block $j'$ and a function $\phi$ of the block $j'$ alone: if $j'>J_\ell$, $\Eloc[\mathfrak T\,Y'^{2r}_{j'}]=\Eloc\cQ^2_{I,\rho}\cdot\Eloc[\exp_{r_T}(\zeta X_k)^2Y'^{2r}_{j'}]$; if $j'\le J_\ell$, $\Eloc[\mathfrak T\,Y'^{2r}_{j'}]=\Eloc[\cQ^2_{I,\rho}Y'^{2r}_{j'}]\cdot\Eloc\exp_{r_T}(\zeta X_k)^2$ and $\Eloc[\cQ^2_{I,\rho}\phi]=\sum_u\prod_{j''\ne j'}\mathsf E_{j''}(u_{j''})\cdot\Eloc[\mathfrak q_{j',u_{j'}}\phi]$.

\emph{Step 4: late blocks without window, $j'\in\,]J_\ell,k]$.} If $\zeta=0$, Hoeffding's inequality with $\sum_P\tilde a_P^2\le0.38$ gives $\Eloc Y'^{2r}_{j'}\le2r!\,(0.76)^r\le(3r)^r$. Otherwise, write $X=X_k$ and follow Lemma~\ref{I:l:tayinc} ($16\zeta^2(\frac12(T_k-T_j)+1)\le\varkappa$). \emph{Splitting:} $\exp_{r_T}(\zeta X)^2\le(1+e^{-6\varkappa})^2e^{2\zeta X}$ on $\{\lvert\zeta X\rvert\le\varkappa\}$, and $\exp_{r_T}(\zeta X)^2\le e^{2\lvert\zeta X\rvert}\le e^{-2\varkappa}e^{4\lvert\zeta X\rvert}$ elsewhere. \emph{Tail term:} by Cauchy--Schwarz, $e^{-2\varkappa}\Eloc[e^{4\lvert\zeta X\rvert}Y'^{2r}_{j'}]\le e^{-2\varkappa}(\Eloc e^{8\lvert\zeta X\rvert})^{1/2}(\Eloc Y'^{4r}_{j'})^{1/2}\le e^{-2\varkappa}\sqrt2e^\varkappa\cdot\sqrt2(1.52r)^r\le2e^{-\varkappa}(1.52r)^r\,\Eloc e^{2\zeta X}$, as $\Eloc e^{2\zeta X}\ge1$. \emph{Main term:} $\Eloc[e^{2\zeta X}Y'^{2r}_{j'}]=\Eloc e^{2\zeta X}\cdot\tilde\EE_\zeta Y'^{2r}_{j'}$, where $\tilde\EE_\zeta$ is the product tilt by $e^{2\zeta X}$: the $\xi_P$ of the block $j'$ remain independent and bounded, $\lvert\tilde\EE_\zeta\xi_P\rvert\le1.01\cdot2\lvert\zeta\rvert\lvert a_P\rvert$, hence $\lvert\tilde\EE_\zeta Y'_{j'}\rvert\le2.02\lvert\zeta\rvert\sum_P\lvert a_P\tilde a_P\rvert\le2.02$, and Hoeffding's inequality (constant $0.38$) gives $\tilde\EE_\zeta Y'^{2r}_{j'}\le2^{2r-1}\bigl(2.02^{2r}+2r!\,(0.76)^r\bigr)\le e^{1.44}(3r)^r$. \emph{Denominator:} $\Eloc\exp_{r_T}(\zeta X)^2\ge(1-e^{-6\varkappa})^2(1-2e^{-\varkappa})\Eloc e^{2\zeta X}$ (Lemma~\ref{I:l:tayinc}). \emph{Conclusion:} $\Eloc[\exp_{r_T}(\zeta X)^2Y'^{2r}_{j'}]\le1.01\,e^{1.44}(3r)^r\,\Eloc\exp_{r_T}(\zeta X)^2$; then Lemma~\ref{I:l:relaxtw} bounds $\Eloc\cQ^2_{I,\rho}$.
\end{proof}

\begin{lemma}[Local law of a late block under tilting {\cite[\lemw~5.15]{P08}}]\label{I:l:LLtilt}
Let $j'$ be a late windowed block, $m=\underline m_{j'}$, $V=V^\loc_{j'}$, $\Delta=\widetilde\Delta_{j'}$, $Y=Y^\loc_{j'}(t)$, $Y'=Y'^{\loc}_{j'}(t')$ and $\sigma\in\RR$ with $\lvert\sigma\rvert\le q^{m/16}$. Let $\tilde\PP_\sigma$ be the product law tilted by $e^{\sigma Y'}$, $\bar Y_\sigma=\tilde\EE_\sigma Y$, $\tilde V_\sigma$ the variance of $Y$ under $\tilde\PP_\sigma$, and $c_{YY'}=\mathrm{Cov}(Y,Y')=\sum_P\frac{\lvert P\rvert}{\lvert P\rvert+1}a_P\tilde a_P$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\lvert\bar Y_\sigma-\sigma c_{YY'}\rvert\le\lvert\sigma\rvert^3q^{-m}$ and $\lvert\tilde V_\sigma-V\rvert\le\sigma^2q^{-m}$;
\item for $\lvert u-\bar Y_\sigma\rvert\le\mathsf U_0(j')/2$,
\[\bigl\lvert\tilde\EE_\sigma G_\Delta(Y-u)^2-\EE G_\Delta(\mathcal N(\bar Y_\sigma,\tilde V_\sigma)-u)^2\bigr\rvert\le q^{-m/20}\,\EE G_\Delta(\mathcal N(\bar Y_\sigma,\tilde V_\sigma)-u)^2 ;\]
\item the comparison $\lvert\EE F_\Delta(Y-u)^2-\EE G_\Delta(Y-u)^2\rvert\le4e^{-\Delta^{200}}$ of the proof of Lemma~\ref{I:l:profile} holds under $\tilde\PP_\sigma$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Ratio per window {\cite[\lemw~5.16]{P08}}]\label{I:l:ratiowin}
Let $j'$ be a late windowed block, $V=V^\loc_{j'}$, $V'=V'_{j'}$ and $V'_\perp=V'-c_{YY'}^2/V$. For $u\in\Gamma_{j'}^+$ and $\lvert\sigma\rvert\le\sqrt{2\delta}$,
\[\Eloc\bigl[\mathfrak q_{j',u}e^{\sigma Y'_{j'}}\bigr]\le(1+4\varepsilon^{\mathrm{pf}}_{j'})\exp\Bigl(\frac{\sigma^2V'_\perp}2+\sigma\frac{c_{YY'}}Vu+10^{-6}\Bigr)\Eloc\bigl[\mathfrak q_{j',u}\bigr] .\]
\end{lemma}

\begin{lemma}[Window shift {\cite[\lemw~5.17]{P08}}]\label{I:l:shift}
Let $j'$ be a late windowed block, $V=V^\loc_{j'}$, $\mathsf z\in\RR$ with $\lvert\mathsf z\rvert V\le0.62\sqrt\delta$, and $\mathsf z'=(V\widetilde\Delta_{j'})^{-1}\lfloor\mathsf z V\widetilde\Delta_{j'}\rfloor$. For $\rho\ge0$ with $\rho+\lvert\mathsf z'\rvert V\le\rho_{\max}$,
\[\sum_{u\in\mathbb A^I(\rho)}e^{\mathsf z u_{j'}}\prod_{j''}\mathsf E_{j''}(u_{j''})\le(1+3\varepsilon^{\mathrm{pf}}_{j'})\,e^{\mathsf z^2V/2+10^{-6}}\,\Eloc\cQ^2_{I,\rho+\lvert\mathsf z'\rvert V} .\]
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:LLtilt}--\ref{I:l:shift}]
Under $\tilde\PP_\sigma$, $\xi_P=\pm1$ with probabilities $\frac{x_P}2e^{\pm s_P}/D_P$ and $\xi_P=0$ with probability $(1-x_P)/D_P$, where $x_P=\frac{\lvert P\rvert}{\lvert P\rvert+1}$, $s_P=\sigma\tilde a_P$, $\lvert s_P\rvert\le q^{-7m/16}$ and $D_P=1-x_P+x_P\cosh s_P$; (a) follows from $\lvert x\sinh s/D-xs\rvert\le\lvert s\rvert^3/3$ and $\sum_{\deg P\ge m}\lvert P\rvert^{-2}\le2q^{-m}/m$. (b) repeats the proof of Lemma~\ref{I:l:locallaw}, with four changes: the modulus bound $\lvert\tilde\phi(\theta)\rvert\le e^{-0.43V\theta^2}$, a Gaussian approximation error $\le q^{-15m/16}(m\log q)^2$, the tails, and the main term $\ge e^{-(\lvert u-\bar Y_\sigma\rvert+1)^2/(2\tilde V_\sigma)}/(4\sqrt{2\pi\tilde V_\sigma}\,\Delta)$, whose exponent is $\le0.07\,m\log q$; the ratio is $\le q^{-m/20}$ by Lemma~\ref{I:l:head}(i). (c) $Y$ is sub-Gaussian around $\bar Y_\sigma$ under $\tilde\PP_\sigma$, with constant $1.1V$. For Lemma~\ref{I:l:ratiowin}, $\Eloc[\mathfrak qe^{\sigma Y'}]=\Eloc e^{\sigma Y'}\cdot\tilde\EE_\sigma\mathfrak q$; the numerator is bounded by Lemma~\ref{I:l:LLtilt}(b), (c) and Lemma~\ref{I:l:profile}(ii) with $p=1$, the denominator by Lemma~\ref{I:l:profile}(i), and the ratio of the Gaussian densities is $\exp(\sigma\frac{c_{YY'}}Vx-\frac{\sigma^2c_{YY'}^2}{2V}+\text{error})$ by (a). For Lemma~\ref{I:l:shift}, the Gaussian identity $e^{\mathsf z x}e^{-x^2/(2V)}=e^{\mathsf z^2V/2}e^{-(x-\mathsf zV)^2/(2V)}$, Lemma~\ref{I:l:profile}(ii) at $u$ and~(i) at $u-\mathsf z'V$ (a central point of the grid, as $\mathsf z'V\in\widetilde\Delta_{j'}^{-1}\ZZ$), and the injective change of variable $u\mapsto u-\mathsf z'V\,e_{j'}$, which maps $\mathbb A^I(\rho)$ into $\mathbb A^I(\rho+\lvert\mathsf z'\rvert V)$ (the elbow $\tilde k_\gamma<j'$ is not touched). See \cite[\S5.9.6--5.9.7]{P08}.
\end{idea}

\begin{proof}[End of the proof of Theorem~\ref{I:t:osc}]
\emph{Step 5: every window of a late windowed block is central.} We have $\mathsf U_1(j')=\min\{\mathsf U_0(j'),\sqrt{\widetilde\Delta_{j'}}V^\loc_{j'}\}\ge0.19\,\mathfrak d_{j'}^{\,2}$, as $\sqrt{\widetilde\Delta_{j'}}V^\loc_{j'}=\mathfrak d_{j'}^{\,2}V^\loc_{j'}$ and $\mathsf U_0(j')\ge\sqrt{0.19\,\underline m_{j'}\log q/2}$ is astronomical. Moreover $0.19\,\mathfrak d_{j'}^{\,2}\ge103\,\mathfrak d_{j'}\ge\mathsf A_{j'}+2\rho_{\max}+1+\sqrt{2\delta}$ for $\mathfrak d_{j'}\ge\delta\ge11841$. Every $u\in\Gamma^+_{j'}$, and every $u$ shifted by $\lvert\sigma c_{YY'}\rvert\le0.62\sqrt\delta$, is therefore in the central zone of Lemma~\ref{I:l:profile}.

\emph{Step 6: assembly for a late windowed block.} By Step~3, Lemma~\ref{I:l:ratiowin}, Lemma~\ref{I:l:shift} with $\mathsf z=\sigma c_{YY'}/V$ ($\lvert\sigma c_{YY'}\rvert\le0.62\sqrt\delta$), and Lemma~\ref{I:l:relaxtw},
\begin{multline*}\Eloc\bigl[\cQ^2_{I,\rho}e^{\sigma Y'_{j'}}\bigr]\le(1+8\varepsilon^{\mathrm{pf}}_{j'})e^{\frac{\sigma^2}2(V'_\perp+c_{YY'}^2/V)+2\cdot10^{-6}}\\\times C_{\mathrm{rel}}C_{\mathrm{BW}}\,e^{16(\rho+\lvert\sigma c_{YY'}\rvert+\widetilde\Delta_{j'}^{-1})}\bigl(1+\rho+\lvert\sigma c_{YY'}\rvert+\widetilde\Delta_{j'}^{-1}\bigr)^3\,\Eloc\cQ^2_I .\end{multline*}
Here $V'_\perp+c_{YY'}^2/V=V'\le0.38$ and $\lvert c_{YY'}\rvert\le\sqrt{VV'}\le0.436$. We take $\sigma=\sqrt{2r}$ ($\le\sqrt{2\delta}$), and use $Y'^{2r}\le(2r)!\,\sigma^{-2r}(e^{\sigma Y'}+e^{-\sigma Y'})$ and $(1+\rho+x)^3\le(1+\rho)^3(1+x)^3$:
\[\Eloc\bigl[\cQ^2_{I,\rho}Y'^{2r}_{j'}\bigr]\le C_{\mathrm{wb}}\,C_{\mathrm{BW}}\,(3r)^re^{16\rho}(1+\rho)^3\,\Eloc\cQ^2_I,\qquad C_{\mathrm{wb}}=e^{37.10},\]
where $\log C_{\mathrm{wb}}=\log2+\log(1+10^{-6})+\log C_{\mathrm{rel}}+\max_{r\ge1}\bigl[\log\bigl((2r)!(2r)^{-r}e^{0.38r}e^{16\cdot0.4359\sqrt{2r}}(1+0.4359\sqrt{2r}+0.01)^3\bigr)-r\log(3r)\bigr]+0.01$; the maximum is $17.08$, attained at $r=7$, so $\log C_{\mathrm{wb}}=37.098$.

With Steps~3 and~4, $\sup_{t'}\Eloc[\mathfrak T\,Y'_{j'}(t')^{2r}]\le\mathfrak K\,(3r)^r$ for every late block, with $\mathfrak K=C_{\mathrm{late}}C_{\mathrm{BW}}e^{16\rho}(1+\rho)^3\Eloc[\cQ^2_I\exp_{r_T}(\zeta X_k)^2]$ and $C_{\mathrm{late}}:=\max\{C_{\mathrm{wb}},\ 1.01\,e^{1.44}C_{\mathrm{rel}}\}=e^{37.10}$. With Step~1, Theorem~\ref{I:t:osc} is proved.
\end{proof}

\textbf{Levels $\ell\ge1$: the upper barrier.} Let $r_{\max}=\delta_\ell$ (the bound for the Markov orders and the oscillation classes; this choice keeps $\rho\le r_{\max}+2$ and $r\le r_{\max}$, so that the late windows stay central) and $c_{\mathrm{cell}}^2=\frac{16}9C'_{\mathrm{osc}}e^{48}=248.7\,e^{48}$, so $\log c_{\mathrm{cell}}\le26.759$. For $k\in I_{\ell+1}$, the step of $\cT_n$ is much smaller than $\mathsf h_k$ ($J_n-k\ge11841$); we choose a set of nodes $\cT^{\mathrm{cell}}_k\subset\cS_\gamma\cap\cT_n$ such that every $t\in\cS_\gamma\cap\cT_n$ belongs to the cell $[\tau,\tau^+[$ of a node $\tau$ ($\tau^+$ the next node, $\tau^+-\tau\le\mathsf h_k$), with $\lvert\cT^{\mathrm{cell}}_k\rvert\le2c_{\mathrm{cell}}\cdot40\log q\cdot e^{T_k-\gamma}$: this is the count of Lemma~\ref{I:l:nodeslate} with the step replaced by $\mathsf h_k$. We have $T_k\ge\gamma+1.69$ ($k>J_\ell\ge\tilde k_\gamma$), so $e^{T_k-\gamma}>1$. Let $\cB^\sharp_\ell(\gamma)$ be the event: \emph{there are $t\in\cS_\gamma\cap\cT_n\cap G_\ell^\gamma$ and $k\in I_{\ell+1}$ such that $\Psi_{2^k}(D;t)>b_\gamma(k)$.}

Figure~\ref{I:f:split} summarises the proof of Proposition~\ref{I:p:Bell} below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\scriptsize,
  boite/.style={draw=black!60,rounded corners=2pt,align=center,inner sep=3pt},
  borne/.style={align=center,inner sep=2pt}]
\node[boite,fill=figbleu!8,minimum width=13.8cm] (top) at (0,0) {$t\in\cS_\gamma\cap\cT_n\cap G_\ell^\gamma$, $k\in I_{\ell+1}$, $\Psi_{2^k}(t)>b_\gamma(k)$\\ node $\tau\in\cT^{\mathrm{cell}}_k$ with $t\in[\tau,\tau^+[$\,; window $I_i\ni\Psi_{2^{J_\ell}}(t)$};
\node[boite,minimum width=3.3cm,minimum height=1.15cm] (e) at (-5.25,-1.9) {early oscillation\\$O^{\mathrm{early}}_a>\frac14$\\$\cE_{\mathrm{osc}}$};
\node[boite,minimum width=3.3cm,minimum height=1.15cm] (a) at (-1.75,-1.9) {failure of $(\cA)$\\$\lvert X_k\rvert>10^3\delta$\\$\widehat{\mathfrak F}_\cA$};
\node[boite,fill=figorange!8,minimum width=3.3cm,minimum height=1.15cm] (b) at (1.75,-1.9) {case B\\$\mathrm{osc}_2(t)>\delta_\ell/2$\\Markov of order $2\delta_\ell$};
\node[boite,fill=figvert!8,minimum width=3.3cm,minimum height=1.15cm] (c) at (5.25,-1.9) {case A, class $o\ge0$\\$o=\lfloor\mathrm{osc}_1(\tau)\rfloor\le\delta_\ell$\\$\tau\in\mathbb T(o+1)$, $\zeta=\psi/2$};
\foreach \n in {e,a,b,c} {\draw[->,black!60] (top.south -| \n.north) -- (\n.north);}
\node[borne] (be) at (-5.25,-3.45) {$n^{-4}B$};
\node[borne] (ba) at (-1.75,-3.45) {$10^{-10^7}C_GK_{\mathrm{sc}}\,(\ast)+n^{-5}$};
\node[borne] (bb) at (1.75,-3.45) {$6.96\,C_GK_{\mathrm{sc}}\,e^{-\mathrm{mg}(\delta_\ell)}\,(\ast)$\\$+\,n^{-5}$};
\node[borne] (bc) at (5.25,-3.45) {$c_{\mathrm{cell}}K_\Sigma\cdot0.082\,e^8K_{\mathrm{sc}}\log q$\\$\times(\ast)+n^{-5}$};
\foreach \n in {e,a,b,c} {\draw[black!40] (\n.south) -- (b\n.north);}
\node[boite,fill=figbleu!8,minimum width=13.8cm] (bot) at (0,-5.0) {$\PP_D\bigl(\cB^\sharp_\ell(\gamma)\cap\cG^\dagger\bigr)\le K_{\mathrm B}\,(\ast)+n^{-3}B$,\qquad$(\ast)=\delta_\ell^2\,(0.693\,\delta_{\ell+1})^{-1999}\,B$};
\foreach \n in {be,ba,bb,bc} {\draw[->,black!60] (\n.south) -- (bot.north -| \n.south);}
\end{tikzpicture}
\caption{The proof of Proposition~\ref{I:p:Bell}. A point of $G_\ell^\gamma$ above the barrier at a scale $k\in I_{\ell+1}$ falls, on $\cG^\dagger$, in one of four events; each is bounded in the proof, with $B=B(\gamma,y)$. Case~B is bounded at the point $t$, by Theorem~\ref{I:t:osc}(ii) with $\rho=0$ and $\zeta=0$. Case~A is bounded at the node $\tau$, in the relaxed tube $\mathbb T(o+1)$ and with the Taylor square of slope $\zeta$, by Theorem~\ref{I:t:osc}(ii) and Lemma~\ref{I:l:relaxtw}, then summed over the classes $o\ge0$ with the weights $w_o$ ($K_\Sigma=\sum_ow_o\le e^{152.41}$). The constant $K_{\mathrm B}$ does not depend on $N$.}
\label{I:f:split}
\end{figure}

\begin{proposition}[Upper barrier at the levels $\ell\ge1$ {\cite[\propw~5.18]{P08}}]\label{I:p:Bell}
For $n\ge n_0(q)$, $y_0(q)\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$ and $1\le\ell<\sL$,
\[\PP_D\bigl(\cB^\sharp_\ell(\gamma)\cap\cG^\dagger\bigr)\le K_{\mathrm B}\,\delta_\ell^2\,(0.693\,\delta_{\ell+1})^{-1999}\,B(\gamma,y)+n^{-3}B(\gamma,y),\]
with $K_{\mathrm B}:=e^{179.17}\cdot0.082\,e^8K_{\mathrm{sc}}\log q+6.96\,C_GK_{\mathrm{sc}}$, \emph{independent of $N$}. Moreover $\PP_D((\cG^\dagger)^{\mathrm c})\le n^{-3}$ (Lemma~\ref{I:l:tubetw}), and $n^{-3}\le B\,\delta_\ell^{-3}$.
\end{proposition}

\begin{proof}
\emph{Inclusion.} Let $t\in\cS_\gamma\cap\cT_n\cap G_\ell^\gamma$ and $k\in I_{\ell+1}$ with $\Psi_{2^k}(t)>b_\gamma(k)$. Let $\tau\in\cT^{\mathrm{cell}}_k$ be the node whose cell contains $t$, and $i$ the index of the window $I_i\ni\Psi_{2^{J_\ell}}(t)$ ($0\le i<i_*$). As $[\tau-\mathsf h_k,\tau+\mathsf h_k]\subset[t-2\mathsf h_k,t+2\mathsf h_k]$, $\mathrm{osc}_1(\tau)\le2\,\mathrm{osc}_2(t)$.
\begin{itemize}[leftmargin=1.5em]
\item If $\mathrm{osc}_2(t)>\delta_\ell/2$: this is the event $\cB^{\sharp B}$ (at the point $t$).
\item Otherwise $o:=\lfloor\mathrm{osc}_1(\tau)\rfloor\le\delta_\ell=r_{\max}$. As $\lvert\Psi_{2^{i'}}(t)-\Psi_{2^{i'}}(\tau)\rvert\le\mathrm{osc}_1(\tau)<o+1$ for $i'\le k$: $\tau\in\mathbb T(o+1)$ (elbow included), $\Psi_{2^{J_\ell}}(\tau)\in I_i(o+1)$, $X_k(\tau)>z_{i,k}-2(o+1)$ with $z_{i,k}:=b_\gamma(k)-(b_*-i)$, and $\mathrm{osc}_1(\tau)\ge o$: this is the event $\cB^{\sharp A}_o$ (at the node $\tau$).
\end{itemize}
Outside $\cE_{\mathrm{osc}}$, Theorem~\ref{I:t:osc}(i) gives $O^{\mathrm{late}}_a\ge\mathrm{osc}_a-\frac14$. Let $\widehat{\mathfrak F}_\cA=\bigcup_{t\in\cS_\gamma\cap\cT_n}\mathfrak F_\cA(t)$ (failure of $(\cA)$). Outside $\widehat{\mathfrak F}_\cA$, $\lvert X_k(t)\rvert\le10^3\delta$, so $\lvert X_k(\tau)\rvert\le10^3\delta+2(o+1)\le1050\,\delta$. By the proof of Proposition~\ref{I:p:failA} (which does not use $t\in\cW$) and $\lvert\cS_\gamma\cap\cT_n\rvert\le6C_Gne^{-\gamma}$,
\[\PP_D(\widehat{\mathfrak F}_\cA\cap\cG^\dagger)\le48.6\,e^8C_GK_{\mathrm{sc}}\,\delta e^{-3963\delta}B+n^{-5}\le10^{-10^7}\,C_GK_{\mathrm{sc}}\,\delta_\ell^2(0.693\,\delta_{\ell+1})^{-1999}B+n^{-5} .\]

\emph{Case B.} On $\cG^\dagger\setminus\cE_{\mathrm{osc}}$, by Lemma~\ref{I:l:tubetw} and $\ind\{\mathrm{osc}_2>\delta_\ell/2\}\le\bigl(O^{\mathrm{late}}_2/(\delta_\ell/2-\frac14)\bigr)^{2\delta_\ell}$ (Theorem~\ref{I:t:osc}(i)),
\[\ind\{t\in G_\ell^\gamma,\ \mathrm{osc}_2(t)>\delta_\ell/2\}\le(1+10^{-10})\sum_{i<i_*}\cQ_i^2(t)\Bigl(\frac{O^{\mathrm{late}}_2(t)}{\delta_\ell/2-\frac14}\Bigr)^{2\delta_\ell} .\]
Theorem~\ref{I:t:osc}(ii) with $r=\delta_\ell$, $\rho=0$, $\zeta=0$ and $a=2$: as $(\delta/2-\frac14)^2\ge0.24995\,\delta^2$ ($\delta\ge12001$), the factor is $\bigl(4C'_{\mathrm{osc}}\delta_\ell/(c_{\mathrm{cell}}^2(\delta_\ell/2-\frac14)^2)\bigr)^{\delta_\ell}C_{\mathrm{late}}C_{\mathrm{BW}}\le\bigl(9.0018\,e^{-48}/\delta_\ell\bigr)^{\delta_\ell}C_{\mathrm{late}}C_{\mathrm{BW}}$. \emph{Counting.} We have $ne^{-T_j}<2^{\delta_\ell+1}$, $i_*\le16\delta_\ell+1$, $\vartheta_\ell e^{2(T_j-m(j))}\le1$, $e^{-2u_*}\le1$, $\lvert I_{\ell+1}\rvert\le\delta_\ell$ and $\sum_{i<i_*}(1+i)e^{2i}\le1.16\,(16\delta+2)e^{2(16\delta+1)}$. With~\eqref{I:e:star}, $\cQ^2_I\le\cQ^2_{I,0}$ and the union over the $\le6C_Gne^{-\gamma}$ points $t$,
\[\PP_D(\cB^{\sharp B}\cap\cG^\dagger\setminus\cE_{\mathrm{osc}})\le6.96\,C_GK_{\mathrm{sc}}\,e^{-\mathrm{mg}(\delta_\ell)}\,\delta_\ell^2(0.693\,\delta_{\ell+1})^{-1999}B+n^{-5},\]
where the factor $C_{\mathrm{late}}C_{\mathrm{BW}}$ is included in the margin
\begin{multline*}
\mathrm{mg}(\delta):=\delta(45.80+\log\delta)-\bigl[(\delta+1)\log2+2(16\delta+1)+\log\delta+\log(16\delta+2)+\log1.16\bigr]\\-\bigl[1999\log(0.693\,\delta)-2\log\delta\bigr]-\log(C_{\mathrm{late}}C_{\mathrm{BW}}) .
\end{multline*}
Here $45.80=48-\log9.0018$; we took $\delta_{\ell+1}\le\delta_\ell$ (the worst case), and $6\,(1+10^{-10})\le6.96$. We have $\mathrm{mg}(12001)=2.52\cdot10^5=21.0\,\delta_\ell$, and the margin increases afterwards (its minimum on $[12001,10^{15}]$ is at $12001$; beyond, it grows like $\delta\log\delta$). The term $n^{-5}$ gathers the transfers of Lemma~\ref{I:l:comp}.

\emph{Case A.} We work on $\cG^\dagger\setminus(\cE_{\mathrm{osc}}\cup\widehat{\mathfrak F}_\cA)$, with $o\ge0$, at the node $\tau$, for fixed $k$ and $i$. Let $\Delta=T_k-T_j$ and
\[\bar a_k=\bigl((T_k-m(k))-(T_j-m(j))\bigr)+\bigl(u_*-10^3\log(N-T_k)\bigr)\ge0,\qquad z_{i,k}=\Delta-\bar a_k+i .\]
As $\bar a_k\le\frac34\frac\Delta N\log N+10^3\log\frac{(N-T_k)+\Delta}{N-T_k}\le0.13\,\Delta$ ($N-T_k\ge0.693\cdot11841$), $z_{i,k}>0$. We choose $\psi=2z_{i,k}/\Delta$ if $z_{i,k}\le2\Delta$, $\psi=4$ otherwise, $\zeta=\psi/2\in[0,2]$, and the Taylor square $\exp_{r_T}(\zeta X_k(\tau))^2$. \emph{Majorant of the indicator.} We have $\ind\{X_k>z_{i,k}-2(o+1)\}\le e^{\psi(X_k-z_{i,k}+2(o+1))}$ and, as $\lvert\zeta X_k(\tau)\rvert\le2100\,\delta=\varkappa$, $e^{2\zeta X_k}\le(1-e^{-6\varkappa})^{-2}\exp_{r_T}(\zeta X_k)^2$ (Lemma~\ref{I:l:tayinc}(ii)). With (M1) and, for $o\ge1$, $\ind\{\mathrm{osc}_1(\tau)\ge o\}\le\bigl(O^{\mathrm{late}}_1(\tau)/(o-\frac14)\bigr)^{2o}$,
\[\ind\{\cB^{\sharp A}_o\ \text{at}\ \tau,i,k\}\le(1+10^{-10})\,\cQ^2_{i,o+1}(\tau)\,(1-e^{-6\varkappa})^{-2}\exp_{r_T}(\zeta X_k(\tau))^2e^{-\psi z_{i,k}}e^{2\psi(o+1)}\Bigl(\frac{O^{\mathrm{late}}_1(\tau)}{o-\frac14}\Bigr)^{2o} .\]
Theorem~\ref{I:t:osc}(ii) with $r=o\le\delta_\ell$, $\rho=o+1\le\delta_\ell+1$, $a=1$, and $e^{2\psi(o+1)}\le e^{8(o+1)}$: the class $o\ge1$ is bounded by $w_o\cdot\bigl[(1-e^{-6\varkappa})^{-2}e^{-\psi z_{i,k}}\Eloc(\cQ_i^2\exp_{r_T}(\zeta X_k)^2)\bigr]$ (plus the transfer term), with
\[w_o:=C_{\mathrm{late}}C_{\mathrm{BW}}\,e^{24(o+1)}(2+o)^3\Bigl(\frac{C'_{\mathrm{osc}}\,o}{c_{\mathrm{cell}}^2(o-\frac14)^2}\Bigr)^o\le C_{\mathrm{late}}C_{\mathrm{BW}}\,e^{24(o+1)}(2+o)^3\Bigl(\frac{e^{-48}}o\Bigr)^o,\]
as $o^2/(o-\frac14)^2\le\frac{16}9$ for $o\ge1$. For the class $o=0$, Lemma~\ref{I:l:relaxtw} with $\rho=1$ gives $w_0:=8.013\,C_{\mathrm{rel}}C_{\mathrm{BW}}e^{24}$. Then $\sum_{o\ge1}w_o=27.0\,C_{\mathrm{late}}C_{\mathrm{BW}}$ (the term $o=1$ equals $27\,C_{\mathrm{late}}C_{\mathrm{BW}}$ and dominates), and $K_\Sigma:=\sum_{o\ge0}w_o\le e^{152.41}$.

\emph{Main sum.} By Lemma~\ref{I:l:tayinc}(i), $\Eloc(\cQ_i^2\exp_{r_T}(\zeta X_k)^2)\le(1+3e^{-\varkappa})e^{\psi^2\Delta/4+\psi^2/2}\Eloc\cQ_i^2$, with $e^{\psi^2/2}\le e^8$; then we use~\eqref{I:e:star}. If $z_{i,k}\le2\Delta$ (that is, $i-\bar a_k\le\Delta$), then $e^{-\psi z_{i,k}+\psi^2\Delta/4}=e^{-z_{i,k}^2/\Delta}$ and, as $z_{i,k}^2/\Delta=\Delta+2(i-\bar a_k)+(i-\bar a_k)^2/\Delta$ and $T_j+\Delta=T_k$,
\[\log\bigl[e^{2i}e^{-T_j-2u_*+2(T_j-m(j))}e^{-z_{i,k}^2/\Delta}\bigr]=-T_k-2\cdot10^3\log(N-T_k)+2(T_k-m(k))-\frac{(i-\bar a_k)^2}\Delta .\]
If $z_{i,k}>2\Delta$ ($\psi=4$), the same computation gives $-T_k-2\cdot10^3\log(N-T_k)+2(T_k-m(k))+\Delta-2(i-\bar a_k)$, with $\Delta-2(i-\bar a_k)<-(i-\bar a_k)$. Hence, with $\vartheta_\ell e^{2(T_k-m(k))}\le1$ ($\ell\ge1$), the sum over $i$, per node and per $k$, is
\begin{gather*}\le1.01\,e^8K_{\mathrm{sc}}\,B\,e^{\gamma-T_k}\,(N-T_k)^{-2000}\,S_k,\qquad S_k:=\sum_{i\ge0}(1+i)\,\phi_\Delta(i-\bar a_k),\\\phi_\Delta(x):=e^{-x^2/\Delta}\ (x\le\Delta),\qquad\phi_\Delta(x):=e^{\Delta-2x}\ (x>\Delta) .\end{gather*}
We have $S_k\le(1+\bar a_k)(1+\sqrt{\pi\Delta})+\Delta+1+2(2+\bar a_k+\Delta)\le\delta_\ell^2$, as $\bar a_k\le10^3\log\delta_\ell$ and $\Delta\le\delta_\ell\log2$ (for $\delta_\ell=12001$: $1.6\cdot10^6\le1.4\cdot10^8$). We multiply by $\lvert\cT^{\mathrm{cell}}_k\rvert\le80\,c_{\mathrm{cell}}\log q\,e^{T_k-\gamma}$, and sum over $k$: $N-T_k\ge(J_n-k)v$, with distinct $J_n-k\ge\delta_{\ell+1}$, so $\sum_k(N-T_k)^{-2000}\le(0.693\,\delta_{\ell+1})^{-1999}\bigl(\frac1{0.693\,\delta_{\ell+1}}+\frac1{0.693\cdot1999}\bigr)\le10^{-3}(0.693\,\delta_{\ell+1})^{-1999}$. With the factors $(1+10^{-10})(1-e^{-6\varkappa})^{-2}(1+3e^{-\varkappa})\le1.0001$,
\[\PP_D\bigl(\cB^{\sharp A}\cap\cG^\dagger\setminus(\cE_{\mathrm{osc}}\cup\widehat{\mathfrak F}_\cA)\bigr)\le c_{\mathrm{cell}}K_\Sigma\cdot0.082\,e^8K_{\mathrm{sc}}\log q\cdot\delta_\ell^2(0.693\,\delta_{\ell+1})^{-1999}B+n^{-5},\]
as $80\cdot1.01\cdot1.0001\cdot10^{-3}\le0.082$, and $\log(c_{\mathrm{cell}}K_\Sigma)=179.166\le179.17$. For $\ell\ge1$, $\vartheta_\ell N^{3/2}=1$: no loss in $N$ occurs.

\emph{Conclusion.} We have $\cB^\sharp_\ell(\gamma)\cap\cG^\dagger\subset\cE_{\mathrm{osc}}\cup(\widehat{\mathfrak F}_\cA\cap\cG^\dagger)\cup(\cB^{\sharp B}\cap\cG^\dagger\setminus\cE_{\mathrm{osc}})\cup(\cB^{\sharp A}\cap\cG^\dagger\setminus(\cE_{\mathrm{osc}}\cup\widehat{\mathfrak F}_\cA))$. By Step~2 of the proof of Theorem~\ref{I:t:osc} and the three bounds above, the probability is
\[\le\bigl[e^{179.166}\cdot0.082\,e^8K_{\mathrm{sc}}\log q+6.96\,C_GK_{\mathrm{sc}}\bigl(e^{-\mathrm{mg}(\delta_\ell)}+10^{-10^7}\bigr)\bigr]\delta_\ell^2(0.693\,\delta_{\ell+1})^{-1999}B+n^{-4}B+3n^{-5},\]
and $n^{-4}B+3n^{-5}\le n^{-3}B$ by~\eqref{I:e:facts}(e). As $\mathrm{mg}(\delta_\ell)\ge\mathrm{mg}(12001)=2.52\cdot10^5$ (Case~B), $e^{-\mathrm{mg}(\delta_\ell)}+10^{-10^7}\le1$; with $e^{179.166}\le e^{179.17}$, this gives the proposition. The constants $C_{\mathrm{rel}}$, $C_{\mathrm{late}}$, $c_{\mathrm{cell}}$, $K_\Sigma$, $C_G$ and $K_{\mathrm{sc}}$ do not depend on $N$: $C_{\mathrm{BW}}$ and $C_{\mathrm{BU}}$ are absolute, and $\vartheta_\ell N^{3/2}=1$ for $\ell\ge1$. The number $\mathsf k_N+1\asymp\log N$ of late blocks enters no constant ($\sum_{i'\ge0}2^{-i'/2}\le3.4142$, without a union over the blocks).
\end{proof}

\subsubsection{Failure of \texorpdfstring{$(\cB)$}{(B)}: conclusion; the low tail}\label{I:sss:lowtail}

\begin{proposition}[Failure of $(\cB)$ {\cite[\propw~5.19]{P08}}]\label{I:p:failB}
Let $\cB_\ell=\bigcup_{t\in\cS_\gamma\cap\cT_n}\bigl(\{t\in G_\ell^\gamma\}\cap\mathfrak F_\cB(t)\bigr)$. For $n\ge n_0(q)$, $y_0(q)\le y\le N/100$, $1\le\gamma\le\gamma_{\max}$ and $0\le\ell<\sL$,
\[\PP_D\bigl(\cB_\ell\cap\cG^\dagger\bigr)\le(10^5\log q+K_{\mathrm B}+1)\,B(\gamma,y)\,\varepsilon_\ell^\gamma .\]
\end{proposition}

\begin{proof}
\emph{Case $\ell=0$.} $\cB_0\subset\cB_0^*(\gamma)$ (Lemma~\ref{I:l:inclB}), and Proposition~\ref{I:p:B0} gives $\PP_D(\cB_0^*(\gamma))\le(10^5\log q+1)\,B(\gamma,y)\,\varepsilon_0^\gamma$.

\emph{Case $1\le\ell<\sL$.} By the definition of $\mathfrak F_\cB(t)$, $\cB_\ell\subset\cB_\ell^\sharp(\gamma)$, and Proposition~\ref{I:p:Bell} gives $\PP_D(\cB^\sharp_\ell(\gamma)\cap\cG^\dagger)\le K_{\mathrm B}\,\delta_\ell^2\,(0.693\,\delta_{\ell+1})^{-1999}\,B(\gamma,y)+n^{-3}B(\gamma,y)$. As $\delta_{\ell+1}=\mathfrak f^\sharp(\delta_\ell)$ and $\delta_\ell\ge12001$,
\begin{equation}\label{I:e:delta4}
\delta_\ell^4\le(0.693\,\delta_{\ell+1})^{1999},
\end{equation}
because $\min_{\delta\ge12001}\bigl[1999\log(0.693\,\mathfrak f^\sharp(\delta))-4\log\delta\bigr]=5572.28>0$ (attained at $\log\delta=6321.17$, where the two terms of $\mathfrak f^\sharp$ cross; beyond, the function grows like $(\frac{1999}{400}-4)\log\delta$). Hence $\PP_D(\cB_\ell^\sharp(\gamma)\cap\cG^\dagger)\le(K_{\mathrm B}+1)\,B(\gamma,y)\,\delta_\ell^{-2}$, as $n^{-3}\le\delta_\ell^{-2}$, and $\varepsilon_\ell^\gamma=\delta_\ell^{-2}$ for $\ell\ge1$.
\end{proof}

\begin{proposition}[Low tail {\cite[\propw~5.20]{P08}}, {\cite[\S2.3.5]{P10}}]\label{I:p:lowtail}
Let $\cC^{\mathrm{low}}_\ell(\gamma)$ be the event: \emph{there is $t\in\cS_\gamma\cap\cT_n\cap G_\ell^\gamma$ with $\Psi_{2^j}(t)<1-4\cV_j$} ($j$ the base level). Then $\cC^{\mathrm{low}}_\ell(\gamma)=\emptyset$ for $\ell\ge1$ and, for $\ell=0$ and $n\ge n_0(q)$,
\[\PP_D\bigl(\cC^{\mathrm{low}}_0(\gamma)\bigr)\le7C_G\,e^{-0.75N+7C'}+6C_G\,n^{10}q^{-n/11}\le7C_G\,B(\gamma,y)\,\delta^{-3}+n^{-5} .\]
\end{proposition}

\begin{proof}
For $\ell\ge1$, $\Psi_{2^j}>a_*>0>1-4\cV_j$ on $G_\ell^\gamma$ (\S\ref{I:ss:scales}). Let $\ell=0$; we forget the condition $t\in G_0^\gamma$. Fix $t\in\cS_\gamma\cap\cT_n$ and let $\sW=-\Psi_{2^j}(t)=\sum_{\deg P\le Z}\lambda_P\chi_D(P)$, with $Z=2^j$, $\lambda_P=-a_P$, $\lvert\lambda_P\rvert\le\lvert P\rvert^{-1/2}$. Let $\cV=\cV_j$, $z=4\cV-1$, $\sigma^2=\cV+C'$ (a majorant of $\sum_Pa_P^2$, by Lemma~\ref{I:l:twosided}) and $\varrho_c=z^2/(2\sigma^2)$. As $\cV\ge\frac{T_j+\gamma(t)}2-C_V(q)\ge\frac N4-C'$ (Lemma~\ref{I:l:twosided}) and $8+16C'\le8\log N+197\le\frac N2$ (by $C'\le\frac12\log N+11.8$, \S\ref{I:ss:scales}), $2\cV\ge\frac N2-2C'\ge8+14C'$; so $(4\cV-1)^2\ge16\cV^2-8\cV\ge14\,\cV(\cV+C')$, that is, $\varrho_c\ge7\cV\ge10$. Moreover $u=z/(2\sigma^2)\le2\le N$, $\varrho_c\le8\cV\le8N$ (as $\cV\le\frac{T_j+\gamma(t)}2+C_V(q)\le0.95N+C_V(q)$ and $C_V(q)\le0.05N$), $r=2\lceil16\varrho_c\rceil\le260N$ and, as $2^j\le2^{J_n-\lceil J_n/11\rceil}\le n^{0.91}$ (Lemma~\ref{I:l:base}(ii)), $2rZ\le520N\,n^{0.91}\le\frac25n$. Lemma~\ref{I:l:chernoff} gives $\PP_D(\sW>z)\le1.01\,e^{-\varrho_c}+n^9q^{-n/11}\le1.01\,e^{-7\cV}+n^9q^{-n/11}$. By~\eqref{I:e:facts}(d), we sum over the $\lvert\cS_\gamma\cap\cT_n\rvert\le6C_Gn$ points: $\PP_D(\cC^{\mathrm{low}}_0(\gamma))\le6.1\,C_G\,e^{N-7\cV}+6C_Gn^{10}q^{-n/11}$, and $e^{N-7\cV}\le e^{-0.75N+7C'}$. Finally, by~\eqref{I:e:facts}(e) and $\delta\le2N$, $e^{-0.75N+7C'}\le B\,\delta^{-3}$, as $0.6275N-7C'\ge3\log(2N)$ for $N\ge2^{63}$ ($7C'\le3.5\log N+83$, by the bound on $C'$ of \S\ref{I:ss:scales}); and $6C_Gn^{10}q^{-n/11}\le n^{-5}$ for $n\ge n_0(q)$.
\end{proof}

\subsubsection{Proof of Proposition~\ref{I:p:recursion}}\label{I:sss:proofrec}

\begin{proof}
Fix $y$, $\gamma$ and $\ell$ as in the statement. As $G_{\ell+1}^\gamma\subset G_\ell^\gamma$,
\begin{multline*}\{\exists t\in\cW\cap\cS_\gamma\cap G_\ell^\gamma\cap\cT_n\}\subset\{\exists t\in\cW\cap\cS_\gamma\cap G_{\ell+1}^\gamma\cap\cT_n\}\cup\cB_\ell\cup\cC^{\mathrm{low}}_\ell(\gamma)\\\cup\bigcup_{t\in\cS_\gamma\cap\cT_n}\bigl(\{t\in\cW\}\cap(\mathfrak F_\cE\cup\mathfrak F_\cA\cup\mathfrak F_\cC^\flat)(t)\bigr),\end{multline*}
where $\mathfrak F_\cC^\flat=\bigcup_{k\in I_{\ell+1}}\mathfrak F_\cC^\flat(k)$. Indeed, for every $t$, $G_\ell^\gamma\setminus G_\ell^{\gamma,\sharp}\subset\cC^{\mathrm{low}}_\ell(\gamma)$ and $G_\ell^{\gamma,\sharp}\setminus G_{\ell+1}^\gamma=\mathfrak F_\cA\cup\mathfrak F_\cB\cup\mathfrak F_\cC\cup\mathfrak F_\cE$; $\{t\in G_\ell^\gamma\}\cap\mathfrak F_\cB(t)\subset\cB_\ell$ by definition; and if $t\in\mathfrak F_\cC(k)$ is neither in $\mathfrak F_\cE$ nor in $\mathfrak F_\cA$, then $\cG_k(t)$ holds and $\lvert X_k\rvert\le10^3\delta$ at the scale $k$, that is, $t\in\mathfrak F_\cC^\flat(k)$. By the union bound, $\cG^\dagger$ (Lemma~\ref{I:l:tubetw}), Propositions~\ref{I:p:failE}, \ref{I:p:failA}, \ref{I:p:failC}, \ref{I:p:failB}, \ref{I:p:lowtail} and~\eqref{I:e:facts}(d),
\begin{multline*}
\PP_D(\exists t\in\cW\cap\cS_\gamma\cap G_\ell^\gamma\cap\cT_n)-\PP_D(\exists t\in\cW\cap\cS_\gamma\cap G_{\ell+1}^\gamma\cap\cT_n)\\
\le\PP_D((\cG^\dagger)^{\mathrm c})+6C_G\,ne^{-\gamma}\Bigl[3K\,B\frac{e^\gamma}n\delta^{-3}+100\,n^{200}\delta^2q^{-n/12}\Bigr]\\+(10^5\log q+K_{\mathrm B}+1)\,B\,\varepsilon_\ell^\gamma+\PP_D(\cC^{\mathrm{low}}_\ell(\gamma)) .
\end{multline*}
Here $K$ is the constant of Propositions~\ref{I:p:failE}, \ref{I:p:failA} and~\ref{I:p:failC}, and $600\,C_Gn^{201}e^{-\gamma}\delta^2q^{-n/12}\le n^{-5}$ for $n\ge n_0(q)$. The right-hand side is $\le n^{-3}+18C_GK\,B\delta^{-3}+n^{-5}+(10^5\log q+K_{\mathrm B}+1)B\varepsilon_\ell^\gamma+7C_GB\delta^{-3}+n^{-5}\le K'\,B(\gamma,y)\,\varepsilon_\ell^\gamma$, with $K'=18C_GK+7C_G+10^5\log q+K_{\mathrm B}+4$, which depends only on $q$, as $n^{-3}\le B\delta^{-3}$ by~\eqref{I:e:facts}(e) and $\delta^{-3}\le\varepsilon_\ell^\gamma$: for $\ell=0$, $\delta=\delta_0^\gamma\ge\lceil J_n/11\rceil$ (Lemma~\ref{I:l:base}(iii)) gives $\delta^{-3}\le10^{-6}=\varepsilon_0^\gamma$; for $\ell\ge1$, $\delta^{-3}\le\delta^{-2}=\varepsilon_\ell^\gamma$. This is Proposition~\ref{I:p:recursion}, with the constant $K'$.
\end{proof}

\subsection{The final step}\label{I:ss:final}

This subsection proves Proposition~\ref{I:p:final}. We work under the standing assumptions of the step $\ell$ (\S\ref{I:ss:scales}) with $\ell=\sL$, and with the notation~\eqref{I:e:step}; the constants $K$, $K_{\mathrm M},\dots$ depend only on $q$. Thus $j=J_\sL$, $\delta=\delta_\sL\in[\underline\delta_q,\overline\delta_q]$ (Lemma~\ref{I:l:scales}(i)), $T=T_j$, and we put
\[A_\gamma=\bigl\{\exists t\in\cW(y)\cap\cS_\gamma\cap G_\sL^\gamma\cap\cT_n\bigr\}.\]

\textbf{The final level.} By Lemma~\ref{I:l:finallevel}, for $n\ge n_0(q)$:
\begin{equation}\label{I:e:finalfacts}
\begin{array}{ll}
\text{(a)}&N-T\in[\delta v,(\delta+1)v[\,\subset[8207,\mathfrak D(N)[,\qquad e^{4u_*}=(N-T)^{4000},\\&u_*=10^3\log(N-T)\le10^3\log\bigl((\overline\delta_q+1)v\bigr) ;\\[1mm]
\text{(b)}&w_*<16\delta-1,\quad i_*\le16\delta\le2.4\cdot10^{-5}N ;\\[1mm]
\text{(c)}&n\,e^{-T}<2^{\overline\delta_q+1},\quad2^j\ge n^{0.9},\quad N^{3(N-T)/N}\le2,\quad T\ge(1-10^{-6})N ;\\[1mm]
\text{(d)}&b_*\ge\frac N2\quad\text{and}\quad a_*>0 .
\end{array}
\end{equation}
For (d): $b_*=m(j)+y+u_*-\frac\gamma2\ge T-\frac34\log N-0.45N\ge\frac N2$, as $T\ge(1-10^{-6})N$, $\gamma\le0.9N$ and $y,u_*>0$; and $a_*=b_*-w_*>0$ by (b).

\textbf{The windows.} For $0\le i<i_*$, the window $I_i$ lies in the class $\mathfrak W_j$ of \S\ref{I:ss:tube}: $\lvert I_i\rvert=1$; $b_{I_i}=b_*-i\le b_*$; $I_i$ meets $]a_*,b_*]$, as $b_*-i_*\le a_*<b_*-i_*+1$; $\inf(I_i\cap\,]a_*,b_*])\ge a_*>0>-4\cV_j$; if $\gamma>y$, (A7) holds by Lemma~\ref{I:l:vargap} ($\ell=\sL\ge1$), and (A8) does not apply, as $j>\tilde k_\gamma$. The windows $I_i$, $0\le i<i_*$, cover $]a_*,b_*]$.

\textbf{The twists.} For $0\le i<i_*$, let $\cQ_i^2=\cQ^2_{I_i}$ be the function of Theorem~\ref{I:t:twists} for the final pair $(\ell,k)=(\sL,J_\sL)$ and $I=I_i$. By Theorem~\ref{I:t:twists}(c) and $\delta\le\overline\delta_q$, its twist constant is at most
\[K_\cQ^\bullet(q)=e^{444}(1+\overline\delta_q)^{10}(q+1)^6e^{2^{10020}},\]
which depends neither on $t$, $i$, $\gamma$, $y$ nor on $n$. A twist with constant $K_\cQ$ is a twist with every larger constant; let $C_0^\bullet$ be the constant $C_0$ of Proposition~\ref{I:p:fourth} for $K_\cQ=K_\cQ^\bullet(q)$.

\begin{proposition}[Markov inequality of order four {\cite[\propw~7.2]{P08}}, {\cite[\S2.3.6]{P10}}]\label{I:p:markov4}
For $n\ge n_0(q)$ odd, with $K_{\mathrm M}=12.02\,C_G\,C_0^\bullet$,
\[\PP_D(A_\gamma)\le2n^{-3}+K_{\mathrm M}\,n\,e^{-\gamma}\,(N-T)^{4000}\sum_{0\le i<i_*}e^{-4i}\,\Eloc\cQ_i^2 .\]
\end{proposition}

\begin{proof}
\emph{Step 1: the tube.} Let $t\in\cW(y)\cap\cS_\gamma\cap G_\sL^\gamma\cap\cT_n$. By~\eqref{I:e:Gell}, $t$ lies in the tube $\mathbb T$ of \S\ref{I:ss:tube} for $\ell=\sL$; in particular $\Psi_{2^j}(t)\in\,]a_*,b_*]$, so $\Psi_{2^j}(t)\in I_i$ for some $0\le i<i_*$. Moreover $j$ belongs to $I^\gamma_{\sL,\cG}$ (to $I_\sL$ if $\sL\ge2$, to $I_1^\gamma$, which is not empty by Lemma~\ref{I:l:base}(iii), if $\sL=1$), so $\cG_j(t)$ holds; and $j$ satisfies~\eqref{I:e:K}, as $k_0\le j\le J_n-1000$.

\emph{Step 2: majorant of the indicator.} On the event $\cG^\dagger$ of Theorem~\ref{I:t:twists}, part~(a) of this theorem gives $\ind\{\Psi_{2^j}(t)\in I_i\}\ind_{\mathbb T}\le(1+10^{-10})\cQ_i^2(t)$. As $t\in\cW(y)$, $\lvert L(\frac12+it,\chi_D)\rvert>e^yn\,N^{-3/4}$; as $\Psi_{2^j}(t)\le v_i$, $\lvert L\rvert^4e^{-4\Psi_{2^j}}\ge e^{4y}n^4N^{-3}e^{-4v_i}$. Hence, for such $t$ and the corresponding $i$,
\[1\le(1+10^{-10})\,e^{-4y}n^{-4}N^3e^{4v_i}\,\ind_{\cG_j(t)}\,\cQ_i^2(t)\,\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert^4e^{-4\Psi_{2^j}(D;t)} .\]

\emph{Step 3: union bound and fourth moment.} We sum over $t\in\cT_n\cap\cS_\gamma$ and $0\le i<i_*$, and use $\PP_D((\cG^\dagger)^{\mathrm c})\le n^{-3}$:
\[\PP_D(A_\gamma)\le n^{-3}+(1+10^{-10})\,e^{-4y}n^{-4}N^3\sum_{t\in\cT_n\cap\cS_\gamma}\ \sum_{0\le i<i_*}e^{4v_i}\,\EE_D\bigl[\ind_{\cG_j(t)}\cQ_i^2\lvert L\rvert^4e^{-4\Psi_{2^j}}\bigr].\]
By Theorem~\ref{I:t:twists}(b), (c), $\cQ_i^2$ is a twist at scale $j$ with $C_\cQ=0$, $W_\cQ\le n/5$ and $K_\cQ\le K_\cQ^\bullet(q)$. Proposition~\ref{I:p:fourth}, with $k=j$ and $\cG_{e_{\max}}=\cG_j(t)$, gives
\[\EE_D\bigl[\ind_{\cG_j(t)}\cQ_i^2\lvert L\rvert^4e^{-4\Psi_{2^j}}\bigr]\le C_0^\bullet\Bigl(\frac n{2^j}\Bigr)^4\max\Bigl\{1,\frac{\min\{n,1/s\}}{2^j}\Bigr\}^4\min\Bigl\{n,\frac1s\Bigr\}^2\Eloc\cQ_i^2+q^{-n/12} .\]
On $\cS_\gamma$, $1/s\le e^\gamma\le e^{\gamma_{\max}}\le n^{0.9}\le2^j$ by~\eqref{I:e:finalfacts}(c), so the maximum equals $1$ and $\min\{n,1/s\}^2\le e^{2\gamma}$. By Proposition~\ref{I:p:grid}(iii), $\lvert\cT_n\cap\cS_\gamma\rvert\le C_G(e\,ne^{-\gamma}+1)\le6C_G\,ne^{-\gamma}$. As $v_i\le b_*$,
\[\PP_D(A_\gamma)\le n^{-3}+6.01\,C_GC_0^\bullet\,e^{-4y}N^3\,n\,e^{\gamma}\,2^{-4j}\sum_ie^{4v_i}\,\Eloc\cQ_i^2+R,\]
with $R=6.01\,C_G\,e^{-4y}n^{-3}N^3e^{-\gamma}\,i_*\,e^{4b_*}q^{-n/12}$.

\emph{Step 4: the exponents.} As $m(j)\le T$, $b_*\le T+y+u_*$; with $e^{4T}=2^{4j}\le n^4$ and~\eqref{I:e:finalfacts}(a), $e^{4b_*}\le n^4e^{4y}(N-T)^{4000}$. As $C_G\le N$ (\S\ref{I:ss:scales}), $N-T\le N$ and $i_*\le N$, $R\le6.01\,N^{4005}\,n\,q^{-n/12}\le n^{-3}$ for $n\ge n_0(q)$. For the main term, $e^{4v_i}=e^{4m(j)}e^{4(y+u_*-\gamma/2-i)}$ and $e^{4m(j)}=2^{4j}N^{-3T/N}$, so $N^32^{-4j}e^{4m(j)}=N^{3(N-T)/N}\le2$ by~\eqref{I:e:finalfacts}(c). Hence
\[e^{-4y}N^32^{-4j}e^{4v_i}\le2\,(N-T)^{4000}e^{-2\gamma}e^{-4i},\]
and the main term is at most $12.02\,C_GC_0^\bullet\,n\,e^{-\gamma}(N-T)^{4000}\sum_ie^{-4i}\Eloc\cQ_i^2$.
\end{proof}

\begin{proposition}[Slices R1 {\cite[\propw~7.4]{P08}}, {\cite[\S2.3.6]{P10}}]\label{I:p:finalR1}
For $n\ge n_0(q)$ odd and $1\le\gamma\le y$, $\PP_D(A_\gamma)\le K\,(1+y)\,e^{\gamma-2y}=K\,B(\gamma,y)$.
\end{proposition}

\begin{proof}
\emph{Step 1: the ballot.} Let $\rho=1.001$ and $\cV=\cV_j$. For $0\le i<i_*$, Theorem~\ref{I:t:twists}(d) gives $\Eloc\cQ_i^2\le C^\flat\,\PP(\mathbb S\in\mathbb T_{I_i}(\rho))$, with $C^\flat\le e^{240}$. As $i<i_*\le16\delta$, the clause (R1) of (BU) (Proposition~\ref{I:p:ballot}) applies:
\[\PP\bigl(\mathbb S\in\mathbb T_{I_i}(\rho)\bigr)\le C_{\mathrm{BU}}\,(1+y)(1+i)\,N^{-3/2}\exp\Bigl(-\frac{x_i^2}{2\cV}\Bigr).\]

\emph{Step 2: the exponent.} We have $T-m(j)=\frac34\frac TN\log N\le\frac34\log N$, so $e^{2(T-m(j))}\le N^{3/2}$, and $x_i=T+e'$ with $e'=y+u_*-\frac\gamma2-i-2.001-(T-m(j))$. By Lemma~\ref{I:l:twosided} at $k=j$, $2\cV=T+g$ with $g\le\gamma(t)+2C_V(q)\le\gamma+2C_V(q)$, as $\gamma(t)\le\gamma$ on $\cS_\gamma$; and $T+g=2\cV>0$. By Lemma~\ref{I:l:target}(iii),
\[\frac{x_i^2}{2\cV}=\frac{(T+e')^2}{T+g}\ge T+2e'-g\ge T+2y+2u_*-2\gamma-2i-2(T-m(j))-4.002-2C_V(q),\]
so that
\[\exp\Bigl(-\frac{x_i^2}{2\cV}\Bigr)\le e^{4.002+2C_V(q)}\,N^{3/2}\,e^{-T}\,e^{2\gamma-2y-2u_*+2i} .\]

\emph{Step 3: assembly.} By Proposition~\ref{I:p:markov4} and Steps~1--2 (the factor $N^{3/2}$ cancels $N^{-3/2}$), with $K_{\mathrm{R1}}=K_{\mathrm M}C^\flat C_{\mathrm{BU}}e^{4.002+2C_V(q)}$,
\begin{align*}
\PP_D(A_\gamma)&\le2n^{-3}+K_{\mathrm{R1}}\,n\,e^{-\gamma}(N-T)^{4000}\sum_ie^{-4i}(1+y)(1+i)\,e^{-T}e^{2\gamma-2y-2u_*+2i}\\
&=2n^{-3}+K_{\mathrm{R1}}\,(1+y)\,(n\,e^{-T})\,e^{\gamma-2y}\,(N-T)^{2000}\sum_i(1+i)e^{-2i},
\end{align*}
as $e^{-2u_*}=(N-T)^{-2000}$. By~\eqref{I:e:finalfacts}(a), (c), $n\,e^{-T}<2^{\overline\delta_q+1}$ and $(N-T)^{2000}\le((\overline\delta_q+1)v)^{2000}$; and $\sum_{i\ge0}(1+i)e^{-2i}<1.35$. Hence $\PP_D(A_\gamma)\le2n^{-3}+K'_{\mathrm{R1}}(1+y)e^{\gamma-2y}$, with $K'_{\mathrm{R1}}=1.35\,K_{\mathrm{R1}}\,2^{\overline\delta_q+1}((\overline\delta_q+1)v)^{2000}$, which depends only on $q$. Finally $n^{-3}\le B(\gamma,y)$ by Lemma~\ref{I:l:target}(i), and we take $K=K'_{\mathrm{R1}}+2$.
\end{proof}

\begin{proposition}[Slices R2 {\cite[\propw~7.5]{P08}}, {\cite[\S2.3.6]{P10}}]\label{I:p:finalR2}
For $n\ge n_0(q)$ odd and $y<\gamma\le\gamma_{\max}$,
\[\PP_D(A_\gamma)\le K\,\frac{\log(\gamma+2)}{\sqrt{\gamma\,(1+y)}}\,B(\gamma,y)\le2\cdot10^{-3}\,K\,B(\gamma,y) .\]
\end{proposition}

\begin{proof}
\emph{Step 1: the ballot.} As in Step~1 of the proof of Proposition~\ref{I:p:finalR1}, $\Eloc\cQ_i^2\le C^\flat\,\PP(\mathbb S\in\mathbb T_{I_i}(\rho))$, and the clause (R2) of (BU) applies.

\emph{Step 2: the exponent.} Let $\kappa=\kappa_\gamma$, $\cV_1=\cV_{\tilde k_\gamma}$ and $\Delta_1=T-T_{\tilde k_\gamma}$. As $T\ge(1-10^{-6})N$ and $T_{\tilde k_\gamma}<\gamma+2.39\le0.9N+2.39$, $\Delta_1>0.09N$.
\begin{itemize}[leftmargin=1.5em]
\item By Lemma~\ref{I:l:twosided} at $k=\tilde k_\gamma$, $\cV_1\le\frac12(T_{\tilde k_\gamma}+\gamma(t))+C_V(q)\le\gamma+C_V^+$, with $C_V^+=C_V(q)+1.2$; Lemma~\ref{I:l:target}(ii) gives $\frac{(\kappa+\rho)^2}{2\cV_1}\ge\frac{\kappa^2}{2\gamma}-\frac98C_V^+$.
\item By Lemma~\ref{I:l:twosided} at $k=j$ and at $k=\tilde k_\gamma$, $2(\cV-\cV_1)=\Delta_1+g_2$ with $\lvert g_2\rvert\le4C_V(q)$, so $\Delta_1+g_2>0$. By Lemma~\ref{I:l:target}(iv) with $\ell=\sL$, $x_i-\kappa-\rho=\Delta_1+e_2$ with $\Delta_1+2e_2\ge T-\gamma-2(T-m(j))+2u_*-2i-4.32$. Lemma~\ref{I:l:target}(iii) gives
\[\frac{(x_i-\kappa-\rho)^2}{2(\cV-\cV_1)}=\frac{(\Delta_1+e_2)^2}{\Delta_1+g_2}\ge\Delta_1+2e_2-g_2\ge T-\gamma-2(T-m(j))+2u_*-2i-4.32-4C_V(q).\]
\end{itemize}
With $e^{2(T-m(j))}\le N^{3/2}$,
\[\exp\Bigl(-\frac{(\kappa+\rho)^2}{2\cV_1}-\frac{(x_i-\kappa-\rho)^2}{2(\cV-\cV_1)}\Bigr)\le e^{\frac98C_V^++4.32+4C_V(q)}\,e^{-\kappa^2/(2\gamma)}\,N^{3/2}\,e^{-T+\gamma-2u_*+2i} .\]

\emph{Step 3: assembly.} By Proposition~\ref{I:p:markov4} and Steps~1--2, with $K_{\mathrm{R2}}=K_{\mathrm M}C^\flat C_{\mathrm{BU}}e^{\frac98C_V^++4.32+4C_V(q)}$,
\begin{align*}
\PP_D(A_\gamma)&\le2n^{-3}+K_{\mathrm{R2}}\,n\,e^{-\gamma}(N-T)^{4000}\sum_ie^{-4i}(1+i)\,\frac{\log(\gamma+2)}{\sqrt\gamma}\,e^{-\kappa^2/(2\gamma)}e^{-T+\gamma-2u_*+2i}\\
&=2n^{-3}+K_{\mathrm{R2}}\,(n\,e^{-T})\,(N-T)^{2000}\,\frac{\log(\gamma+2)}{\sqrt\gamma}\,e^{-\kappa^2/(2\gamma)}\sum_i(1+i)e^{-2i}.
\end{align*}
By Lemma~\ref{I:l:target}(ii), $e^{-\kappa^2/(2\gamma)}=(1+y)^{-1/2}B(\gamma,y)$; with the bounds of Step~3 of the proof of Proposition~\ref{I:p:finalR1}, $\PP_D(A_\gamma)\le2n^{-3}+K'_{\mathrm{R2}}\frac{\log(\gamma+2)}{\sqrt{\gamma(1+y)}}B(\gamma,y)$, with $K'_{\mathrm{R2}}=1.35\,K_{\mathrm{R2}}\,2^{\overline\delta_q+1}((\overline\delta_q+1)v)^{2000}$. By Lemma~\ref{I:l:target}(i), $2n^{-3}\le2e^{-2N}B(\gamma,y)\le\frac1N\,B(\gamma,y)$; and $\frac{\log(\gamma+2)}{\sqrt{\gamma(1+y)}}\ge\frac1N$, as $\gamma(1+y)\le N^2$. This gives the first inequality, with $K=K'_{\mathrm{R2}}+1$. As $\gamma>y\ge y_0(q)\ge8000$ and $x\mapsto\log(x+2)/\sqrt x$ decreases on $[8000,\infty[$, $\frac{\log(\gamma+2)}{\sqrt\gamma}\le\frac{\log8002}{\sqrt{8000}}\le0.1006$ and $(1+y)^{-1/2}\le0.0112$; their product is $\le1.13\cdot10^{-3}$, whence the second inequality.
\end{proof}

\subsubsection{Proof of Proposition~\ref{I:p:final}}\label{I:sss:prooffinal}

\begin{proof}
For $1\le\gamma\le y$, this is Proposition~\ref{I:p:finalR1}; for $y<\gamma\le\gamma_{\max}$, Proposition~\ref{I:p:finalR2}. The constant $K$ is the larger of the two constants: it depends only on $q$, since the twist constants are bounded by $K_\cQ^\bullet(q)$ and the final level by $\overline\delta_q$ (Lemma~\ref{I:l:finallevel}).
\end{proof}

\subsection{Zones II and III; summation; all parities; away from the symmetry points}\label{I:ss:zones}

This subsection proves Proposition~\ref{I:p:zones}, then the bound on the period for every $n\ge2$ (Theorem~\ref{I:t:period}) and the bound away from the symmetry points (Theorem~\ref{I:t:offsym}).

\subsubsection{Zones II and III}\label{I:sss:zones}

In this paragraph $n\ge n_0(q)$ is odd. For $t\in\RR$, the event $\cG_{e_{\max}}$ relative to $(t,k)$ is that of \S\ref{I:ss:fourth}. Let
\begin{equation}\label{I:e:kfin}
k_{\mathrm{fin}}=\Bigl\lfloor\log_2\frac n{N^{16}}\Bigr\rfloor,\qquad u_{\mathrm Z}=\frac n{2^{k_{\mathrm{fin}}}},\qquad b_{\mathrm Z}=\frac N2-50\log N,
\end{equation}
\[\mathfrak z(s)=u_{\mathrm Z}^4\max\Bigl\{1,\frac{\min\{n,1/s\}}{2^{k_{\mathrm{fin}}}}\Bigr\}^4\min\Bigl\{n,\frac1s\Bigr\}^2\qquad(s\ge0,\ 1/0=\infty),\]
so that, for the twist $\cQ^2=1$ ($W_\cQ=C_\cQ=0$, $K_\cQ=e^9$) and $k=k_{\mathrm{fin}}$, the right-hand side of~\eqref{I:e:fourth} is $C_0^*\,\mathfrak z(s)+q^{-n/12}$, where $C_0^*$ is the constant $C_0$ of Proposition~\ref{I:p:fourth} for $K_\cQ=e^9$; $C_0^*$ depends only on $q$. Finally let $K_8=2^{10}C_GC_0^*$ and
\[\mathcal Z=\{t\in\cT_n:\ s(t)<e^{-\gamma_{\max}}\},\qquad\mathcal Z_{\mathrm{III}}=\{t\in\cT_n:\ s(t)<N^{16}/n\},\qquad\mathcal Z_{\mathrm{II}}=\mathcal Z\setminus\mathcal Z_{\mathrm{III}} .\]

\begin{lemma}[Closing scale {\cite[\lemw~9.4]{P08}}]\label{I:l:kfin}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $k_{\mathrm{fin}}$ satisfies~\eqref{I:e:K}.
\item $u_{\mathrm Z}\in[N^{16},2N^{16}[$; for $k=k_{\mathrm{fin}}$, $d_{\max}=J_n-k_{\mathrm{fin}}$, $2^{d_{\max}}\le u_{\mathrm Z}<2^{d_{\max}+1}$, $d_{\max}\ge1008$, $2^{d_{\max}-12}>N^{16}/2^{13}\ge2^{995}$, $e_{\max}\ge d_{\min}$ and $e^9\le e^{2^{d_{\max}-12}}$.
\item $T_{k_{\mathrm{fin}}}\le N-16\log N$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Load, tail, fourth moment {\cite[\lemw~9.5--9.7]{P08}}]\label{I:l:threeterms}
Let $t\in\RR$, $s=s(t)$, $\cG=\cG_{e_{\max}}$ relative to $(t,k_{\mathrm{fin}})$ and $\Psi=\Psi_{2^{k_{\mathrm{fin}}}}(D;t)$. Then, for every $y\ge1$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\PP_D(\cG^{\mathrm c})\le e^{-N^{16}/2^{13}}+q^{-n/12}$;
\item $\PP_D(\Psi>b_{\mathrm Z})\le2.001\,N^{25}e^{-N/8}+n^9q^{-n/11}$;
\item $\PP_D\bigl(\lvert L(\frac12+it,\chi_D)\rvert>e^{m_n+y},\ \cG,\ \Psi\le b_{\mathrm Z}\bigr)\le C_0^*\,\mathfrak z(s)\,e^{-4y}\,n^{-2}N^{-197}+q^{-n/12}$;
\item $\mathfrak z(s)\le2^8N^{64}s^{-2}$ if $s\ge N^{16}/n$, and $\mathfrak z(s)\le2^8N^{128}n^2$ if $s<N^{16}/n$ (including $s=0$).
\end{enumerate}
\end{lemma}

\begin{corollary}[Bound at a point {\cite[\corw~9.8]{P08}}]\label{I:c:point}
For every $t\in\RR$ and every $y\ge1$,
\[\PP_D\bigl(\lvert L(\tfrac12+it,\chi_D)\rvert>e^{m_n+y}\bigr)\le4N^{25}e^{-N/8}+C_0^*\,\mathfrak z(s(t))\,e^{-4y}\,n^{-2}N^{-197} .\]
\end{corollary}

\begin{lemma}[Counting {\cite[\lemw~9.9]{P08}}]\label{I:l:countZ}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\lvert\mathcal Z\rvert\le4C_G\,n^{1/10}$;
\item $\lvert\mathcal Z_{\mathrm{III}}\rvert\le2C_G\,N^{16}$;
\item $\sum_{t\in\mathcal Z_{\mathrm{II}}}(n\,s(t))^{-2}\le8C_G\,N^{-16}$.
\end{enumerate}
\end{lemma}

\begin{idea}[of Lemmas~\ref{I:l:kfin}--\ref{I:l:countZ}]
Lemma~\ref{I:l:kfin}: $\frac n{2N^{16}}<2^{k_{\mathrm{fin}}}\le\frac n{N^{16}}$; as $d_{\mathrm s}\le N$, the lower bound of~\eqref{I:e:K} follows from $2^{11}N^{17}\le e^N$ ($N\ge2^{63}$), and $J_n-k_{\mathrm{fin}}=\lfloor\log_2u_{\mathrm Z}\rfloor$. Lemma~\ref{I:l:threeterms}: (i) is Corollary~\ref{I:c:load} with $\cQ^2=1$, as $e^9\le e^{2^{d_{\max}-12}}$. For (ii), $\sum_Pa_P^2\le\sum_{m\le2^{k_{\mathrm{fin}}}}\frac1m\le1+T_{k_{\mathrm{fin}}}\le N$; Lemma~\ref{I:l:taylorbis}(iii) with $\sigma^2=N$, $z=b_{\mathrm Z}$, $\varkappa=2b_{\mathrm Z}^2/N\in[\frac N8,\frac N2]$ and $r=2\lceil4\varkappa\rceil$ gives a polynomial majorant of the indicator, of mean $\le2(1+4e^{-\varkappa})e^{-b_{\mathrm Z}^2/(2N)}\le2.001\,N^{25}e^{-N/8}$ in the model; its degree $2r\,2^{k_{\mathrm{fin}}}\le(8N+4)n/N^{16}\le0.4\,n$ allows the transfer of Lemma~\ref{I:l:comp}. For (iii), on the event, $\lvert L\rvert^4e^{-4\Psi}>e^{4(m_n+y)-4b_{\mathrm Z}}$, and $e^{-4(m_n+y)+4b_{\mathrm Z}}=e^{-4y}n^{-2}N^{-197}$; Markov's inequality and Proposition~\ref{I:p:fourth} with $\cQ^2=1$ conclude. (iv) follows from $u_{\mathrm Z}<2N^{16}$. Corollary~\ref{I:c:point}: $\ind_{\lvert L\rvert>e^{m_n+y}}\le\ind_{\cG^{\mathrm c}}+\ind_{\Psi>b_{\mathrm Z}}+\ind_{\{\lvert L\rvert>e^{m_n+y}\}\cap\cG\cap\{\Psi\le b_{\mathrm Z}\}}$, and the terms without $\mathfrak z$ sum to at most $(2.001+1+0.001)N^{25}e^{-N/8}$. Lemma~\ref{I:l:countZ}: Proposition~\ref{I:p:grid}(ii) with $a=e^{-\gamma_{\max}}\le e\,n^{-0.9}$, with $a=N^{16}/n$, and on the shells $2^iN^{16}/n\le s<2^{i+1}N^{16}/n$, $i\ge0$. See \cite[\S\S9.2--9.4]{P08}.
\end{idea}

\textbf{Two numerical inequalities.} For $n\ge n_0(q)$, $C_G\le N$ (\S\ref{I:ss:scales}), so $\log(64C_G)+41\log N\le42\log N+\log64\le\frac3{200}N$ for $N\ge2^{63}$; as $\frac3{200}=\frac1{40}-\frac1{100}\le\frac18-\frac1{100}$,
\begin{equation}\label{I:e:num}
\log(32C_G)+41\log N\le\Bigl(\frac18-\frac1{100}\Bigr)N,\qquad\log(64C_G)+25\log N\le\Bigl(\frac1{40}-\frac1{100}\Bigr)N .
\end{equation}
This replaces the bound on $q$ used in \cite[\S9.5]{P08} \cite[\S2.3.3]{P10}.

\begin{proof}[Proof of Proposition~\ref{I:p:zones}]
Let $1\le y\le N/100$.

\emph{Zone III.} The event is $\bigcup_{t\in\mathcal Z_{\mathrm{III}}}\{\lvert L(\frac12+it,\chi_D)\rvert>e^{m_n+y}\}$. By Corollary~\ref{I:c:point}, Lemma~\ref{I:l:threeterms}(iv) for $s<N^{16}/n$ and Lemma~\ref{I:l:countZ}(b),
\[\PP_D\le2C_GN^{16}\bigl(4N^{25}e^{-N/8}+C_0^*\,2^8N^{128}n^2e^{-4y}n^{-2}N^{-197}\bigr)=8C_GN^{41}e^{-N/8}+2^9C_GC_0^*\,N^{-53}e^{-4y}.\]
By the first inequality of~\eqref{I:e:num}, $32\,C_GN^{41}e^{-N/8}\le e^{-N/100}\le e^{-y}$, so $8C_GN^{41}e^{-N/8}\le\frac14e^{-y}$.

\emph{Zone II.} By Corollary~\ref{I:c:point}, Lemma~\ref{I:l:threeterms}(iv) for $s\ge N^{16}/n$ and Lemma~\ref{I:l:countZ}(a), (c),
\begin{align*}\PP_D&\le4C_Gn^{1/10}\cdot4N^{25}e^{-N/8}+C_0^*\,2^8N^{64}e^{-4y}n^{-2}N^{-197}\sum_{t\in\mathcal Z_{\mathrm{II}}}s(t)^{-2}\\&\le16C_GN^{25}e^{-N/40}+2^{11}C_GC_0^*\,N^{-149}e^{-4y},\end{align*}
as $n^{1/10}e^{-N/8}=e^{-N/40}$ and $\sum_{\mathcal Z_{\mathrm{II}}}s^{-2}=n^2\sum_{\mathcal Z_{\mathrm{II}}}(ns)^{-2}\le8C_Gn^2N^{-16}$. By the second inequality of~\eqref{I:e:num}, $64C_GN^{25}e^{-N/40}\le e^{-y}$, so $16C_GN^{25}e^{-N/40}\le\frac14e^{-y}$.

\emph{Conclusion.} The event of Proposition~\ref{I:p:zones} is the union of the events of zones~III and~II. As $(2^9+2^{11}N^{-96})C_GC_0^*N^{-53}\le K_8N^{-53}\le K_8$,
\[\PP_D\bigl(\exists t\in\cW(y):\ s(t)<e^{-\gamma_{\max}}\bigr)\le\tfrac12e^{-y}+K_8\,N^{-53}e^{-4y}\le2e^{-y}+K_8\,e^{-4y}\qquad(1\le y\le N/100),\]
which contains Proposition~\ref{I:p:zones}. The constant $K_8=2^{10}C_GC_0^*$ depends only on $q$.
\end{proof}

\subsubsection{Summation and all parities}\label{I:sss:summation}

\begin{theorem}[Upper bound on the period {\cite[\thmw~2.7, \corw~2.8(i)]{P10}}, {\cite[\thmw~1.1, 10.6]{P08}}]\label{I:t:period}
There is $C=C(q)$ such that, for every integer $n\ge2$, even or odd, and every $1\le y\le\frac1{100}\log n$,
\begin{cadre}
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C(q)\,(1+y)\,e^{-y}.\]
\end{cadre}
\end{theorem}

\begin{proof}
\emph{Step 1: the four propositions, all parities.} For odd $n\ge n_0(q)$, Propositions~\ref{I:p:initial}--\ref{I:p:zones} hold with constants $K=K(q)$ and $K_8=K_8(q)$, which depend only on $q$: they are proved in \S\S\ref{I:ss:initial}, \ref{I:ss:recursion}, \ref{I:ss:final} and~\ref{I:sss:zones}. The number of hinge slices does not enter $K$: each slice carries its own factor $B(\gamma,y)$, and the sum over $\gamma$ is Lemma~\ref{I:l:summation}. In \S\S\ref{I:sec:setting}--\ref{I:sec:period}, the parity of $n$ enters only through Proposition~\ref{I:p:fourth}: Lemma~\ref{I:l:poly}, Proposition~\ref{I:p:grid}, Lemma~\ref{I:l:transfer} and Lemma~\ref{I:l:comp} hold for every $n\ge2$, and Proposition~\ref{I:p:sound} enters only through Step~1 of the proof of Proposition~\ref{I:p:fourth} \cite[proof of \thmw~10.6, Step~1]{P08}. By Remark~\ref{I:r:fourtheven}, for even $n$, Proposition~\ref{I:p:fourth} holds with $C_0$ replaced by $194\,C_0$; as $C_0$ enters $K$ and $K_8$ linearly, through Markov inequalities (\S\S\ref{I:ss:recursion}--\ref{I:ss:zones}), Propositions~\ref{I:p:initial}--\ref{I:p:zones} hold for even $n\ge n_0(q)$ with $194K$ and $194K_8$.

\emph{Step 2: the constant.} Let $c_0$ be the constant of Proposition~\ref{I:p:grid}(i) and put
\[C(q)=\max\bigl\{n_0(q)^{1/100},\ e^{y_0(q)+c_0},\ 194\,(18.81\,K+6+K_8)\,e^{c_0}\bigr\} .\]

\emph{Step 3: trivial ranges.} If $n<n_0(q)$, then $y\le\frac N{100}\le\log C(q)$, so $C(q)(1+y)e^{-y}\ge1$. If $y<y_0(q)+c_0$, then $C(q)(1+y)e^{-y}\ge e^{y_0(q)+c_0-y}\ge1$.

\emph{Step 4: decomposition.} Let $n\ge n_0(q)$, $y_0(q)+c_0\le y\le N/100$ and $y'=y-c_0\in[y_0(q),N/100]$. As $y_0(q)\ge8000$, Propositions~\ref{I:p:initial}--\ref{I:p:zones} and Lemma~\ref{I:l:summation} apply to $y'$, with the constants of Step~1; we write $K^\pm$, $K_8^\pm$ for these constants ($K^\pm=K$ for odd $n$, $194K$ for even $n$). By Proposition~\ref{I:p:grid}(i), the event $\{\sM_n>m_n+y\}$ implies $\cW(y')\ne\emptyset$. Let $E_0=\{\exists t\in\cW(y'):\ s(t)<e^{-\gamma_{\max}}\}$. The slices $\cS_\gamma$, $1\le\gamma\le\gamma_{\max}$, cover $\{s\ge e^{-\gamma_{\max}}\}$, so
\begin{multline*}
\PP_D\bigl(\cW(y')\ne\emptyset\bigr)\le\PP_D(E_0)+\sum_{\gamma\le\gamma_{\max}}\PP_D\bigl(\exists t\in\cW(y')\cap\cS_\gamma\cap\cT_n\setminus G_0^\gamma\bigr)\\+\sum_{\gamma\le\gamma_{\max}}\PP_D\bigl(\exists t\in\cW(y')\cap\cS_\gamma\cap\cT_n\cap G_0^\gamma\bigr).
\end{multline*}
\begin{itemize}[leftmargin=1.5em]
\item \emph{First term.} By Proposition~\ref{I:p:zones}, $\PP_D(E_0)\le2e^{-y'}+K_8^\pm e^{-4y'}\le(2+K_8^\pm)e^{-y'}$.
\item \emph{Second term.} A point $t\in\cS_\gamma\cap\cT_n\setminus G_0^\gamma$ violates the elbow or the upper barrier at a scale of $I_0^\gamma$ (event of Proposition~\ref{I:p:initial}(a)), or the lower barrier (event of (b)), or an event $\cG_k(t)$ with $k\in I^\gamma_{0,\cG}\subset[k_0,J_n-\lceil J_n/11\rceil]$ (event of (c), by Lemma~\ref{I:l:base}(ii)). The events of (b) and (c) do not depend on $\gamma$ and are counted once; with Lemma~\ref{I:l:summation}, the second term is at most $10.1\,K^\pm(1+y')e^{-y'}+2e^{-3y'}+e^{-N/2}+e^{-n^{1/12}}$.
\item \emph{Third term.} For each $\gamma$, we iterate Proposition~\ref{I:p:recursion} for $\ell=0,\dots,\sL-1$, then apply Proposition~\ref{I:p:final} and~\eqref{I:e:sumdelta}:
\[\PP_D\bigl(\exists t\in\cW(y')\cap\cS_\gamma\cap\cT_n\cap G_0^\gamma\bigr)\le K^\pm B(\gamma,y')\Bigl(\sum_{0\le\ell<\sL}\varepsilon_\ell^\gamma+1\Bigr)\le K^\pm(1+10^{-4})\,B(\gamma,y').\]
By Lemma~\ref{I:l:summation}, the sum over $\gamma$ is at most $8.7\,K^\pm(1+10^{-4})(1+y')e^{-y'}$.
\end{itemize}

\emph{Step 5: conclusion.} As $y'\le N/100$, $e^{-3y'}$, $e^{-N/2}$ and $e^{-n^{1/12}}$ are at most $e^{-y'}$, and $10.1+8.7(1+10^{-4})\le18.81$. As $(1+y')e^{-y'}\le e^{c_0}(1+y)e^{-y}$,
\begin{align*}\PP_D\bigl(\sM_n>m_n+y\bigr)&\le(18.81\,K^\pm+6+K_8^\pm)(1+y')e^{-y'}\\&\le194\,(18.81\,K+6+K_8)\,e^{c_0}(1+y)e^{-y}\le C(q)(1+y)e^{-y}.\end{align*}
Steps~3 to~5 cover every $n\ge2$ and every $1\le y\le\frac N{100}$.
\end{proof}

\subsubsection{Away from the symmetry points}\label{I:sss:offsym}

\begin{lemma}[Local sampling {\cite[\lemw~10.7]{P08}}]\label{I:l:locsampling}
Let $Q(\theta)=\sum_{k=0}^{n-1}c_ke^{ik\theta}$ with $c_k\in\CC$, and $\theta_j=\frac{\pi j}{2n}$ for $0\le j<4n$. For every $\theta\in\RR$ and every $\varrho\in[\frac1n,\pi]$,
\[\lvert Q(\theta)\rvert\le9\max_{j:\ \dist(\theta-\theta_j,2\pi\ZZ)\le\varrho}\lvert Q(\theta_j)\rvert+\frac9{n\varrho}\,\sup_\RR\lvert Q\rvert .\]
\end{lemma}

\begin{proof}
\emph{Kernel.} Let $w(m)=\frac1n\#\{(a,b):\ 0\le a<2n,\ 0\le b<n,\ a+b=m+n-1\}$. Then $w$ equals $1$ on $\{0,\dots,n\}$ and vanishes outside $\{1-n,\dots,2n-1\}$, a set of $3n-1<4n$ integers. Let $\mathsf K(\theta)=\sum_mw(m)e^{im\theta}$. For $0\le k\le n-1$, $\frac1{4n}\sum_{j=0}^{4n-1}e^{ik\theta_j}\mathsf K(\theta-\theta_j)=\sum_{m\equiv k\,[4n]}w(m)e^{im\theta}=e^{ik\theta}$, as $m=k$ is the only integer of the support congruent to $k$ modulo $4n$. Hence $Q(\theta)=\frac1{4n}\sum_jQ(\theta_j)\mathsf K(\theta-\theta_j)$.

\emph{Bound on the kernel.} $\mathsf K(\theta)=\frac1ne^{-i(n-1)\theta}\mathsf D_{2n}(\theta)\mathsf D_n(\theta)$, with $\lvert\mathsf D_p(\theta)\rvert=\lvert\sin(p\theta/2)/\sin(\theta/2)\rvert$. As $\sin(\theta/2)\ge\theta/\pi$ for $0\le\theta\le\pi$, $\lvert\mathsf K(\theta)\rvert\le\min\{2n,\pi^2/(n\theta^2)\}$ for $\lvert\theta\rvert\le\pi$.

\emph{Near points.} The step is $\mathsf h=\pi/(2n)$. At most three indices $j$ satisfy $\dist(\theta-\theta_j,2\pi\ZZ)\le\frac1n$; they contribute at most $3\cdot2n/(4n)=\frac32$ to $\frac1{4n}\sum_j\lvert\mathsf K(\theta-\theta_j)\rvert$. The others contribute at most
\[\frac2{4n}\sum_{k\ge0}\frac{\pi^2}{n(1/n+k\mathsf h)^2}=\frac{\pi^2}2\sum_{k\ge0}\Bigl(1+\frac{k\pi}2\Bigr)^{-2}\le\frac{\pi^2}2\cdot1.35\le6.7.\]
The total is at most $9$; this bounds the contribution of the $j$ with $\dist(\theta-\theta_j,2\pi\ZZ)\le\varrho$.

\emph{Far points.} For the $j$ with $\dist(\theta-\theta_j,2\pi\ZZ)>\varrho$,
\[\frac2{4n}\sum_{k\ge0}\frac{\pi^2}{n(\varrho+k\mathsf h)^2}\le\frac{2\pi^2}{4n^2}\Bigl(\frac1{\varrho^2}+\frac1{\mathsf h\varrho}\Bigr)=\frac{\pi^2}{2n^2\varrho^2}+\frac\pi{n\varrho}\le\frac9{n\varrho},\]
the last inequality coming from $n\varrho\ge1$.
\end{proof}

\begin{theorem}[Away from the symmetry points {\cite[\corw~2.9]{P10}}, {\cite[\thmw~10.8]{P08}}]\label{I:t:offsym}
There is $C=C(q)$ such that, for every integer $\gamma_0\ge0$, every integer $n\ge2$ and every $1\le y\le\frac1{200}\log n$,
\begin{cadre}
\[\PP_D\Bigl(\sup_{t:\,s(t)\ge e^{-\gamma_0}}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>m_n+y\Bigr)\le C(q)\,e^{\gamma_0}\,(1+y)\,e^{-2y}.\]
\end{cadre}
\end{theorem}

\begin{proof}
Let $C_1=C(q)$ be the constant of Theorem~\ref{I:t:period}, $K^\pm$ as in Step~4 of its proof ($K^\pm\le194K$), $\cO=\{t:\ s(t)\ge e^{-\gamma_0}\}$ and $A$ the event of the theorem. We take
\[C(q)\ge\max\bigl\{C_1^2,\ e^4C_1,\ e^{2(y_0(q)+c_0+6)},\ 4000\cdot194K+2C_1+3\bigr\} .\]

\emph{Trivial cases.} If $N\le200\log C_1$, then $y\le\log C_1$ and the right-hand side is $\ge C_1^2e^{-2y}\ge1$. If $y<y_0(q)+c_0+6$, it is $\ge1$. If $y\le\gamma_0+4$, it is $\ge e^{-4}C(q)(1+y)e^{-y}\ge C_1(1+y)e^{-y}$, which bounds $\PP_D(A)$ by Theorem~\ref{I:t:period}.

\emph{Main case.} We assume $N>200\log C_1$, so that $n\ge n_0(q)$ (as $C_1\ge n_0(q)^{1/100}$), $y\ge\max\{y_0(q)+c_0+6,\gamma_0+4\}$ and $y\le N/200$. By Lemma~\ref{I:l:poly}, $L(\frac12+it,\chi_D)=Q(\theta)$ with $\theta=-t\log q$ and $Q$ as in Lemma~\ref{I:l:locsampling}; modulo $2\pi$, the points $\theta_j$ are the images of the points of $\cT_n$.

Let $\cE_{\sup}=\{\sup_\RR\lvert Q\rvert\le e^{m_n+2y}\}$. As $2y\le N/100$, Theorem~\ref{I:t:period} gives $\PP_D(\cE_{\sup}^{\mathrm c})\le C_1(1+2y)e^{-2y}$.

\emph{Passage to the grid.} On $A\cap\cE_{\sup}$, there is $t^*\in\cO$ with $\lvert Q(\theta^*)\rvert>e^{m_n+y}$. Let $\varrho=\frac12e^{-\gamma_0}\log q$. Then $\varrho\ge\frac1n$, as $e^{\gamma_0}\le e^y\le n^{1/200}$; and $\varrho\le\frac\pi4$, as $\cO\ne\emptyset$ forces $e^{-\gamma_0}\le\sup_\RR s=\frac\pi{2\log q}$. Lemma~\ref{I:l:locsampling} gives $\theta_j$ with $\dist(\theta_j-\theta^*,2\pi\ZZ)\le\varrho$ and
\[9\lvert Q(\theta_j)\rvert\ge e^{m_n+y}-\frac9{n\varrho}e^{m_n+2y}\ge\frac12e^{m_n+y},\]
as $36e^{y+\gamma_0}\le36n^{1/100}\le n\log q$. The corresponding point $t_j\in\cT_n$ satisfies $s(t_j)\ge e^{-\gamma_0}-\frac12e^{-\gamma_0}\ge e^{-\gamma_0-1}$, so $t_j\in\cS_\gamma$ for some $\gamma\le\gamma_0+1$, and $t_j\in\cW(y'')$ with $y''=y-\log19$. Moreover $y_0(q)\le y''\le N/100$ and $\gamma_0+1\le y''$.

\emph{Summation.} By the decomposition of Step~4 of the proof of Theorem~\ref{I:t:period}, for $\gamma\le y''$ (slices R1),
\[\PP_D\bigl(\exists t\in\cW(y'')\cap\cS_\gamma\cap\cT_n\bigr)\le K^\pm\beta(\gamma,y'')+K^\pm(1+10^{-4})B(\gamma,y'')+\mathcal R,\]
where $\mathcal R=2e^{-3y''}+e^{-N/2}+e^{-n^{1/12}}$ is counted once, $\beta(\gamma,y'')=e^{\gamma-2y''}$ and $B(\gamma,y'')=(1+y'')e^{\gamma-2y''}$. We sum over $\gamma\le\gamma_0+1$: as $e^{-2y''}=361\,e^{-2y}$ and $\sum_{\gamma\le\gamma_0+1}e^\gamma\le\frac e{e-1}e^{\gamma_0+1}$, the contribution is at most $4000K^\pm e^{\gamma_0}(1+y)e^{-2y}+\mathcal R$. As $y''\ge8000$ and $2y\le N/100$, $\mathcal R\le3e^{-2y}$.

\emph{Conclusion.}
\[\PP_D(A)\le\bigl[C_1(1+2y)+4000K^\pm e^{\gamma_0}(1+y)+3\bigr]e^{-2y}\le C(q)\,e^{\gamma_0}(1+y)e^{-2y}.\qedhere\]
\end{proof}

\subsection{Exact order: imposed elbow and anchored barrier, after~\texorpdfstring{\cite{P16}}{[29]}}\label{I:ss:exact}

This subsection describes, at the level of statements, the proof of Theorem~\ref{I:t:exact} given in \cite{P16}; the numbers cited are those of \cite{P16}. This proof transfers to $\FF_q[t]$ the proof of \cite[Part~I]{ORD} for the unitary symplectic matrix. It rereads \S\S3 to~7 and Appendices~A and~B of \cite{P08}, as modified by \cite[\S2]{P10}, whose statements are restated in \S\S\ref{I:ss:scales}--\ref{I:ss:tube} and~\ref{I:ss:initial}--\ref{I:ss:zones}. Unless stated otherwise, $n\ge n_0(q)$, $y\le\frac N{100}$, and $y$ is at least a threshold that depends only on $q$ and is at least $8000$. We write $\varrho_*=\kappa_\gamma^2/(2\gamma)=y+(\gamma-2y)^2/(8\gamma)$.

\textbf{Where the factor $1+y$ comes from.} In the proof of Theorem~\ref{I:t:period}, the factor $1+y$ comes from the target functions~\eqref{I:e:B}, summed by Lemma~\ref{I:l:summation}. On the slices $\gamma\le y$, without an elbow, the target function $B(\gamma,y)=(1+y)e^{\gamma-2y}$ has a sum of order $(1+y)e^{-y}$. On the slices $\gamma>y$, the target functions $\beta(\gamma,y)=\sqrt\gamma\,e^{-\varrho_*}$ and $B(\gamma,y)=(1+y)^{1/2}e^{-\varrho_*}$ have, in $\gamma$, a Gaussian profile centred at $2y$, with standard deviation close to $2\sqrt{2y}$; their sums are of order $(1+y)e^{-y}$, whereas that of $\gamma^{-1/2}e^{-\varrho_*}$ is of order $e^{-y}$.

The factor $\sqrt\gamma$ of $\beta$ is that of the bound on the failure of the elbow (Lemma~\ref{I:l:elbow}). At the final step of the slices $\gamma>y$, Proposition~\ref{I:p:finalR2} gives $K\log(\gamma+2)\,\gamma^{-1/2}e^{-\varrho_*}$. The factor $\log(\gamma+2)$ comes from the clauses (R2) and (R2$'_{\mathrm{lin}}$) of Proposition~\ref{I:p:ballot} and, according to \cite[\S1.2]{P16}, from the height of the upper barrier above the elbow, close to $10^3\log\gamma$ at the level $\tilde k_\gamma$.

\textbf{The threshold of the elbow.} The elbow $\cK_\gamma$ is imposed as soon as $\gamma>\gamma_c$, with $\gamma_c=y-2\log(1+y)$ \cite[\defw~2.1]{P16}, instead of $\gamma>y$. As $e^{\gamma_c}=(1+y)^{-2}e^y$, the sum of the target functions $(1+y)e^{\gamma-2y}$ of the slices $\gamma\le\gamma_c$, without an elbow, is at most $\frac e{e-1}(1+y)^{-1}e^{-y}$ \cite[(2.7)]{P16}. The \emph{critical} slices are those of the integers $\gamma$ with $\gamma_c<\gamma\le4y$. On the other slices, the objects of \S\ref{I:ss:scales} are kept, the elbow being imposed for $\gamma>4y$.

\textbf{The anchored barrier.} On a critical slice, the upper barrier is, instead of $b_\gamma$~\eqref{I:e:bgamma}, the \emph{anchored barrier} of \cite[\defw~2.2]{P16}: for $k\ge\tilde k_\gamma$ with $T_k<N$,
\[m(k)+y+10^3\log\min\Bigl\{2\,e^{(T_{\tilde k_\gamma}-m(\tilde k_\gamma))/1000}\bigl(2000+T_k-T_{\tilde k_\gamma}\bigr),\ T_k,\ N-T_k\Bigr\}-\frac\gamma2 .\]
At the level $\tilde k_\gamma$, it exceeds $\kappa_\gamma$ by a height between $8295.73$ and $8296.44$ \cite[\lemw~2.5]{P16}, instead of about $10^3\log\gamma$ for $b_\gamma$. It is a concave function of $T_k$, bounded above by $b_\gamma$ \cite[\lemw~2.7]{P16}, which coincides with $b_\gamma$ as soon as $T_k\ge2T_{\tilde k_\gamma}-4000$, in particular for $k\ge J_0$ \cite[\lemw~2.6]{P16}. The sets $G_\ell^\gamma$ that it defines are contained in those of \S\ref{I:ss:scales} \cite[\lemw~3.2]{P16}. Figure~\ref{I:f:exact}(a) compares the two barriers.

\textbf{The target functions.} On a critical slice, both target functions equal $\gamma^{-1/2}e^{-\varrho_*}$ \cite[\defw~2.3]{P16}; on the other slices, they are $\beta$ and $B$. For every $y\ge8000$, each of the two sums over the slices is at most $5.025\,e^{-y}$ \cite[\lemw~2.10]{P16}, instead of $10.1\,(1+y)e^{-y}$ and $8.7\,(1+y)e^{-y}$ in Lemma~\ref{I:l:summation}. The main term, $\sqrt{8\pi}\,e^{-y}=5.0132\ldots\,e^{-y}$, is the sum of the Gaussian profile around $\gamma=2y$. On a critical slice with $\gamma\le y$, the target function is at most $e^{-y-y/8}$, as $(\gamma-2y)^2/(8\gamma)$ decreases on $]0,2y]$ and equals $\frac y8$ at $\gamma=y$. Figure~\ref{I:f:exact}(b) compares the target functions.

\begin{figure}[htbp]
\figurelettree
\centering
\begin{tikzpicture}
\begin{axis}[width=0.82\textwidth,height=5.6cm,xmin=1,xmax=3,ymin=-1,ymax=14,
  xtick={1,1.5,2,2.5,3},ytick={0,2,...,14},
  xlabel={$T_k/T_{\tilde k_\gamma}$},ylabel={height$/10^3$},
  grid=major,grid style={black!12},axis line style={black!70},
  tick label style={font=\small},label style={font=\small},
  legend pos=south east,legend cell align=left,
  legend style={font=\footnotesize,draw=none,fill=white,fill opacity=0.9,text opacity=1}]
\addplot[black!60,thick,densely dashed,domain=1:3,samples=200] {12+ln(x)};
\addlegendentry{barrier $b_\gamma$}
\addplot[figbleu,very thick,domain=1:3,samples=400] {min(ln(2*(2000+(x-1)*exp(12))),12+ln(x))};
\addlegendentry{anchored barrier \cite{P16}}
\addplot[only marks,mark=*,mark size=1.8pt,black] coordinates {(1,0)};
\node[anchor=west,font=\small] at (axis cs:1.03,0.6) {elbow};
\draw[densely dotted,black!70] (axis cs:2,-1) -- (axis cs:2,14);
\node[anchor=south west,font=\small] at (axis cs:2.01,4.2) {$T_k\approx2\,T_{\tilde k_\gamma}$};
\node[anchor=north west,font=\small] at (rel axis cs:0.01,0.98) {(a)};
\end{axis}
\end{tikzpicture}

\vspace{3mm}
\begin{tikzpicture}
\begin{axis}[name=g,width=0.5\textwidth,height=6.2cm,
  xmin=-36,xmax=4,ymode=log,ymin=1e-12,ymax=1e5,
  xtick={-30,-20,-10,0},
  ytick={1e-12,1e-9,1e-6,1e-3,1,1e3},
  xlabel={$\gamma-y$},ylabel={$e^{y}\times{}$target},
  grid=major,grid style={black!12},axis line style={black!70},
  tick label style={font=\small},label style={font=\small}]
\addplot[black!60,thick,densely dashed,domain=-36:0,samples=81] {8001*exp(x)};
\draw[black!60,thick,densely dashed] (axis cs:0,8001) -- (axis cs:0,1e-12);
\addplot[figbleu,very thick,domain=-36:-17.975,samples=81] {8001*exp(x)};
\draw[figbleu,very thick] (axis cs:-17.975,1.2498e-4) -- (axis cs:-17.975,1e-12);
\node[anchor=east,font=\footnotesize,text=black!70] at (axis cs:-1,3e3) {$(1+y)e^{\gamma-y}$};
\node[anchor=west,font=\footnotesize,text=figbleu] at (axis cs:-17.3,1e-8) {$\gamma=\gamma_c$};
\node[anchor=north west,font=\small] at (rel axis cs:0.02,0.98) {(b)};
\end{axis}
\begin{axis}[at={($(g.east)+(1.1cm,0)$)},anchor=west,width=0.5\textwidth,height=6.2cm,
  xmin=1.8,xmax=2.2,ymode=log,ymin=1e-12,ymax=1e5,
  xtick={1.8,1.9,2,2.1,2.2},
  ytick={1e-12,1e-9,1e-6,1e-3,1,1e3},yticklabels={},
  xlabel={$\gamma/y$},
  grid=major,grid style={black!12},axis line style={black!70},
  tick label style={font=\small},label style={font=\small},
  legend style={at={(0.5,0.03)},anchor=south},legend cell align=left,
  legend style={font=\footnotesize,draw=none,fill=white,fill opacity=0.9,text opacity=1}]
\addplot[black!60,thick,densely dashed,domain=1.8:2.2,samples=201] {sqrt(8001)*exp(-1000*(x-2)^2/x)};
\addlegendentry{target $B$~\eqref{I:e:B}}
\addplot[figbleu,very thick,domain=1.8:2.2,samples=201] {exp(-1000*(x-2)^2/x)/sqrt(8000*x)};
\addlegendentry{target of \cite{P16}}
\node[anchor=south,font=\footnotesize,text=black!70] at (axis cs:2,2e2) {sum $\approx\sqrt{16\pi}\,y$};
\node[anchor=north,font=\footnotesize,text=figbleu] at (axis cs:2,2.5e-3) {sum $\approx\sqrt{8\pi}$};
\end{axis}
\end{tikzpicture}
\caption{The imposed elbow and the anchored barrier of \cite{P16} (\S\ref{I:ss:exact}). (a)~On a critical slice, height of the upper barrier above $m(k)+y-\frac\gamma2$, divided by $10^3$, as a function of $T_k/T_{\tilde k_\gamma}$: barrier $b_\gamma$ of~\eqref{I:e:bgamma}, of height $10^3\log\min\{T_k,N-T_k\}$ (dashed), and anchored barrier of \cite[\defw~2.2]{P16} (solid), for $T_{\tilde k_\gamma}\approx e^{12}$, $N\ge6\,T_{\tilde k_\gamma}$ and $T_{\tilde k_\gamma}-m(\tilde k_\gamma)$ small compared with $10^3$. The dot marks the elbow at the level $\tilde k_\gamma$, at the height $\gamma-m(\tilde k_\gamma)$, close to $0$ at this scale; the anchored barrier exceeds it by $8295.73$ to $8296.44$ \cite[\lemw~2.5]{P16}, and the two barriers coincide as soon as $T_k\ge2T_{\tilde k_\gamma}-4000$ \cite[\lemw~2.6]{P16}. (b)~The target functions $B$ of~\eqref{I:e:B} (dashed) and those of \cite[\defw~2.3]{P16} (solid), multiplied by $e^y$, for $y=8000$. Left, near $\gamma=y$: the sum of the target functions of the slices without an elbow, at most $\frac e{e-1}(1+y)e^{-y}$ for $\gamma\le y$, is at most $\frac e{e-1}(1+y)^{-1}e^{-y}$ for $\gamma\le\gamma_c=y-2\log(1+y)$ \cite[(2.7)]{P16}. Right, near $\gamma=2y$: profile $e^{-(\gamma-2y)^2/(8\gamma)}$, with standard deviation close to $2\sqrt{2y}$; the sum of the target functions $B$ is of order $(1+y)e^{-y}$, that of the target functions of \cite{P16} is about $\sqrt{8\pi}\,e^{-y}$.}\label{I:f:exact}
\end{figure}

\textbf{Rereading \cite{P08}.} The reading of \cite{P08} defined in \cite[\defw~3.1]{P16} makes three substitutions in it: the conditions $\gamma\le y$ and $\gamma>y$ become $\gamma\le\gamma_c$ and $\gamma>\gamma_c$; on the critical slices, $b_\gamma$ becomes the anchored barrier; $\beta$ and $B$ become the target functions above. Each reread passage is true with the same proof, or with the modifications given in \cite[\propw~3.3]{P16}, or once new estimates are established. These concern the initial step of the critical slices, the ballot bounds under the anchored barrier and the final step with the target functions of \cite{P16}.

If these estimates hold with a constant $K_{\mathrm{ex}}$, Proposition~\ref{I:p:zones}, with constant $K_8$, and assertions (b) and~(c) of Proposition~\ref{I:p:initial} give $\PP_D(\sM_n>m_n+y)\le(10.051\,K_{\mathrm{ex}}+5+K_8)\,e^{c_0}\,e^{-y}$ \cite[\propw~3.4]{P16}, where $c_0$ is the constant of Proposition~\ref{I:p:grid}. This is the analogue of Steps~4 and~5 of the proof of Theorem~\ref{I:t:period}, with $5.025$ instead of $10.1$ and~$8.7$.

\textbf{The initial step} \cite[\S4]{P16}. A critical slice is covered, modulo $2\fp$, by at most $304\log q$ intervals \cite[\lemw~4.4]{P16}. At each centre $t$, the probability that $Z_\gamma(t)$ falls in a window of length $1/\max\{2^{20},\lceil113\gamma\rceil\}$, jointly with the tail of a Taylor form and that of a form carried by larger degrees, is bounded in factorised form \cite[\propw~4.8]{P16}. The bound proceeds via a polynomial majorant of degree at most $n^{0.05}+17N^3\sqrt n\le\frac n8$, its expectation in the local model, and the transfer of Lemma~\ref{I:l:transfer}, which costs $q^{-n/3}$.

In the matrix case, this expectation is computed by exact Gaussianity \cite[\propw~4.7]{ORD}. Here, it rests on an upper local law under tilting \cite[\lemw~4.7]{P16}. Let $\Delta=\max\{2^{20},\lceil113\gamma\rceil\}$. Under a law of the local model exponentially tilted on the primes $P$ of degree at most $2^{\tilde k_\gamma}$, with parameters at most $25\lvert P\rvert^{-1/2}$ in absolute value, the expectation of the window kernel of width $1/\Delta$ of \cite[\lemw~6.2(b)]{P08}, evaluated at $Z_\gamma(t)-v$, is at most $1.023/(\Delta\sqrt\gamma)$ for every $v\in\RR$. This bound uses only the characteristic function of the primes of sufficiently large degree. The tilt bears jointly on $Z_\gamma(t)$ and on the Taylor form; for a single form, it is that of \cite[\lemw~4.1(b), (c)]{P06}.

The bounds of the initial step follow. The probability of failure of the elbow is at most $3.52\cdot10^6\,(\log q)\,\gamma^{-1/2}e^{-\varrho_*}$ \cite[\lemw~4.9]{P16}, with $\gamma^{-1/2}$ instead of the factor $\sqrt\gamma$ of Lemma~\ref{I:l:elbow}, and the crossing of the anchored barrier below the elbow is controlled in the same way \cite[\lemw~4.11]{P16}. The initial step then holds on all slices, with the constant $(1.4\cdot10^7+5\cdot10^4e^{253})\log q+3$ and the target function $\gamma^{-1/2}e^{-\varrho_*}$ on the critical slices \cite[\propw~4.12]{P16}.

\textbf{The ballot under the anchored barrier} \cite[\S5]{P16}. On a critical slice, the clauses (BW), (R2) and (R2$'_{\mathrm{lin}}$) of Proposition~\ref{I:p:ballot} hold for the anchored barrier, with the same constants $C_{\mathrm{BW}}=e^{107}$ and $C_{\mathrm{BU}}=e^{210}$, and with $\gamma^{-1/2}$ instead of $\log(\gamma+2)/\sqrt\gamma$ in (R2) and (R2$'_{\mathrm{lin}}$) \cite[\propw~5.5]{P16}. The proof rereads Appendices~A and~B of \cite{P08} \cite[\propw~5.4]{P16}, following \cite[\S5]{ORD}.

\textbf{Recursion, final step and bound on a slice} \cite[\S6]{P16}. With these bounds, the recursion and the final step (Propositions~\ref{I:p:recursion} and~\ref{I:p:final}) hold with the target functions of \cite{P16}, for odd $n\ge n_0(q)$ \cite[Theorems~6.3 and~6.5]{P16}. On the slices $\gamma>\gamma_c$, Proposition~\ref{I:p:finalR2}, as reread, bounds $\PP_D(A_\gamma)$ by a constant depending only on $q$ times the target function, that is, on the critical slices, without the factor $\log(\gamma+2)$ of Proposition~\ref{I:p:finalR2} \cite[\propw~6.4]{P16}. The bound on a slice follows: a constant depending only on $q$ times the target function \cite[\thmw~6.6]{P16}. For even $n$, these statements hold with their constants multiplied by $194$, the parity entering, as for Theorem~\ref{I:t:period}, only through Proposition~\ref{I:p:fourth}.

\textbf{Assembly} \cite[\S7]{P16}. The constant $C_{\mathrm{ex}}(q)$ of \cite[(7.2)]{P16} is the larger of two numbers: $e^{c_0}$ times the exponential of the threshold in $y$, and $194\,(10.051\,K_{\mathrm{ex}}+5+K_8)\,e^{c_0}$, where $K_{\mathrm{ex}}$ is the maximum of the constants of the previous steps, denoted $K'(q)$ in \cite[(7.1)]{P16}; the factor $194$ covers even $n$. One has $\log C_{\mathrm{ex}}(q)\ge2^{10020}+6\log(q+1)$, and, by \cite[\lemw~10.4]{P08}, $\log n>100\log C_{\mathrm{ex}}(q)$ implies $n\ge n_0(q)$. For $n<n_0(q)$, or for $y$ below the threshold increased by $c_0$, the bound $C_{\mathrm{ex}}(q)e^{-y}$ is therefore trivial, which gives Theorem~\ref{I:t:exact} for every $n\ge2$ and every $0\le y\le\frac N{100}$. Finally, $m_{2g}\ge m_n-\log\frac n{2g}$ and $\frac n{2g}\le2$; the bound centred at $m_{2g}$ follows, with the factor $2$ \cite[\thmw~1.1(ii)]{P16}.

\section{Large deviations; proof of Theorem~\texorpdfstring{\ref{I:t:main}}{1.1}}\label{I:sec:LD}

This section bounds the upper tail for $y$ of order $N$, on the whole period and away from the symmetry points. Subsections~\ref{I:ss:one} and~\ref{I:ss:two} use only \S\S\ref{I:sec:setting}--\ref{I:sec:tools}; \S\ref{I:ss:proofmain} combines their bounds with those of \S\ref{I:sec:period} and proves Theorem~\ref{I:t:main} and Corollary~\ref{I:c:tight}. We use the notation of \S\ref{I:sec:setting}; in particular $\fm(t)$ is defined in~\eqref{I:e:fm}, the forms $\sW_\lambda$ and $\sigma_\lambda^2$ in Definition~\ref{I:d:forms}, the error $\etr=\frac32nq^{-n/14}$ in Corollary~\ref{I:c:moments}, and $S_h(D;t)$ in Proposition~\ref{I:p:sound}.

\subsection{One scale}\label{I:ss:one}

\begin{lemma}[Gaussian domination {\cite[\lemw~3.1]{P10}}]\label{I:l:gauss}
For every finite real family $\lambda=(\lambda_P)$ and every integer $r\ge1$, $\Eloc\bigl(\sW_\lambda^\loc\bigr)^{2r}\le(2r-1)!!\,\sigma_\lambda^{2r}$.
\end{lemma}

\begin{idea}
Expand $(\sW^\loc_\lambda)^{2r}$ over $2r$-tuples of primes. By symmetry and independence, a tuple contributes only if every prime occurs an even number of times $m_P$, and then its contribution $\prod_P\lambda_P^{m_P}\Eloc\xi_P^{m_P}$ is non-negative, with $\Eloc\xi_P^{m_P}=\frac{\lvert P\rvert}{\lvert P\rvert+1}\le(m_P-1)!!$. The same expansion with independent standard Gaussian variables $g_P$ has the factors $(m_P-1)!!$, and $\sum_P\lambda_Pg_P$ is centred Gaussian with variance $\sigma_\lambda^2$. See \cite[\lemw~3.1]{P10}.
\end{idea}

\begin{lemma}[Tail by moments; cf.\ {\cite[\lemw~3.2]{P10}}]\label{I:l:tail}
Let $H\ge1$, $\lambda$ as in Definition~\ref{I:d:forms}, $\sigma^2\ge\sigma_\lambda^2$, $z\ge1$ and $r\ge1$ an integer with $rH\le n/5$. Then
\begin{equation}\label{I:e:tail}
\PP_D(\sW_\lambda\ge z)\le1.5\Bigl(\frac{2r\sigma^2}{e\,z^2}\Bigr)^r+\etr .
\end{equation}
If moreover $\lfloor z^2/(2\sigma^2)\rfloor H\le n/5$, then
\begin{equation}\label{I:e:tailG}
\PP_D(\sW_\lambda\ge z)\le4.1\,e^{-z^2/(2\sigma^2)}+\etr .
\end{equation}
\end{lemma}

\begin{proof}
By Markov's inequality of order $2r$, Corollary~\ref{I:c:moments} with $m=1$ and the exponent $2r$ (licit, as $2rH\le\frac25n$), Lemma~\ref{I:l:gauss} and $z\ge1$,
\[\PP_D(\sW_\lambda\ge z)\le z^{-2r}\EE_D\sW_\lambda^{2r}\le z^{-2r}\bigl(\Eloc(\sW^\loc_\lambda)^{2r}+\etr\bigr)\le(2r-1)!!\,\frac{\sigma^{2r}}{z^{2r}}+\etr .\]
By Robbins' bounds \cite{Rob55}, $(2r)!\le\sqrt{4\pi r}\,(2r/e)^{2r}e^{1/(24r)}$ and $r!\ge\sqrt{2\pi r}\,(r/e)^re^{1/(12r+1)}$; as $12r+1\le24r$, $(2r-1)!!=\frac{(2r)!}{2^rr!}\le\sqrt2\,(2r/e)^r\le1.5(2r/e)^r$. This gives~\eqref{I:e:tail}. For~\eqref{I:e:tailG}, let $r_*=\lfloor z^2/(2\sigma^2)\rfloor$. If $r_*=0$, the right-hand side exceeds $4.1e^{-1}>1$. Otherwise~\eqref{I:e:tail} with $r=r_*$ applies, and $2r_*\sigma^2\le z^2$ gives $(2r_*\sigma^2/(ez^2))^{r_*}\le e^{-r_*}\le e\cdot e^{-z^2/(2\sigma^2)}$; finally $1.5\,e<4.1$.
\end{proof}

\begin{lemma}[Fine grid {\cite[\lemw~3.6]{P10}}]\label{I:l:fine}
Let $\kappa_\flat\in\,]0,\frac1{400}]$, $N\ge e^{40/\kappa_\flat}$, $N\ge120\log q$, and $\Lambda$ real with $N\le\Lambda\le2n\log q/N$. Put
\begin{equation}\label{I:e:fine}
h=\Bigl\lceil\frac n{\kappa_\flat\Lambda}\Bigr\rceil,\qquad R'=\lceil4h\Lambda\rceil,\qquad\cT'=\Bigl\{\frac{2\pi l}{R'\log q}:0\le l<R'\Bigr\},\qquad\delta_\cT=\frac\pi{R'\log q}.
\end{equation}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert\cT'\rvert\le5n/\kappa_\flat$; every $t\in\RR$ is at distance $\le\delta_\cT$ from $\cT'$ modulo $2\fp$; $\delta_\cT\le\frac1{4n\log q}$; and for $a>0$, $\#\{t'\in\cT':s(t')<a\}\le\frac{10\log q}{\pi\kappa_\flat}\,na+2$.
\item If $\lvert t-t'\rvert\le\delta_\cT$, then $\fm(t)\le\fm(t')+\frac12\log2$.
\item $\PP_D\bigl(\sup_{t\in\RR}\lvert\partial_tS_h(D;t)\rvert>h\Lambda\log q\bigr)\le e^{-3\Lambda}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $h\le\frac n{\kappa_\flat\Lambda}+1$, $R'\le\frac{4n}{\kappa_\flat}+4\Lambda+1\le\frac{5n}{\kappa_\flat}$, since $4\Lambda+1\le n$ by $N\ge120\log q$. The step of $\cT'$ is $2\delta_\cT$, and $\delta_\cT\le\frac\pi{4h\Lambda\log q}\le\frac{\pi\kappa_\flat}{4n\log q}\le\frac1{4n\log q}$, as $h\Lambda\ge n/\kappa_\flat$. On the circle $\RR/2\fp\ZZ$, $\{s<a\}$ is the union of two arcs of length $2a$, which contain at most $2(\frac a{\delta_\cT}+1)$ points of $\cT'$, and $\frac{2a}{\delta_\cT}=\frac{2aR'\log q}\pi\le\frac{10\log q}{\pi\kappa_\flat}na$.

(ii) If $s(t')\ge2\delta_\cT$, then $s(t)\ge\frac12s(t')$, and $\log^+\min\{n,2X\}\le\log^+\min\{n,X\}+\log2$ for $X>0$. If $s(t')<2\delta_\cT$, then $\frac1{2s(t')\log q}>\frac1{4\delta_\cT\log q}\ge n$, so $\fm(t')=\frac N2\ge\fm(t)$.

(iii) Put $\theta=t\log q$ and
\[V(\theta)=h^{-1}\partial_\theta S_h=-\sum_{\deg P\le h}\chi_D(P)\varpi_1(\deg P)\frac{\deg P}h\sin(\theta\deg P)\lvert P\rvert^{-1/2}.\]
It is a real trigonometric polynomial of degree $\le h$, its coefficients have modulus $\le\lvert P\rvert^{-1/2}$, and their sum of squares is $\le\sum_{d\le h}d/h^2\le1$ by~\eqref{I:e:Nq}. By Lemma~\ref{I:l:oversampling} with $R=8h$, $\sup\lvert V\rvert\le2\max_{\text{nodes}}\lvert V\rvert$. At each node, Lemma~\ref{I:l:tail} applied to $\pm V$, with $H=h$, $\sigma^2=1$, $z=\Lambda/2$ and $r=\lfloor n/(5h)\rfloor$, gives $\PP_D(\lvert V\rvert\ge\Lambda/2)\le3(8r/(e\Lambda^2))^r+2\etr$. As $\kappa_\flat\Lambda\le\frac n5$ (by $\Lambda\le2n\log q/N$ and $N\ge120\log q$), $\frac n{\kappa_\flat\Lambda}\le h\le\frac65\cdot\frac n{\kappa_\flat\Lambda}$, so $\frac{\kappa_\flat\Lambda}6-1\le r\le\frac{\kappa_\flat\Lambda}5$; as $\kappa_\flat\Lambda\ge\kappa_\flat N\ge42$, the base is $\le\kappa_\flat/\Lambda<1$, and the main term is $\le3\exp(-\frac{\kappa_\flat\Lambda}7\log\frac\Lambda{\kappa_\flat})\le3e^{-5\Lambda}$, as $\log\frac\Lambda{\kappa_\flat}\ge\log N\ge\frac{40}{\kappa_\flat}$. The union over the $8h\le8n+8$ nodes costs at most $24(n+1)e^{-5\Lambda}+16(n+1)\etr$. Now $n\le e^\Lambda$; $n\ge400$, so $\etr\le q^{-n/20}$ (Corollary~\ref{I:c:moments}); and $q^{-n/20}\le e^{-6\Lambda}$, as $6\Lambda\le12n\log q/N\le\frac1{20}n\log q$. With $n+1\le2e^\Lambda$, the cost is therefore $\le48e^{-4\Lambda}+32e^{-5\Lambda}\le80e^{-4\Lambda}\le e^{-3\Lambda}$, as $e^\Lambda\ge80$. Outside this event, $\sup\lvert\partial_tS_h\rvert=h\log q\sup\lvert V\rvert\le h\Lambda\log q$.
\end{proof}

For $\kappa_\flat\in\,]0,\frac1{400}]$, let $N_*(\kappa_\flat,q)$ be the least real such that, for $N\ge N_*(\kappa_\flat,q)$: $N\ge e^{40/\kappa_\flat}$, $N\ge120\log q$, $n\ge n_0(q)$ of Lemma~\ref{I:l:det}, and
\begin{equation}\label{I:e:Nstar}
\log\frac{5e\kappa_\flat N}{2(\log(40/\kappa_\flat)+1)}\ge\frac{35}{\kappa_\flat},\qquad4(2N+16)\le\sqrt{nN}\,e^{-N/3},\qquad\frac{30n}{\kappa_\flat}\,\etr\le q^{-n/20}.
\end{equation}
Each condition holds for $N$ large enough.

\begin{proposition}[Pointwise reduction {\cite[\propw~3.7]{P10}}]\label{I:p:red}
Let $\kappa_\flat\in\,]0,\frac1{400}]$, $N\ge N_*(\kappa_\flat,q)$, $N\le\Lambda\le2n\log q/N$, and $\cT'$, $\delta_\cT$ as in~\eqref{I:e:fine}. For $\cO\subset\RR$, let $\cT'_\cO$ be the set of $t'\in\cT'$ at distance $\le\delta_\cT$ from $\cO$ modulo $2\fp$, and put $\Lambda^-=(1-2\kappa_\flat)\Lambda-\frac12\log N-9$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $\Lambda\le\frac14\sqrt{nN}$, then
\begin{cadre}
\[\PP_D\Bigl(\sup_{t\in\cO}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>\Lambda\Bigr)\le3e^{-2\Lambda}+4.1\sum_{t'\in\cT'_\cO}\exp\Bigl(-\frac{(\Lambda^--\fm(t'))^2}{N+2\fm(t')+6}\Bigr).\]
\end{cadre}
\item If $\Lambda>\frac14\sqrt{nN}$, then $\PP_D(\sM_n>\Lambda)\le3e^{-2\Lambda}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $h$ as in~\eqref{I:e:fine}; then $\frac{n'}h\le\frac nh\le\kappa_\flat\Lambda$ and $h\le n$.

\emph{Step 1: pointwise inequality.} By Proposition~\ref{I:p:sound}, Lemma~\ref{I:l:env}~(i) and Lemma~\ref{I:l:powers}, for every $t\in\RR$,
\[\log\lvert L(\tfrac12+it,\chi_D)\rvert\le\kappa_\flat\Lambda+S_h(D;t)+\fm(t)+\tfrac12\log N+6.3.\]

\emph{Step 2: discretization.} Let $\cE_\partial$ be the event $\sup_t\lvert\partial_tS_h\rvert\le h\Lambda\log q$; by Lemma~\ref{I:l:fine}~(iii), $\PP_D(\cE_\partial^c)\le e^{-3\Lambda}$. Let $t\in\cO$ and $t'\in\cT'_\cO$ with $\lvert t-t'\rvert\le\delta_\cT$ modulo $2\fp$; $S_h$ and $\fm$ are $2\fp$-periodic. On $\cE_\partial$, $S_h(t)\le S_h(t')+\delta_\cT h\Lambda\log q\le S_h(t')+\frac\pi4$, as $\delta_\cT h\Lambda\log q=\pi h\Lambda/R'\le\frac\pi4$. With Lemma~\ref{I:l:fine}~(ii), on $\cE_\partial$:
\[\log\lvert L(\tfrac12+it,\chi_D)\rvert\le\kappa_\flat\Lambda+S_h(t')+\fm(t')+\tfrac12\log N+7.7.\]

\emph{Step 3: splitting.} Let $r_\Lambda=\lfloor\Lambda^2/N\rfloor+1$ and $h_1=\lfloor n/(5r_\Lambda)\rfloor$ in case~(a), $h_1=\lfloor n/(5\lceil\Lambda\rceil)\rfloor$ in case~(b), and $H_1=\min\{h_1,h\}$. Write $S_h=S'+S''$, where $S'$ carries the primes of degree $\le H_1$ and $S''$ those of degree in $]H_1,h]$. On $\cE_\partial$, the event $\{\sup_\cO\log\lvert L\rvert>\Lambda\}$ is contained in the union over $t'\in\cT'_\cO$ of $\{S'(t')\ge\Lambda^--\fm(t')\}$ and $\{S''(t')\ge\kappa_\flat\Lambda\}$: if $S''(t')<\kappa_\flat\Lambda$, Step~2 gives $S'(t')>\Lambda-2\kappa_\flat\Lambda-\frac12\log N-7.7-\fm(t')\ge\Lambda^--\fm(t')$.

\emph{Step 4: the part $S''$.} If $H_1=h$, it vanishes. Otherwise its coefficients have sum of squares $\le\sum_{h_1<d\le h}\frac1d\le\log\frac h{h_1}+1$. In case~(a), $r_\Lambda\le\frac n{16}+1$ gives $h_1\ge\frac n{10r_\Lambda}$, and $r_\Lambda\le2\Lambda^2/N$ gives $h_1\ge\frac{nN}{20\Lambda^2}$; with $h\le\frac{2n}{\kappa_\flat\Lambda}$, $\frac h{h_1}\le\frac{40\Lambda}{\kappa_\flat N}$. In case~(b), $h_1\ge\frac n{6\Lambda}$, as $n/\Lambda\ge N/(2\log q)\ge60$, so again $\frac h{h_1}\le\frac{12}{\kappa_\flat}\le\frac{40\Lambda}{\kappa_\flat N}$. The variance is thus $\le\sigma_\Lambda^2:=\log\frac{40\Lambda}{\kappa_\flat N}+1$. Lemma~\ref{I:l:tail}, with $H=h$, $z=\kappa_\flat\Lambda$ and $r=\lfloor n/(5h)\rfloor\in[\frac{\kappa_\flat\Lambda}7,\frac{\kappa_\flat\Lambda}5]$, gives $\PP_D(S''(t')\ge\kappa_\flat\Lambda)\le1.5(\frac{2\sigma_\Lambda^2}{5e\kappa_\flat\Lambda})^{\kappa_\flat\Lambda/7}+\etr$. As $\Lambda\mapsto\Lambda/\sigma_\Lambda^2$ increases on $[N,\infty[$, the first condition of~\eqref{I:e:Nstar} bounds the first term by $1.5e^{-5\Lambda}$. By the last condition of~\eqref{I:e:Nstar} and $\Lambda\le2n\log q/N$, the union over the $\le5n/\kappa_\flat$ points of $\cT'$ costs at most $e^{-2\Lambda}$.

\emph{Step 5, case (a): the part $S'$.} By Lemma~\ref{I:l:env}~(ii), its coefficients have sum of squares $\le\sigma_+^2:=\frac N2+\fm(t')+2.6$, and $2\sigma_+^2\le N+2\fm(t')+6$. As $\fm\le\frac N2$, $\Lambda\ge N$ and $N\ge e^{40/\kappa_\flat}$, we have $\Lambda^--\fm(t')\ge\Lambda/3\ge1$. Moreover $\lfloor(\Lambda^--\fm(t'))^2/(2\sigma_+^2)\rfloor\le\Lambda^2/N<r_\Lambda$, so $\lfloor(\Lambda^--\fm(t'))^2/(2\sigma_+^2)\rfloor H_1\le r_\Lambda h_1\le n/5$. Hence, by~\eqref{I:e:tailG}, $\PP_D(S'(t')\ge\Lambda^--\fm(t'))\le4.1\exp(-\frac{(\Lambda^--\fm(t'))^2}{N+2\fm(t')+6})+\etr$. The terms $\etr$ summed over $\cT'$, the event $\cE_\partial^c$ and Step~4 cost at most $3e^{-2\Lambda}$ in total.

\emph{Step 5, case (b).} Take $\cO=\RR$. By Lemma~\ref{I:l:env}~(ii), the variance of $S'(t')$ is $\le\log h_1+2.6\le\log\frac n\Lambda+2.6\le\frac N2+4$, since $\frac n\Lambda<4\sqrt{n/N}$. We have $\Lambda^--\fm(t')\ge\Lambda/2$, as $\Lambda>\frac14\sqrt{nN}\ge4N$. Inequality~\eqref{I:e:tail} with $r=\lceil\Lambda\rceil$ (licit, as $rH_1\le n/5$) gives $\PP_D(S'(t')\ge\Lambda^--\fm(t'))\le1.5(\frac{2N+16}\Lambda)^\Lambda+\etr$. By the second condition of~\eqref{I:e:Nstar}, $\frac{2N+16}\Lambda\le\frac{4(2N+16)}{\sqrt{nN}}\le e^{-N/3}$, so this term is $\le1.5e^{-5\Lambda}$. The union over $\cT'$, Step~4 and $\cE_\partial^c$ give $3e^{-2\Lambda}$.
\end{proof}

For $\fb,c\in\RR$ and $\kappa_\flat\ge0$ put $\fs=(1-2\kappa_\flat)(1+\fb)$ and
\begin{equation}\label{I:e:Qk}
Q_{\kappa_\flat}(\fb,c)=(1+c)\Bigl[(1-c)+\fb-\frac{(\fs-c/2)^2}{1+c}\Bigr]=1+\fb-\fs^2+c(\fs+\fb)-\tfrac54c^2 .
\end{equation}
For $\kappa_\flat=0$, $Q_0(\fb,c)=-\fb-\fb^2+c(1+2\fb)-\frac54c^2$; for fixed $\fb$, it is concave in $c$, increasing on $]-\infty,\frac25(1+2\fb)]$, with maximum $\frac15(1-\fb-\fb^2)$. Moreover $Q_{\kappa_\flat}-Q_0=(1+\fb)^2(4\kappa_\flat-4\kappa_\flat^2)-2\kappa_\flat c(1+\fb)\le4\kappa_\flat(1+\fb)^2$ for $c\ge0$ and $\fb\ge-1$.

\begin{lemma}[Exponent {\cite[\lemw~3.8]{P10}}]\label{I:l:exp}
Let $\fb_\star=\frac{\sqrt5-1}2$, $\fb_1>\fb_\star$, $\fe_1=\frac15(\fb_1^2+\fb_1-1)>0$, $\bar\kappa_\flat=\min\{\fe_1/25,\frac1{400}\}$, and $\fe(\fb)=\frac14\fe_1$ if $\fb\le\frac34$, $\fe(\fb)=\frac{\fb^2}{36}$ if $\fb>\frac34$. For $0\le\kappa_\flat\le\bar\kappa_\flat$, $\fb\ge\fb_1$ and $c\in[0,1]$,
\begin{equation}\label{I:e:exp}
(1-c)-\frac{(\fs-c/2)^2}{1+c}\le-\fb-\fe(\fb).
\end{equation}
Let finally $0\le\kappa_\flat\le\frac1{400}$, $-\frac12\le\fb<\fb_\star$ and $c^*=\frac25(1+2\fb)$. Then $c^*\in[0,1]$ and
\begin{equation}\label{I:e:enc}
0<\frac{1-\fb-\fb^2}{5(1+c^*)}\le(1-c^*)-\frac{(\fs-c^*/2)^2}{1+c^*}+\fb\le\frac{1-\fb-\fb^2}{5(1+c^*)}+4\kappa_\flat(1+\fb)^2 ;
\end{equation}
in particular~\eqref{I:e:exp} fails at $c=c^*$, even without the term $\fe(\fb)$.
\end{lemma}

\begin{proof}
The left-hand side of~\eqref{I:e:exp} plus $\fb$ equals $Q_{\kappa_\flat}(\fb,c)/(1+c)$. If $\fb\le\frac34$, then $\frac25(1+2\fb)\le1$ and $\max_{[0,1]}Q_0(\fb,\cdot)=\frac15(1-\fb-\fb^2)\le-\fe_1$, as $\fb\mapsto\fb^2+\fb$ increases. If $\fb>\frac34$, then $\max_{[0,1]}Q_0(\fb,\cdot)=Q_0(\fb,1)=-(\fb-\frac12)^2\le-\frac{\fb^2}9$. For $\fb\le\frac34$, $4\kappa_\flat(1+\fb)^2\le12.25\,\kappa_\flat\le\frac12\fe_1$; for $\fb>\frac34$, $(1+\fb)^2\le\frac{49}9\fb^2$ and $4\kappa_\flat(1+\fb)^2\le\frac{\fb^2}{18}$. In both cases $Q_{\kappa_\flat}\le-2\fe(\fb)<0$, and $1+c\le2$ gives~\eqref{I:e:exp}.

For~\eqref{I:e:enc}: $0\le1+2\fb<\frac52$ gives $c^*\in[0,1]$, and the middle term equals $Q_{\kappa_\flat}(\fb,c^*)/(1+c^*)$ with $1\le1+c^*\le2$. We have $Q_0(\fb,c^*)=\frac15(1-\fb-\fb^2)>0$, as $\fb^2+\fb-1<0$ on $[-\frac12,\fb_\star[$. Further $Q_{\kappa_\flat}-Q_0=2\kappa_\flat(1+\fb)(2(1-\kappa_\flat)(1+\fb)-c^*)$, and $2(1-\kappa_\flat)(1+\fb)-c^*=(\frac85-2\kappa_\flat)+(\frac65-2\kappa_\flat)\fb\ge1-\kappa_\flat>0$ for $\fb\ge-\frac12$; so $Q_0(\fb,c^*)\le Q_{\kappa_\flat}(\fb,c^*)\le Q_0(\fb,c^*)+4\kappa_\flat(1+\fb)^2$, and we divide by $1+c^*\ge1$.
\end{proof}

\begin{theorem}[Whole period, large $y$ {\cite[\thmw~3.9]{P10}}]\label{I:t:per}
Let $\fb_1>\frac{\sqrt5-1}2$. There is $C=C(q,\fb_1)$ such that, for every $n\ge2$ and every $y\ge\fb_1\log n$,
\begin{cadre}
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C\,e^{-y}.\]
\end{cadre}
\end{theorem}

\begin{proof}
Take $\kappa_\flat=\bar\kappa_\flat$ (Lemma~\ref{I:l:exp}) and a threshold $N_{\mathrm{per}}\ge N_*(\kappa_\flat,q)$, fixed in Step~4.

\emph{Step 1: $N<N_{\mathrm{per}}$.} By Lemma~\ref{I:l:det}, $\sM_n\le(n-1)\log2$, and $m_n\ge0$; the probability vanishes for $y>n\log2$, and for $y\le n\log2<e^{N_{\mathrm{per}}}$ the bound is trivial once $C\ge\exp(e^{N_{\mathrm{per}}})$.

\emph{Step 2: $N\ge N_{\mathrm{per}}$, extreme cases.} Let $\Lambda=m_n+y$; then $\Lambda\ge N$, as $\fb_1N\ge\frac34\log N$. If $\Lambda>2n\log q/N$, the probability vanishes (Lemma~\ref{I:l:det}). If $\Lambda>\frac14\sqrt{nN}$, Proposition~\ref{I:p:red}~(b) gives $3e^{-2\Lambda}\le3e^{-y}$.

\emph{Step 3: case (a), packets.} We apply Proposition~\ref{I:p:red}~(a) with $\cO=\RR$. For $0\le\fm\le\frac N2$, the quantity $(\Lambda^--\fm)^2/(N+2\fm+6)$ decreases in $\fm$, as $\Lambda^-\ge\frac N2$; each term of the sum therefore increases with $\fm(t')$. Let $\cT'_k=\{t'\in\cT':\lfloor2\fm(t')\rfloor=k\}$, $0\le k\le\lfloor N\rfloor$, and $u_k=\min\{\frac{k+1}2,\frac N2\}$, so that $\fm\le u_k$ on $\cT'_k$. For $k\ge1$, $\fm(t')\ge\frac k2$ implies $s(t')<e^{-k}$; by Lemma~\ref{I:l:fine}~(i), $\lvert\cT'_k\rvert\le C_\kappa(ne^{-k}+1)$ with $C_\kappa=5\log q/\kappa_\flat$, which also holds for $k=0$. As $k\ge2u_k-1$, $ne^{-k}+1\le2e\,e^{N-2u_k}$, and the sum of Proposition~\ref{I:p:red}~(a) is at most
\[2eC_\kappa\sum_k\exp\Bigl((N-2u_k)-\frac{(\Lambda^--u_k)^2}{N+2u_k+6}\Bigr).\]

\emph{Step 4: exponent.} Put $\fb=y/N$, $c=2u_k/N\in[0,1]$ and $\rho_N=\Lambda^--\fs N$; then $\lvert\rho_N\rvert\le\frac54\log N+9$. Since $(\Lambda^--u)^2\ge(\fs N-u)^2-2\lvert\rho_N\rvert(\fs N-u)$, $\frac1{N+2u+6}\ge\frac1{N+2u}-\frac6{(N+2u)^2}$ and $\frac{\fs N-u}{N+2u}\le\fs\le1+\fb$,
\[\frac{(\Lambda^--u_k)^2}{N+2u_k+6}\ge N\frac{(\fs-c/2)^2}{1+c}-6(1+\fb)^2-2(1+\fb)\bigl(\tfrac54\log N+9\bigr).\]
By Lemma~\ref{I:l:exp}, the exponent of the $k$-th term is $\le-y-\fe(\fb)N+6(1+\fb)^2+(1+\fb)(\frac52\log N+18)$. Choose $N_{\mathrm{per}}$ so that $\fe(\fb)N\ge6(1+\fb)^2+(1+\fb)(\frac52\log N+18)+\log(N+2)$ for all $\fb\ge\fb_1$ and $N\ge N_{\mathrm{per}}$; this is possible, since $\fe(\fb)=\frac{\fe_1}4$ for $\fb\le\frac34$ and $\fe(\fb)=\frac{\fb^2}{36}$ for $\fb>\frac34$, while the right-hand side is $O((1+\fb)^2\log N)$. There are at most $N+2$ packets, so the sum is $\le e^{-y}$, and the probability is $\le3e^{-2\Lambda}+4.1\cdot2eC_\kappa e^{-y}$.
\end{proof}

\begin{theorem}[Away from the symmetry points {\cite[\thmw~3.10]{P10}}]\label{I:t:far}
There is $C=C(q)$ such that, for every $n\ge2$, every integer $\gamma_0\ge0$ and every $y\ge\max\{\frac1{200}\log n,3\gamma_0\}$,
\begin{cadre}
\[\PP_D\Bigl(\sup_{t:\,s(t)\ge e^{-\gamma_0}}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>m_n+y\Bigr)\le C\,e^{\gamma_0-2y}.\]
\end{cadre}
\end{theorem}

\begin{proof}
Take $\kappa_\flat=3\cdot10^{-7}$ and $N_{\mathrm{mac}}\ge N_*(\kappa_\flat,q)$ fixed in Step~3. Step~1 and the extreme cases of Step~2 of the proof of Theorem~\ref{I:t:per} apply unchanged, with $C\ge\exp(2e^{N_{\mathrm{mac}}})$ and $3e^{-2\Lambda}\le3e^{-2y}$, since $\Lambda=m_n+y\ge y$ and $\Lambda\ge N$.

\emph{Step 1: the points.} Let $\cO=\{s\ge e^{-\gamma_0}\}$ and $t'\in\cT'_\cO$. If $e^{-\gamma_0}\ge2\delta_\cT$, then $s(t')\ge\frac12e^{-\gamma_0}$, so $\frac1{2s(t')\log q}\le e^{\gamma_0}$ and $\fm(t')\le\frac{\gamma_0}2$. Otherwise $e^{-\gamma_0}<2\delta_\cT\le\frac1{2n}$, so $\gamma_0>N$ and $\fm(t')\le\frac N2<\frac{\gamma_0}2$. We group the $t'$ as in Step~3 of the proof of Theorem~\ref{I:t:per}, now with $u_k=\min\{\frac{k+1}2,\frac N2,\frac{\gamma_0}2\}$ and $k\le\gamma_0$; the sum of Proposition~\ref{I:p:red}~(a) is $\le2eC_\kappa\sum_{k\le\gamma_0}\exp\bigl((N-2u_k)-\frac{(\Lambda^--u_k)^2}{N+2u_k+6}\bigr)$.

\emph{Step 2: exponent.} Put $\fb=y/N\ge\frac1{200}$, $Z=N+y-u$ and $\delta'=2\kappa_\flat(N+y)+\frac54\log N+9$, so that $\Lambda^--u\ge Z-\delta'$. As in Step~4 of the proof of Theorem~\ref{I:t:per}, with $\frac Z{N+2u}\le1+\fb$,
\[\frac{(\Lambda^--u)^2}{N+2u+6}\ge\frac{Z^2}{N+2u}-6(1+\fb)^2-4\kappa_\flat(1+\fb)^2N-2(1+\fb)\bigl(\tfrac54\log N+9\bigr).\]
The identity $Z=(N+2u)+(y-3u)$ gives $(N-2u)-\frac{Z^2}{N+2u}=2u-2y-\frac{(y-3u)^2}{N+2u}$. As $2u\le\gamma_0\le\frac y3$, $y-3u\ge\frac y2$, and $N+2u\le N\min\{1+\frac\fb3,2\}$; hence $\frac{(y-3u)^2}{N+2u}\ge\frac{\fb^2N}8$. As $1+\fb\le201\fb$, $4\kappa_\flat(1+\fb)^2<\frac{\fb^2}{16}$. The exponent of the $k$-th term is therefore $\le2u_k-2y-\frac{\fb^2N}{16}+6(1+\fb)^2+2(1+\fb)(\frac54\log N+9)$.

\emph{Step 3: sum.} Choose $N_{\mathrm{mac}}$ so that $\frac{\fb^2N}{16}\ge6(1+\fb)^2+2(1+\fb)(\frac54\log N+9)$ for all $\fb\ge\frac1{200}$ and $N\ge N_{\mathrm{mac}}$. As $2u_k\le k+1$ for $k<\gamma_0$ and $2u_{\gamma_0}\le\gamma_0$, $\sum_{k\le\gamma_0}e^{2u_k}\le(\frac e{e-1}+1)e^{\gamma_0}\le2.6\,e^{\gamma_0}$. The probability is therefore $\le3e^{-2y}+4.1\cdot2eC_\kappa\cdot2.6\,e^{\gamma_0-2y}$.
\end{proof}

\subsection{Two scales}\label{I:ss:two}

Figure~\ref{I:f:scales} shows why a second scale is needed near the symmetry points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=12.5cm,height=6.2cm,xmin=0.3,xmax=1,ymin=-0.3,ymax=0.06,
  xlabel={$c$},ylabel={$E_\fb(c)$},
  xtick={0.3,0.5,0.51,0.7,0.84,1},xticklabels={$0.3$,,$0.51$,$0.7$,$c^*$,$1$},
  ytick={-0.3,-0.2,-0.1,0},yticklabels={$-0.3$,$-0.2$,$-0.1$,$0$},
  tick label style={font=\scriptsize},label style={font=\footnotesize},
  axis lines=left,clip=true]
\addplot[fill=figvert!15,draw=none,forget plot] coordinates {(0.3,-0.3) (0.51,-0.3) (0.51,0.06) (0.3,0.06)} -- cycle;
\addplot[black!45,densely dotted,forget plot] coordinates {(0.3,0) (1,0)};
\addplot[black!45,densely dotted,forget plot] coordinates {(0.5,-0.3) (0.5,0.06)};
\addplot[thick,figorange,domain=0.3:1,samples=80] {(-0.55-0.55^2+x*(1+2*0.55)-1.25*x^2)/(1+x)};
\addplot[thick,black,densely dashed,domain=0.3:1,samples=80] {(-0.618034-0.618034^2+x*(1+2*0.618034)-1.25*x^2)/(1+x)};
\addplot[thick,figbleu!70,domain=0.3:1,samples=80] {(-0.75-0.75^2+x*(1+2*0.75)-1.25*x^2)/(1+x)};
\addplot[thick,figbleu,domain=0.3:1,samples=80] {(-0.9-0.9^2+x*(1+2*0.9)-1.25*x^2)/(1+x)};
\addplot[black!45,densely dotted,forget plot] coordinates {(0.84,-0.3) (0.84,0.016)};
\node[font=\scriptsize,figorange,anchor=south] at (axis cs:0.84,0.018) {$\fb=0.55$};
\node[font=\scriptsize,anchor=west] at (axis cs:0.905,0.012) {$\fb_\star$};
\node[font=\scriptsize,figbleu!70,anchor=west] at (axis cs:0.92,-0.05) {$\fb=0.75$};
\node[font=\scriptsize,figbleu,anchor=west] at (axis cs:0.85,-0.13) {$\fb=0.9$};
\node[font=\scriptsize,figvert!50!black,align=center] at (axis cs:0.405,-0.255) {one scale};
\node[font=\scriptsize,black!70,align=center] at (axis cs:0.67,-0.255) {$c>\frac12$: two scales if $\fb<\fb_\star$};
\end{axis}
\end{tikzpicture}
\caption{The excess exponent of a single scale, with $\kappa_\flat=0$. A point $t'$ of the fine grid with bonus $\fm(t')\approx\frac c2N$ ($c\in[0,1]$; $c$ close to $1$ means $s(t')$ of order $\frac1n$) lies in a packet of about $n^{1-c}$ points, and the bound of Proposition~\ref{I:p:red}(a) for $\Lambda=m_n+y$, $y=\fb N$, gives each of them the weight $\exp(-N(1+\fb-\frac c2)^2/(1+c))$ up to lower-order factors. The packet thus contributes about $e^{-y+NE_\fb(c)}$, with $E_\fb(c)=(1-c)-\frac{(1+\fb-c/2)^2}{1+c}+\fb$, drawn here for $\fb=0.55$, $\fb_\star=\frac{\sqrt5-1}2$, $\fb=0.75$ and $\fb=0.9$. One has $E_\fb<0$ for every $c$ when $\fb>\fb_\star$ (Lemma~\ref{I:l:exp}, Theorem~\ref{I:t:per}), and for $c\le0.51$ when $\fb\ge\frac12$ (Lemma~\ref{I:l:one}, shaded). For $\frac12\le\fb<\fb_\star$, $E_\fb>0$ near $c^*=\frac25(1+2\fb)$ ($c^*=0.84$ for $\fb=0.55$): there the field splits into a part common to the points near a symmetry point and a local part (Lemma~\ref{I:l:packet}), and the joint tail of the two parts (Lemma~\ref{I:l:joint}) gives a negative exponent (Lemma~\ref{I:l:two}, Theorem~\ref{I:t:two}).}\label{I:f:scales}
\end{figure}

\begin{lemma}[Joint tail {\cite[\lemw~4.1]{P10}}]\label{I:l:joint}
Let $H\ge1$, and let $\lambda$, $\lambda'$ be as in Definition~\ref{I:d:forms}, supported on disjoint sets of primes of degree $\le H$. Let $\sigma_1^2\ge\sigma_\lambda^2$ and $\sigma_2^2\ge\sigma_{\lambda'}^2$ be positive, $z_1,z_2\ge1$, $r_i=\lfloor z_i^2/(2\sigma_i^2)\rfloor$, and assume $(r_1+r_2)H\le n/5$. Then
\[\PP_D\bigl(\sW_\lambda\ge z_1,\ \sW_{\lambda'}\ge z_2\bigr)\le16.7\exp\Bigl(-\frac{z_1^2}{2\sigma_1^2}-\frac{z_2^2}{2\sigma_2^2}\Bigr)+\etr .\]
\end{lemma}

\begin{proof}
On the event, the non-negative variable $(\sW_\lambda/z_1)^{2r_1}(\sW_{\lambda'}/z_2)^{2r_2}$ is $\ge1$. By Markov's inequality and Corollary~\ref{I:c:moments}, licit as $(2r_1+2r_2)H\le\frac25n$, the probability is at most
\[z_1^{-2r_1}z_2^{-2r_2}\,\Eloc\bigl[(\sW^\loc_\lambda)^{2r_1}(\sW^\loc_{\lambda'})^{2r_2}\bigr]+\etr .\]
The two local forms involve disjoint families of $\xi_P$, hence are independent, and Lemma~\ref{I:l:gauss} bounds the local expectation by $(2r_1-1)!!\sigma_1^{2r_1}(2r_2-1)!!\sigma_2^{2r_2}$, with $(-1)!!=1$. If $r_i\ge1$, Robbins' bound and $2r_i\sigma_i^2\le z_i^2$ give $(2r_i-1)!!\sigma_i^{2r_i}z_i^{-2r_i}\le1.5e^{-r_i}\le1.5e\cdot e^{-z_i^2/(2\sigma_i^2)}$; if $r_i=0$, the factor is $1\le e\cdot e^{-z_i^2/(2\sigma_i^2)}$. Finally $(1.5e)^2<16.7$.
\end{proof}

\begin{lemma}[One-scale exponent {\cite[\lemw~4.2]{P10}}]\label{I:l:one}
Let $\fb\in[\frac12,1]$, $c\in[0,0.51]$ and $\kappa_\flat\in[0,\frac1{40000}]$. Then $(1-c)-\frac{(\fs-c/2)^2}{1+c}\le-\fb-0.033$.
\end{lemma}

\begin{proof}
By~\eqref{I:e:Qk}, $Q_{\kappa_\flat}-Q_0\le4\kappa_\flat(1+\fb)^2\le16\kappa_\flat$. As $\frac25(1+2\fb)\ge\frac45>0.51$, $Q_0(\fb,c)\le Q_0(\fb,0.51)=-\fb^2+0.02\fb+0.184875$, which decreases on $[\frac12,1]$ and equals $-0.055125$ at $\fb=\frac12$. Hence $Q_{\kappa_\flat}\le-0.0547$, and the left-hand side plus $\fb$ is $Q_{\kappa_\flat}/(1+c)\le-0.0547/1.51<-0.033$.
\end{proof}

\begin{lemma}[Two-scale exponent {\cite[\lemw~4.3]{P10}}]\label{I:l:two}
Let $\eta\in\,]0,\frac1{10}]$, $\fb\in[\frac12+\eta,1]$, $c\in[\frac12,1]$, $\varepsilon_\eta\in\,]0,\frac{\eta^2}{50}]$ and $\mathfrak u\ge0$. Put $\mathfrak u_\fb=\fb+\frac c2-2\varepsilon_\eta$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $\mathfrak u\ge\mathfrak u_\fb$, then $\dfrac{\mathfrak u^2}{2(c+\varepsilon_\eta)}\ge\fb+\dfrac{\eta^2}4$.
\item If $\mathfrak u<\mathfrak u_\fb$, then $\Delta_{\mathfrak u}:=1+\fb-\frac c2-\varepsilon_\eta-\mathfrak u>1-c+\varepsilon_\eta$ and
\[\frac{\mathfrak u^2}{2(c+\varepsilon_\eta)}+\frac{\Delta_{\mathfrak u}^2}{1-c+\varepsilon_\eta}-(1-c)\ge\fb+\frac{\eta^2}4 .\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\varepsilon=\varepsilon_\eta$ in this proof.

(a) Let $p=\fb+\frac c2\in[\frac34,\frac32]$. Then $\mathfrak u\ge p-2\varepsilon>0$, $\mathfrak u^2\ge p^2-6\varepsilon$ and $\frac1{2(c+\varepsilon)}\ge\frac{1-2\varepsilon}{2c}$, so $\frac{\mathfrak u^2}{2(c+\varepsilon)}\ge\frac{p^2}{2c}-\varepsilon(\frac{p^2}c+\frac3c)\ge\frac{p^2}{2c}-10.5\,\varepsilon$. Since $p^2=(\fb-\frac c2)^2+2\fb c$ and $\fb-\frac c2\ge\eta$, $\frac{p^2}{2c}\ge\fb+\frac{\eta^2}2$; and $10.5\,\varepsilon\le\frac{\eta^2}4$.

(b) Let $c'=c+\varepsilon$, $\tau=1-c+\varepsilon>0$ and $K'=1+\fb-\frac c2-\varepsilon$, so that $\Delta_{\mathfrak u}=K'-\mathfrak u$ and $K'-\mathfrak u_\fb=\tau$; hence $\Delta_{\mathfrak u}>\tau$. The convex function $g(\mathfrak u)=\frac{\mathfrak u^2}{2c'}+\frac{(K'-\mathfrak u)^2}\tau-(1-c)$ attains its minimum $\frac{K'^2}{2c'+\tau}-(1-c)$ at $\mathfrak u_o=\frac{2c'K'}{2c'+\tau}$, and $\mathfrak u_o<\mathfrak u_\fb$ if and only if $\fb>\frac32c+4\varepsilon$. If $\mathfrak u_o\ge\mathfrak u_\fb$, then $g(\mathfrak u)\ge g(\mathfrak u_\fb)=\frac{\mathfrak u_\fb^2}{2c'}+\varepsilon\ge\fb+\frac{\eta^2}4$ by~(a). If $\mathfrak u_o<\mathfrak u_\fb$, then $\fb>\frac34$ and $c<\frac23\fb$; with $K=1+\fb-\frac c2\in[1,\frac74]$, $K'^2\ge K^2-3.5\varepsilon$ and $K^2-(1+\fb-c)(1+c)=-Q_0(\fb,c)$. As $\frac25(1+2\fb)\ge1>\frac23\fb$, $Q_0(\fb,c)\le Q_0(\fb,\frac23\fb)=-\frac\fb3-\frac{2\fb^2}9\le-0.375$. Since $3\varepsilon(1+\fb-c)\le4.5\varepsilon$, $1+c+3\varepsilon\le2.1$ and $\varepsilon\le\frac1{5000}$,
\[g(\mathfrak u)-\fb\ge\frac{K'^2-(1+\fb-c)(1+c+3\varepsilon)}{1+c+3\varepsilon}\ge\frac{0.375-8\varepsilon}{2.1}\ge0.17\ge\frac{\eta^2}4.\qedhere\]
\end{proof}

\begin{lemma}[Packets near a symmetry point {\cite[\lemw~4.4]{P10}}]\label{I:l:packet}
Let $\kappa_\flat\in\,]0,\frac12[$, $N\ge1$, $k$ an integer with $\frac N2<k\le N$, $H_1\le n$ an integer and $t'\in\RR$ with $\frac k2\le\fm(t')<\frac{k+1}2$. Let $t_0\in\fp\ZZ$ with $\lvert t'-t_0\rvert=s(t')$ and $H_{\mathrm{cl}}=\lfloor e^{k-\kappa_\flat N}\rfloor$. Then $H_{\mathrm{cl}}\ge1$, and:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $s(t')\log q\le\frac12e^{-k}$, and $\lvert a_P(t')-a_P(t_0)\rvert\le\frac18e^{-2\kappa_\flat N}\lvert P\rvert^{-1/2}$ for $\deg P\le H_{\mathrm{cl}}$;
\item $\sum_{\deg P\le H_{\mathrm{cl}}}a_P(t_0)^2\le k+1$ and $\sum_{\deg P\le H_{\mathrm{cl}}}(a_P(t')-a_P(t_0))^2\le e^{-4\kappa_\flat N}N$;
\item $\sum_{H_{\mathrm{cl}}<\deg P\le H_1}a_P(t')^2\le\frac12(N-k)+\kappa_\flat N+2.8$.
\end{enumerate}
Moreover, if $t_0=m\fp$, then $a_P(t_0)=(-1)^{m\deg P}\lvert P\rvert^{-1/2}$ depends only on the parity of $m$.
\end{lemma}

\begin{proof}
As $k>\kappa_\flat N$, $H_{\mathrm{cl}}\ge\max\{1,\frac12e^{k-\kappa_\flat N}\}$.

(i) As $\fm(t')\ge\frac k2>0$, $\min\{n,\frac1{2s(t')\log q}\}\ge e^k$, so $2s(t')\log q\le e^{-k}$. For $d=\deg P\le H_{\mathrm{cl}}$, put $x=(t'-t_0)d\log q$; then $\lvert x\rvert\le\frac12e^{-\kappa_\flat N}$. As $t_0d\log q=m\pi d$, $a_P(t')=(-1)^{md}\cos x\lvert P\rvert^{-1/2}$ and $a_P(t_0)=(-1)^{md}\lvert P\rvert^{-1/2}$, which gives the last assertion (for $m=1$, it is Lemma~\ref{I:l:mirror} at $s=0$) and $\lvert a_P(t')-a_P(t_0)\rvert\le\frac{x^2}2\lvert P\rvert^{-1/2}$.

(ii) By~\eqref{I:e:Nq}, $\sum_{\deg P\le H_{\mathrm{cl}}}\lvert P\rvert^{-1}\le1+\log H_{\mathrm{cl}}\le k+1$; with (i), the second sum is $\le\frac1{64}e^{-4\kappa_\flat N}(1+N)$.

(iii) We may assume $H_{\mathrm{cl}}<H_1$. By~\eqref{I:e:Nq}, with $\phi=2t'\log q$ and $\lVert\phi\rVert=2s(t')\log q$, the sum is at most
\[\frac12\sum_{H_{\mathrm{cl}}<d\le H_1}\frac1d+\frac12\sum_{H_{\mathrm{cl}}<d\le H_1}\frac{\cos(d\phi)}d .\]
The first sum is $\le\log\frac{H_1}{H_{\mathrm{cl}}}\le N-k+\kappa_\flat N+v$. For the second, let $K=H_1$ if $\lVert\phi\rVert\le1/H_1$ and $K=\lfloor1/\lVert\phi\rVert\rfloor$ otherwise. The terms $d\in\,]H_{\mathrm{cl}},K]$ contribute at most $\log^+(K/H_{\mathrm{cl}})$, and, if $K<H_1$, Abel summation as in Lemma~\ref{I:l:osc} bounds the others by $\pi$. Now $\min\{H_1,1/\lVert\phi\rVert\}<e^{k+1}$: if $k+1\le N$, by $\fm(t')<\frac{k+1}2$; if $k+1>N$, by $H_1\le n$. So $\log^+(K/H_{\mathrm{cl}})\le1+\kappa_\flat N+v$, and the sum is $\le\frac12(N-k)+\kappa_\flat N+v+\frac{1+\pi}2$.
\end{proof}

Let $\eta\in\,]0,\frac1{10}]$ and $\kappa_\flat=\eta^2/400\le\frac1{40000}$. Put $C_\kappa=5\log q/\kappa_\flat$, $\sigma_\kappa^2=\log(60/\kappa_\flat^2)$ and $\delta_N=4\kappa_\flat N+\frac54\log N+10.5$. Let $N_\eta(q)$ be the least real $\ge100$ such that, for $N\ge N_\eta(q)$:
\begin{equation}\label{I:e:Neta}
\begin{gathered}
N\ge N_*(\kappa_\flat,q),\qquad n^{\kappa_\flat}\ge\frac{30N}{\kappa_\flat},\qquad N^2\le n\log q,\\ \log\frac{5e\kappa_\flat N}{2\sigma_\kappa^2}\ge\frac{35}{\kappa_\flat},\qquad\frac{\delta_N+1}N\le4\kappa_\flat+\frac{\eta^2}{100},\\
2(4N+1)N\le e^{4\kappa_\flat N-2},\qquad\frac{11nN}{\kappa_\flat}\,\etr\le q^{-n/20}\le e^{-4N},\\
3e^{-N/2}+22.3\,e^{60}C_\kappa N^6e^{-0.033N}+120\,C_\kappa N^2e^{-\eta^2N/4}\le e^{-\eta^2N/8}.
\end{gathered}
\end{equation}
Each condition holds for $N$ large enough. For $N\ge N_\eta(q)$ and $N\le\Lambda\le2N$, we take $h$, $R'$, $\cT'$, $\delta_\cT$ as in~\eqref{I:e:fine}, and
\begin{equation}\label{I:e:H1}
H_1=\Bigl\lfloor\frac{\kappa_\flat n}{15N}\Bigr\rfloor,\qquad S'(D;t)=\sum_{\deg P\le H_1}\chi_D(P)\varpi_1(\deg P)a_P(t),\qquad S''=S_h-S' .
\end{equation}
Then $\lvert\cT'\rvert\le5n/\kappa_\flat$; by the second condition of~\eqref{I:e:Neta}, $\frac{\kappa_\flat n}{30N}\le H_1\le\frac{\kappa_\flat n}{15N}$ and $n^{1-\kappa_\flat}\le H_1$; and $H_1<\frac n{2\kappa_\flat N}\le\frac n{\kappa_\flat\Lambda}\le h\le\frac{2n}{\kappa_\flat\Lambda}\le n$.

\begin{proposition}[Reduction {\cite[\propw~4.5]{P10}}]\label{I:p:red2}
Let $N\ge N_\eta(q)$ and $N\le\Lambda\le2N$. Then, with $\Lambda^-$ as in Proposition~\ref{I:p:red},
\begin{cadre}
\[\PP_D(\sM_n>\Lambda)\le e^{-3\Lambda}+\frac{7.5}{\kappa_\flat}e^{-4\Lambda}+\frac{5n}{\kappa_\flat}\,\etr+\PP_D\Bigl(\bigcup_{t'\in\cT'}\bigl\{S'(D;t')\ge\Lambda^--\fm(t')\bigr\}\Bigr).\]
\end{cadre}
\end{proposition}

\begin{proof}
By the third condition of~\eqref{I:e:Neta}, $\Lambda\le2N\le2n\log q/N$, so the hypotheses of Proposition~\ref{I:p:red} hold. Its Steps~1 and~2 give an event $\cE_\partial$ with $\PP_D(\cE_\partial^c)\le e^{-3\Lambda}$ such that, on $\cE_\partial$, for every $t$ and some $t'\in\cT'$ with $\lvert t-t'\rvert\le\delta_\cT$ modulo $2\fp$, $\log\lvert L(\frac12+it,\chi_D)\rvert\le\kappa_\flat\Lambda+S'(t')+S''(t')+\fm(t')+\frac12\log N+7.7$. If the left-hand side exceeds $\Lambda$, then $S''(t')\ge\kappa_\flat\Lambda$ or $S'(t')\ge\Lambda^--\fm(t')$.

The coefficients of $S''$ are carried by the primes of degree in $]H_1,h]$; by~\eqref{I:e:Nq}, their sum of squares is $\le\log\frac h{H_1}\le\sigma_\kappa^2$, as $h\le\frac{2n}{\kappa_\flat N}$ and $H_1\ge\frac{\kappa_\flat n}{30N}$. Let $r=\lfloor n/(5h)\rfloor$; as $\frac n{\kappa_\flat\Lambda}\le h\le\frac65\cdot\frac n{\kappa_\flat\Lambda}$ and $\kappa_\flat\Lambda\ge42$, we have $\frac{\kappa_\flat\Lambda}7\le r\le\frac{\kappa_\flat\Lambda}5$. By~\eqref{I:e:tail} with $H=h$, $\sigma^2=\sigma_\kappa^2$ and $z=\kappa_\flat\Lambda$,
\[\PP_D\bigl(S''(t')\ge\kappa_\flat\Lambda\bigr)\le1.5\Bigl(\frac{2\sigma_\kappa^2}{5e\kappa_\flat N}\Bigr)^{\kappa_\flat\Lambda/7}+\etr\le1.5\,e^{-5\Lambda}+\etr,\]
by the fourth condition of~\eqref{I:e:Neta}. The union over $\cT'$ costs at most $\frac{7.5}{\kappa_\flat}e^{-4\Lambda}+\frac{5n}{\kappa_\flat}\etr$, as $n\le e^\Lambda$.
\end{proof}

\begin{theorem}[Whole period, $(\frac12+\eta)\log n\le y\le\log n$ {\cite[\thmw~4.6]{P10}}]\label{I:t:two}
Let $\eta\in\,]0,\frac1{10}]$. There is $C=C(q,\eta)$ such that, for every integer $n\ge2$, even or odd, and every $y$ with $(\frac12+\eta)\log n\le y\le\log n$,
\begin{cadre}
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C\,e^{-y}\,n^{-\eta^2/8}.\]
\end{cadre}
\end{theorem}

\begin{proof}
\emph{Step 0.} If $N<N_\eta(q)$, then $y\le N$ and $e^{-y}n^{-\eta^2/8}\ge e^{-2N_\eta(q)}$; the bound is trivial with $C\ge e^{2N_\eta(q)}$. We assume $N\ge N_\eta(q)$.

\emph{Step 1: reduction.} Let $\fb=y/N\in[\frac12+\eta,1]$ and $\Lambda=m_n+y=(1+\fb)N-\frac34\log N\in[N,2N]$. We apply Proposition~\ref{I:p:red2}. As $(1-2\kappa_\flat)(1+\fb)\ge1+\fb-4\kappa_\flat$, $\Lambda^-\ge(1+\fb-4\kappa_\flat)N-\frac54\log N-9$. We group the $t'\in\cT'$ in the packets $\cT'_k=\{t':\lfloor2\fm(t')\rfloor=k\}$, $0\le k\le\lfloor N\rfloor$, with $u_k=\min\{\frac{k+1}2,\frac N2\}$, as in Step~3 of the proof of Theorem~\ref{I:t:per}; thus $\fm\le u_k$ on $\cT'_k$ and $\lvert\cT'_k\rvert\le C_\kappa(ne^{-k}+1)$.

\emph{Step 2: far packets, $k\le\frac N2$.} By Lemma~\ref{I:l:env}~(ii) with $H=H_1$ and $\varpi=\varpi_1$, the variance of $S'(t')$ is $\le\sigma_+^2:=\frac N2+\fm(t')+2.6$, and $2\sigma_+^2\le N+2\fm(t')+6$. We have $\Lambda^--\fm(t')\ge1$, and $\lfloor(\Lambda^--\fm(t'))^2/(2\sigma_+^2)\rfloor H_1\le4N\cdot\frac{\kappa_\flat n}{15N}\le\frac n5$. By~\eqref{I:e:tailG}, $\PP_D(S'(t')\ge\Lambda^--\fm(t'))\le4.1\exp(-\frac{(\Lambda^--\fm(t'))^2}{N+2\fm(t')+6})+\etr$. As in Steps~3 and~4 of the proof of Theorem~\ref{I:t:per}, with $c=2u_k/N$,
\[\frac{(\Lambda^--u_k)^2}{N+2u_k+6}\ge N\frac{(\fs-c/2)^2}{1+c}-60-5\log N .\]
As $k\le\frac N2$ and $N\ge100$, $c\le0.51$; by Lemma~\ref{I:l:one}, the contribution $\Pi_k$ of the packet $k$ satisfies
\[\begin{aligned}\Pi_k&\le4.1\cdot2eC_\kappa\exp\Bigl(N\Bigl[(1-c)-\frac{(\fs-c/2)^2}{1+c}\Bigr]+60+5\log N\Bigr)+\lvert\cT'_k\rvert\,\etr\\&\le22.3\,e^{60}C_\kappa N^5e^{-y-0.033N}+\lvert\cT'_k\rvert\,\etr .\end{aligned}\]
There are at most $N$ such packets.

\emph{Step 3: near packets, $\frac N2<k\le N$; decomposition.} Let $c=k/N\in\,]\frac12,1]$, $H_{\mathrm{cl}}=\lfloor e^{k-\kappa_\flat N}\rfloor$, $t'\in\cT'_k$ and $t_0\in\fp\ZZ$ with $\lvert t'-t_0\rvert=s(t')$. We write $S'(t')=G_{t_0}+R(t')+F(t')$, where
\[G_{t_0}=\sum_{\deg P\le H_{\mathrm{cl}}}\chi_D(P)\varpi_1(\deg P)a_P(t_0),\qquad R(t')=\sum_{\deg P\le H_{\mathrm{cl}}}\chi_D(P)\varpi_1(\deg P)\bigl(a_P(t')-a_P(t_0)\bigr),\]
and $F(t')$ carries the primes of degree in $]H_{\mathrm{cl}},H_1]$; note $H_{\mathrm{cl}}\le n^{1-\kappa_\flat}\le H_1$. By Lemma~\ref{I:l:packet}, $G_{t_0}$ takes only two values $G^{(0)}$, $G^{(1)}$, according to the parity of $t_0/\fp$; let $\cT'^{(\iota)}_k$ ($\iota\in\{0,1\}$) be the corresponding points. Let $\mathsf t_k=(1+\fb-\frac c2)N-\delta_N$. As $\fm(t')<\frac{cN}2+\frac12$, $\Lambda^--\fm(t')-1\ge\mathsf t_k$, so
\[\bigcup_{t'\in\cT'_k}\bigl\{S'(t')\ge\Lambda^--\fm(t')\bigr\}\subset\bigcup_{t'\in\cT'_k}\bigl\{R(t')\ge1\bigr\}\ \cup\bigcup_{\iota\in\{0,1\}}\ \bigcup_{t'\in\cT'^{(\iota)}_k}\bigl\{G^{(\iota)}+F(t')\ge\mathsf t_k\bigr\}.\]

\emph{Step 4: the remainder $R$.} By Lemma~\ref{I:l:packet}~(i)--(ii), the coefficients of $R(t')$ have modulus $\le\lvert P\rvert^{-1/2}$ and sum of squares $\le e^{-4\kappa_\flat N}N$. Let $r=\lceil2\Lambda\rceil\le4N+1$; then $rH_{\mathrm{cl}}\le(4N+1)n^{1-\kappa_\flat}\le\frac n5$. By~\eqref{I:e:tail} with $H=H_{\mathrm{cl}}$, $z=1$ and $\sigma^2=e^{-4\kappa_\flat N}N$, and the sixth condition of~\eqref{I:e:Neta},
\[\PP_D\bigl(R(t')\ge1\bigr)\le1.5\Bigl(\frac{2(4N+1)N\,e^{-4\kappa_\flat N}}e\Bigr)^r+\etr\le1.5\,e^{-6\Lambda}+\etr .\]
The union over $\cT'$ costs at most $\frac{7.5}{\kappa_\flat}e^{-5\Lambda}+\frac{5n}{\kappa_\flat}\etr$.

\emph{Step 5: two scales.} Fix $\iota$ and write $G=G^{(\iota)}$. Let $\varepsilon_\eta=4\kappa_\flat+(\frac54\log N+11.5)/N$; by the fifth condition of~\eqref{I:e:Neta}, $\varepsilon_\eta\le\frac{\eta^2}{50}$, and $\varepsilon_\eta N=\delta_N+1\ge1$. Put
\[\begin{gathered}\sigma_G^2=k+1\le(c+\varepsilon_\eta)N,\qquad\sigma_F^2=\tfrac12(N-k)+\kappa_\flat N+2.8\le\tfrac12(1-c+\varepsilon_\eta)N,\\ m_+=\lceil\mathfrak u_\fb N\rceil,\qquad\mathfrak u_\fb=\fb+\tfrac c2-2\varepsilon_\eta,\end{gathered}\]
and $z_m=\mathsf t_k-1-m$ for integers $m\ge0$. By Lemma~\ref{I:l:packet}~(ii)--(iii), $\sigma^2(G)\le\sigma_G^2$ and $\sigma^2(F(t'))\le\sigma_F^2$. Splitting according to the value of $G$ (less than $1$, in $[m,m+1[$ for $1\le m<m_+$, at least $m_+$),
\[\begin{aligned}\PP_D\Bigl(\bigcup_{t'\in\cT'^{(\iota)}_k}\{G+F(t')\ge\mathsf t_k\}\Bigr)\le{}&\sum_{t'}\PP_D\bigl(F(t')\ge z_0\bigr)+\sum_{m=1}^{m_+-1}\sum_{t'}\PP_D\bigl(G\ge m,\ F(t')\ge z_m\bigr)\\&+\PP_D(G\ge m_+).\end{aligned}\]
For $0\le m<m_+$, let $\mathfrak u=m/N<\mathfrak u_\fb$ and $\Delta_{\mathfrak u}=1+\fb-\frac c2-\varepsilon_\eta-\mathfrak u$; then $z_m=\Delta_{\mathfrak u}N$ and, by Lemma~\ref{I:l:two}~(b), $z_m\ge\varepsilon_\eta N\ge1$. Moreover $z_m\le2N$, $m<\frac32N$, $\sigma_G^2\ge\frac N2$ and $\sigma_F^2\ge\kappa_\flat N$, so $\lfloor m^2/(2\sigma_G^2)\rfloor+\lfloor z_m^2/(2\sigma_F^2)\rfloor\le\frac{3N}{\kappa_\flat}$, and $\frac{3N}{\kappa_\flat}H_1\le\frac n5$.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Term $m=0$.} By~\eqref{I:e:tailG} with $H=H_1$, $\PP_D(F(t')\ge z_0)\le4.1e^{-z_0^2/(2\sigma_F^2)}+\etr$, with $\frac{z_0^2}{2\sigma_F^2}\ge\frac{\Delta_0^2N}{1-c+\varepsilon_\eta}$.
\item \emph{Terms $1\le m<m_+$.} By Lemma~\ref{I:l:joint} with $H=H_1$, $\PP_D(G\ge m,F(t')\ge z_m)\le16.7e^{-m^2/(2\sigma_G^2)-z_m^2/(2\sigma_F^2)}+\etr$, with $\frac{m^2}{2\sigma_G^2}\ge\frac{\mathfrak u^2N}{2(c+\varepsilon_\eta)}$ and $\frac{z_m^2}{2\sigma_F^2}\ge\frac{\Delta_{\mathfrak u}^2N}{1-c+\varepsilon_\eta}$.
\item \emph{Term $m_+$.} By~\eqref{I:e:tailG} with $H=H_{\mathrm{cl}}$ (licit, as $\lfloor m_+^2/(2\sigma_G^2)\rfloor H_{\mathrm{cl}}\le3Nn^{1-\kappa_\flat}\le\frac n5$), $\PP_D(G\ge m_+)\le4.1e^{-m_+^2/(2\sigma_G^2)}+\etr$, and, by Lemma~\ref{I:l:two}~(a), $\frac{m_+^2}{2\sigma_G^2}\ge(\fb+\frac{\eta^2}4)N$.
\end{itemize}
We have $\lvert\cT'^{(\iota)}_k\rvert\le C_\kappa(e^{(1-c)N}+1)\le2C_\kappa e^{(1-c)N}$, and, by Lemma~\ref{I:l:two}~(b), $(1-c)N-\frac{\mathfrak u^2N}{2(c+\varepsilon_\eta)}-\frac{\Delta_{\mathfrak u}^2N}{1-c+\varepsilon_\eta}\le-y-\frac{\eta^2}4N$ for $0\le m<m_+$. As $m_+-1\le\frac32N$, the probability of Step~5 is
\[\le\bigl(4.1\cdot2C_\kappa+\tfrac32N\cdot16.7\cdot2C_\kappa+4.1\bigr)e^{-y-\eta^2N/4}+E_k^{(\iota)}\le60\,NC_\kappa\,e^{-y-\eta^2N/4}+E_k^{(\iota)},\]
where $E_k^{(\iota)}=(1+\frac32N)\lvert\cT'^{(\iota)}_k\rvert\,\etr+\etr$.

\emph{Step 6: summation.} There are at most $N$ near packets and two values of $\iota$. The number of terms $\etr$ in Steps~2 to~5 and in Proposition~\ref{I:p:red2} is $\le\lvert\cT'\rvert(4+\frac32N)+2N\le\frac{11nN}{\kappa_\flat}$; by the seventh condition of~\eqref{I:e:Neta}, their sum is $\le q^{-n/20}\le e^{-4N}\le e^{-2\Lambda}$. The terms $e^{-3\Lambda}$, $\frac{7.5}{\kappa_\flat}e^{-4\Lambda}$ and $\frac{7.5}{\kappa_\flat}e^{-5\Lambda}$ sum to $\le2e^{-2\Lambda}$, as $\frac{15}{\kappa_\flat}\le e^\Lambda$. As $\Lambda\ge y\ge\frac N2$, $3e^{-2\Lambda}\le3e^{-y-N/2}$. In total,
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le e^{-y}\Bigl(3e^{-N/2}+22.3\,e^{60}C_\kappa N^6e^{-0.033N}+120\,C_\kappa N^2e^{-\eta^2N/4}\Bigr)\le e^{-y}n^{-\eta^2/8},\]
by the last condition of~\eqref{I:e:Neta}. We take $C=e^{2N_\eta(q)}$.
\end{proof}

\begin{corollary}[Beyond $(\frac12+\eta)\log n$ {\cite[\corw~4.7(i)]{P10}}]\label{I:c:beyond}
Let $\eta\in\,]0,\frac1{10}]$. There is $C(q,\eta)$ such that, for every $n\ge2$ and every $y\ge(\frac12+\eta)\log n$, $\PP_D(\sM_n>m_n+y)\le C(q,\eta)\,e^{-y}$.
\end{corollary}

\begin{proof}
For $y\le\log n$, this is Theorem~\ref{I:t:two}, as $n^{-\eta^2/8}\le1$. For $y>\log n$, $y\ge\frac9{10}\log n$ and $\frac9{10}>\frac{\sqrt5-1}2$; this is Theorem~\ref{I:t:per} with $\fb_1=\frac9{10}$, valid for every $q$ and every $n\ge2$.
\end{proof}

\subsection{Proof of Theorem~\ref{I:t:main} and Corollary~\ref{I:c:tight}}\label{I:ss:proofmain}

\begin{corollary}[Macroscopic window {\cite[\corw~3.11(ii)]{P10}}]\label{I:c:mac}
There is $C(q)$ such that, for every integer $n\ge2$ and every $y\ge1$,
\begin{cadre}
\[\PP_D\Bigl(\sup_{t\in\Imac}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>m_n+y\Bigr)\le C(q)\,(1+y)\,e^{-2y}.\]
\end{cadre}
\end{corollary}

\begin{proof}
Let $\gamma_{\mathrm{mac}}=\lceil\log(4\log q/\pi)\rceil$. On $\Imac$, $s(t)\ge\frac\fp4=\frac\pi{4\log q}\ge e^{-\gamma_{\mathrm{mac}}}$. For $1\le y\le\frac N{200}$, this is Theorem~\ref{I:t:offsym} with $\gamma_0=\gamma_{\mathrm{mac}}$. For $y\ge\max\{\frac N{200},3\gamma_{\mathrm{mac}}\}$, this is Theorem~\ref{I:t:far} with $\gamma_0=\gamma_{\mathrm{mac}}$, as $e^{\gamma_{\mathrm{mac}}-2y}\le e^{\gamma_{\mathrm{mac}}}(1+y)e^{-2y}$. In the remaining case, $\frac N{200}<y<3\gamma_{\mathrm{mac}}$, so $y<3\gamma_{\mathrm{mac}}$, which depends only on $q$; the bound is trivial once $C(q)\ge e^{6\gamma_{\mathrm{mac}}}$.
\end{proof}

\begin{corollary}[Uniformity in $y$ {\cite[\corw~4.7(ii)]{P10}}]\label{I:c:unif}
Let $\eta\in\,]0,\frac1{10}]$. There is $C(q,\eta)$ such that, for every integer $n\ge2$ and every $y\in[1,\frac N{100}]\cup[(\frac12+\eta)N,\infty[$,
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\le C(q,\eta)\,(1+y)\,e^{-y}.\]
\end{corollary}

\begin{proof}
On $[1,\frac N{100}]$, this is Theorem~\ref{I:t:period}; on $[(\frac12+\eta)N,\infty[$, Corollary~\ref{I:c:beyond}, as $e^{-y}\le(1+y)e^{-y}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:t:main}]
(a) is Theorem~\ref{I:t:period}. In (b), the first bound is Theorem~\ref{I:t:two} and the second, for $y>N$, is Corollary~\ref{I:c:beyond}; $C(q,\eta)$ is the larger of their two constants. (c) is Corollary~\ref{I:c:mac}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{I:c:tight}]
Let $\varepsilon\in\,]0,1[$ and $C(q)$ the constant of Theorem~\ref{I:t:main}(a). As $(1+y)e^{-y}\to0$, there is $y=y(\varepsilon,q)\ge1$ with $C(q)(1+y)e^{-y}\le\varepsilon$. For every $n$ with $N\ge100y$, we have $1\le y\le\frac N{100}$, and Theorem~\ref{I:t:main}(a) gives $\PP_D(\sM_n>m_n+y)\le\varepsilon$.
\end{proof}

\section*{Constants}\phantomsection\label{I:sec:constants}
\addcontentsline{toc}{section}{Constants}

\begin{table}[htbp]
\centering\footnotesize
\phareStretch{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
Constant & Value or bound & Reference\\
\midrule
$c_0$ & $\log\frac8{8-\pi}$ (absolute) & Proposition~\ref{I:p:grid}\\
$C_G$ & $\max\{4,\frac{8\log q}\pi\}$ & Proposition~\ref{I:p:grid}\\
$n_0(q)$ & $\ge\exp\max\{2^{63},250\log q\}$, enlarged finitely many times & \S\ref{I:sec:scales}\\
$C_V(q)$, $C'$, $y_0(q)$ & $3.2+\frac12\log(2\log q)$; $C_V(q)+11$; $\max\{8000,10\,C'\}$ & \eqref{I:e:CV}\\
$\underline\delta_q$, $\overline\delta_q$ & \eqref{I:e:deltabar}; $11841$ and $12000$ if $\log(q+1)\le2^{11824}$ & Lemma~\ref{I:l:thresholds}\\
$C_{\mathrm{BW}}$, $C_{\mathrm{BU}}$, $C^\flat$, $C_\diamond$ & $e^{107}$, $e^{210}$, $\le e^{240}$, $e^{330}$ (absolute) & \S\ref{I:ss:tube}\\
$K_\cQ^\bullet(q)$ & $e^{444}(1+\overline\delta_q)^{10}(q+1)^6e^{2^{10020}}$ & \S\ref{I:ss:final}\\
$K=K(q)$, $K_8=K_8(q)$ & constants of Propositions~\ref{I:p:initial}--\ref{I:p:zones}; $K_8=2^{10}C_GC_0^*$ & \S\S\ref{I:ss:initial}--\ref{I:ss:zones}\\
$C(q)$ & Theorem~\ref{I:t:main}(a), (c); Theorems~\ref{I:t:period}, \ref{I:t:offsym} & \S\S\ref{I:ss:zones}, \ref{I:ss:proofmain}\\
$C_{\mathrm{ex}}(q)$ & constant \cite[(7.2)]{P16}; $\log C_{\mathrm{ex}}(q)\ge2^{10020}+6\log(q+1)$ & Theorem~\ref{I:t:exact}\\
$c_\sharp(q)$, $n_c(q)$ & constant and threshold of \cite[\thmw~1.1(iii)]{PII} & \S\ref{I:ss:results}\\
$\fb_1$, $C(q,\fb_1)$ & $\fb_1>\frac{\sqrt5-1}2$ & Theorem~\ref{I:t:per}\\
$\eta$, $C(q,\eta)$ & $\eta\in\,]0,\frac1{10}]$ & Theorem~\ref{I:t:two}, Corollary~\ref{I:c:beyond}\\
$y(\varepsilon,q)$ & $\varepsilon\in\,]0,1[$ & Corollary~\ref{I:c:tight}\\
\bottomrule
\end{tabular}
\caption{The constants that appear in the statements.}\label{I:tab:constants}
\end{table}

\clearpage
\section*{Declaration of AI use}\phantomsection\label{I:sec:AI}
\addcontentsline{toc}{section}{Declaration of AI use}

Following the form proposed in~\cite{Gal24}, the use of generative artificial intelligence tools in the preparation of this article is declared below; \enquote{mixed} denotes a hybrid work, carried out jointly by the author and the tool. Line~IV completes the form.

\begin{center}\footnotesize
\phareStretch{1.2}%
\begin{tabular}{@{}lccc l@{}}
\toprule
\phareET{Step} & Yes & No & Mixed & \phareOBS{Observations}\\
\midrule
\multicolumn{5}{@{}l}{\emph{I. Plan}}\\
\phareET{Ideation} & & & $\checkmark$ & \phareOBS{Delimitation of the topic and choice of the target statements: author.\\ Work plan and proof outlines: mixed.}\\
\phareET{Information retrieval and synthesis of the state of the art} & & & $\checkmark$ & \phareOBS{References and reused statements located by the AI.}\\
\midrule
\multicolumn{5}{@{}l}{\emph{II. Write}}\\
\phareET{Drafting} & & & $\checkmark$ & \phareOBS{Mixed proofs written under the direction of the author, then submitted to audits by a second instance of the AI in adversarial mode.}\\
\phareET{Rephrasing} & & & & \phareOBS{}\\
\midrule
\multicolumn{5}{@{}l}{\emph{III. Revise}}\\
\phareET{Spelling and/or grammar correction} & $\checkmark$ & & & \phareOBS{}\\
\phareET{Abstract and/or keyword generation} & & & $\checkmark$ & \phareOBS{Keywords and MSC~2020 classification proposed by the AI, adopted by the author.}\\
\phareET{Transformation} & $\checkmark$ & & & \phareOBS{pdfLaTeX compilation; TikZ and pgfplots figures; English version translated by the AI from the French version; parity of the two versions checked by a script.}\\
\midrule
\multicolumn{5}{@{}l}{\emph{IV. Compute (added field)}}\\
\phareET{Numerical checks} & & & $\checkmark$ & \phareOBS{Numerical evaluation of the constants, sums and bounds of explicit functions by the AI; checking by the author.}\\
\bottomrule
\end{tabular}
\end{center}

The AI is not an author of this work. The author has checked all statements, proofs, computations and references, and bears sole responsibility for them.


{\phareRefnameIA
}


\begin{thebibliography}{99}
\bibitem{P08} \RLpre{Upper bound for the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ to precision $O(1)$}{25522828}
\bibitem{P09} \RLpre{Lower bound for the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ to precision $O(1)$ and analogue of the Fyodorov--Hiary--Keating conjecture}{25523873}
\bibitem{P10} \RLpre{Tightness and tails of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ for every odd prime power $q$}{25528200}
\bibitem{P10bis} \RLpre{Lower bound for the upper tail of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$: order $e^{-y}$ over the period}{25561342}
\bibitem{P12} \RLpre{Maximum of $\log|L(\frac12+it,\chi_{8d})|$ on a bounded interval under the generalized Riemann hypothesis: tightness and tails}{25531464}
\bibitem{P16} \RLpre{Upper bound for the upper tail of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$: exact order $e^{-y}$}{25605452}
\bibitem{P18} \RLpre{Exact order of the upper tail of the maximum of $\log|L(\frac12+it,\chi_{8d})|$ over $[-1,1]$ under the generalized Riemann hypothesis}{25720823}
\end{thebibliography}
\end{document}